\documentclass[11pt,a4paper]{article}
\usepackage[margin=25mm]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,needspace,enumitem}
\usepackage[dvipsnames]{xcolor}
\usepackage[expansion=false]{microtype}
\usepackage[titles]{tocloft}
\usepackage{tikz}
\definecolor{glowblue}{HTML}{24576C}
\definecolor{glowgold}{HTML}{BE771E}
\definecolor{sea}{HTML}{14847F}
\definecolor{violetink}{HTML}{674588}
\usepackage{hyperref}

\definecolor{citeblue}{RGB}{0,62,168}
\definecolor{linkred}{RGB}{168,24,36}
\definecolor{urlgreen}{RGB}{0,104,74}
\hypersetup{
    colorlinks=true,
    citecolor=citeblue,
    linkcolor=black,
    urlcolor=urlgreen,
    pdftitle={Hadamard magnetism VI: Quantum spin pressure and its approximation},
    pdfauthor={T. Banica and S. Pineda Montoya}
}

\newtheorem*{theoremA}{Theorem A}
\newtheorem*{theoremB}{Theorem B}
\newtheorem*{theoremC}{Theorem C}
\newtheorem*{theoremD}{Theorem D}
\newtheorem*{theoremE}{Theorem E}
\newtheorem*{theoremF}{Theorem F}
\newtheorem*{theoremG}{Theorem G}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}

\begin{document}
\predisplaypenalty=10000
\postdisplaypenalty=10000

\begin{center}
{\LARGE Hadamard magnetism\\
VI: Quantum spin pressure and its approximation\par}
\bigskip
{\large T. Banica and S. Pineda Montoya\par}
\end{center}

\setlength{\skip\footins}{18pt plus 2pt minus 1pt}
\insert\footins{\hsize=\textwidth\footnotesize
\kern 3pt
\noindent\textit{2020 Mathematics Subject Classification.} Primary 82B20. Secondary 82B26, 81P15, 05B20.\par
\par}

\begin{abstract}
Can one distinguish two crossed arrays of spins by cooling them, when the exchange spectra and all bond magnitudes agree? For Pauli spins coupled by a complex Hadamard matrix of order $4$, the eighth moment of the energy detects a phase. The specific heats of the real and Fourier arrays cross exactly once. We locate the crossing within an interval of length $10^{-12}$. For a family of Fourier deformations of twice odd order the first variable moment occurs at order $16$. It detects Fourier equivalence, although all spectra with up to $3$ excitations stay fixed. At order $6$ the Fourier matrix minimizes this moment for quantum spins and maximizes it for planar rotators. We ask more generally when the pressure of a magnet can be computed by treating prescribed blocks independently. At fixed positive temperature, for linearly independent traceless spins, bounded upper exchange edge and bounded mean incidence of internal energies, the error per site tends to zero precisely when the trace norm of the exchange between blocks is $o(N)$. We study unbounded spectra, give a criterion using the spectral gap on the modes and characterize the physical partitions preserving a Hadamard diagonal algebra.
\end{abstract}

\begingroup
\hypersetup{linkcolor=linkred}
\color{linkred}
\setlength{\cftbeforesecskip}{0pt}
\addtolength{\baselineskip}{1pt}
\tableofcontents
\endgroup

\linespread{1.0}\selectfont
\setlength{\parskip}{0.8pt plus 4pt}
\setlength{\abovedisplayskip}{8.5pt plus 10pt minus 4pt}
\setlength{\belowdisplayskip}{8.5pt plus 10pt minus 4pt}
\section*{Introduction}
\phantomsection\addcontentsline{toc}{section}{Introduction}

Take $4$ horizontal wires crossing $4$ vertical wires and put a spin on each wire. Start with the Walsh array. Turn the phases at the $4$ crossings of the second and fourth wires of both layers through the same angle, keeping the strengths of all $16$ bonds fixed. A single excitation has exactly the same energies as before. Will the magnet have the same specific heat?

This question goes back to the Ising experiment in \cite{HM1,Ising}. For a real Hadamard matrix $H$ of order $m$ the energy of the $2$ layers of signs $a,b$ is $-a^t H b/\sqrt m$. Sampling the spins independently at infinite temperature gives the whole energy distribution. At order $20$ even the $3$ inequivalent real arrays have the same distribution. One needs finer information, for instance the correlations of selected wires, to tell them apart.

In the planar model of \cite{Rotators} each spin can turn continuously. The eighth moment of the energy is the first that can distinguish the phases of two Hadamard matrices of the same order \cite{Unification,Rotators}. In the first model of \cite{Designs} the coupling matrix stays fixed while the spins fluctuate. Let us combine these ideas with a quantum spin on each wire, retaining $2$ transverse components. A phase at a junction now specifies how to rotate these components when coupling the wires. We take units with Boltzmann constant one.

Take a complex Hadamard matrix of order $m$ and divide it by $\sqrt m$. The resulting matrix $\Gamma$ is unitary. Let it couple the $2$ layers. The self-adjoint matrix of the interaction between the sets is
$$A=\begin{pmatrix}0&\Gamma\\
\Gamma^*&0\end{pmatrix}$$
so there are just $2$ eigenvalues, $1$ and $-1$, each with multiplicity $m$. Even the absolute values of all entries are fixed.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!35] (0,0) to (3.45,0);
\draw[black!35] (0,0.69) to (3.45,0.69);
\draw[black!35] (0,1.38) to (3.45,1.38);
\draw[black!35] (0,2.07) to (3.45,2.07);
\draw[black!35] (0.69,-0.51) to (0.69,2.58);
\draw[black!35] (1.38,-0.51) to (1.38,2.58);
\draw[black!35] (2.07,-0.51) to (2.07,2.58);
\draw[black!35] (2.76,-0.51) to (2.76,2.58);
\filldraw[fill=white,draw=black!27] (0.69,2.07) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.69,2.07) to (0.9105,2.07);
\filldraw[fill=white,draw=black!27] (1.38,2.07) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.38,2.07) to (1.6005,2.07);
\filldraw[fill=white,draw=black!27] (2.07,2.07) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.07,2.07) to (2.2905,2.07);
\filldraw[fill=white,draw=black!27] (2.76,2.07) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.76,2.07) to (2.9805,2.07);
\filldraw[fill=white,draw=black!27] (0.69,1.38) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.69,1.38) to (0.9105,1.38);
\filldraw[fill=white,draw=black!27] (1.38,1.38) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.38,1.38) to (1.6005,1.38);
\filldraw[fill=white,draw=black!27] (2.07,1.38) circle (0.225);
\draw[violetink,line width=1.1pt,->,>=stealth] (2.07,1.38) to (1.8495,1.38);
\filldraw[fill=white,draw=black!27] (2.76,1.38) circle (0.225);
\draw[violetink,line width=1.1pt,->,>=stealth] (2.76,1.38) to (2.5395,1.38);
\filldraw[fill=white,draw=black!27] (0.69,0.69) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.69,0.69) to (0.9105,0.69);
\filldraw[fill=white,draw=black!27] (1.38,0.69) circle (0.225);
\draw[violetink,line width=1.1pt,->,>=stealth] (1.38,0.69) to (1.1595,0.69);
\filldraw[fill=white,draw=black!27] (2.07,0.69) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.07,0.69) to (2.2905,0.69);
\filldraw[fill=white,draw=black!27] (2.76,0.69) circle (0.225);
\draw[violetink,line width=1.1pt,->,>=stealth] (2.76,0.69) to (2.5395,0.69);
\filldraw[fill=white,draw=black!27] (0.69,0) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.69,0) to (0.9105,0);
\filldraw[fill=white,draw=black!27] (1.38,0) circle (0.225);
\draw[violetink,line width=1.1pt,->,>=stealth] (1.38,0) to (1.1595,0);
\filldraw[fill=white,draw=black!27] (2.07,0) circle (0.225);
\draw[violetink,line width=1.1pt,->,>=stealth] (2.07,0) to (1.8495,0);
\filldraw[fill=white,draw=black!27] (2.76,0) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.76,0) to (2.9805,0);
\node[] at (1.725,-0.76) {$z=1$};
\draw[black!35] (7.7,0) to (11.15,0);
\draw[black!35] (7.7,0.69) to (11.15,0.69);
\draw[black!35] (7.7,1.38) to (11.15,1.38);
\draw[black!35] (7.7,2.07) to (11.15,2.07);
\draw[black!35] (8.39,-0.51) to (8.39,2.58);
\draw[black!35] (9.08,-0.51) to (9.08,2.58);
\draw[black!35] (9.77,-0.51) to (9.77,2.58);
\draw[black!35] (10.46,-0.51) to (10.46,2.58);
\filldraw[fill=white,draw=black!27] (8.39,2.07) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (8.39,2.07) to (8.6105,2.07);
\filldraw[fill=white,draw=black!27] (9.08,2.07) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.08,2.07) to (9.3005,2.07);
\filldraw[fill=white,draw=black!27] (9.77,2.07) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.77,2.07) to (9.9905,2.07);
\filldraw[fill=white,draw=black!27] (10.46,2.07) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (10.46,2.07) to (10.6805,2.07);
\filldraw[fill=white,draw=black!27] (8.39,1.38) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (8.39,1.38) to (8.6105,1.38);
\filldraw[fill=white,draw=black!27] (9.08,1.38) circle (0.225);
\draw[sea,line width=1.1pt,->,>=stealth] (9.08,1.38) to (9.08,1.6005);
\filldraw[fill=white,draw=black!27] (9.77,1.38) circle (0.225);
\draw[violetink,line width=1.1pt,->,>=stealth] (9.77,1.38) to (9.5495,1.38);
\filldraw[fill=white,draw=black!27] (10.46,1.38) circle (0.225);
\draw[glowgold,line width=1.1pt,->,>=stealth] (10.46,1.38) to (10.46,1.1595);
\filldraw[fill=white,draw=black!27] (8.39,0.69) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (8.39,0.69) to (8.6105,0.69);
\filldraw[fill=white,draw=black!27] (9.08,0.69) circle (0.225);
\draw[violetink,line width=1.1pt,->,>=stealth] (9.08,0.69) to (8.8595,0.69);
\filldraw[fill=white,draw=black!27] (9.77,0.69) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.77,0.69) to (9.9905,0.69);
\filldraw[fill=white,draw=black!27] (10.46,0.69) circle (0.225);
\draw[violetink,line width=1.1pt,->,>=stealth] (10.46,0.69) to (10.2395,0.69);
\filldraw[fill=white,draw=black!27] (8.39,0) circle (0.225);
\draw[glowblue,line width=1.1pt,->,>=stealth] (8.39,0) to (8.6105,0);
\filldraw[fill=white,draw=black!27] (9.08,0) circle (0.225);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.08,0) to (9.08,-0.2205);
\filldraw[fill=white,draw=black!27] (9.77,0) circle (0.225);
\draw[violetink,line width=1.1pt,->,>=stealth] (9.77,0) to (9.5495,0);
\filldraw[fill=white,draw=black!27] (10.46,0) circle (0.225);
\draw[sea,line width=1.1pt,->,>=stealth] (10.46,0) to (10.46,0.2205);
\node[] at (9.425,-0.76) {$z=i$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 1.}} One spin on each of the $8$ wires. Each arrow gives the phase of a coupling of modulus $1/2$. A quarter turn at the crossings of the second and fourth wires of both layers changes the table on the left into the one on the right.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For 2 spin components the answer already depends on the phase of a Hadamard matrix of order $4$. With the Pauli matrices $X,Y$, take $D=(X-iY)/2$. The operator $D_i$ acts on the first set of spins and $D'_j$ on the second. Use
$$H_\Gamma=-2\sum_{ij}\left(\Gamma_{ij}D_i(D'_j)^*+\bar\Gamma_{ij}D_i^*D'_j\right)$$
and write $\tau=2^{-2m}Tr$. The comparison is between exchanges with identical spectra. Their spin Hamiltonians need not have identical spectra.

Use $\beta=1/T$. The normalized partition function is $Z(\beta)=\tau(e^{-\beta H_\Gamma})$, and the specific heat per spin is $\beta^2(\log Z)''/(2m)$. Thus a difference in the first variable even moment produces a difference in the high temperature specific heats. One must take the trace on all $2^{2m}$ spin states. Diagonalizing the exchange matrix alone would amount to studying only the propagation of one excitation, up to scale.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Coupling order $m$} & \textcolor{glowblue}{Spins} & \textcolor{glowblue}{One excitation} & \textcolor{glowblue}{Two excitations} & \textcolor{glowblue}{Full space}\\
\hline
$2$ & $4$ & $4$ & $6$ & $16$\\
\hline
$3$ & $6$ & $6$ & $15$ & $64$\\
\hline
$4$ & $8$ & $8$ & $28$ & $256$\\
\hline
$6$ & $12$ & $12$ & $66$ & $4096$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 1.}} Dimensions of the spaces being compared. In each sector a configuration is specified by the occupied wires, with at most one excitation per wire.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremA}[Isospectral exchanges]
Let $\Gamma$ be a normalized complex Hadamard matrix of order $m$ and put $Q_{ij}=\Gamma_{ij}^2$. All moments of $H_\Gamma$ through order $7$ depend only on $m$, and
$$\tau(H_\Gamma^8)=C_m+4736Tr[(QQ^*)^2]$$
where $C_m$ depends only on $m$. For the normalized matrix
$$\Gamma=\frac12\begin{pmatrix}
1&1&1&1\\
1&z&-1&-z\\
1&-1&1&-1\\
1&-z&-1&z
\end{pmatrix},\qquad z=e^{i\theta}$$
this eighth moment equals $65760+1184\cos(2\theta)$.
\end{theoremA}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

The same trace occurs at the same order for planar rotators \cite{Unification,Rotators}. For Pauli spins the order in which the operators act at each site matters. This changes the coefficients in the moment formula but leaves the Hadamard invariant unchanged.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (10.64,0);
\node[anchor=east] at (-0.025,0) {$64576$};
\draw[black!17] (0,1.04) to (10.64,1.04);
\node[anchor=east] at (-0.025,1.04) {$65760$};
\draw[black!17] (0,2.08) to (10.64,2.08);
\node[anchor=east] at (-0.025,2.08) {$66944$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.66,0) to (2.66,-0.065);
\node[anchor=north] at (2.66,-0.07) {$\pi/2$};
\draw[black!55] (5.32,0) to (5.32,-0.065);
\node[anchor=north] at (5.32,-0.07) {$\pi$};
\draw[black!55] (7.98,0) to (7.98,-0.065);
\node[anchor=north] at (7.98,-0.07) {$3\pi/2$};
\draw[black!55] (10.64,0) to (10.64,-0.065);
\node[anchor=north] at (10.64,-0.07) {$2\pi$};
\draw[black!55] (0,0) to (10.64,0);
\draw[black!55] (0,0) to (0,2.08);
\node[anchor=west] at (10.66,0) {$\theta$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.08) (0.0682,2.0766) (0.1364,2.0665) (0.2046,2.0498) (0.2728,2.0265) (0.341,1.9968) (0.4092,1.9609) (0.4774,1.919) (0.5456,1.8714) (0.6138,1.8185) (0.6821,1.7604) (0.7503,1.6977) (0.8185,1.6308) (0.8867,1.56) (0.9549,1.4858) (1.0231,1.4088) (1.0913,1.3293) (1.1595,1.248) (1.2277,1.1654) (1.2959,1.0819) (1.3641,0.9981) (1.4323,0.9146) (1.5005,0.832) (1.5687,0.7507) (1.6369,0.6712) (1.7051,0.5942) (1.7733,0.52) (1.8415,0.4492) (1.9097,0.3823) (1.9779,0.3196) (2.0462,0.2615) (2.1144,0.2086) (2.1826,0.161) (2.2508,0.1191) (2.319,0.0832) (2.3872,0.0535) (2.4554,0.0302) (2.5236,0.0135) (2.5918,0.0034) (2.66,0) (2.7282,0.0034) (2.7964,0.0135) (2.8646,0.0302) (2.9328,0.0535) (3.001,0.0832) (3.0692,0.1191) (3.1374,0.161) (3.2056,0.2086) (3.2738,0.2615) (3.3421,0.3196) (3.4103,0.3823) (3.4785,0.4492) (3.5467,0.52) (3.6149,0.5942) (3.6831,0.6712) (3.7513,0.7507) (3.8195,0.832) (3.8877,0.9146) (3.9559,0.9981) (4.0241,1.0819) (4.0923,1.1654) (4.1605,1.248) (4.2287,1.3293) (4.2969,1.4088) (4.3651,1.4858) (4.4333,1.56) (4.5015,1.6308) (4.5697,1.6977) (4.6379,1.7604) (4.7062,1.8185) (4.7744,1.8714) (4.8426,1.919) (4.9108,1.9609) (4.979,1.9968) (5.0472,2.0265) (5.1154,2.0498) (5.1836,2.0665) (5.2518,2.0766) (5.32,2.08) (5.3882,2.0766) (5.4564,2.0665) (5.5246,2.0498) (5.5928,2.0265) (5.661,1.9968) (5.7292,1.9609) (5.7974,1.919) (5.8656,1.8714) (5.9338,1.8185) (6.0021,1.7604) (6.0703,1.6977) (6.1385,1.6308) (6.2067,1.56) (6.2749,1.4858) (6.3431,1.4088) (6.4113,1.3293) (6.4795,1.248) (6.5477,1.1654) (6.6159,1.0819) (6.6841,0.9981) (6.7523,0.9146) (6.8205,0.832) (6.8887,0.7507) (6.9569,0.6712) (7.0251,0.5942) (7.0933,0.52) (7.1615,0.4492) (7.2297,0.3823) (7.2979,0.3196) (7.3662,0.2615) (7.4344,0.2086) (7.5026,0.161) (7.5708,0.1191) (7.639,0.0832) (7.7072,0.0535) (7.7754,0.0302) (7.8436,0.0135) (7.9118,0.0034) (7.98,0) (8.0482,0.0034) (8.1164,0.0135) (8.1846,0.0302) (8.2528,0.0535) (8.321,0.0832) (8.3892,0.1191) (8.4574,0.161) (8.5256,0.2086) (8.5938,0.2615) (8.6621,0.3196) (8.7303,0.3823) (8.7985,0.4492) (8.8667,0.52) (8.9349,0.5942) (9.0031,0.6712) (9.0713,0.7507) (9.1395,0.832) (9.2077,0.9146) (9.2759,0.9981) (9.3441,1.0819) (9.4123,1.1654) (9.4805,1.248) (9.5487,1.3293) (9.6169,1.4088) (9.6851,1.4858) (9.7533,1.56) (9.8215,1.6308) (9.8897,1.6977) (9.9579,1.7604) (10.0262,1.8185) (10.0944,1.8714) (10.1626,1.919) (10.2308,1.9609) (10.299,1.9968) (10.3672,2.0265) (10.4354,2.0498) (10.5036,2.0665) (10.5718,2.0766) (10.64,2.08)};
\filldraw[glowgold] (0,2.08) circle (0.08);
\filldraw[glowgold] (2.66,0) circle (0.08);
\filldraw[glowgold] (5.32,2.08) circle (0.08);
\filldraw[glowgold] (7.98,0) circle (0.08);
\filldraw[glowgold] (10.64,2.08) circle (0.08);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 2.}} Eighth energy moment of the $8$ spins as the junction phase turns. The values for the real and Fourier arrays are $66944$ and $64576$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

In particular the coefficient of order $8$ in the logarithm of the normalized partition function, expanded in inverse temperature, sees the phase. The trace on the right can also be expressed using the pair transfer of \cite{HM1}. The exchange provides a way of measuring a Hadamard invariant through the thermodynamics of a system with 2 spin components. With a single excitation one obtains only the spectrum of the exchange. With 2 excitations, exclusion at a site brings in the singular values of $Q$.

Here is the relevant experiment of \cite{HM1}. Divide row $i$ of $H=\sqrt m\,\Gamma$ by row $k$ entrywise and normalize by $\sqrt m$. Project this unit vector onto the line of the reversed quotient. The squared overlap is
$$\frac1{m^2}\left|\sum_j H_{ij}^2\bar H_{kj}^2\right|^2$$
and the sum over ordered pairs divided by $m^2$ is $Tr[(QQ^*)^2]$. Thus the high temperature measurement gives the average of these return probabilities. The passage from a single exchange to a closed spin path is what lets this quantity enter the energy distribution. At order $4$ we can even locate a reversal in the specific heat comparison. On cooling, the real magnet has the larger specific heat until $T=0.24182649\ldots$. At every lower positive temperature the Fourier magnet has the larger specific heat.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[sea!100] (0.0145,1.7545) rectangle (0.5655,2.3055);
\node[white] at (0.29,2.03) {$1$};
\fill[sea!100] (0.5945,1.7545) rectangle (1.1455,2.3055);
\node[white] at (0.87,2.03) {$1$};
\fill[sea!100] (1.1745,1.7545) rectangle (1.7255,2.3055);
\node[white] at (1.45,2.03) {$1$};
\fill[sea!100] (1.7545,1.7545) rectangle (2.3055,2.3055);
\node[white] at (2.03,2.03) {$1$};
\fill[sea!100] (0.0145,1.1745) rectangle (0.5655,1.7255);
\node[white] at (0.29,1.45) {$1$};
\fill[sea!100] (0.5945,1.1745) rectangle (1.1455,1.7255);
\node[white] at (0.87,1.45) {$1$};
\fill[sea!100] (1.1745,1.1745) rectangle (1.7255,1.7255);
\node[white] at (1.45,1.45) {$1$};
\fill[sea!100] (1.7545,1.1745) rectangle (2.3055,1.7255);
\node[white] at (2.03,1.45) {$1$};
\fill[sea!100] (0.0145,0.5945) rectangle (0.5655,1.1455);
\node[white] at (0.29,0.87) {$1$};
\fill[sea!100] (0.5945,0.5945) rectangle (1.1455,1.1455);
\node[white] at (0.87,0.87) {$1$};
\fill[sea!100] (1.1745,0.5945) rectangle (1.7255,1.1455);
\node[white] at (1.45,0.87) {$1$};
\fill[sea!100] (1.7545,0.5945) rectangle (2.3055,1.1455);
\node[white] at (2.03,0.87) {$1$};
\fill[sea!100] (0.0145,0.0145) rectangle (0.5655,0.5655);
\node[white] at (0.29,0.29) {$1$};
\fill[sea!100] (0.5945,0.0145) rectangle (1.1455,0.5655);
\node[white] at (0.87,0.29) {$1$};
\fill[sea!100] (1.1745,0.0145) rectangle (1.7255,0.5655);
\node[white] at (1.45,0.29) {$1$};
\fill[sea!100] (1.7545,0.0145) rectangle (2.3055,0.5655);
\node[white] at (2.03,0.29) {$1$};
\node[] at (1.16,-0.34) {$z=1$};
\fill[sea!100] (4.7545,1.7545) rectangle (5.3055,2.3055);
\node[white] at (5.03,2.03) {$1$};
\fill[sea!50] (5.3345,1.7545) rectangle (5.8855,2.3055);
\node[black] at (5.61,2.03) {$1/2$};
\fill[sea!100] (5.9145,1.7545) rectangle (6.4655,2.3055);
\node[white] at (6.19,2.03) {$1$};
\fill[sea!50] (6.4945,1.7545) rectangle (7.0455,2.3055);
\node[black] at (6.77,2.03) {$1/2$};
\fill[sea!50] (4.7545,1.1745) rectangle (5.3055,1.7255);
\node[black] at (5.03,1.45) {$1/2$};
\fill[sea!100] (5.3345,1.1745) rectangle (5.8855,1.7255);
\node[white] at (5.61,1.45) {$1$};
\fill[sea!50] (5.9145,1.1745) rectangle (6.4655,1.7255);
\node[black] at (6.19,1.45) {$1/2$};
\fill[sea!100] (6.4945,1.1745) rectangle (7.0455,1.7255);
\node[white] at (6.77,1.45) {$1$};
\fill[sea!100] (4.7545,0.5945) rectangle (5.3055,1.1455);
\node[white] at (5.03,0.87) {$1$};
\fill[sea!50] (5.3345,0.5945) rectangle (5.8855,1.1455);
\node[black] at (5.61,0.87) {$1/2$};
\fill[sea!100] (5.9145,0.5945) rectangle (6.4655,1.1455);
\node[white] at (6.19,0.87) {$1$};
\fill[sea!50] (6.4945,0.5945) rectangle (7.0455,1.1455);
\node[black] at (6.77,0.87) {$1/2$};
\fill[sea!50] (4.7545,0.0145) rectangle (5.3055,0.5655);
\node[black] at (5.03,0.29) {$1/2$};
\fill[sea!100] (5.3345,0.0145) rectangle (5.8855,0.5655);
\node[white] at (5.61,0.29) {$1$};
\fill[sea!50] (5.9145,0.0145) rectangle (6.4655,0.5655);
\node[black] at (6.19,0.29) {$1/2$};
\fill[sea!100] (6.4945,0.0145) rectangle (7.0455,0.5655);
\node[white] at (6.77,0.29) {$1$};
\node[] at (5.9,-0.34) {$z=e^{i\pi/4}$};
\fill[sea!100] (9.4945,1.7545) rectangle (10.0455,2.3055);
\node[white] at (9.77,2.03) {$1$};
\fill[black!5] (10.0745,1.7545) rectangle (10.6255,2.3055);
\fill[sea!100] (10.6545,1.7545) rectangle (11.2055,2.3055);
\node[white] at (10.93,2.03) {$1$};
\fill[black!5] (11.2345,1.7545) rectangle (11.7855,2.3055);
\fill[black!5] (9.4945,1.1745) rectangle (10.0455,1.7255);
\fill[sea!100] (10.0745,1.1745) rectangle (10.6255,1.7255);
\node[white] at (10.35,1.45) {$1$};
\fill[black!5] (10.6545,1.1745) rectangle (11.2055,1.7255);
\fill[sea!100] (11.2345,1.1745) rectangle (11.7855,1.7255);
\node[white] at (11.51,1.45) {$1$};
\fill[sea!100] (9.4945,0.5945) rectangle (10.0455,1.1455);
\node[white] at (9.77,0.87) {$1$};
\fill[black!5] (10.0745,0.5945) rectangle (10.6255,1.1455);
\fill[sea!100] (10.6545,0.5945) rectangle (11.2055,1.1455);
\node[white] at (10.93,0.87) {$1$};
\fill[black!5] (11.2345,0.5945) rectangle (11.7855,1.1455);
\fill[black!5] (9.4945,0.0145) rectangle (10.0455,0.5655);
\fill[sea!100] (10.0745,0.0145) rectangle (10.6255,0.5655);
\node[white] at (10.35,0.29) {$1$};
\fill[black!5] (10.6545,0.0145) rectangle (11.2055,0.5655);
\fill[sea!100] (11.2345,0.0145) rectangle (11.7855,0.5655);
\node[white] at (11.51,0.29) {$1$};
\node[] at (10.64,-0.34) {$z=i$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 3.}} Return probabilities from a row quotient to the reversed quotient. Rows and columns label wires of the first layer. The averages from left to right are $1,3/4,1/2$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

How late can the phases first appear? Let $G$ be a finite abelian group of odd order $q\ge3$. For $r\in\widehat G$, $s\in G$ and $u,v\in\mathbb Z_2$ put
$$\Gamma(x)_{ur,vs}=\frac{(-1)^{uv}}{\sqrt{2q}}r(s)x_s^u,\qquad x\in\mathbb T^G$$
so at $x=\mathbf1$ we have the normalized Fourier matrix of $\mathbb Z_2\times G$. All moments through order $15$ are constant in this family. Even the whole spectrum in each of the first $3$ excitation sectors is constant. The moment of order $16$ detects exactly when we leave the equivalence class of the Fourier matrix. In the full spin system it increases from the Fourier value for $q=3$ and decreases for $q\ge5$. Already the sector with $4$ excitations detects every departure from the Fourier class. In that sector the Fourier matrix always maximizes the sixteenth moment. For planar rotators the Fourier matrix also maximizes the sixteenth moment for every odd $q\ge3$. Thus at order $6$ we can reverse the extremum either by fixing the excitation number or by changing the spins.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Order} & \textcolor{glowblue}{First change} & \textcolor{glowblue}{Full trace} & \textcolor{glowblue}{$4$ excitations} & \textcolor{glowblue}{Planar rotators}\\
\hline
$6$ & $16$ & Minimum & Maximum & Maximum\\
\hline
$10$ & $16$ & Maximum & Maximum & Maximum\\
\hline
$14$ & $16$ & Maximum & Maximum & Maximum\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 2.}} The first moment that varies with the phases and its extremum at the Fourier matrix. The two quantum measurements and the planar one use the same tables, with $G$ cyclic of order $3,5,7$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

There is a second question. When can the 2 sets of spins be treated independently in computing the pressure? More generally we can retain every correlation inside a specified part of the system, and take a product over the parts. We compare this restricted variational problem with the pressure of the whole system. The distinction between the spectrum of a matrix and the choice of its eigenvectors is important here too.

Independence here is a restriction on trial states. For instance, one may use an arbitrary density matrix for the horizontal wires and another for the vertical wires. The exchange energy still contributes through the products of their one-spin means. Setting the exchange equal to zero would remove this term as well. The pressure error measures the improvement obtained by admitting correlations across the cut.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!14] (-0.3192,1.8172) rectangle (0.3192,2.6228);
\fill[glowgold!14] (0.4408,1.8172) rectangle (1.0792,2.6228);
\fill[sea!14] (1.2008,1.8172) rectangle (1.8392,2.6228);
\fill[violetink!14] (1.9608,1.8172) rectangle (2.5992,2.6228);
\fill[glowblue!14] (2.7208,1.8172) rectangle (3.3592,2.6228);
\fill[glowgold!14] (3.4808,1.8172) rectangle (4.1192,2.6228);
\fill[sea!14] (4.2408,1.8172) rectangle (4.8792,2.6228);
\fill[violetink!14] (5.0008,1.8172) rectangle (5.6392,2.6228);
\fill[glowblue!14] (5.7608,1.8172) rectangle (6.3992,2.6228);
\fill[glowgold!14] (6.5208,1.8172) rectangle (7.1592,2.6228);
\fill[sea!14] (7.2808,1.8172) rectangle (7.9192,2.6228);
\fill[violetink!14] (8.0408,1.8172) rectangle (8.6792,2.6228);
\draw[glowgold,line width=1.2pt] (0,2.22) to (0.76,2.22);
\draw[glowgold,line width=1.2pt] (0.76,2.22) to (1.52,2.22);
\draw[glowgold,line width=1.2pt] (1.52,2.22) to (2.28,2.22);
\draw[glowgold,line width=1.2pt] (2.28,2.22) to (3.04,2.22);
\draw[glowgold,line width=1.2pt] (3.04,2.22) to (3.8,2.22);
\draw[glowgold,line width=1.2pt] (3.8,2.22) to (4.56,2.22);
\draw[glowgold,line width=1.2pt] (4.56,2.22) to (5.32,2.22);
\draw[glowgold,line width=1.2pt] (5.32,2.22) to (6.08,2.22);
\draw[glowgold,line width=1.2pt] (6.08,2.22) to (6.84,2.22);
\draw[glowgold,line width=1.2pt] (6.84,2.22) to (7.6,2.22);
\draw[glowgold,line width=1.2pt] (7.6,2.22) to (8.36,2.22);
\filldraw[fill=white,draw=black!57] (0,2.22) circle (0.14);
\filldraw[fill=white,draw=black!57] (0.76,2.22) circle (0.14);
\filldraw[fill=white,draw=black!57] (1.52,2.22) circle (0.14);
\filldraw[fill=white,draw=black!57] (2.28,2.22) circle (0.14);
\filldraw[fill=white,draw=black!57] (3.04,2.22) circle (0.14);
\filldraw[fill=white,draw=black!57] (3.8,2.22) circle (0.14);
\filldraw[fill=white,draw=black!57] (4.56,2.22) circle (0.14);
\filldraw[fill=white,draw=black!57] (5.32,2.22) circle (0.14);
\filldraw[fill=white,draw=black!57] (6.08,2.22) circle (0.14);
\filldraw[fill=white,draw=black!57] (6.84,2.22) circle (0.14);
\filldraw[fill=white,draw=black!57] (7.6,2.22) circle (0.14);
\filldraw[fill=white,draw=black!57] (8.36,2.22) circle (0.14);
\node[anchor=west] at (9.4,2.22) {Single sites};
\fill[glowblue!14] (-0.3192,0.7072) rectangle (1.8392,1.5128);
\fill[glowgold!14] (1.9608,0.7072) rectangle (4.1192,1.5128);
\fill[sea!14] (4.2408,0.7072) rectangle (6.3992,1.5128);
\fill[violetink!14] (6.5208,0.7072) rectangle (8.6792,1.5128);
\draw[glowblue,line width=1.2pt] (0,1.11) to (0.76,1.11);
\draw[glowblue,line width=1.2pt] (0.76,1.11) to (1.52,1.11);
\draw[glowgold,line width=1.2pt] (1.52,1.11) to (2.28,1.11);
\draw[glowblue,line width=1.2pt] (2.28,1.11) to (3.04,1.11);
\draw[glowblue,line width=1.2pt] (3.04,1.11) to (3.8,1.11);
\draw[glowgold,line width=1.2pt] (3.8,1.11) to (4.56,1.11);
\draw[glowblue,line width=1.2pt] (4.56,1.11) to (5.32,1.11);
\draw[glowblue,line width=1.2pt] (5.32,1.11) to (6.08,1.11);
\draw[glowgold,line width=1.2pt] (6.08,1.11) to (6.84,1.11);
\draw[glowblue,line width=1.2pt] (6.84,1.11) to (7.6,1.11);
\draw[glowblue,line width=1.2pt] (7.6,1.11) to (8.36,1.11);
\filldraw[fill=white,draw=black!57] (0,1.11) circle (0.14);
\filldraw[fill=white,draw=black!57] (0.76,1.11) circle (0.14);
\filldraw[fill=white,draw=black!57] (1.52,1.11) circle (0.14);
\filldraw[fill=white,draw=black!57] (2.28,1.11) circle (0.14);
\filldraw[fill=white,draw=black!57] (3.04,1.11) circle (0.14);
\filldraw[fill=white,draw=black!57] (3.8,1.11) circle (0.14);
\filldraw[fill=white,draw=black!57] (4.56,1.11) circle (0.14);
\filldraw[fill=white,draw=black!57] (5.32,1.11) circle (0.14);
\filldraw[fill=white,draw=black!57] (6.08,1.11) circle (0.14);
\filldraw[fill=white,draw=black!57] (6.84,1.11) circle (0.14);
\filldraw[fill=white,draw=black!57] (7.6,1.11) circle (0.14);
\filldraw[fill=white,draw=black!57] (8.36,1.11) circle (0.14);
\node[anchor=west] at (9.4,1.11) {Four triples};
\fill[glowblue!14] (-0.3192,-0.4028) rectangle (4.1192,0.4028);
\fill[glowgold!14] (4.2408,-0.4028) rectangle (8.6792,0.4028);
\draw[glowblue,line width=1.2pt] (0,0) to (0.76,0);
\draw[glowblue,line width=1.2pt] (0.76,0) to (1.52,0);
\draw[glowblue,line width=1.2pt] (1.52,0) to (2.28,0);
\draw[glowblue,line width=1.2pt] (2.28,0) to (3.04,0);
\draw[glowblue,line width=1.2pt] (3.04,0) to (3.8,0);
\draw[glowgold,line width=1.2pt] (3.8,0) to (4.56,0);
\draw[glowblue,line width=1.2pt] (4.56,0) to (5.32,0);
\draw[glowblue,line width=1.2pt] (5.32,0) to (6.08,0);
\draw[glowblue,line width=1.2pt] (6.08,0) to (6.84,0);
\draw[glowblue,line width=1.2pt] (6.84,0) to (7.6,0);
\draw[glowblue,line width=1.2pt] (7.6,0) to (8.36,0);
\filldraw[fill=white,draw=black!57] (0,0) circle (0.14);
\filldraw[fill=white,draw=black!57] (0.76,0) circle (0.14);
\filldraw[fill=white,draw=black!57] (1.52,0) circle (0.14);
\filldraw[fill=white,draw=black!57] (2.28,0) circle (0.14);
\filldraw[fill=white,draw=black!57] (3.04,0) circle (0.14);
\filldraw[fill=white,draw=black!57] (3.8,0) circle (0.14);
\filldraw[fill=white,draw=black!57] (4.56,0) circle (0.14);
\filldraw[fill=white,draw=black!57] (5.32,0) circle (0.14);
\filldraw[fill=white,draw=black!57] (6.08,0) circle (0.14);
\filldraw[fill=white,draw=black!57] (6.84,0) circle (0.14);
\filldraw[fill=white,draw=black!57] (7.6,0) circle (0.14);
\filldraw[fill=white,draw=black!57] (8.36,0) circle (0.14);
\node[anchor=west] at (9.4,0) {Two halves};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 4.}} Three choices of independent parts of a spin chain. A product trial state retains the correlations on blue bonds. The energy on a gold bond uses the product of the endpoint means.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For several spin components the observables being measured can fail to commute. One approach is to couple each sum to an auxiliary coordinate, called a pointer. Randomizing the order of the couplings controls the total error. To retain the energy of the negative modes we use the pointer readings on a purification of the Gibbs state. The conditional states then average to the initial Gibbs state.

For classical spins, Basak and Mukherjee \cite{BM} obtained a sufficient mean-field criterion under their regularity assumption (1.10) in terms of $Tr\,J^2$. For the Ising model Jain, Koehler and Risteski \cite{JKR} bounded the total error by $C(N\|J\|_F)^{2/3}$, where $\|J\|_F$ is the Frobenius norm. Eldan \cite{Eld} obtained a family of estimates in Schatten norms for bounded classical spins. At exponent $1$ his bound per site is $C\sqrt{\|J\|_1/N}$. A single eigenvalue of order $-N^{2/3}$ already precludes $Tr\,J^2=o(N)$, yet contributes only $O(N^{2/3})$ to the trace norm.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{$N$} & \textcolor{glowblue}{One negative eigenvalue} & \textcolor{glowblue}{Trace norm per site} & \textcolor{glowblue}{$Tr\, J^2/N$}\\
\hline
$64$ & $-16$ & $1/4$ & $4$\\
\hline
$512$ & $-64$ & $1/8$ & $8$\\
\hline
$4096$ & $-256$ & $1/16$ & $16$\\
\hline
$32768$ & $-1024$ & $1/32$ & $32$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 3.}} Contribution of a single negative eigenvalue $-N^{2/3}$. Its contribution to the trace norm per site vanishes while its contribution to the second moment diverges.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For noncommuting empirical observables see De Roeck, Maes, Neto\v{c}n\'y and Rey-Bellet \cite{DR}. Manai \cite{Man} obtained a variational formula for quantum mean-field systems in a random external field. Product approximations for quantum Hamiltonians were studied by Brand\~ao and Harrow \cite{BH}, Bravyi, Chowdhury, Gosset and Wocjan \cite{BC} and Bergamaschi \cite{Ber}. In particular Bergamaschi gives free energy estimates in terms of the interaction graph and its edge weights.

Our first pressure comparison gives the trace norm rate of Eldan for quantum spins when the upper spectral edge of the signed interaction is bounded. The local Hamiltonians can vary from site to site. The bound controls the value of the variational problem, leaving the optimization over product states to be done.

Take fixed finite-dimensional self-adjoint matrices $H_0,S^1,\ldots,S^q$ and $T>0$. Write $\mathbf S=(S_x^a)_{x,a}$ for their spin observables on $N$ sites. For a real symmetric exchange $J$ on $\mathbb R^{Nq}$ put
$$H_J=\sum_x H_{0,x}-\frac12\mathbf S^tJ\mathbf S$$
and let $\langle\cdot\rangle_J$ denote its Gibbs expectation. Write $p(h)$ for the increase in $T\log Tr\,\exp(-H_0/T)$ when $H_0$ is replaced by $H_0-h\cdot S$.

For general $q$ write $f_N(J)$ for the increase of $(T/N)\log Tr\,\exp(-H_J/T)$ over zero exchange. Assume $\lambda_{\max}(J)\le l$ with $l\ge0$ bounded. Let $d$ count eigenvalues above $\eta\ge0$, with multiplicity. For $l>0$ set
$$\Phi(l)=\max_{h\in\mathbb R^q}\left(p(h)-\frac{|h|^2}{2l}\right),\qquad \Phi(0)=0$$
Only a cutoff on the positive eigenvalues enters the following comparison.

For example, one Ising spin with values $\pm1$ and $H_0=0$ has $p(h)=T\log\cosh(h/T)$. The curvature at the origin of the function being maximized is $1/T-1/l$. For $l\le T$ the origin gives the maximum, by $\log\cosh u\le u^2/2$. For $l>T$ a pair of opposite fields does better. The issue is whether an array can realize these preferred fields throughout the sample.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.05,0);
\node[anchor=east] at (-0.025,0) {$-1.2$};
\draw[black!17] (0,0.595) to (8.05,0.595);
\node[anchor=east] at (-0.025,0.595) {$-0.8$};
\draw[black!17] (0,1.19) to (8.05,1.19);
\node[anchor=east] at (-0.025,1.19) {$-0.4$};
\draw[black!17] (0,1.785) to (8.05,1.785);
\node[anchor=east] at (-0.025,1.785) {$0$};
\draw[black!17] (0,2.38) to (8.05,2.38);
\node[anchor=east] at (-0.025,2.38) {$0.4$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-2$};
\draw[black!55] (2.0125,0) to (2.0125,-0.065);
\node[anchor=north] at (2.0125,-0.07) {$-1$};
\draw[black!55] (4.025,0) to (4.025,-0.065);
\node[anchor=north] at (4.025,-0.07) {$0$};
\draw[black!55] (6.0375,0) to (6.0375,-0.065);
\node[anchor=north] at (6.0375,-0.07) {$1$};
\draw[black!55] (8.05,0) to (8.05,-0.065);
\node[anchor=north] at (8.05,-0.07) {$2$};
\draw[black!55] (0,0) to (8.05,0);
\draw[black!55] (0,0) to (0,2.38);
\node[anchor=west] at (8.07,0) {$h$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.0372) (0.0619,0.1067) (0.1238,0.1745) (0.1858,0.2406) (0.2477,0.3052) (0.3096,0.3681) (0.3715,0.4293) (0.4335,0.489) (0.4954,0.547) (0.5573,0.6034) (0.6192,0.6583) (0.6812,0.7116) (0.7431,0.7632) (0.805,0.8134) (0.8669,0.862) (0.9288,0.909) (0.9908,0.9545) (1.0527,0.9985) (1.1146,1.0411) (1.1765,1.0821) (1.2385,1.1217) (1.3004,1.1598) (1.3623,1.1965) (1.4242,1.2318) (1.4862,1.2657) (1.5481,1.2982) (1.61,1.3294) (1.6719,1.3592) (1.7338,1.3877) (1.7958,1.415) (1.8577,1.441) (1.9196,1.4657) (1.9815,1.4892) (2.0435,1.5116) (2.1054,1.5328) (2.1673,1.5529) (2.2292,1.5718) (2.2912,1.5898) (2.3531,1.6066) (2.415,1.6225) (2.4769,1.6374) (2.5388,1.6513) (2.6008,1.6644) (2.6627,1.6766) (2.7246,1.6879) (2.7865,1.6984) (2.8485,1.7082) (2.9104,1.7172) (2.9723,1.7255) (3.0342,1.7331) (3.0962,1.7401) (3.1581,1.7464) (3.22,1.7522) (3.2819,1.7574) (3.3438,1.7621) (3.4058,1.7663) (3.4677,1.77) (3.5296,1.7733) (3.5915,1.7761) (3.6535,1.7785) (3.7154,1.7805) (3.7773,1.7822) (3.8392,1.7834) (3.9012,1.7843) (3.9631,1.7848) (4.025,1.785) (4.0869,1.7848) (4.1488,1.7843) (4.2108,1.7834) (4.2727,1.7822) (4.3346,1.7805) (4.3965,1.7785) (4.4585,1.7761) (4.5204,1.7733) (4.5823,1.77) (4.6442,1.7663) (4.7062,1.7621) (4.7681,1.7574) (4.83,1.7522) (4.8919,1.7464) (4.9538,1.7401) (5.0158,1.7331) (5.0777,1.7255) (5.1396,1.7172) (5.2015,1.7082) (5.2635,1.6984) (5.3254,1.6879) (5.3873,1.6766) (5.4492,1.6644) (5.5112,1.6513) (5.5731,1.6374) (5.635,1.6225) (5.6969,1.6066) (5.7588,1.5898) (5.8208,1.5718) (5.8827,1.5529) (5.9446,1.5328) (6.0065,1.5116) (6.0685,1.4892) (6.1304,1.4657) (6.1923,1.441) (6.2542,1.415) (6.3162,1.3877) (6.3781,1.3592) (6.44,1.3294) (6.5019,1.2982) (6.5638,1.2657) (6.6258,1.2318) (6.6877,1.1965) (6.7496,1.1598) (6.8115,1.1217) (6.8735,1.0821) (6.9354,1.0411) (6.9973,0.9985) (7.0592,0.9545) (7.1212,0.909) (7.1831,0.862) (7.245,0.8134) (7.3069,0.7632) (7.3688,0.7116) (7.4308,0.6583) (7.4927,0.6034) (7.5546,0.547) (7.6165,0.489) (7.6785,0.4293) (7.7404,0.3681) (7.8023,0.3052) (7.8642,0.2406) (7.9262,0.1745) (7.9881,0.1067) (8.05,0.0372)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,0.7809) (0.0619,0.8277) (0.1238,0.8732) (0.1858,0.9173) (0.2477,0.9602) (0.3096,1.0018) (0.3715,1.0421) (0.4335,1.0812) (0.4954,1.119) (0.5573,1.1555) (0.6192,1.1908) (0.6812,1.2249) (0.7431,1.2577) (0.805,1.2894) (0.8669,1.3198) (0.9288,1.3491) (0.9908,1.3772) (1.0527,1.4041) (1.1146,1.4299) (1.1765,1.4546) (1.2385,1.4781) (1.3004,1.5006) (1.3623,1.522) (1.4242,1.5423) (1.4862,1.5616) (1.5481,1.5799) (1.61,1.5971) (1.6719,1.6134) (1.7338,1.6287) (1.7958,1.6431) (1.8577,1.6566) (1.9196,1.6692) (1.9815,1.6809) (2.0435,1.6919) (2.1054,1.702) (2.1673,1.7113) (2.2292,1.7199) (2.2912,1.7278) (2.3531,1.735) (2.415,1.7415) (2.4769,1.7474) (2.5388,1.7527) (2.6008,1.7575) (2.6627,1.7618) (2.7246,1.7655) (2.7865,1.7688) (2.8485,1.7717) (2.9104,1.7742) (2.9723,1.7763) (3.0342,1.7782) (3.0962,1.7797) (3.1581,1.7809) (3.22,1.782) (3.2819,1.7828) (3.3438,1.7834) (3.4058,1.7839) (3.4677,1.7843) (3.5296,1.7846) (3.5915,1.7847) (3.6535,1.7849) (3.7154,1.7849) (3.7773,1.785) (3.8392,1.785) (3.9012,1.785) (3.9631,1.785) (4.025,1.785) (4.0869,1.785) (4.1488,1.785) (4.2108,1.785) (4.2727,1.785) (4.3346,1.7849) (4.3965,1.7849) (4.4585,1.7847) (4.5204,1.7846) (4.5823,1.7843) (4.6442,1.7839) (4.7062,1.7834) (4.7681,1.7828) (4.83,1.782) (4.8919,1.7809) (4.9538,1.7797) (5.0158,1.7782) (5.0777,1.7763) (5.1396,1.7742) (5.2015,1.7717) (5.2635,1.7688) (5.3254,1.7655) (5.3873,1.7618) (5.4492,1.7575) (5.5112,1.7527) (5.5731,1.7474) (5.635,1.7415) (5.6969,1.735) (5.7588,1.7278) (5.8208,1.7199) (5.8827,1.7113) (5.9446,1.702) (6.0065,1.6919) (6.0685,1.6809) (6.1304,1.6692) (6.1923,1.6566) (6.2542,1.6431) (6.3162,1.6287) (6.3781,1.6134) (6.44,1.5971) (6.5019,1.5799) (6.5638,1.5616) (6.6258,1.5423) (6.6877,1.522) (6.7496,1.5006) (6.8115,1.4781) (6.8735,1.4546) (6.9354,1.4299) (6.9973,1.4041) (7.0592,1.3772) (7.1212,1.3491) (7.1831,1.3198) (7.245,1.2894) (7.3069,1.2577) (7.3688,1.2249) (7.4308,1.1908) (7.4927,1.1555) (7.5546,1.119) (7.6165,1.0812) (7.6785,1.0421) (7.7404,1.0018) (7.8023,0.9602) (7.8642,0.9173) (7.9262,0.8732) (7.9881,0.8277) (8.05,0.7809)};
\draw[sea,line width=1.1pt] plot coordinates {(0,2.2684) (0.0619,2.2698) (0.1238,2.2705) (0.1858,2.2707) (0.2477,2.2703) (0.3096,2.2692) (0.3715,2.2677) (0.4335,2.2655) (0.4954,2.2628) (0.5573,2.2596) (0.6192,2.2558) (0.6812,2.2515) (0.7431,2.2467) (0.805,2.2414) (0.8669,2.2356) (0.9288,2.2293) (0.9908,2.2225) (1.0527,2.2153) (1.1146,2.2076) (1.1765,2.1996) (1.2385,2.1911) (1.3004,2.1822) (1.3623,2.173) (1.4242,2.1634) (1.4862,2.1534) (1.5481,2.1432) (1.61,2.1326) (1.6719,2.1218) (1.7338,2.1107) (1.7958,2.0994) (1.8577,2.0879) (1.9196,2.0762) (1.9815,2.0643) (2.0435,2.0524) (2.1054,2.0403) (2.1673,2.0282) (2.2292,2.016) (2.2912,2.0038) (2.3531,1.9916) (2.415,1.9795) (2.4769,1.9675) (2.5388,1.9555) (2.6008,1.9438) (2.6627,1.9322) (2.7246,1.9208) (2.7865,1.9097) (2.8485,1.8988) (2.9104,1.8883) (2.9723,1.8781) (3.0342,1.8683) (3.0962,1.8589) (3.1581,1.8499) (3.22,1.8415) (3.2819,1.8335) (3.3438,1.826) (3.4058,1.8191) (3.4677,1.8128) (3.5296,1.8071) (3.5915,1.802) (3.6535,1.7975) (3.7154,1.7937) (3.7773,1.7906) (3.8392,1.7882) (3.9012,1.7864) (3.9631,1.7854) (4.025,1.785) (4.0869,1.7854) (4.1488,1.7864) (4.2108,1.7882) (4.2727,1.7906) (4.3346,1.7937) (4.3965,1.7975) (4.4585,1.802) (4.5204,1.8071) (4.5823,1.8128) (4.6442,1.8191) (4.7062,1.826) (4.7681,1.8335) (4.83,1.8415) (4.8919,1.8499) (4.9538,1.8589) (5.0158,1.8683) (5.0777,1.8781) (5.1396,1.8883) (5.2015,1.8988) (5.2635,1.9097) (5.3254,1.9208) (5.3873,1.9322) (5.4492,1.9438) (5.5112,1.9555) (5.5731,1.9675) (5.635,1.9795) (5.6969,1.9916) (5.7588,2.0038) (5.8208,2.016) (5.8827,2.0282) (5.9446,2.0403) (6.0065,2.0524) (6.0685,2.0643) (6.1304,2.0762) (6.1923,2.0879) (6.2542,2.0994) (6.3162,2.1107) (6.3781,2.1218) (6.44,2.1326) (6.5019,2.1432) (6.5638,2.1534) (6.6258,2.1634) (6.6877,2.173) (6.7496,2.1822) (6.8115,2.1911) (6.8735,2.1996) (6.9354,2.2076) (6.9973,2.2153) (7.0592,2.2225) (7.1212,2.2293) (7.1831,2.2356) (7.245,2.2414) (7.3069,2.2467) (7.3688,2.2515) (7.4308,2.2558) (7.4927,2.2596) (7.5546,2.2628) (7.6165,2.2655) (7.6785,2.2677) (7.7404,2.2692) (7.8023,2.2703) (7.8642,2.2707) (7.9262,2.2705) (7.9881,2.2698) (8.05,2.2684)};
\draw[glowblue,line width=1.1pt] (9.54,1.81) to (10.1,1.81);
\node[anchor=west] at (10.18,1.81) {$l=0.8$};
\draw[glowgold,line width=1.1pt] (9.54,1.27) to (10.1,1.27);
\node[anchor=west] at (10.18,1.27) {$l=1$};
\draw[sea,line width=1.1pt] (9.54,0.73) to (10.1,0.73);
\node[anchor=west] at (10.18,0.73) {$l=2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 5.}} Local field competition at $T=1$ for a single Ising spin. Shown is $p(h)-h^2/(2l)$. The strongest exchange produces two distinct maxima.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremB}[Pressure]
The excess pressure satisfies
$$f_N(J)\le\Phi(l)+O\left(\eta+\sqrt{d/N}\right)$$
If $p$ is even and $J=W\otimes I_q$ for a zero-diagonal real symmetric $W$ with top eigenvalue $l$ and a sign eigenvector there, then $f_N(J)\ge\Phi(l)$.
\end{theoremB}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

Write $f_N^{\rm prod}(J)$ for the same excess pressure with the Gibbs variational principle restricted to product states. Put $s^2=\sum_a\|S^a\|^2$ and let $\|J\|_1$ be the sum of the absolute eigenvalues of $J$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremC}[Product states]
For zero on-site blocks of $J$ we have
$$0\le f_N(J)-f_N^{\rm prod}(J)\le C\min\left\{\eta+\sqrt{\frac dN},\sqrt{\frac{\|J\|_1}N}\right\}$$
where $C$ depends only on the local data and an upper bound on $l$. If $d=0$ the difference is at most $\eta s^2/2$, with optimal coefficient. No lower spectral bound is required.
\end{theoremC}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

In particular $\|J\|_1=o(N)$ suffices for convergence. At trace norm of order $N$ the difference can stay strictly positive even for $3$ Pauli matrices and no external field.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Exchange on $N$ sites} & \textcolor{glowblue}{Positive eigenvalues} & \textcolor{glowblue}{Trace norm} & \textcolor{glowblue}{Trace bound factor}\\
\hline
One unit bond & $1$ & $2$ & $\sqrt{2/N}$\\
\hline
Complete graph, weight $1/(N-1)$ & $1$ & $2$ & $\sqrt{2/N}$\\
\hline
Disjoint unit pairs, $N$ even & $N/2$ & $N$ & $1$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 4.}} The positive eigenvalues are counted with multiplicity. A single delocalized mode and a single bond have the same trace cost.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For a block product we retain all correlations inside each part of a partition $\mathcal B$. Write $J$ for the exchange between parts, so $J_{BB}=0$ for every $B$, and $\sum_e K_e$ for the internal Hamiltonian, each term supported on sites $e$ in one part. Denote the difference of unrestricted and block-product pressures per site by $\Delta$. Put $\alpha=Tr\,J_+/N=\|J\|_1/(2N)$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremD}[Exactness for growing blocks]
Assume fixed independent traceless self-adjoint spins, fixed $T>0$, a bounded upper exchange edge and $\sum_e |e|\|K_e\|=O(N)$. Then for arbitrary partitions
$$\Delta\to0\qquad\Longleftrightarrow\qquad\alpha\to0$$
The bound $\Delta=O(\sqrt\alpha)$ is sharp over this class. If at some optimizer the effective block energies are diagonalizable by circuits of uniformly bounded depth and gate size we have $\Delta\ge c\alpha^2 e^{-C/\alpha}$ for $\alpha>0$. The exponential order cannot be improved uniformly even among diagonal models.
\end{theoremD}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

The equivalence extends to arbitrary local dimensions with uniform norm and normalized Gram bounds. To study the role of the basis, take a unitary $U$, real mode parameters $\lambda_i$ and physical block projections $\Pi_B$. Put $A=U\operatorname{diag}(\lambda)U^*$ and $R=A-\sum_B\Pi_B A\Pi_B$. Use the real matrix of the complex linear map $R$ on $2$ spin components. In particular no complex-valued field on a self-adjoint spin is needed.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremE}[Exchange in a prescribed basis]
Under the block pressure hypotheses above, set $P_{ij}=\sum_B |(U^*\Pi_B U)_{ij}|^2$. If the mode parameters are uniformly bounded, then
$$\Delta\to0\qquad\Longleftrightarrow\qquad \frac1N\sum_{ij}P_{ij}(\lambda_i-\lambda_j)^2\to0$$
For normalized complex Hadamard $U$ and a positive fraction of sites in singleton blocks, even without a bound on the mode parameters, the criterion is $N^{-1}\sum_i|\lambda_i-\overline\lambda|\to0$, where $\overline\lambda=N^{-1}\sum_i\lambda_i$.
\end{theoremE}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

There is a useful exact description of the partitions for which the computation of the remaining exchange takes place entirely in the original basis. Write $\mathcal E$ for the operation of keeping just the diagonal blocks. For instance, for a Fourier matrix and the cosets of a subgroup, this operation averages the mode parameters over cosets of the annihilator.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[sea!100] (0.0088,2.4588) rectangle (0.3412,2.7912);
\fill[sea!100] (0.3587,2.4588) rectangle (0.6912,2.7912);
\fill[sea!100] (0.7087,2.4588) rectangle (1.0413,2.7912);
\fill[sea!100] (1.0587,2.4588) rectangle (1.3912,2.7912);
\fill[sea!100] (1.4087,2.4588) rectangle (1.7412,2.7912);
\fill[sea!100] (1.7587,2.4588) rectangle (2.0912,2.7912);
\fill[sea!100] (2.1088,2.4588) rectangle (2.4412,2.7912);
\fill[sea!100] (2.4588,2.4588) rectangle (2.7912,2.7912);
\fill[sea!100] (0.0088,2.1088) rectangle (0.3412,2.4412);
\fill[sea!100] (0.3587,2.1088) rectangle (0.6912,2.4412);
\fill[sea!100] (0.7087,2.1088) rectangle (1.0413,2.4412);
\fill[sea!100] (1.0587,2.1088) rectangle (1.3912,2.4412);
\fill[sea!100] (1.4087,2.1088) rectangle (1.7412,2.4412);
\fill[sea!100] (1.7587,2.1088) rectangle (2.0912,2.4412);
\fill[sea!100] (2.1088,2.1088) rectangle (2.4412,2.4412);
\fill[sea!100] (2.4588,2.1088) rectangle (2.7912,2.4412);
\fill[sea!100] (0.0088,1.7587) rectangle (0.3412,2.0912);
\fill[sea!100] (0.3587,1.7587) rectangle (0.6912,2.0912);
\fill[sea!100] (0.7087,1.7587) rectangle (1.0413,2.0912);
\fill[sea!100] (1.0587,1.7587) rectangle (1.3912,2.0912);
\fill[sea!100] (1.4087,1.7587) rectangle (1.7412,2.0912);
\fill[sea!100] (1.7587,1.7587) rectangle (2.0912,2.0912);
\fill[sea!100] (2.1088,1.7587) rectangle (2.4412,2.0912);
\fill[sea!100] (2.4588,1.7587) rectangle (2.7912,2.0912);
\fill[sea!100] (0.0088,1.4087) rectangle (0.3412,1.7412);
\fill[sea!100] (0.3587,1.4087) rectangle (0.6912,1.7412);
\fill[sea!100] (0.7087,1.4087) rectangle (1.0413,1.7412);
\fill[sea!100] (1.0587,1.4087) rectangle (1.3912,1.7412);
\fill[sea!100] (1.4087,1.4087) rectangle (1.7412,1.7412);
\fill[sea!100] (1.7587,1.4087) rectangle (2.0912,1.7412);
\fill[sea!100] (2.1088,1.4087) rectangle (2.4412,1.7412);
\fill[sea!100] (2.4588,1.4087) rectangle (2.7912,1.7412);
\fill[sea!100] (0.0088,1.0587) rectangle (0.3412,1.3912);
\fill[sea!100] (0.3587,1.0587) rectangle (0.6912,1.3912);
\fill[sea!100] (0.7087,1.0587) rectangle (1.0413,1.3912);
\fill[sea!100] (1.0587,1.0587) rectangle (1.3912,1.3912);
\fill[sea!100] (1.4087,1.0587) rectangle (1.7412,1.3912);
\fill[sea!100] (1.7587,1.0587) rectangle (2.0912,1.3912);
\fill[sea!100] (2.1088,1.0587) rectangle (2.4412,1.3912);
\fill[sea!100] (2.4588,1.0587) rectangle (2.7912,1.3912);
\fill[sea!100] (0.0088,0.7087) rectangle (0.3412,1.0413);
\fill[sea!100] (0.3587,0.7087) rectangle (0.6912,1.0413);
\fill[sea!100] (0.7087,0.7087) rectangle (1.0413,1.0413);
\fill[sea!100] (1.0587,0.7087) rectangle (1.3912,1.0413);
\fill[sea!100] (1.4087,0.7087) rectangle (1.7412,1.0413);
\fill[sea!100] (1.7587,0.7087) rectangle (2.0912,1.0413);
\fill[sea!100] (2.1088,0.7087) rectangle (2.4412,1.0413);
\fill[sea!100] (2.4588,0.7087) rectangle (2.7912,1.0413);
\fill[sea!100] (0.0088,0.3587) rectangle (0.3412,0.6912);
\fill[sea!100] (0.3587,0.3587) rectangle (0.6912,0.6912);
\fill[sea!100] (0.7087,0.3587) rectangle (1.0413,0.6912);
\fill[sea!100] (1.0587,0.3587) rectangle (1.3912,0.6912);
\fill[sea!100] (1.4087,0.3587) rectangle (1.7412,0.6912);
\fill[sea!100] (1.7587,0.3587) rectangle (2.0912,0.6912);
\fill[sea!100] (2.1088,0.3587) rectangle (2.4412,0.6912);
\fill[sea!100] (2.4588,0.3587) rectangle (2.7912,0.6912);
\fill[sea!100] (0.0088,0.0088) rectangle (0.3412,0.3412);
\fill[sea!100] (0.3587,0.0088) rectangle (0.6912,0.3412);
\fill[sea!100] (0.7087,0.0088) rectangle (1.0413,0.3412);
\fill[sea!100] (1.0587,0.0088) rectangle (1.3912,0.3412);
\fill[sea!100] (1.4087,0.0088) rectangle (1.7412,0.3412);
\fill[sea!100] (1.7587,0.0088) rectangle (2.0912,0.3412);
\fill[sea!100] (2.1088,0.0088) rectangle (2.4412,0.3412);
\fill[sea!100] (2.4588,0.0088) rectangle (2.7912,0.3412);
\node[] at (1.4,-0.34) {Singletons};
\fill[sea!100] (4.9387,2.4588) rectangle (5.2712,2.7912);
\fill[black!5] (5.2888,2.4588) rectangle (5.6212,2.7912);
\fill[black!5] (5.6387,2.4588) rectangle (5.9712,2.7912);
\fill[black!5] (5.9887,2.4588) rectangle (6.3212,2.7912);
\fill[sea!100] (6.3388,2.4588) rectangle (6.6712,2.7912);
\fill[black!5] (6.6887,2.4588) rectangle (7.0212,2.7912);
\fill[black!5] (7.0388,2.4588) rectangle (7.3712,2.7912);
\fill[black!5] (7.3887,2.4588) rectangle (7.7212,2.7912);
\fill[black!5] (4.9387,2.1088) rectangle (5.2712,2.4412);
\fill[sea!100] (5.2888,2.1088) rectangle (5.6212,2.4412);
\fill[black!5] (5.6387,2.1088) rectangle (5.9712,2.4412);
\fill[black!5] (5.9887,2.1088) rectangle (6.3212,2.4412);
\fill[black!5] (6.3388,2.1088) rectangle (6.6712,2.4412);
\fill[sea!100] (6.6887,2.1088) rectangle (7.0212,2.4412);
\fill[black!5] (7.0388,2.1088) rectangle (7.3712,2.4412);
\fill[black!5] (7.3887,2.1088) rectangle (7.7212,2.4412);
\fill[black!5] (4.9387,1.7587) rectangle (5.2712,2.0912);
\fill[black!5] (5.2888,1.7587) rectangle (5.6212,2.0912);
\fill[sea!100] (5.6387,1.7587) rectangle (5.9712,2.0912);
\fill[black!5] (5.9887,1.7587) rectangle (6.3212,2.0912);
\fill[black!5] (6.3388,1.7587) rectangle (6.6712,2.0912);
\fill[black!5] (6.6887,1.7587) rectangle (7.0212,2.0912);
\fill[sea!100] (7.0388,1.7587) rectangle (7.3712,2.0912);
\fill[black!5] (7.3887,1.7587) rectangle (7.7212,2.0912);
\fill[black!5] (4.9387,1.4087) rectangle (5.2712,1.7412);
\fill[black!5] (5.2888,1.4087) rectangle (5.6212,1.7412);
\fill[black!5] (5.6387,1.4087) rectangle (5.9712,1.7412);
\fill[sea!100] (5.9887,1.4087) rectangle (6.3212,1.7412);
\fill[black!5] (6.3388,1.4087) rectangle (6.6712,1.7412);
\fill[black!5] (6.6887,1.4087) rectangle (7.0212,1.7412);
\fill[black!5] (7.0388,1.4087) rectangle (7.3712,1.7412);
\fill[sea!100] (7.3887,1.4087) rectangle (7.7212,1.7412);
\fill[sea!100] (4.9387,1.0587) rectangle (5.2712,1.3912);
\fill[black!5] (5.2888,1.0587) rectangle (5.6212,1.3912);
\fill[black!5] (5.6387,1.0587) rectangle (5.9712,1.3912);
\fill[black!5] (5.9887,1.0587) rectangle (6.3212,1.3912);
\fill[sea!100] (6.3388,1.0587) rectangle (6.6712,1.3912);
\fill[black!5] (6.6887,1.0587) rectangle (7.0212,1.3912);
\fill[black!5] (7.0388,1.0587) rectangle (7.3712,1.3912);
\fill[black!5] (7.3887,1.0587) rectangle (7.7212,1.3912);
\fill[black!5] (4.9387,0.7087) rectangle (5.2712,1.0413);
\fill[sea!100] (5.2888,0.7087) rectangle (5.6212,1.0413);
\fill[black!5] (5.6387,0.7087) rectangle (5.9712,1.0413);
\fill[black!5] (5.9887,0.7087) rectangle (6.3212,1.0413);
\fill[black!5] (6.3388,0.7087) rectangle (6.6712,1.0413);
\fill[sea!100] (6.6887,0.7087) rectangle (7.0212,1.0413);
\fill[black!5] (7.0388,0.7087) rectangle (7.3712,1.0413);
\fill[black!5] (7.3887,0.7087) rectangle (7.7212,1.0413);
\fill[black!5] (4.9387,0.3587) rectangle (5.2712,0.6912);
\fill[black!5] (5.2888,0.3587) rectangle (5.6212,0.6912);
\fill[sea!100] (5.6387,0.3587) rectangle (5.9712,0.6912);
\fill[black!5] (5.9887,0.3587) rectangle (6.3212,0.6912);
\fill[black!5] (6.3388,0.3587) rectangle (6.6712,0.6912);
\fill[black!5] (6.6887,0.3587) rectangle (7.0212,0.6912);
\fill[sea!100] (7.0388,0.3587) rectangle (7.3712,0.6912);
\fill[black!5] (7.3887,0.3587) rectangle (7.7212,0.6912);
\fill[black!5] (4.9387,0.0088) rectangle (5.2712,0.3412);
\fill[black!5] (5.2888,0.0088) rectangle (5.6212,0.3412);
\fill[black!5] (5.6387,0.0088) rectangle (5.9712,0.3412);
\fill[sea!100] (5.9887,0.0088) rectangle (6.3212,0.3412);
\fill[black!5] (6.3388,0.0088) rectangle (6.6712,0.3412);
\fill[black!5] (6.6887,0.0088) rectangle (7.0212,0.3412);
\fill[black!5] (7.0388,0.0088) rectangle (7.3712,0.3412);
\fill[sea!100] (7.3887,0.0088) rectangle (7.7212,0.3412);
\node[] at (6.33,-0.34) {Parity classes};
\fill[sea!100] (9.8688,2.4588) rectangle (10.2012,2.7912);
\fill[black!5] (10.2188,2.4588) rectangle (10.5512,2.7912);
\fill[black!5] (10.5687,2.4588) rectangle (10.9012,2.7912);
\fill[black!5] (10.9187,2.4588) rectangle (11.2512,2.7912);
\fill[black!5] (11.2687,2.4588) rectangle (11.6012,2.7912);
\fill[black!5] (11.6188,2.4588) rectangle (11.9512,2.7912);
\fill[black!5] (11.9688,2.4588) rectangle (12.3012,2.7912);
\fill[black!5] (12.3187,2.4588) rectangle (12.6512,2.7912);
\fill[black!5] (9.8688,2.1088) rectangle (10.2012,2.4412);
\fill[sea!100] (10.2188,2.1088) rectangle (10.5512,2.4412);
\fill[black!5] (10.5687,2.1088) rectangle (10.9012,2.4412);
\fill[black!5] (10.9187,2.1088) rectangle (11.2512,2.4412);
\fill[black!5] (11.2687,2.1088) rectangle (11.6012,2.4412);
\fill[black!5] (11.6188,2.1088) rectangle (11.9512,2.4412);
\fill[black!5] (11.9688,2.1088) rectangle (12.3012,2.4412);
\fill[black!5] (12.3187,2.1088) rectangle (12.6512,2.4412);
\fill[black!5] (9.8688,1.7587) rectangle (10.2012,2.0912);
\fill[black!5] (10.2188,1.7587) rectangle (10.5512,2.0912);
\fill[sea!100] (10.5687,1.7587) rectangle (10.9012,2.0912);
\fill[black!5] (10.9187,1.7587) rectangle (11.2512,2.0912);
\fill[black!5] (11.2687,1.7587) rectangle (11.6012,2.0912);
\fill[black!5] (11.6188,1.7587) rectangle (11.9512,2.0912);
\fill[black!5] (11.9688,1.7587) rectangle (12.3012,2.0912);
\fill[black!5] (12.3187,1.7587) rectangle (12.6512,2.0912);
\fill[black!5] (9.8688,1.4087) rectangle (10.2012,1.7412);
\fill[black!5] (10.2188,1.4087) rectangle (10.5512,1.7412);
\fill[black!5] (10.5687,1.4087) rectangle (10.9012,1.7412);
\fill[sea!100] (10.9187,1.4087) rectangle (11.2512,1.7412);
\fill[black!5] (11.2687,1.4087) rectangle (11.6012,1.7412);
\fill[black!5] (11.6188,1.4087) rectangle (11.9512,1.7412);
\fill[black!5] (11.9688,1.4087) rectangle (12.3012,1.7412);
\fill[black!5] (12.3187,1.4087) rectangle (12.6512,1.7412);
\fill[black!5] (9.8688,1.0587) rectangle (10.2012,1.3912);
\fill[black!5] (10.2188,1.0587) rectangle (10.5512,1.3912);
\fill[black!5] (10.5687,1.0587) rectangle (10.9012,1.3912);
\fill[black!5] (10.9187,1.0587) rectangle (11.2512,1.3912);
\fill[sea!100] (11.2687,1.0587) rectangle (11.6012,1.3912);
\fill[black!5] (11.6188,1.0587) rectangle (11.9512,1.3912);
\fill[black!5] (11.9688,1.0587) rectangle (12.3012,1.3912);
\fill[black!5] (12.3187,1.0587) rectangle (12.6512,1.3912);
\fill[black!5] (9.8688,0.7087) rectangle (10.2012,1.0413);
\fill[black!5] (10.2188,0.7087) rectangle (10.5512,1.0413);
\fill[black!5] (10.5687,0.7087) rectangle (10.9012,1.0413);
\fill[black!5] (10.9187,0.7087) rectangle (11.2512,1.0413);
\fill[black!5] (11.2687,0.7087) rectangle (11.6012,1.0413);
\fill[sea!100] (11.6188,0.7087) rectangle (11.9512,1.0413);
\fill[black!5] (11.9688,0.7087) rectangle (12.3012,1.0413);
\fill[black!5] (12.3187,0.7087) rectangle (12.6512,1.0413);
\fill[black!5] (9.8688,0.3587) rectangle (10.2012,0.6912);
\fill[black!5] (10.2188,0.3587) rectangle (10.5512,0.6912);
\fill[black!5] (10.5687,0.3587) rectangle (10.9012,0.6912);
\fill[black!5] (10.9187,0.3587) rectangle (11.2512,0.6912);
\fill[black!5] (11.2687,0.3587) rectangle (11.6012,0.6912);
\fill[black!5] (11.6188,0.3587) rectangle (11.9512,0.6912);
\fill[sea!100] (11.9688,0.3587) rectangle (12.3012,0.6912);
\fill[black!5] (12.3187,0.3587) rectangle (12.6512,0.6912);
\fill[black!5] (9.8688,0.0088) rectangle (10.2012,0.3412);
\fill[black!5] (10.2188,0.0088) rectangle (10.5512,0.3412);
\fill[black!5] (10.5687,0.0088) rectangle (10.9012,0.3412);
\fill[black!5] (10.9187,0.0088) rectangle (11.2512,0.3412);
\fill[black!5] (11.2687,0.0088) rectangle (11.6012,0.3412);
\fill[black!5] (11.6188,0.0088) rectangle (11.9512,0.3412);
\fill[black!5] (11.9688,0.0088) rectangle (12.3012,0.3412);
\fill[sea!100] (12.3187,0.0088) rectangle (12.6512,0.3412);
\node[] at (11.26,-0.34) {One block};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 6.}} Fourier modes in order $8$. The colored positions are the support of $P$, with respective positive values $1/8,1/2,1$. Only modes in a common component can be averaged together.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremF}[Block structure]
Let $U$ be a normalized complex Hadamard matrix of order $N$. With $P_{ij}=\sum_B|(U^*\Pi_B U)_{ij}|^2$, the following are equivalent.
\begin{enumerate}
\item The operation $\mathcal E$ preserves the algebra of matrices diagonal in the basis $U$.
\item The matrix $P$ satisfies $P^2=P$.
\item There exist $k,m$ with $N=km$ such that the given partition consists of $k$ blocks of $m$ sites and the columns admit a partition into $m$ classes of $k$ columns, with each resulting rectangle of rank one.
\end{enumerate}
\end{theoremF}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

The rank one rectangles characterize the generalized tensor products of Hosoya and Suzuki \cite{HS}, including the construction of Di\c{t}\u{a} \cite{Dita}. Here we can recognize this form by deleting the interactions between blocks and testing whether the original modes still diagonalize the exchange.

Even when this condition fails, $P$ measures how much the physical partition separates the modes. For a real vector $\lambda$, subtract a median on each connected component of the graph of $P$ and call the resulting vector $\mu$. Write $l=N^{-1}\sum_i|\mu_i|$, let $f_\pm(i)=\sqrt{(\pm\mu_i)_+}$ and put
$$D=\frac1N\sum_{\sigma=\pm} f_\sigma^t(I-P)f_\sigma$$
using the positive part of each signed coordinate. This choice allows individual mode parameters of arbitrarily large magnitude.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theoremG}[Mode comparison]
Let $\gamma$ be the smallest spectral gap of $P$ inside its nonsingleton components, with value $1$ if there are none. For $A=U\operatorname{diag}(\lambda)U^*$ one has
$$\frac{\gamma l}6\le\frac D3\le\frac{\|A-\mathcal E A\|_1}N \le\min\{2l,2\sqrt{2l D}\}$$
for any unitary $U$ and any physical partition.
\end{theoremG}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

In particular, under the block pressure hypotheses for the realification of $A-\mathcal E A$, a uniform positive gap makes $l\to0$ necessary and sufficient for asymptotic exactness. We also obtain a criterion when the gap can close, and study uniformly permuted physical blocks. The actual pressure difference at positive temperature carries more information than the criterion for its vanishing.

The paper is organized as follows. Sections 1-2 concern local pressure, spin measurements and the approximation by products. Sections 3-5 treat block products and the converse problem. Sections 6-8 discuss spectral tails, propagation and exceptional sets. Sections 9-11 concern local mixing, Hadamard bases and isospectral exchanges. Section 12 gives the computational checks.

\medskip
\noindent\textit{Acknowledgments.} OpenAI ChatGPT and Codex assisted with the mathematical exploration, the proofs, the computer programs and the preparation of the manuscript. Anthropic Claude helped with the reports, sometimes leading to new theorems. We are very grateful to both.

\section{Spin measurements and pressure}\label{point}

Take 2 sets of $m$ sites and connect them by a unitary matrix $\Gamma$ with entries of modulus $1/\sqrt m$. The matrix with zero diagonal blocks and upper right block $\Gamma$ has square equal to the identity. Thus the spectrum alone gives no information on the phases. To see which quantities it does control, we begin with a pressure bound for arbitrary real interactions on the spin components. A complex coupling acts on a pair of components through its real and imaginary parts.

Suppose the coupling on one crossing is $r e^{i\theta}$. For planar unit spins at angles $\phi,\psi$ the bond energy is $-r\cos(\phi-\psi-\theta)$. On replacing the coordinates of the two spins by Pauli matrices the same expression, expanded before substitution, becomes
$$-r\cos\theta(X_iX'_j+Y_iY'_j)-r\sin\theta(Y_iX'_j-X_iY'_j)$$
with the primes denoting the second layer. The resulting exchange is real on the list of components. What changes on quantization is that the two preferred directions at one site cannot in general be read simultaneously. The independent-site pressure comparison makes sense in both cases.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!35,thick] (0,0) to (1.78,0);
\filldraw[fill=white,draw=black!27] (0,0) circle (0.63);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0,0) to (0.6174,0);
\filldraw[fill=white,draw=black!27] (1.78,0) circle (0.63);
\draw[glowgold,line width=1.1pt,->,>=stealth] (1.78,0) to (2.3974,0);
\node[] at (0.89,-1.06) {$\theta=0$};
\draw[black!35,thick] (4.76,0) to (6.54,0);
\filldraw[fill=white,draw=black!27] (4.76,0) circle (0.63);
\draw[glowblue,line width=1.1pt,->,>=stealth] (4.76,0) to (4.76,0.6174);
\filldraw[fill=white,draw=black!27] (6.54,0) circle (0.63);
\draw[glowgold,line width=1.1pt,->,>=stealth] (6.54,0) to (7.1574,0);
\node[] at (5.65,-1.06) {$\theta=\pi/2$};
\draw[black!35,thick] (9.52,0) to (11.3,0);
\filldraw[fill=white,draw=black!27] (9.52,0) circle (0.63);
\draw[glowblue,line width=1.1pt,->,>=stealth] (9.52,0) to (8.9026,0);
\filldraw[fill=white,draw=black!27] (11.3,0) circle (0.63);
\draw[glowgold,line width=1.1pt,->,>=stealth] (11.3,0) to (11.9174,0);
\node[] at (10.41,-1.06) {$\theta=\pi$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 7.}} One crossing in the planar model, with the second direction fixed to the right. The first direction minimizes the energy by following the coupling phase.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

The local observables need not commute. We specify the hypotheses for each estimate separately.

\smallskip
\noindent\textit{Model.} Fix self-adjoint matrices $H_0,S^1,\ldots,S^q$ on a single finite-dimensional space, and a temperature $T>0$. Let $s^2=\sum_a\|S^a\|_{\mathrm{op}}^2>0$. The local pressure increment is
$$p(h)=T\log\frac{Tr\,\exp((h\cdot S-H_0)/T)}{Tr\,\exp(-H_0/T)},\qquad h\in\mathbb{R}^q$$
For $N$ sites, write $\mathbf{S}=(S_x^a)_{x,a}$ for the vector of local operators, in site order. For a real symmetric matrix $J$ on $\mathbb{R}^{Nq}$ put
$$H_J=\sum_x H_{0,x}-\frac12\mathbf{S}^t J\mathbf{S},\quad f_N(J)=\frac TN\log Tr\, e^{-H_J/T}-T\log Tr\, e^{-H_0/T}$$
The symmetric sum includes both orders for on-site products. In particular $J\le J'$ implies $\mathbf{S}^tJ\mathbf{S}\le\mathbf{S}^tJ'\mathbf{S}$ by a decomposition into squares. Write $\langle\cdot\rangle_J$ for the Gibbs expectation. All logarithms are natural. Set
$$\Phi(l)=\max_{h\in\mathbb{R}^q}\left\{p(h)-\frac{|h|^2}{2l}\right\} \quad(l>0),\qquad \Phi(0)=0$$
The maximum exists since $|p(h)|\le s|h|$ by the Gibbs principle.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Spin at one site} & \textcolor{glowblue}{On-site Hamiltonian} & \textcolor{glowblue}{$p(h)$}\\
\hline
Ising sign & $0$ & $T\log\cosh(h/T)$\\
\hline
Pauli $X,Y,Z$ & $0$ & $T\log\cosh(|h|/T)$\\
\hline
Pauli $X$ & $-b Z$ & $T\log(\cosh(\sqrt{b^2+h^2}/T)/\cosh(b/T))$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 5.}} One-site increments by direct diagonalization. In the last row the test field is perpendicular to the local field.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Spectral cutoff.} Given $\eta\ge0$, let $K$ be the positive spectral truncation of $J$ keeping eigenvalues greater than $\eta$. For an orthonormal frame $v_1,\ldots,v_d$ of its range set
$$r_x=\sum_{j=1}^d|v_{j,x}|^2,\quad \|r\|_2=\Big(\sum_x r_x^2\Big)^{1/2}, \quad v_{j,x}\in\mathbb{R}^q$$
Thus $\sum r_x=d$, $r_x\le q$, and $\|r\|_2\le\sqrt{qd}$. Define
$$E_N(J,\eta;l)=\mathcal{E}_N(d,\|r\|_2,\eta;l) =O\left(\eta+\frac dN\log\frac{eqN}d+\frac{\|r\|_2}{\sqrt N}\right)$$
Here $\mathcal{E}_N\ge0$ bounds the error. Constants are uniform for bounded $l$ with fixed local data. Terms containing $d\log(1/d)$ vanish at $d=0$.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0348,0) rectangle (0.2818,0.4875);
\fill[glowblue] (0.3515,0) rectangle (0.5985,0.4875);
\fill[glowblue] (0.6682,0) rectangle (0.9152,0.4875);
\fill[glowblue] (0.9848,0) rectangle (1.2318,0.4875);
\fill[glowblue] (1.3015,0) rectangle (1.5485,0.4875);
\fill[glowblue] (1.6182,0) rectangle (1.8652,0.4875);
\fill[glowblue] (1.9348,0) rectangle (2.1818,0.4875);
\fill[glowblue] (2.2515,0) rectangle (2.4985,0.4875);
\fill[glowblue] (2.5682,0) rectangle (2.8152,0.4875);
\fill[glowblue] (2.8848,0) rectangle (3.1318,0.4875);
\fill[glowblue] (3.2015,0) rectangle (3.4485,0.4875);
\fill[glowblue] (3.5182,0) rectangle (3.7652,0.4875);
\draw[black!53] (0,0) to (3.8,0);
\node[] at (1.9,2.27) {$\|r\|_2^2=3/4$};
\fill[sea] (4.7148,0) rectangle (4.9618,0.975);
\fill[sea] (5.0315,0) rectangle (5.2785,0.975);
\fill[sea] (5.3482,0) rectangle (5.5952,0.975);
\fill[sea] (5.6648,0) rectangle (5.9118,0.975);
\fill[sea] (5.9815,0) rectangle (6.2285,0.975);
\fill[sea] (6.2982,0) rectangle (6.5452,0.975);
\draw[black!53] (4.68,0) to (8.48,0);
\node[] at (6.58,2.27) {$\|r\|_2^2=3/2$};
\fill[glowgold] (9.3948,0) rectangle (9.6418,1.95);
\fill[glowgold] (9.7115,0) rectangle (9.9585,1.95);
\fill[glowgold] (10.0282,0) rectangle (10.2752,1.95);
\draw[black!53] (9.36,0) to (13.16,0);
\node[] at (11.26,2.27) {$\|r\|_2^2=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 8.}} Diagonals of three rank $3$ projections on $12$ scalar sites. They have the same total weight and different costs in the rotation estimate. One can use normalized indicators of $3$ disjoint groups of equal size.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Product states.} To distinguish approximation of the pressure from saturation of the bound, take $\rho_0=e^{-H_0/T}/Tr\, e^{-H_0/T}$, write $\mathcal{S}$ for von Neumann entropy, and set
$$g(\omega)=T\mathcal{S}(\omega)-Tr\,\omega H_0-T\log Tr\, e^{-H_0/T},\qquad m(\omega)=Tr\,\omega S$$
Thus $g(\omega)\le0$ and equality holds at $\rho_0$. For a family of one-site density matrices $(\omega_x)$ concatenate the real vectors $m_x=m(\omega_x)$ into $m$ and put
$$\delta_N(J,l)=\min_{(\omega_x)} \bigg\{\frac1N\sum_x\Big(\Phi(l)-g(\omega_x)-\frac l2|m_x|^2\Big) +\frac{m^t(lI-J)m}{2N}\bigg\}$$
The first term measures the local variational loss. The second measures the cost of placing the mean profile away from the top of the spectrum.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}
If $J\le lI$, each term in the minimum is $\ge0$. For zero on-site blocks of $J$, the maximum excess pressure among product states is $\Phi(l)-\delta_N(J,l)$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For $l>0$ the Gibbs principle gives $p(h)=\max_\omega(g(\omega)+h\cdot m(\omega))$. Maximizing over $h$ after subtracting $|h|^2/(2l)$ gives
$$\Phi(l)=\max_\omega\left(g(\omega)+\frac l2|m(\omega)|^2\right)$$
The formula also holds at $l=0$ by the choice of $\rho_0$. This proves the first assertion since $lI-J$ is positive semidefinite.

For product states the entropy is additive and the exchange expectation is $m^tJm$ when the site blocks vanish. Subtracting the resulting variational functional per site from $\Phi(l)$ gives precisely the $2$ losses.
\end{proof}

A field at a local maximum need not produce a compatible spin pattern. For instance, if an Ising magnet has an optimal nonzero magnitude $m_*$ at each site, equality requires a vector with entries $\pm m_*$ in the top eigenspace. At a single flat real mode this is exactly the sign profile prescribed by that mode. A localized mode leaves part of the sample without this field.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0774,1.05) rectangle (0.6263,2.1);
\fill[glowgold] (0.7812,1.05) rectangle (1.3301,0);
\fill[glowblue] (1.4849,1.05) rectangle (2.0338,2.1);
\fill[glowgold] (2.1887,1.05) rectangle (2.7376,0);
\fill[glowblue] (2.8924,1.05) rectangle (3.4413,2.1);
\fill[glowgold] (3.5962,1.05) rectangle (4.1451,0);
\fill[glowblue] (4.2999,1.05) rectangle (4.8488,2.1);
\fill[glowgold] (5.0037,1.05) rectangle (5.5526,0);
\draw[black!53] (0,1.05) to (5.63,1.05);
\node[] at (2.815,2.42) {Flat top mode};
\fill[glowblue] (6.8374,0) rectangle (7.3863,2.1);
\fill[glowblue] (7.5412,0) rectangle (8.0901,2.1);
\fill[glowblue] (8.2449,0) rectangle (8.7938,2.1);
\fill[glowblue] (8.9487,0) rectangle (9.4976,2.1);
\draw[black!53] (6.76,0) to (12.39,0);
\node[] at (9.575,2.42) {Localized top mode};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 9.}} Two candidate profiles rescaled to largest absolute entry one. Only the first has a common nonzero magnitude throughout the sample.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Random pointer order.}

Here $v_j$ is any real orthonormal frame on the spin-component space. Define
$$Y_j=\sum_x v_{j,x}\cdot S_x,\quad D_0=6\pi^2s^4,\quad A=2D_0+32\pi^2s^4,\quad B_0=3(1/4+A+D_0)$$
For an operator $Z$ let $\|Z\|_2^2=Tr\, Z^*Z$ and $\|Z\|_\rho^2=Tr\,\rho Z^* Z$. This is the squared norm on applying $Z$ to a fixed purification of the state $\rho$. For columns of operators sum these squared norms. A real orthogonal projection contracts this column norm even for noncommuting entries. In particular $\sum_j\|Y_j\|_\rho^2\le Ns^2$.

\smallskip
\noindent\textit{Effect of random rotations.} Let $p_j$ be independent real random variables with density $\cos^2(p/2)/\pi$ on $[-\pi,\pi]$. For an ordered list of distinct indices, form the unitary $U$ by applying the rotations $e^{-ip_jY_j}$ in list order, earliest on the right. Each rotation factors over sites. Write $\Delta_x^a=U^*S_x^aU-S_x^a$.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.05,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.19) to (8.05,1.19);
\node[anchor=east] at (-0.025,1.19) {$0.5$};
\draw[black!17] (0,2.38) to (8.05,2.38);
\node[anchor=east] at (-0.025,2.38) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-1$};
\draw[black!55] (2.0125,0) to (2.0125,-0.065);
\node[anchor=north] at (2.0125,-0.07) {$-0.5$};
\draw[black!55] (4.025,0) to (4.025,-0.065);
\node[anchor=north] at (4.025,-0.07) {$0$};
\draw[black!55] (6.0375,0) to (6.0375,-0.065);
\node[anchor=north] at (6.0375,-0.07) {$0.5$};
\draw[black!55] (8.05,0) to (8.05,-0.065);
\node[anchor=north] at (8.05,-0.07) {$1$};
\draw[black!55] (0,0) to (8.05,0);
\draw[black!55] (0,0) to (0,2.38);
\node[anchor=west] at (8.07,0) {$p/\pi$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0) (0.0619,0.0014) (0.1238,0.0056) (0.1858,0.0125) (0.2477,0.0222) (0.3096,0.0346) (0.3715,0.0497) (0.4335,0.0675) (0.4954,0.0879) (0.5573,0.1108) (0.6192,0.1363) (0.6812,0.1643) (0.7431,0.1946) (0.805,0.2273) (0.8669,0.2622) (0.9288,0.2993) (0.9908,0.3384) (1.0527,0.3796) (1.1146,0.4226) (1.1765,0.4675) (1.2385,0.514) (1.3004,0.5621) (1.3623,0.6117) (1.4242,0.6626) (1.4862,0.7148) (1.5481,0.768) (1.61,0.8223) (1.6719,0.8774) (1.7338,0.9332) (1.7958,0.9897) (1.8577,1.0466) (1.9196,1.1038) (1.9815,1.1612) (2.0435,1.2188) (2.1054,1.2762) (2.1673,1.3334) (2.2292,1.3903) (2.2912,1.4468) (2.3531,1.5026) (2.415,1.5577) (2.4769,1.612) (2.5388,1.6652) (2.6008,1.7174) (2.6627,1.7683) (2.7246,1.8179) (2.7865,1.866) (2.8485,1.9125) (2.9104,1.9574) (2.9723,2.0004) (3.0342,2.0416) (3.0962,2.0807) (3.1581,2.1178) (3.22,2.1527) (3.2819,2.1854) (3.3438,2.2157) (3.4058,2.2437) (3.4677,2.2692) (3.5296,2.2921) (3.5915,2.3125) (3.6535,2.3303) (3.7154,2.3454) (3.7773,2.3578) (3.8392,2.3675) (3.9012,2.3744) (3.9631,2.3786) (4.025,2.38) (4.0869,2.3786) (4.1488,2.3744) (4.2108,2.3675) (4.2727,2.3578) (4.3346,2.3454) (4.3965,2.3303) (4.4585,2.3125) (4.5204,2.2921) (4.5823,2.2692) (4.6442,2.2437) (4.7062,2.2157) (4.7681,2.1854) (4.83,2.1527) (4.8919,2.1178) (4.9538,2.0807) (5.0158,2.0416) (5.0777,2.0004) (5.1396,1.9574) (5.2015,1.9125) (5.2635,1.866) (5.3254,1.8179) (5.3873,1.7683) (5.4492,1.7174) (5.5112,1.6652) (5.5731,1.612) (5.635,1.5577) (5.6969,1.5026) (5.7588,1.4468) (5.8208,1.3903) (5.8827,1.3334) (5.9446,1.2762) (6.0065,1.2188) (6.0685,1.1612) (6.1304,1.1038) (6.1923,1.0466) (6.2542,0.9897) (6.3162,0.9332) (6.3781,0.8774) (6.44,0.8223) (6.5019,0.768) (6.5638,0.7148) (6.6258,0.6626) (6.6877,0.6117) (6.7496,0.5621) (6.8115,0.514) (6.8735,0.4675) (6.9354,0.4226) (6.9973,0.3796) (7.0592,0.3384) (7.1212,0.2993) (7.1831,0.2622) (7.245,0.2273) (7.3069,0.1946) (7.3688,0.1643) (7.4308,0.1363) (7.4927,0.1108) (7.5546,0.0879) (7.6165,0.0675) (7.6785,0.0497) (7.7404,0.0346) (7.8023,0.0222) (7.8642,0.0125) (7.9262,0.0056) (7.9881,0.0014) (8.05,0)};
\draw[glowblue,line width=1.1pt] (9.54,1.31) to (10.1,1.31);
\node[anchor=west] at (10.18,1.31) {$\pi$ times density};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 10.}} Pointer rotation density against the rotation angle in units of $\pi$. Opposite angles have equal weight, canceling the term of first order.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}
For any local operator $O_x$ we have
$$\|E(U^*O_xU)-O_x\|_{\mathrm{op}}\le 2\pi^2 s^2 r_x\|O_x\|_{\mathrm{op}}$$
This estimate is uniform in the list and the input state.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For one rotation the first derivative integrates to zero by symmetry, and the second derivative has norm at most $4s^2|v_{j,x}|^2\|O_x\|_{\mathrm{op}}$ by the double commutator. The general case follows by telescoping compositions of contractive expected conjugations. Expanding the square of $\Delta_x^a$ and applying the local rotation bound to $S_x^a$ and $(S_x^a)^2$ yields
$$E\left(\sum_{x,a}\|\Delta_x^a\|_\rho^2\right)\le D_0d,\qquad \sum_{x,a}\|E(\Delta_x^a)\|_\rho^2\le4\pi^4s^6 \|r\|_2^2$$
These bounds use $\sum_x r_x=d$ and $\sum_x r_x^2=\|r\|_2^2$.

The program \texttt{section\_seven.py} also tests the rotation estimate on sampled lists of local unitaries.
\end{proof}

\smallskip
\noindent\textit{Why the order is randomized.} Now take a uniformly random permutation of all $d$ indices, independent of the $p_j$. Write $U_{<j}$ for the product preceding index $j$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}
For any input state one has
$$E\left(\sum_j\|U_{<j}^*Y_jU_{<j}-Y_j\|_\rho^2\right)\le Ad$$
The expectation includes the order and the angles.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
One needs an estimate for different partial products in the same sum. Fix a length $k$ between zero and $d-1$. Start with one uniform permutation and let $U_k$ denote its first $k$ rotations. For each $j$ interchange the position of $j$ and position $k+1$. The resulting permutation is uniform conditional on $j$ occupying position $k+1$, since each such permutation has exactly $d$ preimages. Call the new prefix $U_{k,j}$.

The $2$ prefixes differ in at most one position. If a rotation with index $j$ is exchanged for one with index $i$, the difference of the $2$ local unitaries at $x$ has norm at most $\pi s(|v_{j,x}|+|v_{i,x}|)$. Consequently
$$\|U_{k,j}^*Y_jU_{k,j}-U_k^*Y_jU_k\|_{\mathrm{op}} \le 2\pi s^2\sum_x |v_{j,x}|(|v_{j,x}|+|v_{i,x}|)\le4\pi s^2$$
For the shared prefix, Bessel's inequality and the rotation estimates bound the sum of mean squares by $D_0d$. Squaring the sum of the $2$ differences contributes at most $2D_0d+32\pi^2s^4d$. Averaging over $k$ proves the prefix estimate. The argument controls the full sum without supposing that $[Y_i,Y_j]$ is small.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Length of prefix} & \textcolor{glowblue}{$0$} & \textcolor{glowblue}{$1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$}\\
\hline
Possible preceding sets & $1$ & $3$ & $3$ & $1$\\
\hline
Orders per set & $6$ & $2$ & $2$ & $6$\\
\hline
Probability of each set & $1/4$ & $1/12$ & $1/12$ & $1/4$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 6.}} One distinguished index among $4$ rotations. Each possible prefix length occurs in exactly $6$ of the $24$ orders.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Pointer measurement and entropy.} Realize each $p_j$ as multiplication on $L^2([-\pi,\pi],\mathrm dp)$ with initial wavefunction $\varphi(p)=\cos(p/2)/\sqrt\pi$. The pointer $X_j=i\partial_{p_j}$ with periodic boundary condition has integer spectrum. The initial wavefunction vanishes at both endpoints and $\|X_j\varphi\|^2=1/4$. After the rotations the product wavefunction still satisfies these boundary conditions. With $U$ denoting the full product, differentiation on the initial vector gives
$$U^* X_j U = X_j+U_{<j}^*Y_j U_{<j}$$
All operator identities involving derivatives here are evaluated on that vector tensored with an arbitrary system vector. The expectations of squared norms involving only multiplication operators are precisely the independent random averages in the rotation estimates and the prefix estimate.

For a single pointer and an eigenstate of $Y$ with integer eigenvalue $k$, the rotation multiplies the initial wavefunction by $e^{-ikp}$. The distribution of the readout is translated by $k$. Its variance is still $1/4$. With more than one observable, the conjugation by the preceding rotations describes exactly how far this elementary picture can be used.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0724,0) rectangle (0.5854,0.0013);
\node[] at (0.3289,-0.27) {$-3$};
\fill[glowblue] (0.7301,0) rectangle (1.2432,0.0071);
\node[] at (0.9867,-0.27) {$-2$};
\fill[glowblue] (1.3879,0) rectangle (1.901,0.1783);
\node[] at (1.6444,-0.27) {$-1$};
\fill[glowblue] (2.0457,0) rectangle (2.5588,1.6049);
\node[] at (2.3022,-0.27) {$0$};
\fill[glowblue] (2.7035,0) rectangle (3.2165,0.1783);
\node[] at (2.96,-0.27) {$1$};
\fill[glowblue] (3.3612,0) rectangle (3.8743,0.0071);
\node[] at (3.6178,-0.27) {$2$};
\fill[glowblue] (4.019,0) rectangle (4.5321,0.0013);
\node[] at (4.2756,-0.27) {$3$};
\fill[glowblue] (4.6768,0) rectangle (5.1899,0.0004);
\node[] at (4.9333,-0.27) {$4$};
\fill[glowblue] (5.3346,0) rectangle (5.8476,0.0002);
\node[] at (5.5911,-0.27) {$5$};
\draw[black!53] (0,0) to (5.92,0);
\node[] at (2.96,2.3) {$k=0$};
\fill[sea] (6.9224,0) rectangle (7.4354,0.0002);
\node[] at (7.1789,-0.27) {$-3$};
\fill[sea] (7.5801,0) rectangle (8.0932,0.0004);
\node[] at (7.8367,-0.27) {$-2$};
\fill[sea] (8.2379,0) rectangle (8.751,0.0013);
\node[] at (8.4944,-0.27) {$-1$};
\fill[sea] (8.8957,0) rectangle (9.4088,0.0071);
\node[] at (9.1522,-0.27) {$0$};
\fill[sea] (9.5535,0) rectangle (10.0665,0.1783);
\node[] at (9.81,-0.27) {$1$};
\fill[sea] (10.2112,0) rectangle (10.7243,1.6049);
\node[] at (10.4678,-0.27) {$2$};
\fill[sea] (10.869,0) rectangle (11.3821,0.1783);
\node[] at (11.1256,-0.27) {$3$};
\fill[sea] (11.5268,0) rectangle (12.0399,0.0071);
\node[] at (11.7833,-0.27) {$4$};
\fill[sea] (12.1846,0) rectangle (12.6976,0.0013);
\node[] at (12.4411,-0.27) {$5$};
\draw[black!53] (6.85,0) to (12.77,0);
\node[] at (9.81,2.3) {$k=2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 11.}} Pointer probabilities at integer outcomes $-3$ through $5$ for two input eigenstates. The central probability is $8/\pi^2$ in each case.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For each fixed order measure the pointers in their joint Fourier basis. Let $z\in\mathbb Z^d$ be the outcome, $q_z$ its probability, $\rho_z$ the conditional state at positive probability and $\bar\rho=\sum q_z\rho_z$. Write $E_\pi$ for the average over the order.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}
The conditional states and pointer labels satisfy
$$\begin{aligned}
E_\pi\left(\sum_z q_z\sum_j\operatorname{Var}_{\rho_z}(Y_j)\right)
&\le E_\pi\left(\sum_z q_z\sum_j Tr\,\rho_z (Y_j-z_j)^2\right)
\le B_0d,\\
E_\pi\left(\sum_z q_z|z|^2\right)&\le d/2+4(Ad+Ns^2)=:M
\end{aligned}$$
These bounds hold for every initial state.
\end{lemma}

\begin{proof}
Since the final $X_j$ and system $Y_j$ act on different factors, Parseval applies to the joint moments. For the variance bound pull back $Y_j-X_j$ to the initial vector. The $3$ contributions are the full disturbance of $Y_j$, the prefix disturbance and $-X_j$. Their summed squared norms are bounded in expectation by $D_0d,Ad,d/4$ respectively. For the pointer moment bound pull back $X_j$ and use $\|a+b\|^2\le2\|a\|^2+2\|b\|^2$ twice.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

For each fixed order, the entropy satisfies
$$\mathcal{S}(\rho)\le H(q_z)+\sum_z q_z\mathcal{S}(\rho_z)$$
Indeed the rotations with pure initial pointers define an isometry. Dephasing the pointer label gives a block diagonal state with the entropy on the right. If $\tau$ and $\tau_0$ are the states before and after dephasing, respectively, then $\mathcal S(\tau_0)-\mathcal S(\tau)=D(\tau\|\tau_0)\ge0$. In the countable case the same identity follows by summing in a block eigenbasis, since the right side is finite by the pointer moment bound.

To see finiteness and the bound, add independent uniform noise on the unit cube centered at zero to $z$. The differential entropy is $H(q_z)$ and the second moment increases by $d/12$. Comparing with a centered isotropic Gaussian of that second moment and using concavity of the logarithm gives
$$E_\pi(H(q_z))\le H_d:=\frac d2\log\big(2\pi e(M/d+1/12)\big)$$
At $d=0$ use $H_d=0$ and the unchanged state. Averaging individual entropy inequalities avoids an entropy cost for a permutation label. The conditional variance bound can also be compared with exhaustive orders in the finite example in \texttt{check\_IX.py}.

\smallskip
\noindent\textit{The pressure estimate.}

For an arbitrary real symmetric matrix $K$ supported on the resolved span and $\|K\|_{\mathrm{op}}\le l$, the rotation estimates give
$$\left|Tr(\bar\rho-\rho)\mathbf{S}^t K\mathbf{S}\right| \le l(4\pi^2s^4\sqrt N \|r\|_2 +D_0d)$$
Indeed ignoring the pointers amounts to averaging the conjugated state over $p$. Expand $(\mathbf{S}+\Delta)^tK(\mathbf{S}+\Delta)$ in that average. The quadratic term in $\Delta$ uses the first bound in the rotation estimates. The $2$ cross terms are bounded by $2l\|\mathbf{S}\|_\rho\|E(\Delta)\|_\rho$. The change of the entire on-site energy is at most $2\pi^2s^2\|H_0\|_{\mathrm{op}}d$ by the local rotation bound.

Write $m_{z,x}=Tr\,\rho_z S_x$ componentwise. The expectation of the interaction in a conditional state differs from $m_z^t K m_z$ by at most $l\sum_j\operatorname{Var}_{\rho_z}(Y_j)$ by positivity of the symmetrized covariance restricted to the span.

In the spectral cutoff estimate we take
$$\mathcal{E}_N=\frac{\eta s^2}{2}+ \frac{TH_d+2\pi^2s^2\|H_0\|_{\mathrm{op}}d+ (l/2)\big(4\pi^2s^4\sqrt N \|r\|_2+(D_0+B_0)d\big)}N$$
All constants are explicit for use in one-sided tests. These coarse constants can be large at laboratory sizes.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|}\hline
\textcolor{glowblue}{Contribution} & \textcolor{glowblue}{Dependence before division by $N$}\\
\hline
Unresolved positive modes & $N\eta$\\
\hline
Information in the pointers & $d\log(eqN/d)$\\
\hline
Local energy changes & $d$\\
\hline
Changes in the resolved energy & $\sqrt N\|r\|_2+d$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 7.}} Terms in the upper estimate with fixed spin data, temperature and upper spectral edge. A term with $d=0$ is interpreted by continuity.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Pressure from the positive spectrum]\label{main}
For $l\ge0$ and $\lambda_{\max}(J)\le l$,
$$f_N(J)\le \Phi(l)+E_N(J,\eta;l)$$
If $p$ is even, $J=W\otimes I_q$ for a real symmetric zero-diagonal site matrix $W$ and $W$ has top eigenvalue $l$ with eigenvector $\sigma\in\{-1,1\}^N$, then
$$\Phi(l)\le f_N(J)\le \Phi(l)+E_N(J,\eta;l)$$
In particular the error tends to zero for bounded $l$, $\eta=o(1)$ and $d=o(N)$. If the retained spectral projection has uniform site traces then $\|r\|_2=d/\sqrt N$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Take $K$ to be the spectral truncation of $J$ at $\eta$, keeping just the eigenvalues greater than $\eta$. Since $J-K\le\eta I$, replacing $J$ by $K$ in an upper bound for the Gibbs variational functional costs at most $\eta Ns^2/2$. Apply the pointer entropy bound, the exchange disturbance bound and the variance bound to the Gibbs state. With the remaining terms use entropy subadditivity on each conditional state. The functional per site above zero exchange is bounded by $\mathcal{E}_N$ plus an average over orders, outcomes and sites of
$$T\mathcal{S}(\omega)-Tr\,\omega H_0-T\log Tr\, e^{-H_0/T} +\frac l2|m|^2,\qquad m=Tr\,\omega S$$
where $\omega$ is the conditional marginal. Here $m_z^t K m_z\le l\|m_z\|^2$. The supremum of the display over one-site states equals $\Phi(l)$ since $l|m|^2/2=\sup_h(h\cdot m-|h|^2/(2l))$ for $l>0$, followed by the one-site Gibbs principle. At zero use the zero-field principle directly. These standard entropy inequalities follow by comparison in relative entropy with the Gibbs state or with the product of marginals.

For the converse at $l>0$ choose a maximizer $h$ of the field objective defining $\Phi(l)$. The one-site Gibbs state in field $h$ has mean $\nabla p(h)=h/l$ by trace differentiation and stationarity. Evenness gives opposite means in opposite fields. Use the product of the Gibbs states in fields $\sigma_x h$. The vanishing site diagonal makes the exchange contribution exactly $l|h/l|^2/2$ per site. The local term above zero field is $p(h)-|h|^2/l$. Their sum is $\Phi(l)$. At $l=0$ the zero diagonal and $W\le0$ force $W=0$.
\end{proof}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[A $2$-sided product approximation for general exchange]\label{prod}
Suppose $J$ has zero on-site blocks and $\|J\|_{\mathrm{op}}\le l$ with $l$ bounded. Let $f_N^{\rm prod}$ be the Gibbs variational supremum restricted to product states, with the same subtraction as in $f_N$. If $d$ and $\|r\|_2$ are computed using all eigenvectors with $|\lambda|>\eta$, then
$$0\le f_N(J)-f_N^{\rm prod}(J)\le\mathcal{E}_N(d,\|r\|_2,\eta;l)+\eta s^2/2$$
In particular $Tr\, J^2=o(N)$ suffices for a vanishing difference at bounded norm.
\end{proposition}

\begin{proof}
Repeat the upper bound through the conditional marginal step with the signed truncation. Replace $m_z^t K m_z$ by $m_z^t Jm_z$ at a further cost of at most $\eta Ns^2$ before the factor $1/2$. The zero on-site blocks identify the resulting expression with the variational functional of the product of conditional marginals. For the last statement take $\eta=(Tr\, J^2/N)^{1/3}$, treating $J=0$ separately, and use $d\eta^2\le Tr\, J^2$ and $\|r\|_2^2\le qd$.
\end{proof}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

The top eigenvalue alone cannot guarantee the lower bound of Theorem~\ref{main}. On $n=[\sqrt N]$ sites take a complete graph with edge value $l/(n-1)$ and leave the others isolated. The top eigenvalue is $l$ and the positive site rank is one, but the absolute excess pressure is at most $l n s^2/(2N)$ by the interaction norm. No nonzero bulk pressure follows from that localized eigenvalue.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!5] (0.0139,1.6789) rectangle (0.5411,2.2061);
\fill[sea!100] (0.5689,1.6789) rectangle (1.0961,2.2061);
\fill[sea!100] (1.1239,1.6789) rectangle (1.6511,2.2061);
\fill[sea!100] (1.6789,1.6789) rectangle (2.2061,2.2061);
\fill[sea!100] (0.0139,1.1239) rectangle (0.5411,1.6511);
\fill[black!5] (0.5689,1.1239) rectangle (1.0961,1.6511);
\fill[sea!100] (1.1239,1.1239) rectangle (1.6511,1.6511);
\fill[sea!100] (1.6789,1.1239) rectangle (2.2061,1.6511);
\fill[sea!100] (0.0139,0.5689) rectangle (0.5411,1.0961);
\fill[sea!100] (0.5689,0.5689) rectangle (1.0961,1.0961);
\fill[black!5] (1.1239,0.5689) rectangle (1.6511,1.0961);
\fill[sea!100] (1.6789,0.5689) rectangle (2.2061,1.0961);
\fill[sea!100] (0.0139,0.0139) rectangle (0.5411,0.5411);
\fill[sea!100] (0.5689,0.0139) rectangle (1.0961,0.5411);
\fill[sea!100] (1.1239,0.0139) rectangle (1.6511,0.5411);
\fill[black!5] (1.6789,0.0139) rectangle (2.2061,0.5411);
\node[] at (1.11,-0.34) {$N=16$};
\node[] at (1.11,2.59) {$n/N=1/4$};
\fill[black!5] (4.6269,1.9494) rectangle (4.8906,2.2131);
\fill[sea!100] (4.9044,1.9494) rectangle (5.1681,2.2131);
\fill[sea!100] (5.1819,1.9494) rectangle (5.4456,2.2131);
\fill[sea!100] (5.4594,1.9494) rectangle (5.7231,2.2131);
\fill[sea!100] (5.7369,1.9494) rectangle (6.0006,2.2131);
\fill[sea!100] (6.0144,1.9494) rectangle (6.2781,2.2131);
\fill[sea!100] (6.2919,1.9494) rectangle (6.5556,2.2131);
\fill[sea!100] (6.5694,1.9494) rectangle (6.8331,2.2131);
\fill[sea!100] (4.6269,1.6719) rectangle (4.8906,1.9356);
\fill[black!5] (4.9044,1.6719) rectangle (5.1681,1.9356);
\fill[sea!100] (5.1819,1.6719) rectangle (5.4456,1.9356);
\fill[sea!100] (5.4594,1.6719) rectangle (5.7231,1.9356);
\fill[sea!100] (5.7369,1.6719) rectangle (6.0006,1.9356);
\fill[sea!100] (6.0144,1.6719) rectangle (6.2781,1.9356);
\fill[sea!100] (6.2919,1.6719) rectangle (6.5556,1.9356);
\fill[sea!100] (6.5694,1.6719) rectangle (6.8331,1.9356);
\fill[sea!100] (4.6269,1.3944) rectangle (4.8906,1.6581);
\fill[sea!100] (4.9044,1.3944) rectangle (5.1681,1.6581);
\fill[black!5] (5.1819,1.3944) rectangle (5.4456,1.6581);
\fill[sea!100] (5.4594,1.3944) rectangle (5.7231,1.6581);
\fill[sea!100] (5.7369,1.3944) rectangle (6.0006,1.6581);
\fill[sea!100] (6.0144,1.3944) rectangle (6.2781,1.6581);
\fill[sea!100] (6.2919,1.3944) rectangle (6.5556,1.6581);
\fill[sea!100] (6.5694,1.3944) rectangle (6.8331,1.6581);
\fill[sea!100] (4.6269,1.1169) rectangle (4.8906,1.3806);
\fill[sea!100] (4.9044,1.1169) rectangle (5.1681,1.3806);
\fill[sea!100] (5.1819,1.1169) rectangle (5.4456,1.3806);
\fill[black!5] (5.4594,1.1169) rectangle (5.7231,1.3806);
\fill[sea!100] (5.7369,1.1169) rectangle (6.0006,1.3806);
\fill[sea!100] (6.0144,1.1169) rectangle (6.2781,1.3806);
\fill[sea!100] (6.2919,1.1169) rectangle (6.5556,1.3806);
\fill[sea!100] (6.5694,1.1169) rectangle (6.8331,1.3806);
\fill[sea!100] (4.6269,0.8394) rectangle (4.8906,1.1031);
\fill[sea!100] (4.9044,0.8394) rectangle (5.1681,1.1031);
\fill[sea!100] (5.1819,0.8394) rectangle (5.4456,1.1031);
\fill[sea!100] (5.4594,0.8394) rectangle (5.7231,1.1031);
\fill[black!5] (5.7369,0.8394) rectangle (6.0006,1.1031);
\fill[sea!100] (6.0144,0.8394) rectangle (6.2781,1.1031);
\fill[sea!100] (6.2919,0.8394) rectangle (6.5556,1.1031);
\fill[sea!100] (6.5694,0.8394) rectangle (6.8331,1.1031);
\fill[sea!100] (4.6269,0.5619) rectangle (4.8906,0.8256);
\fill[sea!100] (4.9044,0.5619) rectangle (5.1681,0.8256);
\fill[sea!100] (5.1819,0.5619) rectangle (5.4456,0.8256);
\fill[sea!100] (5.4594,0.5619) rectangle (5.7231,0.8256);
\fill[sea!100] (5.7369,0.5619) rectangle (6.0006,0.8256);
\fill[black!5] (6.0144,0.5619) rectangle (6.2781,0.8256);
\fill[sea!100] (6.2919,0.5619) rectangle (6.5556,0.8256);
\fill[sea!100] (6.5694,0.5619) rectangle (6.8331,0.8256);
\fill[sea!100] (4.6269,0.2844) rectangle (4.8906,0.5481);
\fill[sea!100] (4.9044,0.2844) rectangle (5.1681,0.5481);
\fill[sea!100] (5.1819,0.2844) rectangle (5.4456,0.5481);
\fill[sea!100] (5.4594,0.2844) rectangle (5.7231,0.5481);
\fill[sea!100] (5.7369,0.2844) rectangle (6.0006,0.5481);
\fill[sea!100] (6.0144,0.2844) rectangle (6.2781,0.5481);
\fill[black!5] (6.2919,0.2844) rectangle (6.5556,0.5481);
\fill[sea!100] (6.5694,0.2844) rectangle (6.8331,0.5481);
\fill[sea!100] (4.6269,0.0069) rectangle (4.8906,0.2706);
\fill[sea!100] (4.9044,0.0069) rectangle (5.1681,0.2706);
\fill[sea!100] (5.1819,0.0069) rectangle (5.4456,0.2706);
\fill[sea!100] (5.4594,0.0069) rectangle (5.7231,0.2706);
\fill[sea!100] (5.7369,0.0069) rectangle (6.0006,0.2706);
\fill[sea!100] (6.0144,0.0069) rectangle (6.2781,0.2706);
\fill[sea!100] (6.2919,0.0069) rectangle (6.5556,0.2706);
\fill[black!5] (6.5694,0.0069) rectangle (6.8331,0.2706);
\node[] at (5.73,-0.34) {$N=64$};
\node[] at (5.73,2.59) {$n/N=1/8$};
\fill[black!5] (9.2435,2.0847) rectangle (9.3753,2.2165);
\fill[sea!100] (9.3822,2.0847) rectangle (9.514,2.2165);
\fill[sea!100] (9.521,2.0847) rectangle (9.6528,2.2165);
\fill[sea!100] (9.6597,2.0847) rectangle (9.7915,2.2165);
\fill[sea!100] (9.7985,2.0847) rectangle (9.9303,2.2165);
\fill[sea!100] (9.9372,2.0847) rectangle (10.069,2.2165);
\fill[sea!100] (10.076,2.0847) rectangle (10.2078,2.2165);
\fill[sea!100] (10.2147,2.0847) rectangle (10.3465,2.2165);
\fill[sea!100] (10.3535,2.0847) rectangle (10.4853,2.2165);
\fill[sea!100] (10.4922,2.0847) rectangle (10.624,2.2165);
\fill[sea!100] (10.631,2.0847) rectangle (10.7628,2.2165);
\fill[sea!100] (10.7697,2.0847) rectangle (10.9015,2.2165);
\fill[sea!100] (10.9085,2.0847) rectangle (11.0403,2.2165);
\fill[sea!100] (11.0472,2.0847) rectangle (11.179,2.2165);
\fill[sea!100] (11.186,2.0847) rectangle (11.3178,2.2165);
\fill[sea!100] (11.3247,2.0847) rectangle (11.4565,2.2165);
\fill[sea!100] (9.2435,1.946) rectangle (9.3753,2.0778);
\fill[black!5] (9.3822,1.946) rectangle (9.514,2.0778);
\fill[sea!100] (9.521,1.946) rectangle (9.6528,2.0778);
\fill[sea!100] (9.6597,1.946) rectangle (9.7915,2.0778);
\fill[sea!100] (9.7985,1.946) rectangle (9.9303,2.0778);
\fill[sea!100] (9.9372,1.946) rectangle (10.069,2.0778);
\fill[sea!100] (10.076,1.946) rectangle (10.2078,2.0778);
\fill[sea!100] (10.2147,1.946) rectangle (10.3465,2.0778);
\fill[sea!100] (10.3535,1.946) rectangle (10.4853,2.0778);
\fill[sea!100] (10.4922,1.946) rectangle (10.624,2.0778);
\fill[sea!100] (10.631,1.946) rectangle (10.7628,2.0778);
\fill[sea!100] (10.7697,1.946) rectangle (10.9015,2.0778);
\fill[sea!100] (10.9085,1.946) rectangle (11.0403,2.0778);
\fill[sea!100] (11.0472,1.946) rectangle (11.179,2.0778);
\fill[sea!100] (11.186,1.946) rectangle (11.3178,2.0778);
\fill[sea!100] (11.3247,1.946) rectangle (11.4565,2.0778);
\fill[sea!100] (9.2435,1.8072) rectangle (9.3753,1.939);
\fill[sea!100] (9.3822,1.8072) rectangle (9.514,1.939);
\fill[black!5] (9.521,1.8072) rectangle (9.6528,1.939);
\fill[sea!100] (9.6597,1.8072) rectangle (9.7915,1.939);
\fill[sea!100] (9.7985,1.8072) rectangle (9.9303,1.939);
\fill[sea!100] (9.9372,1.8072) rectangle (10.069,1.939);
\fill[sea!100] (10.076,1.8072) rectangle (10.2078,1.939);
\fill[sea!100] (10.2147,1.8072) rectangle (10.3465,1.939);
\fill[sea!100] (10.3535,1.8072) rectangle (10.4853,1.939);
\fill[sea!100] (10.4922,1.8072) rectangle (10.624,1.939);
\fill[sea!100] (10.631,1.8072) rectangle (10.7628,1.939);
\fill[sea!100] (10.7697,1.8072) rectangle (10.9015,1.939);
\fill[sea!100] (10.9085,1.8072) rectangle (11.0403,1.939);
\fill[sea!100] (11.0472,1.8072) rectangle (11.179,1.939);
\fill[sea!100] (11.186,1.8072) rectangle (11.3178,1.939);
\fill[sea!100] (11.3247,1.8072) rectangle (11.4565,1.939);
\fill[sea!100] (9.2435,1.6685) rectangle (9.3753,1.8003);
\fill[sea!100] (9.3822,1.6685) rectangle (9.514,1.8003);
\fill[sea!100] (9.521,1.6685) rectangle (9.6528,1.8003);
\fill[black!5] (9.6597,1.6685) rectangle (9.7915,1.8003);
\fill[sea!100] (9.7985,1.6685) rectangle (9.9303,1.8003);
\fill[sea!100] (9.9372,1.6685) rectangle (10.069,1.8003);
\fill[sea!100] (10.076,1.6685) rectangle (10.2078,1.8003);
\fill[sea!100] (10.2147,1.6685) rectangle (10.3465,1.8003);
\fill[sea!100] (10.3535,1.6685) rectangle (10.4853,1.8003);
\fill[sea!100] (10.4922,1.6685) rectangle (10.624,1.8003);
\fill[sea!100] (10.631,1.6685) rectangle (10.7628,1.8003);
\fill[sea!100] (10.7697,1.6685) rectangle (10.9015,1.8003);
\fill[sea!100] (10.9085,1.6685) rectangle (11.0403,1.8003);
\fill[sea!100] (11.0472,1.6685) rectangle (11.179,1.8003);
\fill[sea!100] (11.186,1.6685) rectangle (11.3178,1.8003);
\fill[sea!100] (11.3247,1.6685) rectangle (11.4565,1.8003);
\fill[sea!100] (9.2435,1.5297) rectangle (9.3753,1.6615);
\fill[sea!100] (9.3822,1.5297) rectangle (9.514,1.6615);
\fill[sea!100] (9.521,1.5297) rectangle (9.6528,1.6615);
\fill[sea!100] (9.6597,1.5297) rectangle (9.7915,1.6615);
\fill[black!5] (9.7985,1.5297) rectangle (9.9303,1.6615);
\fill[sea!100] (9.9372,1.5297) rectangle (10.069,1.6615);
\fill[sea!100] (10.076,1.5297) rectangle (10.2078,1.6615);
\fill[sea!100] (10.2147,1.5297) rectangle (10.3465,1.6615);
\fill[sea!100] (10.3535,1.5297) rectangle (10.4853,1.6615);
\fill[sea!100] (10.4922,1.5297) rectangle (10.624,1.6615);
\fill[sea!100] (10.631,1.5297) rectangle (10.7628,1.6615);
\fill[sea!100] (10.7697,1.5297) rectangle (10.9015,1.6615);
\fill[sea!100] (10.9085,1.5297) rectangle (11.0403,1.6615);
\fill[sea!100] (11.0472,1.5297) rectangle (11.179,1.6615);
\fill[sea!100] (11.186,1.5297) rectangle (11.3178,1.6615);
\fill[sea!100] (11.3247,1.5297) rectangle (11.4565,1.6615);
\fill[sea!100] (9.2435,1.391) rectangle (9.3753,1.5228);
\fill[sea!100] (9.3822,1.391) rectangle (9.514,1.5228);
\fill[sea!100] (9.521,1.391) rectangle (9.6528,1.5228);
\fill[sea!100] (9.6597,1.391) rectangle (9.7915,1.5228);
\fill[sea!100] (9.7985,1.391) rectangle (9.9303,1.5228);
\fill[black!5] (9.9372,1.391) rectangle (10.069,1.5228);
\fill[sea!100] (10.076,1.391) rectangle (10.2078,1.5228);
\fill[sea!100] (10.2147,1.391) rectangle (10.3465,1.5228);
\fill[sea!100] (10.3535,1.391) rectangle (10.4853,1.5228);
\fill[sea!100] (10.4922,1.391) rectangle (10.624,1.5228);
\fill[sea!100] (10.631,1.391) rectangle (10.7628,1.5228);
\fill[sea!100] (10.7697,1.391) rectangle (10.9015,1.5228);
\fill[sea!100] (10.9085,1.391) rectangle (11.0403,1.5228);
\fill[sea!100] (11.0472,1.391) rectangle (11.179,1.5228);
\fill[sea!100] (11.186,1.391) rectangle (11.3178,1.5228);
\fill[sea!100] (11.3247,1.391) rectangle (11.4565,1.5228);
\fill[sea!100] (9.2435,1.2522) rectangle (9.3753,1.384);
\fill[sea!100] (9.3822,1.2522) rectangle (9.514,1.384);
\fill[sea!100] (9.521,1.2522) rectangle (9.6528,1.384);
\fill[sea!100] (9.6597,1.2522) rectangle (9.7915,1.384);
\fill[sea!100] (9.7985,1.2522) rectangle (9.9303,1.384);
\fill[sea!100] (9.9372,1.2522) rectangle (10.069,1.384);
\fill[black!5] (10.076,1.2522) rectangle (10.2078,1.384);
\fill[sea!100] (10.2147,1.2522) rectangle (10.3465,1.384);
\fill[sea!100] (10.3535,1.2522) rectangle (10.4853,1.384);
\fill[sea!100] (10.4922,1.2522) rectangle (10.624,1.384);
\fill[sea!100] (10.631,1.2522) rectangle (10.7628,1.384);
\fill[sea!100] (10.7697,1.2522) rectangle (10.9015,1.384);
\fill[sea!100] (10.9085,1.2522) rectangle (11.0403,1.384);
\fill[sea!100] (11.0472,1.2522) rectangle (11.179,1.384);
\fill[sea!100] (11.186,1.2522) rectangle (11.3178,1.384);
\fill[sea!100] (11.3247,1.2522) rectangle (11.4565,1.384);
\fill[sea!100] (9.2435,1.1135) rectangle (9.3753,1.2453);
\fill[sea!100] (9.3822,1.1135) rectangle (9.514,1.2453);
\fill[sea!100] (9.521,1.1135) rectangle (9.6528,1.2453);
\fill[sea!100] (9.6597,1.1135) rectangle (9.7915,1.2453);
\fill[sea!100] (9.7985,1.1135) rectangle (9.9303,1.2453);
\fill[sea!100] (9.9372,1.1135) rectangle (10.069,1.2453);
\fill[sea!100] (10.076,1.1135) rectangle (10.2078,1.2453);
\fill[black!5] (10.2147,1.1135) rectangle (10.3465,1.2453);
\fill[sea!100] (10.3535,1.1135) rectangle (10.4853,1.2453);
\fill[sea!100] (10.4922,1.1135) rectangle (10.624,1.2453);
\fill[sea!100] (10.631,1.1135) rectangle (10.7628,1.2453);
\fill[sea!100] (10.7697,1.1135) rectangle (10.9015,1.2453);
\fill[sea!100] (10.9085,1.1135) rectangle (11.0403,1.2453);
\fill[sea!100] (11.0472,1.1135) rectangle (11.179,1.2453);
\fill[sea!100] (11.186,1.1135) rectangle (11.3178,1.2453);
\fill[sea!100] (11.3247,1.1135) rectangle (11.4565,1.2453);
\fill[sea!100] (9.2435,0.9747) rectangle (9.3753,1.1065);
\fill[sea!100] (9.3822,0.9747) rectangle (9.514,1.1065);
\fill[sea!100] (9.521,0.9747) rectangle (9.6528,1.1065);
\fill[sea!100] (9.6597,0.9747) rectangle (9.7915,1.1065);
\fill[sea!100] (9.7985,0.9747) rectangle (9.9303,1.1065);
\fill[sea!100] (9.9372,0.9747) rectangle (10.069,1.1065);
\fill[sea!100] (10.076,0.9747) rectangle (10.2078,1.1065);
\fill[sea!100] (10.2147,0.9747) rectangle (10.3465,1.1065);
\fill[black!5] (10.3535,0.9747) rectangle (10.4853,1.1065);
\fill[sea!100] (10.4922,0.9747) rectangle (10.624,1.1065);
\fill[sea!100] (10.631,0.9747) rectangle (10.7628,1.1065);
\fill[sea!100] (10.7697,0.9747) rectangle (10.9015,1.1065);
\fill[sea!100] (10.9085,0.9747) rectangle (11.0403,1.1065);
\fill[sea!100] (11.0472,0.9747) rectangle (11.179,1.1065);
\fill[sea!100] (11.186,0.9747) rectangle (11.3178,1.1065);
\fill[sea!100] (11.3247,0.9747) rectangle (11.4565,1.1065);
\fill[sea!100] (9.2435,0.836) rectangle (9.3753,0.9678);
\fill[sea!100] (9.3822,0.836) rectangle (9.514,0.9678);
\fill[sea!100] (9.521,0.836) rectangle (9.6528,0.9678);
\fill[sea!100] (9.6597,0.836) rectangle (9.7915,0.9678);
\fill[sea!100] (9.7985,0.836) rectangle (9.9303,0.9678);
\fill[sea!100] (9.9372,0.836) rectangle (10.069,0.9678);
\fill[sea!100] (10.076,0.836) rectangle (10.2078,0.9678);
\fill[sea!100] (10.2147,0.836) rectangle (10.3465,0.9678);
\fill[sea!100] (10.3535,0.836) rectangle (10.4853,0.9678);
\fill[black!5] (10.4922,0.836) rectangle (10.624,0.9678);
\fill[sea!100] (10.631,0.836) rectangle (10.7628,0.9678);
\fill[sea!100] (10.7697,0.836) rectangle (10.9015,0.9678);
\fill[sea!100] (10.9085,0.836) rectangle (11.0403,0.9678);
\fill[sea!100] (11.0472,0.836) rectangle (11.179,0.9678);
\fill[sea!100] (11.186,0.836) rectangle (11.3178,0.9678);
\fill[sea!100] (11.3247,0.836) rectangle (11.4565,0.9678);
\fill[sea!100] (9.2435,0.6972) rectangle (9.3753,0.829);
\fill[sea!100] (9.3822,0.6972) rectangle (9.514,0.829);
\fill[sea!100] (9.521,0.6972) rectangle (9.6528,0.829);
\fill[sea!100] (9.6597,0.6972) rectangle (9.7915,0.829);
\fill[sea!100] (9.7985,0.6972) rectangle (9.9303,0.829);
\fill[sea!100] (9.9372,0.6972) rectangle (10.069,0.829);
\fill[sea!100] (10.076,0.6972) rectangle (10.2078,0.829);
\fill[sea!100] (10.2147,0.6972) rectangle (10.3465,0.829);
\fill[sea!100] (10.3535,0.6972) rectangle (10.4853,0.829);
\fill[sea!100] (10.4922,0.6972) rectangle (10.624,0.829);
\fill[black!5] (10.631,0.6972) rectangle (10.7628,0.829);
\fill[sea!100] (10.7697,0.6972) rectangle (10.9015,0.829);
\fill[sea!100] (10.9085,0.6972) rectangle (11.0403,0.829);
\fill[sea!100] (11.0472,0.6972) rectangle (11.179,0.829);
\fill[sea!100] (11.186,0.6972) rectangle (11.3178,0.829);
\fill[sea!100] (11.3247,0.6972) rectangle (11.4565,0.829);
\fill[sea!100] (9.2435,0.5585) rectangle (9.3753,0.6903);
\fill[sea!100] (9.3822,0.5585) rectangle (9.514,0.6903);
\fill[sea!100] (9.521,0.5585) rectangle (9.6528,0.6903);
\fill[sea!100] (9.6597,0.5585) rectangle (9.7915,0.6903);
\fill[sea!100] (9.7985,0.5585) rectangle (9.9303,0.6903);
\fill[sea!100] (9.9372,0.5585) rectangle (10.069,0.6903);
\fill[sea!100] (10.076,0.5585) rectangle (10.2078,0.6903);
\fill[sea!100] (10.2147,0.5585) rectangle (10.3465,0.6903);
\fill[sea!100] (10.3535,0.5585) rectangle (10.4853,0.6903);
\fill[sea!100] (10.4922,0.5585) rectangle (10.624,0.6903);
\fill[sea!100] (10.631,0.5585) rectangle (10.7628,0.6903);
\fill[black!5] (10.7697,0.5585) rectangle (10.9015,0.6903);
\fill[sea!100] (10.9085,0.5585) rectangle (11.0403,0.6903);
\fill[sea!100] (11.0472,0.5585) rectangle (11.179,0.6903);
\fill[sea!100] (11.186,0.5585) rectangle (11.3178,0.6903);
\fill[sea!100] (11.3247,0.5585) rectangle (11.4565,0.6903);
\fill[sea!100] (9.2435,0.4197) rectangle (9.3753,0.5515);
\fill[sea!100] (9.3822,0.4197) rectangle (9.514,0.5515);
\fill[sea!100] (9.521,0.4197) rectangle (9.6528,0.5515);
\fill[sea!100] (9.6597,0.4197) rectangle (9.7915,0.5515);
\fill[sea!100] (9.7985,0.4197) rectangle (9.9303,0.5515);
\fill[sea!100] (9.9372,0.4197) rectangle (10.069,0.5515);
\fill[sea!100] (10.076,0.4197) rectangle (10.2078,0.5515);
\fill[sea!100] (10.2147,0.4197) rectangle (10.3465,0.5515);
\fill[sea!100] (10.3535,0.4197) rectangle (10.4853,0.5515);
\fill[sea!100] (10.4922,0.4197) rectangle (10.624,0.5515);
\fill[sea!100] (10.631,0.4197) rectangle (10.7628,0.5515);
\fill[sea!100] (10.7697,0.4197) rectangle (10.9015,0.5515);
\fill[black!5] (10.9085,0.4197) rectangle (11.0403,0.5515);
\fill[sea!100] (11.0472,0.4197) rectangle (11.179,0.5515);
\fill[sea!100] (11.186,0.4197) rectangle (11.3178,0.5515);
\fill[sea!100] (11.3247,0.4197) rectangle (11.4565,0.5515);
\fill[sea!100] (9.2435,0.281) rectangle (9.3753,0.4128);
\fill[sea!100] (9.3822,0.281) rectangle (9.514,0.4128);
\fill[sea!100] (9.521,0.281) rectangle (9.6528,0.4128);
\fill[sea!100] (9.6597,0.281) rectangle (9.7915,0.4128);
\fill[sea!100] (9.7985,0.281) rectangle (9.9303,0.4128);
\fill[sea!100] (9.9372,0.281) rectangle (10.069,0.4128);
\fill[sea!100] (10.076,0.281) rectangle (10.2078,0.4128);
\fill[sea!100] (10.2147,0.281) rectangle (10.3465,0.4128);
\fill[sea!100] (10.3535,0.281) rectangle (10.4853,0.4128);
\fill[sea!100] (10.4922,0.281) rectangle (10.624,0.4128);
\fill[sea!100] (10.631,0.281) rectangle (10.7628,0.4128);
\fill[sea!100] (10.7697,0.281) rectangle (10.9015,0.4128);
\fill[sea!100] (10.9085,0.281) rectangle (11.0403,0.4128);
\fill[black!5] (11.0472,0.281) rectangle (11.179,0.4128);
\fill[sea!100] (11.186,0.281) rectangle (11.3178,0.4128);
\fill[sea!100] (11.3247,0.281) rectangle (11.4565,0.4128);
\fill[sea!100] (9.2435,0.1422) rectangle (9.3753,0.274);
\fill[sea!100] (9.3822,0.1422) rectangle (9.514,0.274);
\fill[sea!100] (9.521,0.1422) rectangle (9.6528,0.274);
\fill[sea!100] (9.6597,0.1422) rectangle (9.7915,0.274);
\fill[sea!100] (9.7985,0.1422) rectangle (9.9303,0.274);
\fill[sea!100] (9.9372,0.1422) rectangle (10.069,0.274);
\fill[sea!100] (10.076,0.1422) rectangle (10.2078,0.274);
\fill[sea!100] (10.2147,0.1422) rectangle (10.3465,0.274);
\fill[sea!100] (10.3535,0.1422) rectangle (10.4853,0.274);
\fill[sea!100] (10.4922,0.1422) rectangle (10.624,0.274);
\fill[sea!100] (10.631,0.1422) rectangle (10.7628,0.274);
\fill[sea!100] (10.7697,0.1422) rectangle (10.9015,0.274);
\fill[sea!100] (10.9085,0.1422) rectangle (11.0403,0.274);
\fill[sea!100] (11.0472,0.1422) rectangle (11.179,0.274);
\fill[black!5] (11.186,0.1422) rectangle (11.3178,0.274);
\fill[sea!100] (11.3247,0.1422) rectangle (11.4565,0.274);
\fill[sea!100] (9.2435,0.0035) rectangle (9.3753,0.1353);
\fill[sea!100] (9.3822,0.0035) rectangle (9.514,0.1353);
\fill[sea!100] (9.521,0.0035) rectangle (9.6528,0.1353);
\fill[sea!100] (9.6597,0.0035) rectangle (9.7915,0.1353);
\fill[sea!100] (9.7985,0.0035) rectangle (9.9303,0.1353);
\fill[sea!100] (9.9372,0.0035) rectangle (10.069,0.1353);
\fill[sea!100] (10.076,0.0035) rectangle (10.2078,0.1353);
\fill[sea!100] (10.2147,0.0035) rectangle (10.3465,0.1353);
\fill[sea!100] (10.3535,0.0035) rectangle (10.4853,0.1353);
\fill[sea!100] (10.4922,0.0035) rectangle (10.624,0.1353);
\fill[sea!100] (10.631,0.0035) rectangle (10.7628,0.1353);
\fill[sea!100] (10.7697,0.0035) rectangle (10.9015,0.1353);
\fill[sea!100] (10.9085,0.0035) rectangle (11.0403,0.1353);
\fill[sea!100] (11.0472,0.0035) rectangle (11.179,0.1353);
\fill[sea!100] (11.186,0.0035) rectangle (11.3178,0.1353);
\fill[black!5] (11.3247,0.0035) rectangle (11.4565,0.1353);
\node[] at (10.35,-0.34) {$N=256$};
\node[] at (10.35,2.59) {$n/N=1/16$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 12.}} Only the active square of each coupling table is shown. Outside it the sites are isolated. The active fraction falls even though the top eigenvalue stays equal to $l$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\section{Pressure with a one-sided cutoff}

The signed truncation in Proposition~\ref{prod} loses control when the negative spectrum grows. A direct measurement of the state can damage precisely the degrees of freedom carrying large negative eigenvalues. We construct a decomposition of the Gibbs state with an exact barycenter. Only the positive modes need small average conditional variances. Throughout this section the on-site blocks of $J$ vanish, $\lambda_{\max}(J)\le l$ with $l\ge0$ bounded, and $d$ counts eigenvalues of $J$ above $\eta\ge0$.

A useful test case is a complete antiferromagnet with one scalar spin per site. The matrix $J=\gamma(I-\mathbf1\mathbf1^t)$ has a uniform mode with eigenvalue $-(N-1)\gamma$. For fixed $\gamma>0$ the remaining $N-1$ eigenvalues are only $\gamma$. A small amount of extra variance in the uniform mode can carry a large energy cost. We must therefore keep track of the state averaged over the measurement outcomes.

\smallskip
\noindent\textit{Adaptive local compression.} Write $J=J_+-J_-$ with $J_\pm\ge0$. Since all site blocks vanish,
$$Tr\, J_-=Tr\, J_+\le ld+Nq\eta$$
Under the bounded upper edge assumption and at fixed $q$, the existence of cutoffs $\eta=o(1)$ with $d=o(N)$ is therefore equivalent to $\|J\|_1=o(N)$, with $\|\cdot\|_1$ denoting trace norm. Indeed $\|J\|_1=2Tr\, J_+$ and $\eta d\le Tr\, J_+$. To go from the trace norm to a cutoff take $\eta=\sqrt{Tr\, J_+/N}$, using zero if $J_+=0$.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.1072,1.25) rectangle (0.8678,1.6667);
\fill[glowblue] (1.0822,1.25) rectangle (1.8428,1.6667);
\fill[glowblue] (2.0572,1.25) rectangle (2.8178,1.6667);
\fill[glowgold] (3.0322,1.25) rectangle (3.7927,0);
\draw[black!53] (0,1.25) to (3.9,1.25);
\node[] at (1.95,2.82) {$N=4$};
\fill[glowblue] (4.7536,1.25) rectangle (5.1339,1.4286);
\fill[glowblue] (5.2411,1.25) rectangle (5.6214,1.4286);
\fill[glowblue] (5.7286,1.25) rectangle (6.1089,1.4286);
\fill[glowblue] (6.2161,1.25) rectangle (6.5964,1.4286);
\fill[glowblue] (6.7036,1.25) rectangle (7.0839,1.4286);
\fill[glowblue] (7.1911,1.25) rectangle (7.5714,1.4286);
\fill[glowblue] (7.6786,1.25) rectangle (8.0589,1.4286);
\fill[glowgold] (8.1661,1.25) rectangle (8.5464,0);
\draw[black!53] (4.7,1.25) to (8.6,1.25);
\node[] at (6.65,2.82) {$N=8$};
\fill[glowblue] (9.4358,1.25) rectangle (9.6893,1.3636);
\fill[glowblue] (9.7607,1.25) rectangle (10.0143,1.3636);
\fill[glowblue] (10.0858,1.25) rectangle (10.3392,1.3636);
\fill[glowblue] (10.4108,1.25) rectangle (10.6642,1.3636);
\fill[glowblue] (10.7358,1.25) rectangle (10.9893,1.3636);
\fill[glowblue] (11.0608,1.25) rectangle (11.3143,1.3636);
\fill[glowblue] (11.3858,1.25) rectangle (11.6393,1.3636);
\fill[glowblue] (11.7108,1.25) rectangle (11.9642,1.3636);
\fill[glowblue] (12.0358,1.25) rectangle (12.2892,1.3636);
\fill[glowblue] (12.3608,1.25) rectangle (12.6143,1.3636);
\fill[glowblue] (12.6858,1.25) rectangle (12.9393,1.3636);
\fill[glowgold] (13.0108,1.25) rectangle (13.2643,0);
\draw[black!53] (9.4,1.25) to (13.3,1.25);
\node[] at (11.35,2.82) {$N=12$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 13.}} Spectrum of the complete antiferromagnet, normalized by $(N-1)\gamma$. The larger the sample, the smaller the weight of each positive eigenvalue needed to balance the negative one.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

Let $\rho$ be the Gibbs state, $\rho_x$ its one-site marginal and $m$ its vector of means. Define the cost of resetting site $x$ to its own marginal by
$$e_x=Tr\big((\rho_x\otimes\rho_{x^c}-\rho)H_J\big)$$
Tensor factors are reordered in site order. The reset increases entropy by subadditivity, hence $e_x\ge0$ by Gibbs optimality. Every interaction with distinct sites is counted twice in the sum over the replaced sites. With $\Gamma$ the symmetrized Gibbs covariance,
$$\sum_x e_x=\langle\mathbf{S}^t J\mathbf{S}\rangle_J-m^tJm =Tr\, J\Gamma\le lNs^2$$
Indeed $\Gamma\ge0$ and $Tr\,\Gamma\le Ns^2$.

For a pair of Ising signs with energy $-J S_1S_2$ in zero field, resetting one site leaves both signs uniform. It takes their correlation from $\tanh(J/T)$ to zero. Thus the cost of the reset is $J\tanh(J/T)$, positive for both signs of the coupling whenever $J\ne0$.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.05,0);
\node[anchor=east] at (-0.025,0) {$-1$};
\draw[black!17] (0,0.7933) to (8.05,0.7933);
\node[anchor=east] at (-0.025,0.7933) {$0$};
\draw[black!17] (0,1.5867) to (8.05,1.5867);
\node[anchor=east] at (-0.025,1.5867) {$1$};
\draw[black!17] (0,2.38) to (8.05,2.38);
\node[anchor=east] at (-0.025,2.38) {$2$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-2$};
\draw[black!55] (2.0125,0) to (2.0125,-0.065);
\node[anchor=north] at (2.0125,-0.07) {$-1$};
\draw[black!55] (4.025,0) to (4.025,-0.065);
\node[anchor=north] at (4.025,-0.07) {$0$};
\draw[black!55] (6.0375,0) to (6.0375,-0.065);
\node[anchor=north] at (6.0375,-0.07) {$1$};
\draw[black!55] (8.05,0) to (8.05,-0.065);
\node[anchor=north] at (8.05,-0.07) {$2$};
\draw[black!55] (0,0) to (8.05,0);
\draw[black!55] (0,0) to (0,2.38);
\node[anchor=west] at (8.07,0) {$J/T$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0.0285) (0.0619,0.0303) (0.1238,0.0322) (0.1858,0.0342) (0.2477,0.0363) (0.3096,0.0386) (0.3715,0.041) (0.4335,0.0435) (0.4954,0.0462) (0.5573,0.049) (0.6192,0.052) (0.6812,0.0552) (0.7431,0.0586) (0.805,0.0621) (0.8669,0.0659) (0.9288,0.0699) (0.9908,0.0742) (1.0527,0.0786) (1.1146,0.0834) (1.1765,0.0884) (1.2385,0.0936) (1.3004,0.0992) (1.3623,0.1051) (1.4242,0.1113) (1.4862,0.1178) (1.5481,0.1247) (1.61,0.132) (1.6719,0.1396) (1.7338,0.1476) (1.7958,0.1561) (1.8577,0.165) (1.9196,0.1743) (1.9815,0.1841) (2.0435,0.1943) (2.1054,0.2051) (2.1673,0.2163) (2.2292,0.2281) (2.2912,0.2403) (2.3531,0.2532) (2.415,0.2665) (2.4769,0.2805) (2.5388,0.2949) (2.6008,0.31) (2.6627,0.3257) (2.7246,0.3419) (2.7865,0.3587) (2.8485,0.376) (2.9104,0.394) (2.9723,0.4125) (3.0342,0.4315) (3.0962,0.4511) (3.1581,0.4713) (3.22,0.4919) (3.2819,0.513) (3.3438,0.5346) (3.4058,0.5567) (3.4677,0.5791) (3.5296,0.6019) (3.5915,0.6251) (3.6535,0.6485) (3.7154,0.6722) (3.7773,0.6962) (3.8392,0.7203) (3.9012,0.7446) (3.9631,0.7689) (4.025,0.7933) (4.0869,0.8177) (4.1488,0.8421) (4.2108,0.8664) (4.2727,0.8905) (4.3346,0.9144) (4.3965,0.9382) (4.4585,0.9616) (4.5204,0.9848) (4.5823,1.0076) (4.6442,1.03) (4.7062,1.052) (4.7681,1.0736) (4.83,1.0948) (4.8919,1.1154) (4.9538,1.1355) (5.0158,1.1551) (5.0777,1.1742) (5.1396,1.1927) (5.2015,1.2106) (5.2635,1.228) (5.3254,1.2448) (5.3873,1.261) (5.4492,1.2767) (5.5112,1.2917) (5.5731,1.3062) (5.635,1.3201) (5.6969,1.3335) (5.7588,1.3463) (5.8208,1.3586) (5.8827,1.3704) (5.9446,1.3816) (6.0065,1.3923) (6.0685,1.4026) (6.1304,1.4124) (6.1923,1.4217) (6.2542,1.4306) (6.3162,1.439) (6.3781,1.4471) (6.44,1.4547) (6.5019,1.462) (6.5638,1.4688) (6.6258,1.4754) (6.6877,1.4816) (6.7496,1.4875) (6.8115,1.493) (6.8735,1.4983) (6.9354,1.5033) (6.9973,1.508) (7.0592,1.5125) (7.1212,1.5167) (7.1831,1.5207) (7.245,1.5245) (7.3069,1.5281) (7.3688,1.5315) (7.4308,1.5347) (7.4927,1.5377) (7.5546,1.5405) (7.6165,1.5432) (7.6785,1.5457) (7.7404,1.5481) (7.8023,1.5503) (7.8642,1.5525) (7.9262,1.5545) (7.9881,1.5564) (8.05,1.5581)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.3229) (0.0619,2.2959) (0.1238,2.2688) (0.1858,2.2415) (0.2477,2.2142) (0.3096,2.1867) (0.3715,2.1592) (0.4335,2.1315) (0.4954,2.1038) (0.5573,2.0759) (0.6192,2.0479) (0.6812,2.0198) (0.7431,1.9916) (0.805,1.9632) (0.8669,1.9348) (0.9288,1.9063) (0.9908,1.8776) (1.0527,1.8489) (1.1146,1.8201) (1.1765,1.7912) (1.2385,1.7622) (1.3004,1.7331) (1.3623,1.7039) (1.4242,1.6748) (1.4862,1.6455) (1.5481,1.6163) (1.61,1.587) (1.6719,1.5577) (1.7338,1.5284) (1.7958,1.4992) (1.8577,1.47) (1.9196,1.4409) (1.9815,1.412) (2.0435,1.3831) (2.1054,1.3545) (2.1673,1.326) (2.2292,1.2977) (2.2912,1.2698) (2.3531,1.2421) (2.415,1.2148) (2.4769,1.1879) (2.5388,1.1614) (2.6008,1.1354) (2.6627,1.1099) (2.7246,1.085) (2.7865,1.0608) (2.8485,1.0373) (2.9104,1.0145) (2.9723,0.9926) (3.0342,0.9714) (3.0962,0.9513) (3.1581,0.9321) (3.22,0.9139) (3.2819,0.8968) (3.3438,0.8809) (3.4058,0.8662) (3.4677,0.8527) (3.5296,0.8405) (3.5915,0.8296) (3.6535,0.8201) (3.7154,0.812) (3.7773,0.8053) (3.8392,0.8001) (3.9012,0.7963) (3.9631,0.7941) (4.025,0.7933) (4.0869,0.7941) (4.1488,0.7963) (4.2108,0.8001) (4.2727,0.8053) (4.3346,0.812) (4.3965,0.8201) (4.4585,0.8296) (4.5204,0.8405) (4.5823,0.8527) (4.6442,0.8662) (4.7062,0.8809) (4.7681,0.8968) (4.83,0.9139) (4.8919,0.9321) (4.9538,0.9513) (5.0158,0.9714) (5.0777,0.9926) (5.1396,1.0145) (5.2015,1.0373) (5.2635,1.0608) (5.3254,1.085) (5.3873,1.1099) (5.4492,1.1354) (5.5112,1.1614) (5.5731,1.1879) (5.635,1.2148) (5.6969,1.2421) (5.7588,1.2698) (5.8208,1.2977) (5.8827,1.326) (5.9446,1.3545) (6.0065,1.3831) (6.0685,1.412) (6.1304,1.4409) (6.1923,1.47) (6.2542,1.4992) (6.3162,1.5284) (6.3781,1.5577) (6.44,1.587) (6.5019,1.6163) (6.5638,1.6455) (6.6258,1.6748) (6.6877,1.7039) (6.7496,1.7331) (6.8115,1.7622) (6.8735,1.7912) (6.9354,1.8201) (6.9973,1.8489) (7.0592,1.8776) (7.1212,1.9063) (7.1831,1.9348) (7.245,1.9632) (7.3069,1.9916) (7.3688,2.0198) (7.4308,2.0479) (7.4927,2.0759) (7.5546,2.1038) (7.6165,2.1315) (7.6785,2.1592) (7.7404,2.1867) (7.8023,2.2142) (7.8642,2.2415) (7.9262,2.2688) (7.9881,2.2959) (8.05,2.3229)};
\draw[glowblue,line width=1.1pt] (9.54,1.56) to (10.1,1.56);
\node[anchor=west] at (10.18,1.56) {Correlation};
\draw[glowgold,line width=1.1pt] (9.54,1.02) to (10.1,1.02);
\node[anchor=west] at (10.18,1.02) {Reset cost in $T$ units};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 14.}} Resetting a spin on an isolated Ising bond. The correlation changes sign with the coupling while the cost divided by temperature is even.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

Take $v_j$ to be the retained positive eigenvectors. Set
$$\delta_x=\sqrt{r_x(1+e_x)},\qquad P_x=\mathbf1_{[\delta_x,\infty)}(\rho_x),\qquad \sum_x\delta_x\le\sqrt{dN(1+ls^2)}$$
by Cauchy-Schwarz. In this section the projections act on single-site Hilbert spaces. A projection may be zero. Put $\widehat S_x^i=P_x S_x^i P_x$ and $Y_j=v_j^t\widehat{\mathbf{S}}$. Section~\ref{point} applies to these site-dependent operators because the bounds on each component are unchanged and the eigenvectors are orthonormal. In particular the prefix bound with constant $A$, the moment bound $M$ and the entropy bound $H_d$ remain true. The case $d=0$ uses the unchanged state and empty sums.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0701,0) rectangle (0.5674,1.7455);
\fill[glowblue] (0.7076,0) rectangle (1.2049,1.0545);
\fill[glowblue] (1.3451,0) rectangle (1.8424,0.5455);
\fill[glowblue] (1.9826,0) rectangle (2.4799,0.2909);
\draw[black!53] (0,0) to (2.55,0);
\draw[glowgold,thick] (0,0.2182) to (2.55,0.2182);
\node[] at (1.27,-0.32) {$\delta_x=0.06$};
\fill[glowblue] (3.5501,0) rectangle (4.0474,1.7455);
\fill[glowblue] (4.1876,0) rectangle (4.6849,1.0545);
\fill[glowblue] (4.8251,0) rectangle (5.3224,0.5455);
\fill[glowblue] (5.4626,0) rectangle (5.9599,0.2909);
\draw[black!53] (3.48,0) to (6.03,0);
\fill[black!16] (4.8251,0) rectangle (5.3224,0.5455);
\fill[black!16] (5.4626,0) rectangle (5.9599,0.2909);
\draw[glowgold,thick] (3.48,0.5818) to (6.03,0.5818);
\node[] at (4.75,-0.32) {$\delta_x=0.16$};
\fill[glowblue] (7.0301,0) rectangle (7.5274,1.7455);
\fill[glowblue] (7.6676,0) rectangle (8.1649,1.0545);
\fill[glowblue] (8.3051,0) rectangle (8.8024,0.5455);
\fill[glowblue] (8.9426,0) rectangle (9.4399,0.2909);
\draw[black!53] (6.96,0) to (9.51,0);
\fill[black!16] (8.3051,0) rectangle (8.8024,0.5455);
\fill[black!16] (8.9426,0) rectangle (9.4399,0.2909);
\draw[glowgold,thick] (6.96,1.0182) to (9.51,1.0182);
\node[] at (8.23,-0.32) {$\delta_x=0.28$};
\fill[glowblue] (10.5101,0) rectangle (11.0074,1.7455);
\fill[glowblue] (11.1476,0) rectangle (11.6449,1.0545);
\fill[glowblue] (11.7851,0) rectangle (12.2824,0.5455);
\fill[glowblue] (12.4226,0) rectangle (12.9199,0.2909);
\draw[black!53] (10.44,0) to (12.99,0);
\fill[black!16] (10.5101,0) rectangle (11.0074,1.7455);
\fill[black!16] (11.1476,0) rectangle (11.6449,1.0545);
\fill[black!16] (11.7851,0) rectangle (12.2824,0.5455);
\fill[black!16] (12.4226,0) rectangle (12.9199,0.2909);
\draw[glowgold,thick] (10.44,1.8545) to (12.99,1.8545);
\node[] at (11.71,-0.32) {$\delta_x=0.51$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 15.}} Compression of a single-site state with eigenvalues $0.48,0.29,0.15,0.08$. The spectral projection retains precisely the blue levels at or above the gold threshold.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{An ensemble with the exact Gibbs average.} Let $K_z$ be the matrix obtained by projecting the rotated initial pointer wavefunction onto outcome $z$ at a fixed order. Thus $\sum_z K_z^* K_z=I$. Write $\|\cdot\|_2$ for Hilbert-Schmidt norm. Use the ensemble
$$q_z\widetilde\rho_z=\sqrt\rho\,K_z^*K_z\sqrt\rho , \qquad q_z=\|K_z\sqrt\rho\|_2^2$$
In the ensemble construction of Hughston, Jozsa and Wootters \cite{HJW}, a measurement on a purifying system selects a decomposition of the original state. Here the factor $\sqrt\rho$ on each side of the measurement effect ensures that summing over the outcomes returns $\rho$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{ensemble}
The ensemble has average $\rho$ and satisfies the pointer entropy bound. The conditional variances obey
$$E_\pi\left(\sum_z q_z\sum_j\operatorname{Var}_{\widetilde\rho_z}(Y_j)\right) \le 2\sum_j\|[Y_j,\sqrt\rho]\|_2^2+(4A+1)d$$
The average on the left is over the pointer order.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The average is $\rho$ by completeness. The nonzero eigenvalues of each weighted state equal those of $K_z\rho K_z^*$, since these matrices have the forms $B^*B$ and $BB^*$. The entropy inequality of Section~\ref{point} therefore holds with $\widetilde\rho_z$.

For each target the weighted mean square about $z_j$ is $\|K_z\sqrt\rho(Y_j-z_j)\|_2^2$. Commute $\sqrt\rho$ past $Y_j$ and use the squared triangle inequality. Completeness of the $K_z$ gives the commutator term. Before the factor $2$, the other term is
$$\sum_z\|(K_z Y_j-z_jK_z)\sqrt\rho\|_2^2$$
By Parseval and the pulled-back pointer identity this is the squared norm of $Y_j-U_{<j}^*Y_jU_{<j}-X_j$ on the initial purified vector. After summing over $j$ and averaging the order it is bounded by $2Ad+d/2$. There is no disturbance term involving $J_-$.
\end{proof}

For a qubit this distinction can be seen with an ordinary projective measurement. Let $\rho=\operatorname{diag}(3/4,1/4)$ and measure along the $X$ axis. The direct measurement with the result ignored gives $I/2$. On a purification, the same real projections on the auxiliary spin instead give the pure states with vectors $(\sqrt3,\pm1)^t/2$, each with probability $1/2$. Their average density matrix is $\rho$.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!97] (0.023,0.943) rectangle (0.897,1.817);
\node[white] at (0.46,1.38) {$1/2$};
\fill[black!5] (0.943,0.943) rectangle (1.817,1.817);
\fill[black!5] (0.023,0.023) rectangle (0.897,0.897);
\fill[glowblue!97] (0.943,0.023) rectangle (1.817,0.897);
\node[white] at (1.38,0.46) {$1/2$};
\node[] at (0.92,-0.34) {Direct average};
\fill[glowblue!97] (3.453,0.943) rectangle (4.327,1.817);
\node[white] at (3.89,1.38) {$3/4$};
\fill[glowblue!56] (4.373,0.943) rectangle (5.247,1.817);
\node[black] at (4.81,1.38) {$\frac{\sqrt3}4$};
\fill[glowblue!56] (3.453,0.023) rectangle (4.327,0.897);
\node[black] at (3.89,0.46) {$\frac{\sqrt3}4$};
\fill[glowblue!32] (4.373,0.023) rectangle (5.247,0.897);
\node[black] at (4.81,0.46) {$1/4$};
\node[] at (4.35,-0.34) {First outcome};
\fill[glowblue!97] (6.883,0.943) rectangle (7.757,1.817);
\node[white] at (7.32,1.38) {$3/4$};
\fill[glowgold!56] (7.803,0.943) rectangle (8.677,1.817);
\node[black] at (8.24,1.38) {$-\frac{\sqrt3}4$};
\fill[glowgold!56] (6.883,0.023) rectangle (7.757,0.897);
\node[black] at (7.32,0.46) {$-\frac{\sqrt3}4$};
\fill[glowblue!32] (7.803,0.023) rectangle (8.677,0.897);
\node[black] at (8.24,0.46) {$1/4$};
\node[] at (7.78,-0.34) {Second outcome};
\fill[glowblue!97] (10.313,0.943) rectangle (11.187,1.817);
\node[white] at (10.75,1.38) {$3/4$};
\fill[black!5] (11.233,0.943) rectangle (12.107,1.817);
\fill[black!5] (10.313,0.023) rectangle (11.187,0.897);
\fill[glowblue!32] (11.233,0.023) rectangle (12.107,0.897);
\node[black] at (11.67,0.46) {$1/4$};
\node[] at (11.21,-0.34) {Auxiliary average};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 16.}} The sign of the coherence changes between the two conditional states. The coherences cancel in the average, while the initial populations are preserved.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Bounding the total Gibbs skew information.} The Wigner-Yanase skew information \cite{WY} of $Y$ in the state $\rho$ is $\|[Y,\sqrt\rho]\|_2^2/2$. Thus the commutator sum in the conditional variance bound is twice the sum of these quantities. For any self-adjoint $Y$,
$$4T\|[Y,\sqrt\rho]\|_2^2\le \langle [Y,[H_J,Y]]\rangle_J=:\mathcal D(Y)$$
Indeed in an energy eigenbasis with Gibbs probabilities $p_i$ the coefficient of $|Y_{ij}|^2$ on the right after symmetrizing the ordered sum is $T(p_i-p_j)\log(p_i/p_j)$. This dominates $4T(\sqrt{p_i}-\sqrt{p_j})^2$ because $\log t\ge 2(t-1)/(t+1)$ for $t\ge1$, applied to the larger square root ratio. In particular adding self-adjoint generators cannot decrease the sum of $\mathcal D$.

Let $a$ be the one-site dimension and at each site take a self-adjoint basis $F_{x\mu}$ of $P_x M_a(\mathbb{C})P_x$ orthonormal for the unnormalized trace inner product. Put $c=a s^2$, $\beta_x=cr_x$. The coefficients $u_{j,x\mu}$ of $Y_j$ in these local bases have a Gram matrix
$$U=\sum_j u_j u_j^t\le c I,\qquad U_{xx}\le\beta_x I$$
Indeed the linear map given by $F_x(b)=\sum_i b_i \widehat S_x^i$ has squared Hilbert-Schmidt operator bound $a s^2$, and the local coefficient input Gram has trace $r_x$. Add generators supported on single sites whose coefficient Gram matrices at $x$ sum to $\beta_x I-U_{xx}$. Their existence follows by spectral decomposition. Index all generators, old and new, by $\nu$ and call them $G_\nu=\sum_xG_{\nu,x}$ with $G_{\nu,x}$ its local part. Their combined coefficient Gram is bounded by $c(1+q) I$ and each diagonal block is exactly $\beta_x I$.

Let $\partial_\nu O=i[G_\nu,O]$, so that $\partial_\nu^2 H_J=[G_\nu,[H_J,G_\nu]]$. In addition, for any real vector $z$ on the component space,
$$\sum_\nu\|\partial_\nu(z^t\mathbf{S})\|_\rho^2 \le C_0 |z|^2,\qquad C_0=4a^2 s^2 c(1+q)$$
Apply the combined Gram bound to the vectors obtained by acting with $i[F_{x\mu},z_x\cdot S_x]$ on a purification. Each squared norm is at most $4s^2|z_x|^2$ since $\|F_{x\mu}\|_{\mathrm{op}}\le1$, and there are at most $a^2$ local basis elements.

For any operator $V$ write $\mathcal L_V(O)=V^*OV-\{V^*V,O\}/2$, where braces denote the anticommutator. For self-adjoint $G$, $2\mathcal L_G(O)=[G,[O,G]]$. By the product rule, the mixed derivatives at distinct sites come only from differentiating opposite factors of a pair. As the site blocks vanish,
$$\begin{aligned}
\sum_j\mathcal D(Y_j)&\le\sum_\nu\mathcal D(G_\nu)\\
&=2\sum_{\nu,x}\langle\mathcal L_{G_{\nu,x}}(H_J)\rangle_J
-\sum_\nu\langle(\partial_\nu\mathbf{S})^t J(\partial_\nu\mathbf{S})\rangle_J
\end{aligned}$$
Dropping $J_+$ and expanding in eigenvectors of $J_-$ bounds the last term from above by $C_0Tr\, J_-$.

For arbitrary $V$, in the energy basis,
$$\langle\mathcal L_V(H_J)\rangle_J =T\sum_{ij}p_i\log(p_i/p_j)|V_{ji}|^2 \ge T\sum_{ij}(p_i-p_j)|V_{ji}|^2\ge-T\|V\|_{\mathrm{op}}^2$$
Use $\log t\ge1-1/t$ and bound the negative sum $-Tr(\rho VV^*)$. Write $\rho_x=\sum_b\lambda_b|b\rangle\langle b|$ and $E_{bi}=|b\rangle\langle i|$ in this basis. Then
$$\sum_{b,i}\lambda_b\langle\mathcal L_{E_{bi}}(H_J)\rangle_J=e_x$$
Indeed the completely positive part replaces a local observable by its $\rho_x$ mean times the identity, and $\sum_{b,i}\lambda_b E_{bi}^*E_{bi}=I$. If $r_x>0$, subtract weight $\delta_x$ on pairs $b,i$ in the retained space. Each remaining weight is $\ge0$ and their sum is at most $a$. Hence
$$\delta_x\sum_{b,i\ {\rm retained}}\langle\mathcal L_{E_{bi}}(H_J)\rangle_J \le e_x+Ta$$
The sum over the retained matrix units equals the sum over the self-adjoint basis because a unitary change of coefficients preserves the sum of the quadratic expressions $\mathcal L$.

The diagonal coefficient Gram matrix therefore gives
$$\sum_\nu\langle\mathcal L_{G_{\nu,x}}(H_J)\rangle_J \le \frac{c r_x(e_x+Ta)}{\delta_x} \le c\max(1,Ta)\delta_x$$
When $r_x=0$ all generators vanish at that site. By the summed double commutator identity and the trace bound,
$$\sum_j\|[Y_j,\sqrt\rho]\|_2^2 \le (4T)^{-1}\big(2c\max(1,Ta)\sum_x\delta_x+C_0(ld+Nq\eta)\big)$$
Thus the skew information is controlled by the local compression thresholds and the positive spectral mass. The program \texttt{check\_IX.py} tests the skew and local generator estimates in finite examples.

\smallskip
\noindent\textit{The cost of omitted local transitions.} Set $Q_x=I-P_x$ and write $S_x^i-\widehat S_x^i=R_x^i+(R_x^i)^*+D_x^i$ with $R_x^i=P_x S_x^i Q_x$ and $D_x^i=Q_x S_x^i Q_x$. The discarded mass $Tr(\rho_x Q_x)$ is at most $a\delta_x$. For collective operators $R_j=v_j^t\mathbf R$ and $D_j=v_j^t\mathbf D$, contraction of the frame gives
$$\sum_j\big(\|R_j\|_\rho^2+\|D_j\|_\rho^2\big) \le\sum_{x,i}Tr(\rho_x Q_x (S_x^i)^2 Q_x) \le as^2\sum_x\delta_x$$
Since different sites commute, $[R_j,R_j^*]$ is a sum of local commutators with total norm at most $2s^2\sum_x|v_{j,x}|^2=2s^2$. Thus $\|R_j^*\|_\rho^2\le\|R_j\|_\rho^2+2s^2$. It follows that
$$\sum_j\|v_j^t\mathbf{S}-Y_j\|_\rho^2\le 6s^2(a\sum_x\delta_x+d)=:D_{\rm miss}$$
This holds after averaging squared norms in the conditional states because their barycenter is exactly $\rho$.

The program \texttt{section\_seven.py} checks the reset identity and the estimates for the compressed spins, the skew information and the omitted transitions by diagonalizing small Gibbs systems.

\smallskip
We can now return to the full exchange, including the negative modes.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[A product formula with unbounded negative spectrum]\label{stiff}
Suppose the on-site blocks of $J$ vanish and $\lambda_{\max}(J)\le l$ with $l$ bounded. With only the positive spectral cutoff, the pressure satisfies
$$0\le f_N(J)-\big(\Phi(l)-\delta_N(J,l)\big) \le C\left(\eta+\sqrt{\frac dN}+\frac dN\log\frac{eqN}{d}\right)$$
The expression in parentheses on the left is exactly the optimal product pressure. The constant depends only on the fixed local data and a bound on $l$. When $d=0$ the difference is at most $\eta s^2/2$. If $\eta=o(1)$ and $d=o(N)$, then
$$f_N(J)-\Phi(l)\to0 \quad\Longleftrightarrow\quad \delta_N(J,l)\to0$$
Thus the $2$ losses characterize saturation in this regime.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For a conditional state $\widetilde\rho_z$ the difference between its exchange quadratic expectation and the corresponding quadratic of the means is $Tr(J\Gamma_z)$ for its symmetrized covariance $\Gamma_z\ge0$, with $Tr\,\Gamma_z\le Ns^2$. Consequently
$$Tr(J\Gamma_z)\le\eta Ns^2+ l\sum_j\operatorname{Var}_{\widetilde\rho_z}(v_j^t\mathbf{S}) \le\eta Ns^2+2l\sum_j\operatorname{Var}_{\widetilde\rho_z}(Y_j) +2l D_{{\rm miss},z}$$
For the last step use the squared triangle inequality on centered operators. Here the error
$$D_{{\rm miss},z}=\sum_j\|v_j^t\mathbf{S}-Y_j\|_{\widetilde\rho_z}^2$$
has average at most $D_{\rm miss}$.

The ensemble average preserves the original energy exactly. Apply the entropy bound and conditional subadditivity and then insert this covariance estimate. The pressure is bounded by the best product functional plus
$$\frac{TH_d}{N}+\frac{\eta s^2}{2} +\frac lN\left(2\sum_j\|[Y_j,\sqrt\rho]\|_2^2 +(4A+1)d+D_{\rm miss}\right)$$
The skew and omission bounds give the stated rate. At $d=0$ we can use the Gibbs state itself, since $Tr(J\Gamma)\le\eta Ns^2$. Entropy subadditivity then leaves just the cost $\eta s^2/2$ per site. The lower bound follows by restricting to product states. Their functional is $\sum_x g(\omega_x)/N+m^tJm/(2N)$ because the site blocks vanish. Subtracting it from $\Phi(l)$ gives the variational loss formula. The equivalence follows by sending the error to zero.
\end{proof}

Optimizing the cutoff in Theorem~\ref{stiff} using $d\eta\le Tr\,J_+$ gives an error of order $(\|J\|_1/N)^{1/3}$. To recover the square root rate of Eldan \cite{Eld} under our upper spectral bound, we weight the variances by the retained eigenvalues and change the resolution of the pointers.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Trace cost per site} & \textcolor{glowblue}{Cutoff scale} & \textcolor{glowblue}{$d/N$ at most} & \textcolor{glowblue}{Root rank term}\\
\hline
$10^{-3}$ & $10^{-1}$ & $10^{-2}$ & $10^{-1}$\\
\hline
$10^{-6}$ & $10^{-2}$ & $10^{-4}$ & $10^{-2}$\\
\hline
$10^{-9}$ & $10^{-3}$ & $10^{-6}$ & $10^{-3}$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 8.}} Setting $\eta=(Tr\,J_+/N)^{1/3}$ balances the cutoff against the estimate $\sqrt{d/N}\le\sqrt{Tr\,J_+/(N\eta)}$. The first column uses the positive trace only.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Trace norm bound for the product pressure]\label{weighted}
Under the hypotheses of Theorem~\ref{stiff} we have
$$0\le f_N(J)-f_N^{\rm prod}(J)\le C\sqrt{\frac{\|J\|_1}{N}}$$
with the same dependence of the constant on the local data and the upper spectral bound.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put $\eta=(Tr\,J_+/N)^{1/2}$. If $\eta=0$ then $J=0$, and for $\eta\ge1$ the cutoff $l$ gives a constant bound. Assume $0<\eta<1$. The retained eigenvalues $\lambda_j>\eta$ satisfy
$$\sum_j\lambda_j\le N\eta^2,\qquad d\le N\eta$$
The reason for weighting can be seen already in the compression step. Define
$$w_x=\sum_j\lambda_j|v_{j,x}|^2,\qquad \delta_x=\sqrt{w_x(1+e_x)}$$
Use these thresholds to define $P_x,\widehat S_x^i$ and $Y_j$ as before. The sum of the $w_x$ is bounded by $Tr\,J_+$, whereas $\sum_x r_x=d$. Thus Cauchy-Schwarz and the reset identity give
$$\sum_x\delta_x\le\left(\sum_j\lambda_j\right)^{1/2}\left(N+\sum_xe_x\right)^{1/2}\le N\eta\sqrt{1+ls^2}$$
This is the required scale for the loss due to omitted local states.

Apply the generator argument to $\sqrt{\lambda_j}Y_j$. The coefficient Gram matrix is bounded by $lcI$ and its diagonal blocks by $cw_xI$. Completing them to $cw_xI$ gives a bound $lc(1+q)I$ since $w_x\le lq$. Thus the local reset estimate uses $w_x$ in place of $r_x$ and the mixed term costs at most $lC_0Tr\,J_-$. We obtain
$$4T\sum_j\lambda_j\|[Y_j,\sqrt\rho]\|_2^2\le 2c\max(1,Ta)\sum_x\delta_x+lC_0N\eta^2$$
The omitted transitions satisfy
$$\sum_j\lambda_j\|v_j^t\mathbf S-Y_j\|_\rho^2\le 6s^2\left(la\sum_x\delta_x+\sum_j\lambda_j\right)$$
Indeed the frame contraction now costs a factor $l$ and the local commutator bound $2s^2$ is multiplied by $\lambda_j$.

The entropy of the readings still needs attention. With the original resolution its bound at $d=N\eta$ contains a factor $\log(1/\eta)$. We can afford less precise readings because the sum of the weights is small.

For the pointers rotate by $e^{-i\sqrt\eta\,p_jY_j}$ and estimate $Y_j$ by $z_j/\sqrt\eta$. The prefix bound $Ad$ for the unscaled targets $Y_j$ still holds, since the rotation estimates and the permutation comparison only use upper bounds on the angle sizes and symmetry. The pulled-back pointer is $X_j+\sqrt\eta\, U_{<j}^*Y_jU_{<j}$. Hence
$$E_\pi\sum_z q_z|z|^2\le d/2+4\eta(Ad+Ns^2)\le CN\eta$$
The entropy cost is at most $(d/2)\log(CN\eta/d)=O(N\eta)$, with zero cost if $d=0$.

Use the resulting effects $K_z^*K_z$ to form the ensemble of Lemma~\ref{ensemble}. Commuting $\sqrt\rho$ past $Y_j$ leaves an error measured about $z_j/\sqrt\eta$. By Parseval the corresponding difference on the initial vector is
$$Y_j-U_{<j}^*Y_jU_{<j}-X_j/\sqrt\eta$$
The first $2$ terms together are controlled by the prefix bound. The prefix disturbance is weighted by at most $l$, and the initial pointer contributes $\|X_j\varphi\|^2/\eta=1/(4\eta)$. Consequently
$$E_\pi\sum_z q_z\sum_j\lambda_j\operatorname{Var}_{\widetilde\rho_z}(Y_j)\le 2\sum_j\lambda_j\|[Y_j,\sqrt\rho]\|_2^2+4lAd+\frac1\eta\sum_j\lambda_j$$
This is $O(N\eta)$. The ensemble has the same exact average as before, so adding the omitted transitions leaves this order unchanged for the full observables. Finally use
$$Tr(J\Gamma_z)\le\eta Ns^2+\sum_j\lambda_j\operatorname{Var}_{\widetilde\rho_z}(v_j^t\mathbf S)$$
and divide the total entropy and energy errors by $N$. The result follows from $\|J\|_1=2N\eta^2$.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.35,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.7333) to (8.35,0.7333);
\node[anchor=east] at (-0.025,0.7333) {$1$};
\draw[black!17] (0,1.4667) to (8.35,1.4667);
\node[anchor=east] at (-0.025,1.4667) {$2$};
\draw[black!17] (0,2.2) to (8.35,2.2);
\node[anchor=east] at (-0.025,2.2) {$3$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (1.3917,0) to (1.3917,-0.065);
\node[anchor=north] at (1.3917,-0.07) {$1$};
\draw[black!55] (2.7833,0) to (2.7833,-0.065);
\node[anchor=north] at (2.7833,-0.07) {$2$};
\draw[black!55] (4.175,0) to (4.175,-0.065);
\node[anchor=north] at (4.175,-0.07) {$3$};
\draw[black!55] (5.5667,0) to (5.5667,-0.065);
\node[anchor=north] at (5.5667,-0.07) {$4$};
\draw[black!55] (6.9583,0) to (6.9583,-0.065);
\node[anchor=north] at (6.9583,-0.07) {$5$};
\draw[black!55] (8.35,0) to (8.35,-0.065);
\node[anchor=north] at (8.35,-0.07) {$6$};
\draw[black!55] (0,0) to (8.35,0);
\draw[black!55] (0,0) to (0,2.2);
\node[anchor=west] at (8.37,0) {$u$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,0) (0.0696,0.0122) (0.1392,0.0244) (0.2088,0.0367) (0.2783,0.0489) (0.3479,0.0611) (0.4175,0.0733) (0.4871,0.0856) (0.5567,0.0978) (0.6262,0.11) (0.6958,0.1222) (0.7654,0.1344) (0.835,0.1467) (0.9046,0.1589) (0.9742,0.1711) (1.0437,0.1833) (1.1133,0.1956) (1.1829,0.2078) (1.2525,0.22) (1.3221,0.2322) (1.3917,0.2444) (1.4612,0.2567) (1.5308,0.2689) (1.6004,0.2811) (1.67,0.2933) (1.7396,0.3056) (1.8092,0.3178) (1.8788,0.33) (1.9483,0.3422) (2.0179,0.3544) (2.0875,0.3667) (2.1571,0.3789) (2.2267,0.3911) (2.2963,0.4033) (2.3658,0.4156) (2.4354,0.4278) (2.505,0.44) (2.5746,0.4522) (2.6442,0.4644) (2.7138,0.4767) (2.7833,0.4889) (2.8529,0.5011) (2.9225,0.5133) (2.9921,0.5256) (3.0617,0.5378) (3.1312,0.55) (3.2008,0.5622) (3.2704,0.5744) (3.34,0.5867) (3.4096,0.5989) (3.4792,0.6111) (3.5488,0.6233) (3.6183,0.6356) (3.6879,0.6478) (3.7575,0.66) (3.8271,0.6722) (3.8967,0.6844) (3.9663,0.6967) (4.0358,0.7089) (4.1054,0.7211) (4.175,0.7333) (4.2446,0.7456) (4.3142,0.7578) (4.3838,0.77) (4.4533,0.7822) (4.5229,0.7944) (4.5925,0.8067) (4.6621,0.8189) (4.7317,0.8311) (4.8013,0.8433) (4.8708,0.8556) (4.9404,0.8678) (5.01,0.88) (5.0796,0.8922) (5.1492,0.9044) (5.2188,0.9167) (5.2883,0.9289) (5.3579,0.9411) (5.4275,0.9533) (5.4971,0.9656) (5.5667,0.9778) (5.6362,0.99) (5.7058,1.0022) (5.7754,1.0144) (5.845,1.0267) (5.9146,1.0389) (5.9842,1.0511) (6.0538,1.0633) (6.1233,1.0756) (6.1929,1.0878) (6.2625,1.1) (6.3321,1.1122) (6.4017,1.1244) (6.4713,1.1367) (6.5408,1.1489) (6.6104,1.1611) (6.68,1.1733) (6.7496,1.1856) (6.8192,1.1978) (6.8888,1.21) (6.9583,1.2222) (7.0279,1.2344) (7.0975,1.2467) (7.1671,1.2589) (7.2367,1.2711) (7.3062,1.2833) (7.3758,1.2956) (7.4454,1.3078) (7.515,1.32) (7.5846,1.3322) (7.6542,1.3444) (7.7237,1.3567) (7.7933,1.3689) (7.8629,1.3811) (7.9325,1.3933) (8.0021,1.4056) (8.0717,1.4178) (8.1413,1.43) (8.2108,1.4422) (8.2804,1.4544) (8.35,1.4667)};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0) (0.0696,0.0183) (0.1392,0.0367) (0.2088,0.055) (0.2783,0.0733) (0.3479,0.0917) (0.4175,0.11) (0.4871,0.1283) (0.5567,0.1467) (0.6262,0.165) (0.6958,0.1833) (0.7654,0.2017) (0.835,0.22) (0.9046,0.2383) (0.9742,0.2567) (1.0437,0.275) (1.1133,0.2933) (1.1829,0.3117) (1.2525,0.33) (1.3221,0.3483) (1.3917,0.3667) (1.4612,0.385) (1.5308,0.4033) (1.6004,0.4217) (1.67,0.44) (1.7396,0.4583) (1.8092,0.4767) (1.8788,0.495) (1.9483,0.5133) (2.0179,0.5317) (2.0875,0.55) (2.1571,0.5683) (2.2267,0.5867) (2.2963,0.605) (2.3658,0.6233) (2.4354,0.6417) (2.505,0.66) (2.5746,0.6783) (2.6442,0.6967) (2.7138,0.715) (2.7833,0.7333) (2.8529,0.7517) (2.9225,0.77) (2.9921,0.7883) (3.0617,0.8067) (3.1312,0.825) (3.2008,0.8433) (3.2704,0.8617) (3.34,0.88) (3.4096,0.8983) (3.4792,0.9167) (3.5488,0.935) (3.6183,0.9533) (3.6879,0.9717) (3.7575,0.99) (3.8271,1.0083) (3.8967,1.0267) (3.9663,1.045) (4.0358,1.0633) (4.1054,1.0817) (4.175,1.1) (4.2446,1.1183) (4.3142,1.1367) (4.3838,1.155) (4.4533,1.1733) (4.5229,1.1917) (4.5925,1.21) (4.6621,1.2283) (4.7317,1.2467) (4.8013,1.265) (4.8708,1.2833) (4.9404,1.3017) (5.01,1.32) (5.0796,1.3383) (5.1492,1.3567) (5.2188,1.375) (5.2883,1.3933) (5.3579,1.4117) (5.4275,1.43) (5.4971,1.4483) (5.5667,1.4667) (5.6362,1.485) (5.7058,1.5033) (5.7754,1.5217) (5.845,1.54) (5.9146,1.5583) (5.9842,1.5767) (6.0538,1.595) (6.1233,1.6133) (6.1929,1.6317) (6.2625,1.65) (6.3321,1.6683) (6.4017,1.6867) (6.4713,1.705) (6.5408,1.7233) (6.6104,1.7417) (6.68,1.76) (6.7496,1.7783) (6.8192,1.7967) (6.8888,1.815) (6.9583,1.8333) (7.0279,1.8517) (7.0975,1.87) (7.1671,1.8883) (7.2367,1.9067) (7.3062,1.925) (7.3758,1.9433) (7.4454,1.9617) (7.515,1.98) (7.5846,1.9983) (7.6542,2.0167) (7.7237,2.035) (7.7933,2.0533) (7.8629,2.0717) (7.9325,2.09) (8.0021,2.1083) (8.0717,2.1267) (8.1413,2.145) (8.2108,2.1633) (8.2804,2.1817) (8.35,2.2)};
\draw[glowgold,line width=1.1pt] (9.4,1.65) to (9.96,1.65);
\node[anchor=west] at (10.04,1.65) {Cutoff};
\draw[glowblue,line width=1.1pt] (9.4,1.11) to (9.96,1.11);
\node[anchor=west] at (10.04,1.11) {Weighted estimate};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 17.}} For $\|J\|_1/N=10^{-u}$ these lines give the decay exponent $v$ of a bound proportional to $10^{-v}$. Constants are suppressed.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

The program \texttt{section\_seven.py} also checks the weighted skew and omission bounds on the same small systems after rescaling the energy and temperature.

Both product pressure bounds hold for different on-site Hamiltonians and spin matrices at each site, with uniformly bounded local dimensions and component norms and fixed $q,T$. Indeed all bounds above use the largest local dimension and a uniform bound on $s$. Resetting a site preserves every local marginal, so the estimates are independent of the norm of each on-site Hamiltonian. Subtract the average of the local reference pressures and use the corresponding $g_x$ in the product functional. Only the reduction to a common $\Phi$ needs an identical local pressure.

For instance, take site-dependent magnetic fields and $J=(\mathbf1\mathbf1^t-I)\otimes A/N$ with $A$ a fixed real symmetric matrix and $\mathbf1$ the all-ones column. Then $\|J\|_1=2(1-1/N)\|A\|_1$. Theorem~\ref{weighted} gives an $O(N^{-1/2})$ error for every realization. For random fields this is a finite-volume comparison with the product optimization. The limiting variational problem for mean-field spins with a random field is studied by Manai \cite{Man}, who also allows more general functions of the collective spin.

We next ask whether the coefficient at rank zero can be reduced. The example uses an antiferromagnetic coupling of the total spin.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Sharp cutoff coefficient]\label{sharp}
Take the $3$ Pauli matrices, $H_0=0$, $N$ even and $0<\gamma\le T$. For $J=\gamma(I-\mathbf1\mathbf1^t)\otimes I_3$ and $\eta=\gamma$, we have $d=0$, $f_N^{\rm prod}(J)=0$ and
$$\frac{3\gamma}2-\frac TN\log\frac{2^N}{C_{N/2}}\le f_N(J)\le\frac{3\gamma}2,\qquad C_n=\frac1{n+1}\binom{2n}n$$
Thus the coefficient $s^2/2$ is optimal even along sequences with $\|J\|_1=o(N)$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The site matrix has eigenvalues $\gamma$ with multiplicity $N-1$ and $\gamma(1-N)$ with multiplicity one. Each occurs $3$ times as often for $J$. Thus $\|J\|_1=6\gamma(N-1)$ and the strict cutoff retains no eigenvalue. Write
$$S^1=\begin{pmatrix}0&1\\
1&0\end{pmatrix},\qquad S^2=\begin{pmatrix}0&-i\\
i&0\end{pmatrix},\qquad S^3=\begin{pmatrix}1&0\\
0&-1\end{pmatrix}$$
These matrices give $s^2=3$ and $(h\cdot S)^2=|h|^2I$. Thus $p(h)=T\log\cosh(|h|/T)\le |h|^2/(2T)$. The one-site Gibbs bound at $h=Tm_x$ gives $g(\omega_x)\le-T|m_x|^2/2$. Since $m^tJm\le\gamma\|m\|^2$, the product maximum is zero, attained at the trace. Theorem~\ref{stiff} gives the upper bound.

For the lower bound put $N=2n$ and use the normalized projection onto total spin zero. To compute its dimension, decompose the tensor power of the spin $1/2$ representation into integer spins. Each spin $j$ contributes one vector of weight zero and, if $j\ge1$, one of weight $1$. Counting the $2$ weights in the product basis therefore gives
$$\dim\ker\left(\sum_{a=1}^3\Big(\sum_x S_x^a\Big)^2\right)=\binom{2n}n-\binom{2n}{n-1}=C_n$$
On this subspace $\mathbf S^tJ\mathbf S=3\gamma N I$, so the Gibbs principle gives the stated lower bound. Stirling's formula gives $\log(2^N/C_n)=O(\log N)$. Taking $\gamma=N^{-1/3}$ for large $N$ gives $\|J\|_1=o(N)$ and $f_N(J)/\eta\to3/2$.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Spins} & \textcolor{glowblue}{Balanced signs} & \textcolor{glowblue}{Spin-zero dimension} & \textcolor{glowblue}{All spin states}\\
\hline
$2$ & $2$ & $1$ & $4$\\
\hline
$4$ & $6$ & $2$ & $16$\\
\hline
$6$ & $20$ & $5$ & $64$\\
\hline
$8$ & $70$ & $14$ & $256$\\
\hline
$10$ & $252$ & $42$ & $1024$\\
\hline
$12$ & $924$ & $132$ & $4096$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 9.}} Subspaces with zero total magnetization and with zero total spin give different entropies. The ratio of their dimensions grows only linearly in the number of sites.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

Keeping $\gamma$ fixed gives a positive limiting difference, so a uniform hypothesis $\|J\|_1=O(N)$ would fail. For Ising spins use the balanced configurations, of multiplicity $\binom{N}{N/2}$, in place of the spin-zero subspace. This gives the sharp coefficient $1/2$. At $\gamma=0.3$, $T=1$ and $N=10000$ the program \texttt{sharp.py} gives pressures $0.448814$ and $0.149600$, respectively, for the Pauli and Ising systems.

With $\gamma=N^{-1/3}$ the negative eigenvalue is of order $-N^{2/3}$ and $Tr\,J^2$ is of order $N^{4/3}$. We can also add a positive mode. For a balanced sign vector $\sigma$ and $b>0$ put
$$W=N^{-1/3}(I-\mathbf1\mathbf1^t)+\frac bN(\sigma\sigma^t-I),\qquad J=W\otimes I_3$$
At cutoff $N^{-1/3}$ only the site direction $\sigma$ survives for large $N$, giving $d=3$. The pressure comparison uses no translation symmetry of the sites.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0536,0.965) rectangle (0.4339,1.93);
\fill[glowgold] (0.5411,0.965) rectangle (0.9214,0);
\fill[glowblue] (1.0286,0.965) rectangle (1.4089,1.93);
\fill[glowgold] (1.5161,0.965) rectangle (1.8964,0);
\fill[glowblue] (2.0036,0.965) rectangle (2.3839,1.93);
\fill[glowgold] (2.4911,0.965) rectangle (2.8714,0);
\fill[glowblue] (2.9786,0.965) rectangle (3.3589,1.93);
\fill[glowgold] (3.4661,0.965) rectangle (3.8464,0);
\fill[glowblue] (3.9536,0.965) rectangle (4.3339,1.93);
\fill[glowgold] (4.4411,0.965) rectangle (4.8214,0);
\fill[glowblue] (4.9286,0.965) rectangle (5.3089,1.93);
\fill[glowgold] (5.4161,0.965) rectangle (5.7964,0);
\draw[black!53] (0,0.965) to (5.85,0.965);
\node[] at (2.925,2.25) {Balanced sign mode};
\fill[glowblue] (7.0136,0) rectangle (7.3939,1.93);
\fill[glowblue] (7.5011,0) rectangle (7.8814,1.93);
\fill[glowblue] (7.9886,0) rectangle (8.3689,1.93);
\fill[glowblue] (8.4761,0) rectangle (8.8564,1.93);
\fill[glowblue] (8.9636,0) rectangle (9.3439,1.93);
\fill[glowblue] (9.4511,0) rectangle (9.8314,1.93);
\fill[glowblue] (9.9386,0) rectangle (10.3189,1.93);
\fill[glowblue] (10.4261,0) rectangle (10.8064,1.93);
\fill[glowblue] (10.9136,0) rectangle (11.2939,1.93);
\fill[glowblue] (11.4011,0) rectangle (11.7814,1.93);
\fill[glowblue] (11.8886,0) rectangle (12.2689,1.93);
\fill[glowblue] (12.3761,0) rectangle (12.7564,1.93);
\draw[black!53] (6.96,0) to (12.81,0);
\node[] at (9.885,2.25) {Uniform mode};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 18.}} Two orthogonal modes of the modified antiferromagnet. The sign mode gains $b(1-1/N)$ in eigenvalue. The uniform mode loses $b/N$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

The program \texttt{heisenberg.py} evaluates this last example by addition of the angular momenta of the 2 sign classes.

\section{Block products and energy bounds}\label{block-start}

Sampling individual sites will preserve internal energies on average except for terms touched by the sample. In the other direction we must correlate the optimizing block densities without changing their marginals. We give $2$ constructions. The first controls a determinant in a local basis and the second uses a noisy measurement that works in any basis. Our bounds are per original site.

There are two natural ways of grouping a crossed array. Grouping by layer keeps every junction between blocks. Grouping a horizontal wire with its vertical partner moves their crossing into the internal energy. The matrix governing the error changes with this choice, even though the physical Hamiltonian stays fixed.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue!48] (0,2) to (0,0);
\draw[glowblue!48] (0,2) to (1.54,0);
\draw[glowblue!48] (0,2) to (3.08,0);
\draw[glowblue!48] (0,2) to (4.62,0);
\draw[glowblue!48] (1.54,2) to (0,0);
\draw[glowblue!48] (1.54,2) to (1.54,0);
\draw[glowblue!48] (1.54,2) to (3.08,0);
\draw[glowblue!48] (1.54,2) to (4.62,0);
\draw[glowblue!48] (3.08,2) to (0,0);
\draw[glowblue!48] (3.08,2) to (1.54,0);
\draw[glowblue!48] (3.08,2) to (3.08,0);
\draw[glowblue!48] (3.08,2) to (4.62,0);
\draw[glowblue!48] (4.62,2) to (0,0);
\draw[glowblue!48] (4.62,2) to (1.54,0);
\draw[glowblue!48] (4.62,2) to (3.08,0);
\draw[glowblue!48] (4.62,2) to (4.62,0);
\filldraw[fill=white,draw=glowblue,thick] (0,0) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (0,2) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (1.54,0) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (1.54,2) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (3.08,0) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (3.08,2) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (4.62,0) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (4.62,2) circle (0.13);
\node[] at (2.31,-0.42) {Two layers};
\draw[sea,line width=1.2pt] (6.9,2) to (6.9,0);
\draw[glowblue!48] (6.9,2) to (8.44,0);
\draw[glowblue!48] (6.9,2) to (9.98,0);
\draw[glowblue!48] (6.9,2) to (11.52,0);
\draw[glowblue!48] (8.44,2) to (6.9,0);
\draw[sea,line width=1.2pt] (8.44,2) to (8.44,0);
\draw[glowblue!48] (8.44,2) to (9.98,0);
\draw[glowblue!48] (8.44,2) to (11.52,0);
\draw[glowblue!48] (9.98,2) to (6.9,0);
\draw[glowblue!48] (9.98,2) to (8.44,0);
\draw[sea,line width=1.2pt] (9.98,2) to (9.98,0);
\draw[glowblue!48] (9.98,2) to (11.52,0);
\draw[glowblue!48] (11.52,2) to (6.9,0);
\draw[glowblue!48] (11.52,2) to (8.44,0);
\draw[glowblue!48] (11.52,2) to (9.98,0);
\draw[sea,line width=1.2pt] (11.52,2) to (11.52,0);
\filldraw[fill=white,draw=glowblue,thick] (6.9,0) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (6.9,2) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (8.44,0) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (8.44,2) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (9.98,0) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (9.98,2) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (11.52,0) circle (0.13);
\filldraw[fill=white,draw=glowblue,thick] (11.52,2) circle (0.13);
\node[] at (9.21,-0.42) {Four pairs};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 19.}} The same $16$ physical bonds for both partitions. The vertical green bonds on the right now contribute to the internal energies. Only the remaining bonds enter $J$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

Fix $N$ sites of dimension $d_0$, a partition $\mathcal B$, and $q\ge1$ real-linearly independent traceless self-adjoint spins $S^a$. Let $S$ collect their copies at each site. Write $s^2=\sum_a\|S^a\|^2$, with operator norms. Fix $T,L>0$. Set
$$H=\sum_e K_e-\tfrac12 S^{t}JS,\quad \lambda_{\max}(J)\le L,\quad J=J^{t}\ \text{real},\quad J_{BB}=0,\qquad \alpha=N^{-1}Tr\,J_+$$
Each self-adjoint term $K_e$ is supported on a nonempty set inside one block. Assume $N^{-1}\sum_e|e|\|K_e\|\le D_*$. Write $f$ for $N^{-1}$ times the maximum of $T\mathcal S(\rho)-Tr\,\rho H$ over densities, with von Neumann entropy and natural logs. Let $f_{\mathcal B}$ be the restricted value on products of block densities, and $\Delta=f-f_{\mathcal B}$. The positive and negative parts of $J$ have equal trace. Thus $\alpha=0$ gives $J=0$ and $\Delta=0$. Assume $\alpha>0$.

An optimizer $\omega=\bigotimes_B\omega_B$ exists by compactness. Write $m_x=Tr\,\omega S_x$ for the vector of means at site $x$ and $h=Jm$. The effective energy, including inverse temperature, is
$$G_B=T^{-1}\left(\sum_{e\subset B} K_e-\sum_{x\in B}h_x\cdot S_x\right), \qquad \omega_B=e^{-G_B}/Tr\,e^{-G_B}$$
where the inclusion in this sum permits equality. The last identity follows by optimizing that block alone, using $J_{BB}=0$ and the Gibbs variational principle.

For example, couple two Ising spins in a block with internal energy $-K S_1S_2$. If the exterior produces the same field $h$ at each of them, their block partition function is $2e^{K/T}\cosh(2h/T)+2e^{-K/T}$. Even at $h=0$ the block has correlation $\tanh(K/T)$. A product over individual sites with the same zero means would assign zero to that bond.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Pair configuration} & \textcolor{glowblue}{Internal energy} & \textcolor{glowblue}{Field energy} & \textcolor{glowblue}{Multiplicity}\\
\hline
$+,+$ & $-K$ & $-2h$ & $1$\\
\hline
$-,-$ & $-K$ & $2h$ & $1$\\
\hline
Opposite signs & $K$ & $0$ & $2$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 10.}} One block of $2$ Ising spins in the induced field. Opposite spins make no contribution to its total magnetization.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Upper scale]\label{blk-a}
For the above model and $0<\theta\le1$,
$$0\le\Delta\le (2D_*+Ls^2)\theta+s^2\alpha/(2\theta)$$
Thus $\Delta=O(\sqrt\alpha)$ as $\alpha\downarrow0$. For diagonal Ising systems with $D_*=4T$ there is a sequence with $\Delta\ge c\sqrt\alpha$ for a fixed $c>0$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}\hypertarget{blk-up}{}
Start with the full Gibbs state. Select sites independently with probability $0<\theta\le1$. At a selected site randomly choose component $a$ with probability $w_a=\|S^a\|^2/s^2$ and measure effects $(I\pm S^a/\|S^a\|)/2$. Return the vector $\xi_x=\pm e_a\|S^a\|/w_a$. Its operator first moment is the spin vector and its operator second moment along any $v_x$ is $s^2 |v_x|^2 I$. Keep in each block the original marginal on the selected part times the conditional marginal on the unselected part given all outcomes. Take a product over blocks.

For fixed selection the average entropy is at least the original entropy. Subadditivity bounds the sum of selected marginal entropies below by the entropy on the whole selection. The average sum on unselected parts is at least their joint entropy conditioned on the classical record. This is at least their joint entropy conditioned on the original selected quantum system by strong subadditivity, after dilating the measurement to an isometry and discarding its environment. The $2$ bounds sum to the original entropy. A singleton term has unchanged average, as does any term disjoint from the selection. The total possible internal loss is thus at most $2\sum_{|e|\ge2}\min(1,\theta |e|)\|K_e\|$ by a union bound.

Let $\Gamma$ be the symmetrized spin covariance in the original state, and $\Gamma'$ the conditional covariance in the unselected system padded by zero on the selected sites. These real matrices are positive semidefinite, with $Tr\,\Gamma\le Ns^2$. We claim
$$E(\Gamma')\le s^2 (1-\theta)I/\theta$$
Write $C$ for the selected set. For a real vector $v$ estimate $\sum_{x\notin C}v_x\cdot S_x$ by $(1-\theta)\sum_{x\in C} v_x\cdot\xi_x/\theta$. Conditional mean squared error dominates conditional variance. In the averaged squared error all distinct-site terms cancel because the first moment is unbiased and the $2$ coefficients $1,-(1-\theta)/\theta$ have zero average independently at each site. Each diagonal term is bounded by $s^2|v_x|^2((1-\theta)+(1-\theta)^2/\theta)$ using the operator second moment and the norm of the unselected observable at that site. This proves the claim.

On averaging the trial products, a cross-block pair meeting the selection has lost its full original covariance. An untouched cross-block pair has lost exactly its mean conditional covariance for that selection. The corresponding exchange loss divided by $N$ is
$$\frac{(2\theta-\theta^2)Tr\,J\Gamma+ Tr\,J\,E(\Gamma')}{2N} \le\frac{s^2}{2}\left((2\theta-\theta^2)L+ \frac{1-\theta}{\theta}\alpha\right)$$
Each trial is admissible. Adding the internal loss divided by $N$, bounded by $2\theta D_*$, proves the asserted upper bound.

Take $\theta=\sqrt\alpha$ when $\alpha\le1$.

For sharpness use $2$ blocks of $n$ Ising spins, $M=n^{-1}\sum_i\sigma_i$ and $M'$ the corresponding normalized magnetizations. Give each block energy $-2Tn M^2$ up to a constant and use cross energy $-\kappa MM'$ with $0<\kappa\le T$. Each internal pair has strength $4T/n$, as required. The nonzero eigenvalues of $J$ are $\pm\kappa/n$ so $\alpha=\kappa/(2n^2)$. Use sufficiently large $n$ for the spectral bound. Dephasing in the spin basis preserves energy and cannot decrease entropy, also on products. The isolated block Gibbs law $\nu$ is symmetric. Every trial law of mean $m$ for $M$ costs at least $Tm^2/2$ relative to $\nu$. Indeed $E_\nu e^{uM}\le\cosh u\le e^{u^2/2}$, and comparison to the exponential tilt at $u=m$ gives the cost. The product exchange cannot compensate the $2$ costs. Therefore
$$\Delta=\frac{T}{2n}\log E_{\nu\otimes\nu} \cosh(\kappa MM'/T)$$
The probability of $|M|<1/2$ is at most $2^{n-1}e^{-3n/2}$ by comparing to the $2$ uniform configurations. Thus $E(M^2)\ge1/8$ for large $n$, giving $\Delta\ge T\log(1+\kappa^2/(128T^2))/(2n)$. This finishes the proof of Theorem~\ref{blk-a}.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0625,0) rectangle (0.506,2.0832);
\fill[glowblue] (0.6311,0) rectangle (1.0746,0.0159);
\fill[glowblue] (1.1997,0) rectangle (1.6432,0.0007);
\fill[glowblue] (1.7683,0) rectangle (2.2117,0.0003);
\fill[glowblue] (2.3368,0) rectangle (2.7803,0.0007);
\fill[glowblue] (2.9054,0) rectangle (3.3489,0.0159);
\fill[glowblue] (3.474,0) rectangle (3.9175,2.0832);
\draw[black!53] (0,0) to (3.98,0);
\node[] at (1.99,2.42) {$n=6$};
\node[] at (0.17,-0.36) {$-1$};
\node[] at (1.99,-0.36) {$0$};
\node[] at (3.81,-0.36) {$1$};
\fill[sea] (4.7137,0) rectangle (4.9525,2.0834);
\fill[sea] (5.0198,0) rectangle (5.2586,0.0163);
\fill[sea] (5.326,0) rectangle (5.5648,0.0002);
\fill[sea] (5.6321,0) rectangle (5.8709,0);
\fill[sea] (5.9383,0) rectangle (6.1771,0);
\fill[sea] (7.1629,0) rectangle (7.4017,0);
\fill[sea] (7.4691,0) rectangle (7.7079,0);
\fill[sea] (7.7752,0) rectangle (8.014,0.0002);
\fill[sea] (8.0814,0) rectangle (8.3202,0.0163);
\fill[sea] (8.3875,0) rectangle (8.6263,2.0834);
\draw[black!53] (4.68,0) to (8.66,0);
\node[] at (6.67,2.42) {$n=12$};
\node[] at (4.85,-0.36) {$-1$};
\node[] at (6.67,-0.36) {$0$};
\node[] at (8.49,-0.36) {$1$};
\fill[violetink] (9.3775,0) rectangle (9.5017,2.0764);
\fill[violetink] (9.5367,0) rectangle (9.6609,0.0233);
\fill[violetink] (9.6959,0) rectangle (9.8201,0.0002);
\fill[violetink] (9.8551,0) rectangle (9.9793,0);
\fill[violetink] (12.7207,0) rectangle (12.8449,0);
\fill[violetink] (12.8799,0) rectangle (13.0041,0.0002);
\fill[violetink] (13.0391,0) rectangle (13.1633,0.0233);
\fill[violetink] (13.1983,0) rectangle (13.3225,2.0764);
\draw[black!53] (9.36,0) to (13.34,0);
\node[] at (11.35,2.42) {$n=24$};
\node[] at (9.53,-0.36) {$-1$};
\node[] at (11.35,-0.36) {$0$};
\node[] at (13.17,-0.36) {$1$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 20.}} Isolated block magnetization for internal energy $-2Tn M^2$. The heights are the probabilities proportional to $\binom nj e^{2n M^2}$ for $M=2j/n-1$. The two outer peaks dominate.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

The same measurement gives a bound in which many small positive eigenvalues are charged only at their largest value. This is useful, for instance, if adding weak modes to a fixed band increases the positive trace substantially.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Block size $n$} & \textcolor{glowblue}{$\alpha$} & \textcolor{glowblue}{$\Delta$} & \textcolor{glowblue}{$\Delta/\sqrt\alpha$}\\
\hline
$4$ & $1/32$ & $0.053476$ & $0.3025$\\
\hline
$8$ & $1/128$ & $0.026959$ & $0.3050$\\
\hline
$16$ & $1/512$ & $0.013507$ & $0.3056$\\
\hline
$32$ & $1/2048$ & $0.006758$ & $0.3058$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 11.}} Finite sums for the ordered blocks at $T=\kappa=1$. The effect per site is small, but its ratio to $\sqrt\alpha$ remains appreciable.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[A cutoff for block products]
For $0\le\eta\le L$ and $0<\theta\le1$ put $R_\eta=N^{-1}Tr(J-\eta I)_+$. We have
$$\Delta\le 2D_*\theta+\frac{s^2}2\left((2\theta-\theta^2)L+ (1-\theta)\left(\eta+\frac{R_\eta}{\theta}\right)\right)$$
In particular, if $k$ eigenvalues exceed $\eta$, then $\Delta\le s^2\eta/2+C\sqrt{k/N}$ with $C$ depending only on $D_*,L,s$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
A site contributes zero to the trace of $\Gamma'$ if selected and at most $s^2$ otherwise. Thus $Tr\,E(\Gamma')\le Ns^2(1-\theta)$. Use
$$J\le\eta I+(J-\eta I)_+$$
in the conditional part of the exchange loss. Apply the trace bound to the first summand and the operator bound $E(\Gamma')\le s^2(1-\theta)I/\theta$ to the second. This proves the first assertion. Now $R_\eta\le Lk/N$. Take $\theta=\sqrt{k/N}$ for $0<k<N$, take $\theta=1$ for $k\ge N$ and let $\theta$ decrease to zero for $k=0$.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[black!15] (0.0538,0) rectangle (0.435,2.13);
\fill[black!15] (0.5425,0) rectangle (0.9237,1.704);
\fill[black!15] (1.0313,0) rectangle (1.4125,1.3845);
\fill[black!15] (1.52,0) rectangle (1.9012,0.3195);
\fill[black!15] (2.0088,0) rectangle (2.39,0.2556);
\fill[black!15] (2.4975,0) rectangle (2.8787,0.213);
\fill[black!15] (2.9863,0) rectangle (3.3675,0.1704);
\fill[black!15] (3.475,0) rectangle (3.8562,0.0852);
\draw[black!53] (0,0) to (3.91,0);
\node[] at (1.955,2.45) {$\eta=0$};
\fill[glowblue] (0.0538,0) rectangle (0.435,2.13);
\fill[glowblue] (0.5425,0) rectangle (0.9237,1.704);
\fill[glowblue] (1.0313,0) rectangle (1.4125,1.3845);
\fill[glowblue] (1.52,0) rectangle (1.9012,0.3195);
\fill[glowblue] (2.0088,0) rectangle (2.39,0.2556);
\fill[glowblue] (2.4975,0) rectangle (2.8787,0.213);
\fill[glowblue] (2.9863,0) rectangle (3.3675,0.1704);
\fill[glowblue] (3.475,0) rectangle (3.8562,0.0852);
\draw[glowgold,thick] (0,0) to (3.91,0);
\fill[black!15] (4.6938,0) rectangle (5.075,2.13);
\fill[black!15] (5.1825,0) rectangle (5.5637,1.704);
\fill[black!15] (5.6713,0) rectangle (6.0525,1.3845);
\fill[black!15] (6.16,0) rectangle (6.5412,0.3195);
\fill[black!15] (6.6488,0) rectangle (7.03,0.2556);
\fill[black!15] (7.1375,0) rectangle (7.5187,0.213);
\fill[black!15] (7.6263,0) rectangle (8.0075,0.1704);
\fill[black!15] (8.115,0) rectangle (8.4962,0.0852);
\draw[black!53] (4.64,0) to (8.55,0);
\node[] at (6.595,2.45) {$\eta=0.16$};
\fill[glowblue] (4.6938,0.3408) rectangle (5.075,2.13);
\fill[glowblue] (5.1825,0.3408) rectangle (5.5637,1.704);
\fill[glowblue] (5.6713,0.3408) rectangle (6.0525,1.3845);
\draw[glowgold,thick] (4.64,0.3408) to (8.55,0.3408);
\fill[black!15] (9.3338,0) rectangle (9.715,2.13);
\fill[black!15] (9.8225,0) rectangle (10.2037,1.704);
\fill[black!15] (10.3113,0) rectangle (10.6925,1.3845);
\fill[black!15] (10.8,0) rectangle (11.1812,0.3195);
\fill[black!15] (11.2888,0) rectangle (11.67,0.2556);
\fill[black!15] (11.7775,0) rectangle (12.1587,0.213);
\fill[black!15] (12.2663,0) rectangle (12.6475,0.1704);
\fill[black!15] (12.755,0) rectangle (13.1362,0.0852);
\draw[black!53] (9.28,0) to (13.19,0);
\node[] at (11.235,2.45) {$\eta=0.68$};
\fill[glowblue] (9.3338,1.4484) rectangle (9.715,2.13);
\fill[glowblue] (9.8225,1.4484) rectangle (10.2037,1.704);
\draw[glowgold,thick] (9.28,1.4484) to (13.19,1.4484);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 21.}} The excess above a moving cutoff. The blue lengths of the positive modes sum to $NR_\eta$, retaining the size of each excess as well as the count.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For the ordered pair of blocks in the preceding proof, taking $\eta=\kappa/n$ removes the only positive eigenvalue. The remaining error bound has order $1/n$, which is attained there. In particular a bound based on the number of retained directions alone would lose information even for a single direction.

For a positive integer $b$, say that the optimizer admits spread $b$ if each $G_B$ is diagonal in a basis $U_B|z\rangle$ indexed by product words, where conjugation in either direction sends the entire one-site algebra into a set of at most $b$ sites. A depth $a$ circuit of disjoint gates per layer of size at most $k$ suffices with $b=k^a$. No geometric locality of the gates is needed.

\smallskip
\noindent\hypertarget{blk-budget}{}\textit{An effective energy budget.} Choose traceless self-adjoint trace duals $D_a$ by inverting the spin Gram matrix. Take $\delta>0$ such that $I/d_0+\sum_a v_aD_a$ is a density for $|v|\le\delta$, possible by the triangle inequality. Comparison of each optimizing block with a product realizing local means $\delta h_x/|h_x|$ (zero at $h_x=0$) gives
$$\delta\sum_x|h_x|\le m^{t}Jm+2ND_*+TN\log d_0 \le N(Ls^2+2D_*+T\log d_0)$$
Indeed the conditional field term is linear, and the internal energy and entropy changes are bounded respectively by twice the block norm sum and $|B|\log d_0$. Put
$$v_x=\frac2T\left(\sum_{e\ni x}\|K_e\|+s|h_x|\right), \qquad V=\frac2T\left(D_*+s(Ls^2+2D_*+T\log d_0)/\delta\right)$$
Then $\sum_x v_x\le VN$, and the commutator of $G_B$ with a contraction at $x$ has norm at most $v_x$.

In a diagonalizing basis, let $\mu$ be the classical Gibbs law of one block. For each physical site $x$ let $A_x$ be the actual support of its full conjugated algebra. Each input site $j$ lies in at most $b$ such sets. Indeed if $j\in A_x$, some operator on $j$ does not commute with the conjugated algebra of $x$. Conjugating back forces $x$ to lie in the support of the algebra from $j$. For a set $C$ in the input basis write
$$h(C)=\sum_{x:A_x\cap C\ne\emptyset}v_x$$
Changing only the letters in $C$ changes the dimensionless diagonal energy by at most $h(C)$. Each changed term has an original supporting site $x$ with $A_x$ meeting $C$. The bound follows by counting twice its norm. As a result, even conditional on any subcollection of the other letters, every configuration on $C$ has probability at least $e^{-h(C)}/d_0^{|C|}$. Sum the pointwise weight ratios over the remaining coordinates.

\section{Response inside a block}

A block of spins can have zero mean at each site and still be very easy to polarize. We seek small variations of its state that can be correlated with variations on other blocks. We must get back the original block density on averaging. For a quantum spin, varying just the probabilities in a fixed basis would miss coherences, so we vary both populations and off-diagonal entries.

Fix disjoint active clusters $C$ of sizes at most $b$. Condition on all letters outside their union. Their joint law $\pi$ now satisfies the preceding bounds. Set $D=d_0^b$ and $l_C=d_0^{|C|}$. On every single input site choose an orthonormal basis of self-adjoint matrices for normalized trace, containing the identity, diagonal traceless matrices and off-diagonal matrices with zero diagonal. Tensor these on $C$ and discard the identity. Denote the resulting list by $W_{Ci}$, of length $l_C^2-1$. Each has norm at most $\sqrt D$. The goal is a random density of mean $\operatorname{diag}\pi$ with many independent first coefficients for these lists.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Qubits in cluster} & \textcolor{glowblue}{$l_C$} & \textcolor{glowblue}{Diagonal traceless} & \textcolor{glowblue}{Off-diagonal} & \textcolor{glowblue}{Total}\\
\hline
$1$ & $2$ & $1$ & $2$ & $3$\\
\hline
$2$ & $4$ & $3$ & $12$ & $15$\\
\hline
$3$ & $8$ & $7$ & $56$ & $63$\\
\hline
$4$ & $16$ & $15$ & $240$ & $255$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 12.}} Independent real variations of a cluster density matrix. For one qubit the $3$ directions are just the Pauli axes.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

Let the Gaussian coordinates $Z_{Ci}$ be independent standard real normals. Write $r_{Ci}=\operatorname{sgn}Z_{Ci}$ and $\gamma=\sqrt{2/\pi_{\rm circ}}$ where $\pi_{\rm circ}$ denotes the circle constant. Set $\varepsilon_C=e^{-h(C)}/(8D^4)$. Use an equal mixture of the following $2$ preparations.

For the diagonal preparation order the clusters. Given the previously sampled configurations, modify the next conditional probability of $u$ on $C$ to
$$p_C(u\mid{\rm past})+ \frac{\varepsilon_C}{l_C}\sum_{i\ {\rm diagonal}}r_{Ci}W_{Ci}(u,u)$$
This is a probability since the summands have zero trace and the correction is smaller than $e^{-h(C)}/l_C$. Use the resulting basis state. Averaging the independent signs restores $\pi$ sequentially. The first coefficient matrix for the diagonal estimators, with entries $E[Tr(\rho W_{Ci})Z_{C'j}]$, is lower triangular in the cluster order with diagonal $\gamma\varepsilon_C$ by orthonormality. Later signs do not affect earlier samples.

For a comparison with fixed-amplitude phase ensembles see \cite{phase}. For the coherent preparation use the state vector with coefficients
$$\sqrt{\pi(z)}\prod_C e^{\mathrm i\theta_C(z_C)}$$
Set $w_{uv}=\sum_y\sqrt{\pi(u,y)\pi(v,y)}$ for distinct configurations $u,v$ on $C$, with $y$ indexing the other active clusters. Conditioning on $y$ gives $w_{uv}\ge e^{-h(C)}/l_C$. Independently for each $C$ given its signs, use the following density relative to independent uniform angles given by
$$1+\sum_{u\ne v} e^{-\mathrm i(\theta_C(u)-\theta_C(v))} \frac{\varepsilon_C}{l_Cw_{uv}} \sum_{i\ {\rm off}} r_{Ci} W_{Ci}(u,v)$$
This is real by Hermiticity and integrates to one. For positivity use $\sum_i|W_{Ci}(u,v)|^2=l_C$ for $u\ne v$, by completeness. By Cauchy-Schwarz the absolute sum is at most $D^2D^{3/2}e^{h(C)}\varepsilon_C\le1/8$. After averaging signs all phases are independent and uniform, yielding mean $\operatorname{diag}\pi$. In the reduced density of cluster $C$ the $(u,v)$ entry equals $w_{uv}$ times the phase factor with positive exponent, before averaging angles. Orthogonality of the distinct phase differences produces precisely $\varepsilon_C l_C^{-1}\sum_{i\ {\rm off}}r_{Ci} W_{Ci}(u,v)$ on averaging. Diagonal entries are fixed. The off-diagonal first coefficient matrix is therefore diagonal with entries $\gamma\varepsilon_C$.

Denote the full first coefficient of the equal mixture by $C_0$. Cross terms vanish because the unused Gaussian coordinates are independent. Hence
$$|\det C_0|=\prod_C(\gamma\varepsilon_C/2)^{l_C^2-1}, \qquad \|C_0\|_2^2\le D^3\#\{C\}$$
where $\|\cdot\|_2$ is Hilbert-Schmidt norm. The latter follows by Bessel's inequality on each bounded observable.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!97] (0.012,1.932) rectangle (0.468,2.388);
\fill[black!5] (0.492,1.932) rectangle (0.948,2.388);
\fill[black!5] (0.972,1.932) rectangle (1.428,2.388);
\fill[black!5] (1.452,1.932) rectangle (1.908,2.388);
\fill[black!5] (1.932,1.932) rectangle (2.388,2.388);
\fill[glowblue!48] (0.012,1.452) rectangle (0.468,1.908);
\fill[glowblue!97] (0.492,1.452) rectangle (0.948,1.908);
\fill[black!5] (0.972,1.452) rectangle (1.428,1.908);
\fill[black!5] (1.452,1.452) rectangle (1.908,1.908);
\fill[black!5] (1.932,1.452) rectangle (2.388,1.908);
\fill[glowblue!48] (0.012,0.972) rectangle (0.468,1.428);
\fill[glowblue!48] (0.492,0.972) rectangle (0.948,1.428);
\fill[glowblue!97] (0.972,0.972) rectangle (1.428,1.428);
\fill[black!5] (1.452,0.972) rectangle (1.908,1.428);
\fill[black!5] (1.932,0.972) rectangle (2.388,1.428);
\fill[glowblue!48] (0.012,0.492) rectangle (0.468,0.948);
\fill[glowblue!48] (0.492,0.492) rectangle (0.948,0.948);
\fill[glowblue!48] (0.972,0.492) rectangle (1.428,0.948);
\fill[glowblue!97] (1.452,0.492) rectangle (1.908,0.948);
\fill[black!5] (1.932,0.492) rectangle (2.388,0.948);
\fill[glowblue!48] (0.012,0.012) rectangle (0.468,0.468);
\fill[glowblue!48] (0.492,0.012) rectangle (0.948,0.468);
\fill[glowblue!48] (0.972,0.012) rectangle (1.428,0.468);
\fill[glowblue!48] (1.452,0.012) rectangle (1.908,0.468);
\fill[glowblue!97] (1.932,0.012) rectangle (2.388,0.468);
\node[] at (1.2,-0.34) {Diagonal preparation};
\fill[glowblue!97] (6.932,1.932) rectangle (7.388,2.388);
\fill[black!5] (7.412,1.932) rectangle (7.868,2.388);
\fill[black!5] (7.892,1.932) rectangle (8.348,2.388);
\fill[black!5] (8.372,1.932) rectangle (8.828,2.388);
\fill[black!5] (8.852,1.932) rectangle (9.308,2.388);
\fill[black!5] (6.932,1.452) rectangle (7.388,1.908);
\fill[glowblue!97] (7.412,1.452) rectangle (7.868,1.908);
\fill[black!5] (7.892,1.452) rectangle (8.348,1.908);
\fill[black!5] (8.372,1.452) rectangle (8.828,1.908);
\fill[black!5] (8.852,1.452) rectangle (9.308,1.908);
\fill[black!5] (6.932,0.972) rectangle (7.388,1.428);
\fill[black!5] (7.412,0.972) rectangle (7.868,1.428);
\fill[glowblue!97] (7.892,0.972) rectangle (8.348,1.428);
\fill[black!5] (8.372,0.972) rectangle (8.828,1.428);
\fill[black!5] (8.852,0.972) rectangle (9.308,1.428);
\fill[black!5] (6.932,0.492) rectangle (7.388,0.948);
\fill[black!5] (7.412,0.492) rectangle (7.868,0.948);
\fill[black!5] (7.892,0.492) rectangle (8.348,0.948);
\fill[glowblue!97] (8.372,0.492) rectangle (8.828,0.948);
\fill[black!5] (8.852,0.492) rectangle (9.308,0.948);
\fill[black!5] (6.932,0.012) rectangle (7.388,0.468);
\fill[black!5] (7.412,0.012) rectangle (7.868,0.468);
\fill[black!5] (7.892,0.012) rectangle (8.348,0.468);
\fill[black!5] (8.372,0.012) rectangle (8.828,0.468);
\fill[glowblue!97] (8.852,0.012) rectangle (9.308,0.468);
\node[] at (8.12,-0.34) {Off-diagonal preparation};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 22.}} Allowed positions of coefficients for a list of $5$ tests of each kind. Pale squares below the diagonal can depend on earlier signs. Dark squares give the prescribed diagonal response.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Isolating the exact supports.} Let $\mathcal F$ consist of the distinct nonempty subsets of the $A_x$ in one block. Its size is at most $2^b|B|$. At most $b2^b$ members contain any fixed site. In the graph on $\mathcal F$ joining intersecting members the maximum degree is at most $b^2 2^b$. Greedily color the square of this graph using
$$K=1+(b^2 2^b)^2$$
colors, retaining unused colors if necessary. Active clusters of one color are disjoint and each $A\in\mathcal F$ meets at most one active cluster. Consider the list $\mathcal W$ of tensor words with exact support $A\in\mathcal F$, using the fixed bases above and identities on all remaining sites.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.1pt] (0,1.84) to (1,1.84);
\filldraw[glowblue] (0,1.84) circle (0.139);
\draw[black!15] (1,1.84) to (2,1.84);
\filldraw[glowblue] (1,1.84) circle (0.139);
\draw[black!15] (2,1.84) to (3,1.84);
\filldraw[black!19] (2,1.84) circle (0.139);
\draw[glowblue,line width=1.1pt] (3,1.84) to (4,1.84);
\filldraw[glowblue] (3,1.84) circle (0.139);
\draw[black!15] (4,1.84) to (5,1.84);
\filldraw[glowblue] (4,1.84) circle (0.139);
\draw[black!15] (5,1.84) to (6,1.84);
\filldraw[black!19] (5,1.84) circle (0.139);
\draw[glowblue,line width=1.1pt] (6,1.84) to (7,1.84);
\filldraw[glowblue] (6,1.84) circle (0.139);
\draw[black!15] (7,1.84) to (8,1.84);
\filldraw[glowblue] (7,1.84) circle (0.139);
\draw[black!15] (8,1.84) to (9,1.84);
\filldraw[black!19] (8,1.84) circle (0.139);
\draw[glowblue,line width=1.1pt] (9,1.84) to (10,1.84);
\filldraw[glowblue] (9,1.84) circle (0.139);
\filldraw[glowblue] (10,1.84) circle (0.139);
\node[anchor=west] at (10.65,1.84) {$1$};
\draw[black!15] (0,0.92) to (1,0.92);
\filldraw[black!19] (0,0.92) circle (0.139);
\draw[glowblue,line width=1.1pt] (1,0.92) to (2,0.92);
\filldraw[glowblue] (1,0.92) circle (0.139);
\draw[black!15] (2,0.92) to (3,0.92);
\filldraw[glowblue] (2,0.92) circle (0.139);
\draw[black!15] (3,0.92) to (4,0.92);
\filldraw[black!19] (3,0.92) circle (0.139);
\draw[glowblue,line width=1.1pt] (4,0.92) to (5,0.92);
\filldraw[glowblue] (4,0.92) circle (0.139);
\draw[black!15] (5,0.92) to (6,0.92);
\filldraw[glowblue] (5,0.92) circle (0.139);
\draw[black!15] (6,0.92) to (7,0.92);
\filldraw[black!19] (6,0.92) circle (0.139);
\draw[glowblue,line width=1.1pt] (7,0.92) to (8,0.92);
\filldraw[glowblue] (7,0.92) circle (0.139);
\draw[black!15] (8,0.92) to (9,0.92);
\filldraw[glowblue] (8,0.92) circle (0.139);
\draw[black!15] (9,0.92) to (10,0.92);
\filldraw[black!19] (9,0.92) circle (0.139);
\filldraw[black!19] (10,0.92) circle (0.139);
\node[anchor=west] at (10.65,0.92) {$2$};
\draw[black!15] (0,0) to (1,0);
\filldraw[black!19] (0,0) circle (0.139);
\draw[black!15] (1,0) to (2,0);
\filldraw[black!19] (1,0) circle (0.139);
\draw[glowblue,line width=1.1pt] (2,0) to (3,0);
\filldraw[glowblue] (2,0) circle (0.139);
\draw[black!15] (3,0) to (4,0);
\filldraw[glowblue] (3,0) circle (0.139);
\draw[black!15] (4,0) to (5,0);
\filldraw[black!19] (4,0) circle (0.139);
\draw[glowblue,line width=1.1pt] (5,0) to (6,0);
\filldraw[glowblue] (5,0) circle (0.139);
\draw[black!15] (6,0) to (7,0);
\filldraw[glowblue] (6,0) circle (0.139);
\draw[black!15] (7,0) to (8,0);
\filldraw[black!19] (7,0) circle (0.139);
\draw[glowblue,line width=1.1pt] (8,0) to (9,0);
\filldraw[glowblue] (8,0) circle (0.139);
\draw[black!15] (9,0) to (10,0);
\filldraw[glowblue] (9,0) circle (0.139);
\filldraw[black!19] (10,0) circle (0.139);
\node[anchor=west] at (10.65,0) {$3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 23.}} Edge supports on a chain. Coloring the edges periodically with $3$ colors ensures that an edge sharing a vertex with a selected one cannot also meet another selected edge. Each row highlights one color.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

First fix a color and the outside configuration. In $C_0$ order the outputs by placing the words with full active support (all factors on one active cluster nonidentity) first. Denote the remaining rows by $R$. Choose orthonormal columns $U$ spanning $\ker R$, in number equal to the full rows. The matrix $C_0 U$ has zero remaining rows and an invertible full square part. Right rotation makes this part positive definite, denoted by $P$. In the preparation replace the input Gaussian by $UZ$ plus an independent standard Gaussian in the orthogonal complement, using only the full word coordinates in $Z$. This gives the first coefficient $C_0 U$ by Gaussian conditioning. Complete $U$ to an orthogonal matrix. The determinant of $C_0$ in that input basis factors as $\det P$ times the determinant of the remaining square part in absolute value. Since $\log t\le t^2/2$ for $t>0$, the previous bounds imply
$$-\log\det P\le \sum_{C\ {\rm active}}\left[D^2\big(h(C)+\log(16D^4/\gamma)\big)+D^3/2\right]$$
This also holds when there are no remaining rows.

Average outside configurations with their original marginal, independently of the reported Gaussian. The full square part is now $\overline P=E(P)$ and the determinant bound persists by concavity of log determinant, which follows by differentiating twice along positive matrix segments. Words with support disjoint from the active union have zero response. For a support $A$ meeting a single cluster $C$, the expectation is the expectation on $A\cap C$ times the diagonal value of the pinned factors. A proper intersection with $C$ uses a remaining row killed before averaging. Thus a nonzero row requires $A\supset C$. Such a row may have contributions from all columns of that color, because $P$ can mix clusters. We therefore refine the coloring to separate sizes. Use
$$K'=bK$$
colors, indexed by the original color and cluster size. Apply the entire construction to each refined color. For a column of size $l$, only rows of size at least $l$ can respond. At equal size exactly the full square part on that color survives.

Choose the refined color uniformly and use independent unused Gaussian coordinates to complete a standard vector indexed by $\mathcal W$. For an empty color use the original diagonal density. The total mean density in this basis is exactly the diagonal Gibbs law. The first coefficient $C_*$ for the words, ordered by support size, is block triangular with diagonal blocks $\overline P/K'$. The determinant bound follows by multiplication. All extra random choices are averaged conditionally on the final vector, giving genuine density matrices.

\smallskip
\noindent\hypertarget{blk-det}{}\textit{Loss of small singular directions.} Combine the first coefficients $C_*$ of all blocks by direct sum, calling the result $F$. Each physical $v_x$ occurs in at most $b^2 2^b$ terms $h(C)$. The number of word coordinates is at most $2^bD^2 N$. Consequently
$$\sum_j\log^-(\sigma_j(F))\le BN, \quad B=D^2 b^2 2^b V+ 2^b[D^2\log(16D^4 K'/\gamma)+D^3]$$
where $\log^- t=\max(0,-\log t)$. Indeed the determinant estimate controls the signed sum of negative logarithms, and positive logarithms cost at most $\|F\|_2^2/2\le 2^bD^3N/2$ by Bessel's inequality.

Return to the physical basis by conjugating the prepared states. The normalized trace coefficient matrix $M$ expressing the conjugated physical spins in the word basis satisfies
$$MM^{t}=I_N\otimes \left(d_0^{-1}Tr\, S^a S^{a'}\right)_{a,a'}\ge g^2 I$$
where $g>0$ may be chosen as the square root of the least eigenvalue of the one-site Gram matrix. This uses tracelessness, orthonormality of the words and inclusion of every possible support. Thus the Gaussian first coefficient $C=MF$ of the physical means has at most $\alpha N/(8L)$ left singular directions with singular value below
$$t=g\exp(-8LB/\alpha)$$
Indeed impose that $M^{t}v$ be orthogonal to the left singular space of $F$ below $t/g$. Its codimension is at most the stated number by the log bound. On the resulting subspace $\|C^{t}v\|\ge t\|v\|$. This proves the claim by the variational principle. Rectangular inputs are permitted.

\smallskip
\noindent\hypertarget{blk-gain}{}\textit{Converting response to pressure.} We give the conversion in detail to track dependence on dimension. Suppose the block preparations have mean $\omega_B$ and independent standard Gaussian inputs of total dimension $m\le m_* N$. Write $C$ for the block diagonal first coefficient as above. Let $\Pi_0$ be the left spectral projection onto singular values below $t>0$, with rank at most $\alpha N/(8L)$. It is block diagonal by functional calculus. Set $U=I-\Pi_0$, let $P_+$ project onto positive eigenvalues of $J$, and take a block diagonal contraction $D_0$ with $CD_0=tU$ by truncated singular inversion. Then
$$Tr\,J U P_+ U \ge N\alpha-2Tr\,\Pi_0J_+-Tr\,\Pi_0J_- \ge N\alpha-3L\operatorname{rank} \Pi_0\ge N\alpha/2$$
Here $\Pi_0P_+\Pi_0\le \Pi_0$ and $Tr\,\Pi_0J=0$ by the block condition. Remove the diagonal blocks of $D_0P_+D_0^{t}$ to obtain $A$. This difference of positive contractions is a symmetric contraction. The removed blocks do not affect the trace, giving $Tr\,JCAC^{t}\ge t^2N\alpha/2$.

Use Gaussian covariance $I+\varepsilon A$ for $0<\varepsilon\le1/2$. Every block marginal is preserved. Conditional on the inputs prepare a product and then average. Relative entropy to the original product equals entropy loss and is bounded by the Gaussian relative entropy, at most $m\varepsilon^2$ since $(x-\log(1+x))/2\le x^2$ for $|x|\le1/2$. The preparations use finite mixtures of sign tests after Gaussian rotations, including independent ancillary variables. Equivalently first sample all finite choices and ancillary normals independently in both laws and retain only the finite choices and sign strings. Quantum preparation depends on these finite records alone. Passage to the records contracts relative entropy by the log-sum inequality applied to the corresponding events. For the preparation step attach a binary flag choosing the $2$ record laws with probabilities $u,1-u$. Conditional on the record, the flag and output are independent. Strong subadditivity \cite{SSA} therefore bounds the mutual information between flag and output by that between flag and record. Divide by $u$ and let $u$ decrease to zero. Differentiating the entropy of the mixture gives relative entropy on each side. The $2$ record laws have identical supports by Gaussian equivalence and the reference quantum state is faithful.

In the scalar case the gain mechanism can be seen with two standard normal variables of correlation $u$. The expected product of their signs is $2\arcsin(u)/\pi$, by the angular measure of the sectors in which the signs differ. The relative entropy from the independent law is $-\log(1-u^2)/2$, by the determinant of their covariance. The first quantity starts linearly and the second quadratically.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.05,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.595) to (8.05,0.595);
\node[anchor=east] at (-0.025,0.595) {$0.1$};
\draw[black!17] (0,1.19) to (8.05,1.19);
\node[anchor=east] at (-0.025,1.19) {$0.2$};
\draw[black!17] (0,1.785) to (8.05,1.785);
\node[anchor=east] at (-0.025,1.785) {$0.3$};
\draw[black!17] (0,2.38) to (8.05,2.38);
\node[anchor=east] at (-0.025,2.38) {$0.4$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (1.61,0) to (1.61,-0.065);
\node[anchor=north] at (1.61,-0.07) {$0.1$};
\draw[black!55] (3.22,0) to (3.22,-0.065);
\node[anchor=north] at (3.22,-0.07) {$0.2$};
\draw[black!55] (4.83,0) to (4.83,-0.065);
\node[anchor=north] at (4.83,-0.07) {$0.3$};
\draw[black!55] (6.44,0) to (6.44,-0.065);
\node[anchor=north] at (6.44,-0.07) {$0.4$};
\draw[black!55] (8.05,0) to (8.05,-0.065);
\node[anchor=north] at (8.05,-0.07) {$0.5$};
\draw[black!55] (0,0) to (8.05,0);
\draw[black!55] (0,0) to (0,2.38);
\node[anchor=west] at (8.07,0) {$u$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0) (0.0619,0.0146) (0.1238,0.0291) (0.1858,0.0437) (0.2477,0.0583) (0.3096,0.0728) (0.3715,0.0874) (0.4335,0.102) (0.4954,0.1166) (0.5573,0.1311) (0.6192,0.1457) (0.6812,0.1603) (0.7431,0.1749) (0.805,0.1895) (0.8669,0.2041) (0.9288,0.2187) (0.9908,0.2332) (1.0527,0.2478) (1.1146,0.2624) (1.1765,0.2771) (1.2385,0.2917) (1.3004,0.3063) (1.3623,0.3209) (1.4242,0.3355) (1.4862,0.3501) (1.5481,0.3648) (1.61,0.3794) (1.6719,0.3941) (1.7338,0.4087) (1.7958,0.4234) (1.8577,0.438) (1.9196,0.4527) (1.9815,0.4674) (2.0435,0.4821) (2.1054,0.4968) (2.1673,0.5115) (2.2292,0.5262) (2.2912,0.5409) (2.3531,0.5556) (2.415,0.5703) (2.4769,0.5851) (2.5388,0.5998) (2.6008,0.6146) (2.6627,0.6293) (2.7246,0.6441) (2.7865,0.6589) (2.8485,0.6737) (2.9104,0.6885) (2.9723,0.7033) (3.0342,0.7182) (3.0962,0.733) (3.1581,0.7479) (3.22,0.7627) (3.2819,0.7776) (3.3438,0.7925) (3.4058,0.8074) (3.4677,0.8223) (3.5296,0.8372) (3.5915,0.8522) (3.6535,0.8671) (3.7154,0.8821) (3.7773,0.8971) (3.8392,0.9121) (3.9012,0.9271) (3.9631,0.9421) (4.025,0.9571) (4.0869,0.9722) (4.1488,0.9872) (4.2108,1.0023) (4.2727,1.0174) (4.3346,1.0326) (4.3965,1.0477) (4.4585,1.0628) (4.5204,1.078) (4.5823,1.0932) (4.6442,1.1084) (4.7062,1.1236) (4.7681,1.1389) (4.83,1.1541) (4.8919,1.1694) (4.9538,1.1847) (5.0158,1.2) (5.0777,1.2154) (5.1396,1.2308) (5.2015,1.2461) (5.2635,1.2615) (5.3254,1.277) (5.3873,1.2924) (5.4492,1.3079) (5.5112,1.3234) (5.5731,1.3389) (5.635,1.3544) (5.6969,1.37) (5.7588,1.3856) (5.8208,1.4012) (5.8827,1.4168) (5.9446,1.4325) (6.0065,1.4482) (6.0685,1.4639) (6.1304,1.4797) (6.1923,1.4954) (6.2542,1.5112) (6.3162,1.527) (6.3781,1.5429) (6.44,1.5588) (6.5019,1.5747) (6.5638,1.5906) (6.6258,1.6066) (6.6877,1.6226) (6.7496,1.6386) (6.8115,1.6547) (6.8735,1.6708) (6.9354,1.6869) (6.9973,1.7031) (7.0592,1.7193) (7.1212,1.7355) (7.1831,1.7518) (7.245,1.7681) (7.3069,1.7844) (7.3688,1.8008) (7.4308,1.8172) (7.4927,1.8336) (7.5546,1.8501) (7.6165,1.8666) (7.6785,1.8832) (7.7404,1.8997) (7.8023,1.9164) (7.8642,1.9331) (7.9262,1.9498) (7.9881,1.9665) (8.05,1.9833)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,0) (0.0619,0) (0.1238,0.0002) (0.1858,0.0004) (0.2477,0.0007) (0.3096,0.0011) (0.3715,0.0016) (0.4335,0.0022) (0.4954,0.0028) (0.5573,0.0036) (0.6192,0.0044) (0.6812,0.0053) (0.7431,0.0063) (0.805,0.0074) (0.8669,0.0086) (0.9288,0.0099) (0.9908,0.0113) (1.0527,0.0127) (1.1146,0.0143) (1.1765,0.0159) (1.2385,0.0177) (1.3004,0.0195) (1.3623,0.0214) (1.4242,0.0234) (1.4862,0.0255) (1.5481,0.0276) (1.61,0.0299) (1.6719,0.0323) (1.7338,0.0347) (1.7958,0.0372) (1.8577,0.0399) (1.9196,0.0426) (1.9815,0.0454) (2.0435,0.0483) (2.1054,0.0513) (2.1673,0.0544) (2.2292,0.0576) (2.2912,0.0609) (2.3531,0.0642) (2.415,0.0677) (2.4769,0.0713) (2.5388,0.0749) (2.6008,0.0787) (2.6627,0.0825) (2.7246,0.0864) (2.7865,0.0905) (2.8485,0.0946) (2.9104,0.0988) (2.9723,0.1032) (3.0342,0.1076) (3.0962,0.1121) (3.1581,0.1167) (3.22,0.1214) (3.2819,0.1263) (3.3438,0.1312) (3.4058,0.1362) (3.4677,0.1413) (3.5296,0.1465) (3.5915,0.1519) (3.6535,0.1573) (3.7154,0.1628) (3.7773,0.1684) (3.8392,0.1742) (3.9012,0.18) (3.9631,0.186) (4.025,0.192) (4.0869,0.1982) (4.1488,0.2044) (4.2108,0.2108) (4.2727,0.2173) (4.3346,0.2239) (4.3965,0.2306) (4.4585,0.2374) (4.5204,0.2443) (4.5823,0.2513) (4.6442,0.2585) (4.7062,0.2657) (4.7681,0.2731) (4.83,0.2806) (4.8919,0.2882) (4.9538,0.2959) (5.0158,0.3037) (5.0777,0.3117) (5.1396,0.3198) (5.2015,0.328) (5.2635,0.3363) (5.3254,0.3447) (5.3873,0.3533) (5.4492,0.362) (5.5112,0.3708) (5.5731,0.3797) (5.635,0.3888) (5.6969,0.398) (5.7588,0.4073) (5.8208,0.4167) (5.8827,0.4263) (5.9446,0.436) (6.0065,0.4459) (6.0685,0.4559) (6.1304,0.466) (6.1923,0.4763) (6.2542,0.4867) (6.3162,0.4972) (6.3781,0.5079) (6.44,0.5187) (6.5019,0.5297) (6.5638,0.5408) (6.6258,0.5521) (6.6877,0.5635) (6.7496,0.575) (6.8115,0.5867) (6.8735,0.5986) (6.9354,0.6106) (6.9973,0.6228) (7.0592,0.6352) (7.1212,0.6477) (7.1831,0.6603) (7.245,0.6732) (7.3069,0.6862) (7.3688,0.6993) (7.4308,0.7127) (7.4927,0.7262) (7.5546,0.7398) (7.6165,0.7537) (7.6785,0.7677) (7.7404,0.782) (7.8023,0.7964) (7.8642,0.811) (7.9262,0.8257) (7.9881,0.8407) (8.05,0.8559)};
\draw[glowblue,line width=1.1pt] (9.54,1.56) to (10.1,1.56);
\node[anchor=west] at (10.18,1.56) {Sign correlation};
\draw[glowgold,line width=1.1pt] (9.54,1.02) to (10.1,1.02);
\node[anchor=west] at (10.18,1.02) {Relative entropy};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 24.}} Correlated Gaussian signs. At small positive correlation the induced spin correlation (blue) is much larger than the entropy cost (gold).
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

Let $X$ be the centered vector of prepared spin means. We claim
$$\left|Tr\,J E(XX^{t}) -\varepsilon Tr\,JCAC^{t}\right| \le L\varepsilon^2 Ns^2$$
To see this, represent the degree $k$ Gaussian coefficients of coordinate $i$ by symmetric tensors $v_{ik}$ on its input block, normalized so $\sum_{k\ge1}|v_{ik}|^2=E(X_i^2)$. For standard Gaussian marginals $Z,Z'$ on distinct blocks with cross covariance $\varepsilon A_{BB'}$, the joint expectation of $e^{u^tZ-|u|^2/2}e^{v^tZ'-|v|^2/2}$ is $e^{\varepsilon u^t A_{BB'}v}$. On one block use the same Gaussian twice and replace $\varepsilon A_{BB'}$ by the identity. Comparing coefficients with degree $k$ tensors normalized using $\sqrt{k!}$ gives cross contractions $\varepsilon^k\langle v_{ik},A^{\otimes k}v_{jk}\rangle$ for different blocks, with different degrees orthogonal. Completeness follows from uniqueness of the Gaussian-weighted Laplace transform. Put $w_i=(LI-J)^{1/2}e_i$. Then $\|\sum_i w_i\otimes v_{ik}\|^2=L\sum_i\|v_{ik}\|^2$ since different blocks have orthogonal tensor spaces and within a block the $w_i$ are orthogonal. Applying $I\otimes A^{\otimes k}$ to this sum and pairing against itself gives the negative exchange coefficient before multiplication by $\varepsilon^k$. Same-block terms vanish since $A$ has zero diagonal blocks. Summing for $k\ge2$ gives the estimate, independently of the negative edge of $J$.

Internal energies agree. Using the exchange gain and entropy cost, put $K_0=Ls^2/2+Tm_*$ and obtain
$$\Delta\ge\varepsilon t^2\alpha/4-K_0\varepsilon^2 \ge \frac{t^2\alpha}8\min\left(\frac12,\frac{t^2\alpha}{8K_0}\right)$$
at $\varepsilon$ equal to the indicated minimum. This argument applies to either branch of the proof.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Lower scale]\label{blk-b}
If some optimizer admits spread $b$, there are constants $c,C>0$ depending only on $b,d_0,S,T,L,D_*$ with
$$\Delta\ge c\alpha^2\exp(-C/\alpha)$$
For fixed $D_*>0$ there exist diagonal Ising examples of spread one with $\alpha\downarrow0$ and $\Delta\le C'\alpha\exp(-c'/\alpha)$, $c'>0$. In particular the exponent scale $1/\alpha$ is optimal in this class.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
In the \hyperlink{blk-det}{singular value estimate} we may use $m_*=2^bD^2$. Since $\alpha\le qL$ and $t\le g$, the \hyperlink{blk-gain}{pressure estimate} gives the lower bound with $C=32LB$ and
$$c=\frac{g^4}8\min\left(\frac1{2g^2qL},\frac1{8K_0}\right)$$
\hypertarget{blk-ex}{}For sharpness take $2$ equal blocks with $r$ active pairs of matching sites, exchange $L$ on each pair and no other exchange. Then $\alpha=Lr/N$. Apply fields of strength $h=D_*N/(2r)$ favoring the positive spin on each active site and none elsewhere. This uses exactly the incidence budget. The optimizer is diagonal after dephasing. Take as trial product all positive active spins and independent uniform idle spins. The exact partition function of a pair, divided by its all-positive contribution, gives
$$\Delta\le\frac{T\alpha}{L} \log\left(1+2e^{-(2h+2L)/T}+e^{-4h/T}\right) \le\frac{3T\alpha}{L}\exp(-D_*L/(T\alpha))$$
Let $r/N$ tend to zero. This proves the asserted obstruction to any substantially larger lower modulus.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Active density $r/N$} & \textcolor{glowblue}{$h$} & \textcolor{glowblue}{$\alpha$} & \textcolor{glowblue}{Upper estimate}\\
\hline
$1/4$ & $2$ & $1/4$ & $1.37\cdot10^{-2}$\\
\hline
$1/8$ & $4$ & $1/8$ & $1.26\cdot10^{-4}$\\
\hline
$1/12$ & $6$ & $1/12$ & $1.54\cdot10^{-6}$\\
\hline
$1/16$ & $8$ & $1/16$ & $2.11\cdot10^{-8}$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 13.}} Concentrating the field on a few active pairs at $D_*=L=T=1$. The last column is $3\alpha e^{-1/\alpha}$ rounded to $3$ significant digits.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

A useful special case of the theorem allows entangling circuits applied to diagonal Gibbs densities. The condition concerns the optimizing energies, including the induced fields. A diagonalization of the internal terms alone need not diagonalize those fields. A guaranteed example uses Ising $Z$ spins and internal products of Pauli $X$ on disjoint pairs. The field perturbation is a sum of one-site $Z$ terms. Each effective pair is diagonalizable by a $2$-site gate for every field, so $b=2$ works regardless of optimality or uniqueness of the zero-field state. The mixed $2$-site terms need not commute with the exchange.

\Needspace{6\baselineskip}
\section{General block optimizers}\label{blk-gen}

The optimizer inside one block can have eigenvectors involving every site in the block. The price of a change at a single site is still controlled by commutators with the effective energy. In its eigenbasis such a commutator multiplies each transition amplitude by the corresponding energy difference. This gives a way to remove very high frequencies without requiring a product eigenbasis.

We give a second construction with no restriction on the eigenbasis of a block. $2$ energy filters with different widths control a signed replacement test. A noisy measurement and a polynomial in its transition kernel realize this test by a positive preparation. All constants here depend on the fixed spin system. Use $b_0=\max_a\|S^a\|$, $l=2q$, $F_0=2qb_0$ and the same duals as in the \hyperlink{blk-budget}{field estimate}. Set
$$C_0=d_0\max_a\|D_a\|_1\sqrt{2l},\qquad c_0=F_0 C_0\sqrt q, \qquad v_*=16qLV/\alpha$$
Here $\|\cdot\|_1$ denotes trace norm. Use coordinates on sites with $v_x\le v_*$, with projection $Q$. This omits at most $\alpha N/(16L)$ coordinates. Define
$$\begin{aligned}
 k(u)&=c_k\left(\frac{\sin(u/4)}{u/4}\right)^4,
 &\int k(u)\,du&=1,\qquad m_1=\int |u|k(u)\,du,\\
 B_0&=c_k\int\min(1,4/|u|)^4\,du,
 &r&=\max\{1,96Lc_0m_1\sqrt{Vv_*}/\alpha\},\\
 r'&=B_0 r e^{r/2},
 &m_0&=\left\lceil(96Lc_0B_0^2/\alpha)^2e^{(r+r')/2}\right\rceil
\end{aligned}$$
All integrals are on the real line. The removable value at zero is understood. In the \hyperlink{blk-gain}{pressure estimate} we take
$$m_*=q,\qquad t=\frac{\gamma b_0}{4(2^{m_0}-1)}$$
for the input dimension factor and the singular value threshold, respectively.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (10.36,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,1.07) to (10.36,1.07);
\node[anchor=east] at (-0.025,1.07) {$0.5$};
\draw[black!17] (0,2.14) to (10.36,2.14);
\node[anchor=east] at (-0.025,2.14) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$-8\pi$};
\draw[black!55] (2.59,0) to (2.59,-0.065);
\node[anchor=north] at (2.59,-0.07) {$-4\pi$};
\draw[black!55] (5.18,0) to (5.18,-0.065);
\node[anchor=north] at (5.18,-0.07) {$0$};
\draw[black!55] (7.77,0) to (7.77,-0.065);
\node[anchor=north] at (7.77,-0.07) {$4\pi$};
\draw[black!55] (10.36,0) to (10.36,-0.065);
\node[anchor=north] at (10.36,-0.07) {$8\pi$};
\draw[black!55] (0,0) to (10.36,0);
\draw[black!55] (0,0) to (0,2.14);
\node[anchor=west] at (10.38,0) {$u$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0) (0.0345,0) (0.0691,0) (0.1036,0) (0.1381,0) (0.1727,0) (0.2072,0) (0.2417,0) (0.2763,0) (0.3108,0) (0.3453,0) (0.3799,0.0001) (0.4144,0.0001) (0.4489,0.0001) (0.4835,0.0002) (0.518,0.0002) (0.5525,0.0003) (0.5871,0.0004) (0.6216,0.0005) (0.6561,0.0006) (0.6907,0.0007) (0.7252,0.0009) (0.7597,0.001) (0.7943,0.0012) (0.8288,0.0014) (0.8633,0.0016) (0.8979,0.0018) (0.9324,0.002) (0.9669,0.0023) (1.0015,0.0025) (1.036,0.0027) (1.0705,0.003) (1.1051,0.0032) (1.1396,0.0035) (1.1741,0.0037) (1.2087,0.0039) (1.2432,0.0041) (1.2777,0.0043) (1.3123,0.0044) (1.3468,0.0045) (1.3813,0.0046) (1.4159,0.0047) (1.4504,0.0048) (1.4849,0.0048) (1.5195,0.0047) (1.554,0.0047) (1.5885,0.0046) (1.6231,0.0045) (1.6576,0.0043) (1.6921,0.0041) (1.7267,0.0039) (1.7612,0.0037) (1.7957,0.0034) (1.8303,0.0032) (1.8648,0.0029) (1.8993,0.0026) (1.9339,0.0023) (1.9684,0.002) (2.0029,0.0018) (2.0375,0.0015) (2.072,0.0013) (2.1065,0.001) (2.1411,0.0008) (2.1756,0.0007) (2.2101,0.0005) (2.2447,0.0004) (2.2792,0.0003) (2.3137,0.0002) (2.3483,0.0001) (2.3828,0.0001) (2.4173,0) (2.4519,0) (2.4864,0) (2.5209,0) (2.5555,0) (2.59,0) (2.6245,0) (2.6591,0) (2.6936,0) (2.7281,0) (2.7627,0.0001) (2.7972,0.0001) (2.8317,0.0002) (2.8663,0.0004) (2.9008,0.0007) (2.9353,0.0011) (2.9699,0.0016) (3.0044,0.0024) (3.0389,0.0034) (3.0735,0.0047) (3.108,0.0064) (3.1425,0.0085) (3.1771,0.0112) (3.2116,0.0145) (3.2461,0.0184) (3.2807,0.0232) (3.3152,0.0288) (3.3497,0.0355) (3.3843,0.0432) (3.4188,0.0522) (3.4533,0.0626) (3.4879,0.0744) (3.5224,0.0878) (3.5569,0.1029) (3.5915,0.1198) (3.626,0.1387) (3.6605,0.1596) (3.6951,0.1827) (3.7296,0.208) (3.7641,0.2356) (3.7987,0.2656) (3.8332,0.2981) (3.8677,0.3331) (3.9023,0.3706) (3.9368,0.4106) (3.9713,0.4532) (4.0059,0.4982) (4.0404,0.5457) (4.0749,0.5956) (4.1095,0.6478) (4.144,0.7021) (4.1785,0.7585) (4.2131,0.8168) (4.2476,0.8767) (4.2821,0.9382) (4.3167,1.001) (4.3512,1.0648) (4.3857,1.1294) (4.4203,1.1945) (4.4548,1.2598) (4.4893,1.3251) (4.5239,1.3899) (4.5584,1.4541) (4.5929,1.5172) (4.6275,1.5789) (4.662,1.639) (4.6965,1.697) (4.7311,1.7527) (4.7656,1.8057) (4.8001,1.8557) (4.8347,1.9024) (4.8692,1.9457) (4.9037,1.9851) (4.9383,2.0205) (4.9728,2.0516) (5.0073,2.0782) (5.0419,2.1003) (5.0764,2.1176) (5.1109,2.13) (5.1455,2.1375) (5.18,2.14) (5.2145,2.1375) (5.2491,2.13) (5.2836,2.1176) (5.3181,2.1003) (5.3527,2.0782) (5.3872,2.0516) (5.4217,2.0205) (5.4563,1.9851) (5.4908,1.9457) (5.5253,1.9024) (5.5599,1.8557) (5.5944,1.8057) (5.6289,1.7527) (5.6635,1.697) (5.698,1.639) (5.7325,1.5789) (5.7671,1.5172) (5.8016,1.4541) (5.8361,1.3899) (5.8707,1.3251) (5.9052,1.2598) (5.9397,1.1945) (5.9743,1.1294) (6.0088,1.0648) (6.0433,1.001) (6.0779,0.9382) (6.1124,0.8767) (6.1469,0.8168) (6.1815,0.7585) (6.216,0.7021) (6.2505,0.6478) (6.2851,0.5956) (6.3196,0.5457) (6.3541,0.4982) (6.3887,0.4532) (6.4232,0.4106) (6.4577,0.3706) (6.4923,0.3331) (6.5268,0.2981) (6.5613,0.2656) (6.5959,0.2356) (6.6304,0.208) (6.6649,0.1827) (6.6995,0.1596) (6.734,0.1387) (6.7685,0.1198) (6.8031,0.1029) (6.8376,0.0878) (6.8721,0.0744) (6.9067,0.0626) (6.9412,0.0522) (6.9757,0.0432) (7.0103,0.0355) (7.0448,0.0288) (7.0793,0.0232) (7.1139,0.0184) (7.1484,0.0145) (7.1829,0.0112) (7.2175,0.0085) (7.252,0.0064) (7.2865,0.0047) (7.3211,0.0034) (7.3556,0.0024) (7.3901,0.0016) (7.4247,0.0011) (7.4592,0.0007) (7.4937,0.0004) (7.5283,0.0002) (7.5628,0.0001) (7.5973,0.0001) (7.6319,0) (7.6664,0) (7.7009,0) (7.7355,0) (7.77,0) (7.8045,0) (7.8391,0) (7.8736,0) (7.9081,0) (7.9427,0) (7.9772,0.0001) (8.0117,0.0001) (8.0463,0.0002) (8.0808,0.0003) (8.1153,0.0004) (8.1499,0.0005) (8.1844,0.0007) (8.2189,0.0008) (8.2535,0.001) (8.288,0.0013) (8.3225,0.0015) (8.3571,0.0018) (8.3916,0.002) (8.4261,0.0023) (8.4607,0.0026) (8.4952,0.0029) (8.5297,0.0032) (8.5643,0.0034) (8.5988,0.0037) (8.6333,0.0039) (8.6679,0.0041) (8.7024,0.0043) (8.7369,0.0045) (8.7715,0.0046) (8.806,0.0047) (8.8405,0.0047) (8.8751,0.0048) (8.9096,0.0048) (8.9441,0.0047) (8.9787,0.0046) (9.0132,0.0045) (9.0477,0.0044) (9.0823,0.0043) (9.1168,0.0041) (9.1513,0.0039) (9.1859,0.0037) (9.2204,0.0035) (9.2549,0.0032) (9.2895,0.003) (9.324,0.0027) (9.3585,0.0025) (9.3931,0.0023) (9.4276,0.002) (9.4621,0.0018) (9.4967,0.0016) (9.5312,0.0014) (9.5657,0.0012) (9.6003,0.001) (9.6348,0.0009) (9.6693,0.0007) (9.7039,0.0006) (9.7384,0.0005) (9.7729,0.0004) (9.8075,0.0003) (9.842,0.0002) (9.8765,0.0002) (9.9111,0.0001) (9.9456,0.0001) (9.9801,0.0001) (10.0147,0) (10.0492,0) (10.0837,0) (10.1183,0) (10.1528,0) (10.1873,0) (10.2219,0) (10.2564,0) (10.2909,0) (10.3255,0) (10.36,0)};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 25.}} The time kernel $k(u)/k(0)$. Its first zeros occur at $u=\pm4\pi$, and its fourth-power tail gives a finite first absolute moment.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

The spread condition limits the number of sites on which a single spin can act after diagonalization. If this number grows with the block size, a noisy measurement still gives a lower bound uniform in $N$, at the cost of a weaker dependence on $\alpha$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[No diagonalization assumption]\label{blk-c}
Even without the spread assumption, $\Delta$ has a uniform positive lower bound whenever $\alpha$ stays bounded away from zero. In particular there is a constant $C>0$ depending only on $d_0,S,T,L,D_*$ such that
$$\Delta\ge\exp\{-\exp(\exp(C\alpha^{-3/2}))\}$$
for all sufficiently small $\alpha>0$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Within a block write $\omega$ for its Gibbs state and $G$ for its effective energy. At each site use the measurement with fine effects $M^0_{a,\sigma}=(I+\sigma S^a/b_0)/l$, $\sigma=\pm1$. Apply the classical transition $L_{ry}=\mathbf1_{r=y}/2+1/(2l)$ independently at each site, obtaining effects $M_y=(I+\sigma S^a/(2b_0))/l$. Write $R,Y$ for the $2$ outcome strings, $M(y)$ for the tensor product of coarse effects and $p(y)=Tr\,\omega M(y)$. The estimator $F_{x,a}=F_0\sigma_x\mathbf1_{a=a_x}$ obeys $O_{F_i}=S_i$ for $O_w=\sum_y w(y)M(y)$. We have $O_w^2\le O_{w^2}$ by expanding the sum of the positive matrices $(w(y)I-O_w)M(y)(w(y)I-O_w)$. Prepare
$$\rho_y=\sqrt\omega M(y)\sqrt\omega/p(y), \qquad P(y,z)=Tr\,\rho_y M(z)$$
Then $E(\rho_Y)=\omega$. For real test functions $w$, cyclicity gives reversibility for $p$, with $\langle w,Pw\rangle_p=\|\omega^{1/4}O_w\omega^{1/4}\|_2^2$. Thus $P$ is self-adjoint with $0\le P\le I$.

For $i=(x,a)$ put
$$h_i'=Q_{ii}Tr(D_a M_{Y_x})/L_{R_xY_x}$$
Conditional on $R$, these local vectors are independent across sites, centered, and have $l^1$ norm at most $1/b_0$ by the dual relation. Canceling the transition at $x$ gives $E[h_i'w(Y)]=Q_{ii}Tr(D_a\otimes\omega_{\bar x}) O_w$ and $E[F(h')^{t}]=Q$. Give a Gaussian vector conditional density relative to the standard law
$$\prod_x\left(1+\frac{b_0}2\sum_a h'_{x,a} \operatorname{sgn}Z_{x,a}\right)$$
This is positive, has unconditional standard law by centering and has conditional mean $\gamma b_0 h'/2$.

We claim for each retained $i$ that
$$\begin{aligned}
 |E[h'_i w(Y)]|\le C_0\bigg[
 m_1 v_x\left(r^{-1}+ B_0 e^{r/2}/r'\right)\|w\|_{L^2(p)}
 + B_0^2e^{(r+r')/4}\langle w,Pw\rangle_p^{1/2}\bigg]
\end{aligned}$$
Use the spectral decomposition of $D_a$ to write $D_a\otimes\omega_{\bar x}$ as a signed sum of $V_0\omega V_0^*$ for one-site matrix units $V_0=|u\rangle\langle v|$ with total absolute coefficient at most $d_0\|D_a\|_1$. For $D'=O_w$ one has $\|D'V_0\sqrt\omega\|_2\le\sqrt{2l}\|w\|_{L^2(p)}$. In fact the positive matrix $V_0\omega V_0^*$ is bounded by $|u\rangle\langle u|\otimes\omega_{\bar x}$ by summing over $v$. The measurement law of that replacement is bounded by $2l p$ because the outside marginal agrees and the original conditional outcome probability at the site is at least $1/(2l)$. Apply $O_w^2\le O_{w^2}$.

Define $V_r=\int k(u)e^{\mathrm i uG/r}V_0 e^{-\mathrm i uG/r}\,du$. The commutator estimate gives $\|V_0-V_r\|\le m_1v_x/r$. For real $a$,
$$\|\omega^{-a}V_r\omega^a\|\le B_0e^{|a|r}$$
Indeed in the energy basis shift the integration variable in $k$ to $u+\mathrm i ar$. The Fourier integral at gap $z$ acquires exactly $e^{az}$ by contour translation, since the vertical end integrals vanish by fourth-power decay. The absolute value of the shifted sinc is at most $e^{|a|r/4}\min(1,4/|u|)$ by its integral formula and the sine bound. Integrating the norm proves the estimate.

In $Tr\,\omega V_0^*D'V_0$ split the left factor into $V_0-V_r$ and $V_r$ before adjointing. On the second term split the right factor into $V_0-V_{r'}$ and $V_{r'}$. The first error is bounded by $m_1 v_x\sqrt{2l}\|w\|_{L^2(p)}/r$ by Hilbert-Schmidt Cauchy-Schwarz. The second uses $\|D'V_r\sqrt\omega\|_2\le B_0 e^{r/2}\|w\|_{L^2(p)}$. Pair the last term by cyclicity with $\omega^{1/4}D'\omega^{1/4}$ and
$$(\omega^{-1/4}V_{r'}\omega^{1/4})\sqrt\omega (\omega^{1/4}V_r^*\omega^{-1/4})$$
This proves the claim.

On all blocks use the residual $F'=(I-P)^{m_0}F$, computed separately. In testing $E[F'(h')^{t}]$ against a contraction, only block diagonal tests matter by centering. Put $w=AF'$ for such a contraction $A$. The summed squared norms of its coordinates are at most $F_0^2N$ and the summed $P$ forms are at most $F_0^2N/(2m_0+1)$ by $\lambda(1-\lambda)^{2m_0}\le1/(2m_0+1)$ on $[0,1]$. On retained coordinates the sum of $v_x^2$ with multiplicities is at most $qv_*VN$. Cauchy-Schwarz and trace duality give
$$N^{-1}\|E[F'(h')^{t}]\|_1\le c_0\left[2m_1\sqrt{v_*V}/r+B_0^2e^{(r+r')/4}/\sqrt{2m_0+1}\right] \le\alpha/(32L)$$

Independently in each block choose $j=1,\ldots,m_0$ with probabilities $\binom{m_0}j/(2^{m_0}-1)$. Starting at $Y$, apply $j-1$ transitions and prepare the recovery state of the final string. Report the input as $(-1)^{j-1}Z$ and conditionally average the prepared state given that input. The Gaussian law and barycenter are unchanged by reversibility and symmetry. Since one further transition gives the spin expectation, the binomial formula gives the response
$$C=2t\left(Q-E[F'(h')^{t}]\right)$$
The left singular space below $t$, intersected with $\operatorname{ran}Q$, has dimension at most $\alpha N/(16L)$ because the transposed residual has norm at least $1/2$ on each unit vector of that intersection. Adding the omitted coordinates gives the rank bound of the \hyperlink{blk-gain}{pressure estimate}. Finally $r=O(\alpha^{-3/2})$, $r'\le e^{O(\alpha^{-3/2})}$ and $m_0\le\exp\{\exp(O(\alpha^{-3/2}))\}$. Substitution proves the stated bound.
\end{proof}

\smallskip
\noindent\textit{Uniformity and limits.} The incidence condition in these estimates is used only for the sampling loss and the effective energy budget. The determinant construction itself requires just bounded spread and a bound on the sum of the conditional log-ratio costs $h(C)$. Its estimate remains valid with any such bounds substituted directly. The uncontrolled quantity in applying this argument to a general Hamiltonian is the spread of a diagonalizing basis. A circuit with unbounded spread may make the determinant constant grow with volume. The gap between the general lower modulus and the diagonal examples remains open. The $2$-block constructions also show why a single order in $\alpha$ cannot describe all systems, even with the same $D_*=4T$ and the same spins. In particular a dimension-independent quadratic lower bound under a mean budget would contradict the concentrated-field example. The implementation \texttt{press9.py} tests the $2$ mechanisms separately. The program \texttt{mean8.py} checks the sign and transpose conventions for a related Gaussian filter and the recovery chain on $2$-qubit densities.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Exactness for growing blocks]\label{blocksF}
Fix the local dimension $d_0$, the independent traceless self-adjoint spins $S^a$, the temperature $T>0$ and the bounds $L,D_*$ on the upper exchange edge and the mean internal incidence. For arbitrary sequences of partitions with $J_{BB}=0$ we have
$$\Delta\to0\qquad\Longleftrightarrow\qquad \alpha=\frac{\|J\|_1}{2N}\to0$$
The upper order $\sqrt{\alpha}$ is sharp. If an optimizer has uniformly bounded spread, then $\Delta\ge c\alpha^2\exp(-C/\alpha)$ for $\alpha>0$, and the exponential order is sharp even for diagonal models.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The trace identity follows from $Tr\,J=0$. Theorem~\ref{blk-a} gives sufficiency. In the other direction suppose $\alpha\ge a>0$ along a subsequence. We may use $a$ throughout the general construction in place of $\alpha$. All error budgets and allowable rank losses decrease and the retained gain is still at least $t^2Na/2$ before multiplication by the covariance parameter. Thus the explicit gap from the \hyperlink{blk-gain}{pressure estimate} is bounded away from zero. Theorems~\ref{blk-a} and \ref{blk-b} give the quantitative assertions and the $2$ diagonal examples.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Bonds between blocks} & \textcolor{glowblue}{Nonzero spectrum} & \textcolor{glowblue}{$\alpha$} & \textcolor{glowblue}{Behavior of $\Delta$}\\
\hline
One fixed unit pair & $\pm1$ & $1/N$ & Zero\\
\hline
All $N/2$ unit pairs & $\pm1$ each $N/2$ times & $1/2$ & Bounded below\\
\hline
All pairs, weight $1/N$ & $\pm1/2$ & $1/(2N)$ & Zero\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 14.}} Comparison on $2$ equal blocks of scalar spins. The last row uses every crossing between the two blocks. Only the matching has a positive density of independent modes.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Separate assumptions for the $2$ directions]\label{tail-block}
Drop the incidence bound in Theorem~\ref{blocksF}. Sufficiency still holds if
$$\lim_{\theta\downarrow0}\limsup_N N^{-1}\sum_{e:\,|e|\ge2}\min(1,\theta|e|)\|K_e\|=0$$
For necessity it suffices that for some choice of optimizers, with $u_x$ the supremum of $\|[G_{B(x)},V]\|$ over one-site contractions at $x$,
$$\lim_{u_*\to\infty}\limsup_N N^{-1}\#\{x:u_x>u_*\}=0$$
The $2$ assumptions can be used separately.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For the first assertion retain the union bound before estimating by incidence, pass to the upper limit at fixed $\theta$ and then let $\theta$ decrease to zero. For the second work on a subsequence $\alpha\ge a>0$. Choose $u_*\ge1$ so large that omitting the sites with $u_x>u_*$ eventually discards at most $aN/(16L)$ spin coordinates. Use $v_x=u_x$ on the retained sites and take $V=v_*=u_*$ in the filter parameters. Only the retained commutators enter the signed tests, and their squared sum with multiplicity is bounded by $qu_*^2N$. The proof with $a$ in place of $\alpha$ now gives a fixed positive gap.
\end{proof}

For instance, one may have disjoint internal pairs with strengths $j$ and counts $[ cN/j^3]$ with small fixed $c$. The mean incidence is bounded but at each fixed threshold a positive fraction remains above it. Adding a bounded-strength chain within each block and a bounded operator on every entire block preserves the mean bound.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0839,0) rectangle (0.6789,2);
\node[] at (0.3814,-0.27) {$1$};
\fill[glowblue] (0.8468,0) rectangle (1.4418,0.25);
\node[] at (1.1443,-0.27) {$2$};
\fill[glowblue] (1.6096,0) rectangle (2.2047,0.0741);
\node[] at (1.9071,-0.27) {$3$};
\fill[glowblue] (2.3725,0) rectangle (2.9675,0.0312);
\node[] at (2.67,-0.27) {$4$};
\fill[glowblue] (3.1353,0) rectangle (3.7304,0.016);
\node[] at (3.4329,-0.27) {$5$};
\fill[glowblue] (3.8982,0) rectangle (4.4932,0.0093);
\node[] at (4.1957,-0.27) {$6$};
\fill[glowblue] (4.6611,0) rectangle (5.2561,0.0058);
\node[] at (4.9586,-0.27) {$7$};
\draw[black!53] (0,0) to (5.34,0);
\node[] at (2.67,2.32) {Pair counts};
\fill[glowgold] (6.9739,0) rectangle (7.5689,2);
\node[] at (7.2714,-0.27) {$1$};
\fill[glowgold] (7.7368,0) rectangle (8.3318,0.5);
\node[] at (8.0343,-0.27) {$2$};
\fill[glowgold] (8.4996,0) rectangle (9.0947,0.2222);
\node[] at (8.7971,-0.27) {$3$};
\fill[glowgold] (9.2625,0) rectangle (9.8575,0.125);
\node[] at (9.56,-0.27) {$4$};
\fill[glowgold] (10.0253,0) rectangle (10.6204,0.08);
\node[] at (10.3229,-0.27) {$5$};
\fill[glowgold] (10.7882,0) rectangle (11.3832,0.0556);
\node[] at (11.0857,-0.27) {$6$};
\fill[glowgold] (11.5511,0) rectangle (12.1461,0.0408);
\node[] at (11.8486,-0.27) {$7$};
\draw[black!53] (6.89,0) to (12.23,0);
\node[] at (9.56,2.32) {Weighted counts};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 26.}} Pair strengths $j$ and limiting counts divided by $cN$. Weighting by $j$ changes $j^{-3}$ to $j^{-2}$, which still has a summable tail.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

The criterion of Theorem~\ref{blocksF} extends to a fixed list for which the one-site mean body contains a ball of radius $\delta>0$ around zero. In fact the field budget needs only that ball. The trace-centered spins are independent, since any dependence would confine all means to an affine hyperplane. Use these centered spins in the $2$ response constructions, increasing the norm constants there if needed. Keep the original energies and fields. All constant shifts drop out of the first Gaussian coefficients and all terms linear in a site mean cancel since the marginals are unchanged. This proves the assertion, also for singleton blocks. Conversely if $S^1=S^2$ the difference direction at each site vanishes. Unit exchange coupling only such unit difference directions in disjoint pairs has $\alpha=1/2$ but $\Delta=0$.

\smallskip
\noindent\textit{An upper bound with growing spin spaces.} For site-dependent lists, put $s_x^2=\sum_a\|S_x^a\|^2$ and $D_s=\bigoplus_x s_x^2 I_{q_x}$, with $q_x$ the number of spins there. No dimension or spectral bound is needed for
$$\begin{aligned}
 2N\Delta&\le 4\sum_{e:\,|e|\ge2}\min(1,\theta |e|)\|K_e\|+(2\theta-\theta^2)L_s+\frac{1-\theta}{\theta}B_s,\\
L_s&=\max_{G\ge0,\ Tr\,G_{xx}\le s_x^2}Tr\,JG,\qquad
 B_s=Tr(D_s^{1/2}JD_s^{1/2})_+
\end{aligned}$$
Indeed sampling with the local norm weights, skipping zero components and using the zero estimator on empty lists, gives $E(\Gamma')\le(1-\theta)D_s/\theta$. The covariance $\Gamma$ is feasible in the maximum. Factoring the second covariance on the support of $D_s$ through a positive contraction proves the inequality. For arbitrary internal terms one may also sample whole blocks, treating each block as one site. With $s_x\le s$, maximal block size $b$ and $\lambda_{\max}(J)\le L$, this gives $L_s\le LNs^2$ and $B_s\le bs^2Tr\,J_+$ in the block variables. No internal term costs anything in this version. Thus $b\alpha=o(1)$ suffices with arbitrary internal energies. With singleton blocks even an isolated edge of strength $\sqrt N$ in addition to a disjoint complete graph with weights $1/N$ is allowed for bounded scalar spins. Here $L_s=O(N)$ by positivity of each $2$-site minor, and $B_s=O(\sqrt N)$ by the positive spectrum.

The whole-block argument tolerates another exchange $\widetilde J$, with zero site blocks but possibly nonzero diagonal blocks relative to $\mathcal B$, as the original interaction. Assume $\lambda_{\max}(\widetilde J)\le L$ and put $\tau=Tr\,\widetilde J_+$. Absorb the diagonal part $J_0$ into the block energies. Pinching is an average of conjugations by block signs. Thus $\|J_0\|_1\le2\tau$, and $J'=\widetilde J-J_0$ has positive trace at most $2\tau$. In the bound for whole blocks, $B_s(J')\le2bs^2\tau$ and $L_s(J')\le LNs^2+2bs^2\tau$ since every diagonal block of a feasible $G$ has norm at most $bs^2$. The conclusion still holds when $b\tau=o(N)$ and the other interactions crossing the partition have total operator norm $o(N)$. Dropping these changes each pressure by $o(1)$. On boxes with diverging side lengths, cubes of side $k$ and boundary pieces cut $O(N/k)$ bounded finite-range terms of bounded incidence. If $\tau=o(N)$ choose $k\to\infty$ slowly enough that $k^{D}\tau=o(N)$ in spatial dimension $D$.

\smallskip
\noindent\textit{No dimension bound on the cells.} The signed test above used matrix units. Their number can grow too fast if the local spaces grow with $N$. A local unitary average removes this dependence, even inside blocks of unbounded size.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Growing local dimensions]\label{growth}
Allow arbitrary finite dimensions $d_x$ and lists $S_x^1,\ldots,S_x^{q_x}$ of traceless self-adjoint spins with $q_x\ge1$. Suppose for fixed $s,\kappa>0$
$$\sum_a\|S_x^a\|^2\le s^2,\qquad G_x^{\rm spin}=\left[d_x^{-1}Tr(S_x^a S_x^b)\right]_{ab}\ge\kappa I$$
Under the temperature, incidence, partition and exchange assumptions of Theorem~\ref{blocksF}, its equivalence and the bounds of Theorems~\ref{blk-a} and \ref{blk-c} hold with constants depending only on $s,\kappa,T,L,D_*$. The separate implications of Corollary~\ref{tail-block} also hold with these spin assumptions.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Set $q=\lceil s^2/\kappa\rceil$, so $q_x\le q$ by taking traces. The upper estimate was proved above. Write
$$D_x(w)=d_x^{-1}\sum_a ((G_x^{\rm spin})^{-1} w)_a S_x^a,\quad K=s/\kappa,\quad \delta=(2K)^{-1}$$
Then $D_x(w)$ has trace zero, has spin increments $w$ and satisfies $d_x\|D_x(w)\|\le K|w|$. For $|w|\le\delta$, the density $I/d_x+D_x(w)$ has largest eigenvalue at most $3/(2d_x)$ and entropy at least $\log d_x-\log(3/2)$. Therefore comparison with the product trial in the \hyperlink{blk-budget}{field estimate} costs at most $TN\log(3/2)$ in entropy, since the optimizing entropy is at most $\sum_x\log d_x$. In the definition of $V$ replace $\log d_0$ by $\log(3/2)$. This gives the required dimension-free commutator budget.

Use the measurement of Section~\ref{blk-gen} with $b_0=s$, $l=2q$, adjoining zero operators for missing labels in the measurement only. The transition remains strictly positive. Estimator and score vectors have only physical coordinates, with $D_a=D_x(e_a)$ at $x$. The score is zero at dummy outcomes. Independence conditional on the fine string, the response identity, the bound $F_0=2qs$ and the Gaussian density are unchanged. We prove the signed test with
$$C_0=2K\sqrt{2l}$$
Write $D_a=D_a^+-D_a^-$ for the positive and negative parts. For each sign, take $V=(d_xD_a^\pm/K)^{1/2}U$ with $U$ a uniform local unitary. It suffices to use the finite family of all products of cyclic shifts and powers of the diagonal matrix of successive $d_x$-th roots of unity. Averaging phases kills off-diagonal entries and averaging shifts equalizes the diagonal. As a result
$$\|V\|\le1,\qquad E_U V\omega V^*=(D_a^\pm/K)\otimes\omega_{\bar x}$$
The right hand side has outside marginal at most $\omega_{\bar x}$ since $Tr\, D_a^\pm\le K$. With $D'=O_w$ we get
$$E_U\|D' V\sqrt\omega\|_2^2\le 2l\|w\|_{L^2(p)}^2$$
Indeed use $(D')^2\le O_{w^2}$. At each fixed outside outcome, each joint weight of the averaged replacement is at most the original outside probability, and the original joint weight is at least $1/(2l)$ times this same probability. This bound holds after averaging, which is all that is needed.

Apply the $2$ filter splittings to each such $V$ as $V_0$. In the first error average $\|D' V\sqrt\omega\|_2$ by Cauchy-Schwarz and use the uniform commutator bound for the other factor. The second error and final pairing already hold for every contraction separately. Multiplication by $K$ and summing the $2$ signs proves the asserted signed test with this $C_0$. All dimension counts in the residual and gain estimates are at most $qN$. Their bounds and the cutoff argument thus apply verbatim. For the separate necessity condition the initial field budget is again dispensable.
\end{proof}

Normalized irreducible angular momenta $S_x^a=J_x^a/\sqrt{j_x(j_x+1)/3}$ of any positive spins $j_x$ give $G_x^{\rm spin}=I_3$ by rotation symmetry and $s^2\le9$. No limiting classical spin is required. The unitary averaging identity, including entangled inputs of unequal local dimensions, is checked in \texttt{modes.py}.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Spin} & \textcolor{glowblue}{Local dimension} & \textcolor{glowblue}{$\|S_x^3\|^2$} & \textcolor{glowblue}{$\sum_a\|S_x^a\|^2$}\\
\hline
$1/2$ & $2$ & $1$ & $3$\\
\hline
$1$ & $3$ & $3/2$ & $9/2$\\
\hline
$3/2$ & $4$ & $9/5$ & $27/5$\\
\hline
$2$ & $5$ & $2$ & $6$\\
\hline
$4$ & $9$ & $12/5$ & $36/5$\\
\hline
$10$ & $21$ & $30/11$ & $90/11$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 15.}} Angular momenta after normalization by their root mean square in the trace state. The local dimension can grow without increasing the last column beyond $9$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\section{Unbounded spectral edges}

The role of the upper spectral edge in the pressure argument can be split into $2$ estimates. One controls the energy of bounded vector spins. The other controls the positive exchange lost on discarding a small number of response directions. This separation also gives sharp logarithmic exponents under moment assumptions.

Write $q_x$ for the number of spins at $x$ and take $q\ge\max_x q_x$ as in Theorem~\ref{growth}, or use the original fixed list. For $R>0$ define
$$\begin{aligned}
 \mathcal K_N&=N^{-1}\max\{Tr\,JG:
 G=G^{t}\ge0,\ Tr\,G_{xx}\le1\text{ for every site }x\},\\
 \beta_R&=N^{-1}\sum_j\min\{(\lambda_j(J))_+,R\},\qquad
 \alpha-\beta_R=N^{-1}Tr(J-RI)_+
\end{aligned}$$
The maximum exists because these constraints bound the trace of $G$ by $N$. For $J\le LI$ we have $\mathcal K_N\le L$ and $\beta_L=\alpha$. More generally, $P_+/q$ is feasible for the positive spectral projection $P_+$ of $J$, so $\alpha\le q\mathcal K_N$. For scalar spins a convenient sufficient estimate is $\mathcal K_N\le N^{-1}\sum_{x,y}|J_{xy}|$, since each feasible entry has absolute value at most one.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowgold] (0.0715,0) rectangle (0.5785,2.16);
\fill[glowgold] (0.7215,0) rectangle (1.2285,1.242);
\fill[glowgold] (1.3715,0) rectangle (1.8785,1.026);
\fill[glowgold] (2.0215,0) rectangle (2.5285,0.6588);
\fill[glowgold] (2.6715,0) rectangle (3.1785,0.4536);
\fill[glowgold] (3.3215,0) rectangle (3.8285,0.0864);
\draw[black!53] (0,0) to (3.9,0);
\node[] at (1.95,2.48) {$R=0.6$};
\fill[sea] (0.0715,0) rectangle (0.5785,0.324);
\fill[sea] (0.7215,0) rectangle (1.2285,0.324);
\fill[sea] (1.3715,0) rectangle (1.8785,0.324);
\fill[sea] (2.0215,0) rectangle (2.5285,0.324);
\fill[sea] (2.6715,0) rectangle (3.1785,0.324);
\fill[sea] (3.3215,0) rectangle (3.8285,0.0864);
\draw[black!53] (0,0) to (3.9,0);
\draw[black!50,dashed] (0,0.324) to (3.9,0.324);
\fill[glowgold] (4.8115,0) rectangle (5.3185,2.16);
\fill[glowgold] (5.4615,0) rectangle (5.9685,1.242);
\fill[glowgold] (6.1115,0) rectangle (6.6185,1.026);
\fill[glowgold] (6.7615,0) rectangle (7.2685,0.6588);
\fill[glowgold] (7.4115,0) rectangle (7.9185,0.4536);
\fill[glowgold] (8.0615,0) rectangle (8.5685,0.0864);
\draw[black!53] (4.74,0) to (8.64,0);
\node[] at (6.69,2.48) {$R=1.7$};
\fill[sea] (4.8115,0) rectangle (5.3185,0.918);
\fill[sea] (5.4615,0) rectangle (5.9685,0.918);
\fill[sea] (6.1115,0) rectangle (6.6185,0.918);
\fill[sea] (6.7615,0) rectangle (7.2685,0.6588);
\fill[sea] (7.4115,0) rectangle (7.9185,0.4536);
\fill[sea] (8.0615,0) rectangle (8.5685,0.0864);
\draw[black!53] (4.74,0) to (8.64,0);
\draw[black!50,dashed] (4.74,0.918) to (8.64,0.918);
\fill[glowgold] (9.5515,0) rectangle (10.0585,2.16);
\fill[glowgold] (10.2015,0) rectangle (10.7085,1.242);
\fill[glowgold] (10.8515,0) rectangle (11.3585,1.026);
\fill[glowgold] (11.5015,0) rectangle (12.0085,0.6588);
\fill[glowgold] (12.1515,0) rectangle (12.6585,0.4536);
\fill[glowgold] (12.8015,0) rectangle (13.3085,0.0864);
\draw[black!53] (9.48,0) to (13.38,0);
\node[] at (11.43,2.48) {$R=3.3$};
\fill[sea] (9.5515,0) rectangle (10.0585,1.782);
\fill[sea] (10.2015,0) rectangle (10.7085,1.242);
\fill[sea] (10.8515,0) rectangle (11.3585,1.026);
\fill[sea] (11.5015,0) rectangle (12.0085,0.6588);
\fill[sea] (12.1515,0) rectangle (12.6585,0.4536);
\fill[sea] (12.8015,0) rectangle (13.3085,0.0864);
\draw[black!53] (9.48,0) to (13.38,0);
\draw[black!50,dashed] (9.48,1.782) to (13.38,1.782);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 27.}} Clipping the positive exchange at $R$. The retained green part sums to $N\beta_R$. The gold excess must be controlled separately.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Truncated positive spectrum]\label{st-clip}
Keep the spin, temperature, partition and mean incidence assumptions of Theorem~\ref{growth}. Replace the upper spectral bound by $\mathcal K_N\le K$ for fixed $K>0$. Then
$$0\le\Delta\le(2D_*+Ks^2)\theta+\frac{s^2\alpha}{2\theta} \qquad(0<\theta\le1)$$
For every $R,a>0$, $\beta_R\ge a$ implies $\Delta\ge c(R,a)>0$, uniformly in the system size. In particular, if
$$\lim_{R\to\infty}\limsup_{N\to\infty}N^{-1}Tr(J-RI)_+=0$$
then $\Delta\to0$ if and only if $\alpha\to0$. For the fixed spin list of Section~\ref{block-start}, if some optimizer admits spread $b$ uniformly, there are constants $c,C>0$ independent of $N,R$ such that
$$\Delta\ge c\,\beta_R^2\exp(-C R/\beta_R)$$
whenever $\beta_R>0$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
In the proof of Theorem~\ref{blk-a} the original covariance $\Gamma$ satisfies $Tr\,\Gamma_{xx}\le s^2$. Thus $Tr\,J\Gamma\le NKs^2$. The second covariance uses only $\alpha$ and the conditional variance estimate. This gives the first assertion. Likewise $m m^{t}/s^2$ is feasible, so $m^{t}Jm\le NKs^2$. The bound $\sum_x v_x\le VN$ on effective commutators holds with $K$ in place of $L$ in the \hyperlink{blk-budget}{field estimate}, using the entropy comparison in Theorem~\ref{growth} for varying local dimensions.

Fix $0<a\le\beta_R$. The construction in Section~\ref{blk-gen} with the new budget $V$ gives a block diagonal first coefficient $C$ having at most $aN/(8R)$ left singular directions below a positive threshold $t$. Indeed use $v_*=16qRV/a$ and replace every $L/\alpha$ in the filter parameters by $R/a$. The omitted coordinates number at most $aN/(16R)$, and the trace norm residual is at most $aN/(32R)$. The singular space intersection argument adds at most $aN/(16R)$ directions. The filter and recovery depend on the exchange only through the effective energies and this budget. The input dimension bound is $m_*N=qN$. With bounded spread and fixed spins the determinant argument of the \hyperlink{blk-det}{singular value estimate} gives instead
$$t=g\exp(-8RB/a),\qquad m_*=2^bD^2$$
where $B$ is computed with the new $V$. Denote the projection on the discarded left singular directions by $\Pi_0$ and put $U=I-\Pi_0$. Both are block diagonal.

Let $P$ project onto the positive spectrum of $UJU$ on the retained space and extend it by zero on $\operatorname{ran}\Pi_0$. Write $r=\operatorname{rank}\Pi_0$. If the eigenvalues of $J$ are ordered decreasingly, the $j$th eigenvalue of this compression is at least $\lambda_{j+r}(J)$. Indeed the span of the first $j+r$ eigenvectors intersects $\operatorname{ran}U$ in dimension at least $j$. Every unit vector in the intersection has Rayleigh quotient at least $\lambda_{j+r}(J)$. Hence
$$Tr\,JP=Tr(UJU)_+ \ge \sum_{j>r}(\lambda_j(J))_+ \ge N\beta_R-rR\ge Na/2$$
Take the block diagonal contraction $D_0$ with $CD_0=tU$ as in the \hyperlink{blk-gain}{pressure estimate}. Removing the diagonal blocks of $D_0PD_0^{t}$ gives a symmetric contraction $A$ and $Tr\,JCAC^{t}\ge t^2Na/2$.

We now bound all higher Gaussian degrees without a bound on either spectral edge. In the notation of the \hyperlink{blk-gain}{pressure estimate}, let $W_k$ have columns $v_{ik}$ for all physical coordinates $i$, with each tensor embedded in the full $k$-fold tensor power of the input space. For $0<\varepsilon\le1/2$ put
$$G_0=\sum_{k\ge2} W_k^{t}W_k,\qquad G_1=\sum_{k\ge2}\varepsilon^{k-2}W_k^{t} A^{\otimes k} W_k$$
The first sum converges in trace norm by the variance identity, and so does the second by the contraction bound. The matrices $G_0\pm G_1$ are positive semidefinite. Distinct input blocks give orthogonal tensor subspaces, so $G_0$ is block diagonal. The diagonal blocks of $G_1$ vanish because those of $A$ vanish. At each site the trace of either sum $G_0\pm G_1$ on the diagonal is at most the sum of the variances of its prepared means, bounded by $s^2$. Thus $Tr\,JG_0=0$ and
$$|Tr\,JG_1|\le NKs^2$$
This bounds the exchange remainder by $NKs^2\varepsilon^2$ before the energy factor $1/2$. The entropy estimate is unchanged. With $K_0=Ks^2/2+Tm_*$ the same choice of $\varepsilon$ yields
$$\Delta\ge \frac{t^2a}{8} \min\left\{\frac12,\frac{t^2a}{8K_0}\right\}$$
This proves the uniform gap. For bounded spread take $a=\beta_R$ and use $a\le qK$, $t\le g$ to obtain the stated bound with $C=32B$. Finally, if $\alpha$ stays above some $2a>0$ on a subsequence, the tail assumption supplies a fixed $R$ for which $\beta_R\ge a$ eventually on that subsequence. This precludes $\Delta\to0$. The upper bound proves the converse by taking $\theta=\min(1,\sqrt\alpha)$ when $\alpha>0$. If $\alpha=0$, tracelessness of $J$ gives $J=0$.
\end{proof}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Sharp logarithmic scale under a moment bound]\label{st-pmoment}
In Theorem~\ref{st-clip} suppose for fixed $p>1$ and $M>0$ that $N^{-1}Tr(J_+^p)\le M$. Then the equivalence holds. In the fixed-spin, bounded-spread case one has
$$\Delta\ge c_1\alpha^2\exp\big(-C_1\alpha^{-p/(p-1)}\big) \qquad(\alpha>0)$$
For each $p>1$ the exponent $p/(p-1)$ cannot be decreased uniformly in this class when $D_*>0$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The inequality $(x-R)_+\le x^p/R^{p-1}$ for $x\ge0$ gives $\alpha-\beta_R\le M/R^{p-1}$. Take $R=(2M/\alpha)^{1/(p-1)}$ for $\alpha>0$ so that $\beta_R\ge\alpha/2$ and apply Theorem~\ref{st-clip}.

For sharpness take $2$ equal Ising blocks and $r$ disjoint cross pairs, with $u=r/N\downarrow0$ and coupling $w=u^{-1/p}$ per active pair. At each active site use a positive field $D_*/(2u)$, with no other internal terms. Then
$$\mathcal K_N=2uw,\qquad N^{-1}Tr(J_+^p)=uw^p=1,\qquad \alpha=uw=u^{(p-1)/p}$$
The first equality follows from the entry bound and the feasible all-ones matrix. The incidence is $D_*$ and the model has spread one. Comparing the partition function with all active spins positive and all idle spins uniform as in the \hyperlink{blk-ex}{concentrated field example} gives
$$\Delta\le3Tu\exp(-D_*/(Tu))$$
Since $u=\alpha^{p/(p-1)}$, every lower estimate with a smaller inverse power in the exponential and a fixed polynomial prefactor fails along this sequence. Rescaling $w$ by a fixed positive constant accommodates any prescribed positive moment bound.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Moment $p$} & \textcolor{glowblue}{Active strength $w$} & \textcolor{glowblue}{Positive weight $\alpha$} & \textcolor{glowblue}{Exponent $p/(p-1)$}\\
\hline
$3/2$ & $u^{-2/3}$ & $u^{1/3}$ & $3$\\
\hline
$2$ & $u^{-1/2}$ & $u^{1/2}$ & $2$\\
\hline
$3$ & $u^{-1/3}$ & $u^{2/3}$ & $3/2$\\
\hline
$4$ & $u^{-1/4}$ & $u^{3/4}$ & $4/3$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 16.}} Concentrated matching at active density $u$. Each row has $uw^p=1$, and the final exponent converts an inverse power of $\alpha$ to $1/u$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\noindent\textit{Boundary examples.} With just one Ising pair of strength $N$ and all remaining sites idle, $\mathcal K_N=2$ and $\alpha=1$. The all-positive pair gives $\Delta\le T\log(4)/N$, so the semidefinite bound alone cannot ensure necessity. A single quantum pair of the same strength coupling $3$ Pauli components antiferromagnetically also has $\beta_R\to0$ for fixed $R$ and $\mathcal K_N\le2$. Its Hamiltonian $N\sum_{a=1}^3\sigma^a\otimes\sigma^a$ has singlet energy $-3N$ and triplet energy $N$, by the identity $\sum_a\sigma^a\otimes\sigma^a=2\,\mathrm{Swap}-I$. A product across the pair has energy at least $-N$ by the Bloch ball bound. With singleton blocks the gap is therefore at least $2-T\log(4)/N$. Truncation alone cannot characterize both directions.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.12pt] (0,1.02) to (2.74,1.02);
\node[anchor=east] at (-0.16,1.02) {$-1$};
\filldraw[glowblue] (0.89,1.02) circle (0.101);
\filldraw[glowblue] (1.36,1.02) circle (0.101);
\draw[glowblue,line width=1.12pt] (0,2.04) to (2.74,2.04);
\node[anchor=east] at (-0.16,2.04) {$1$};
\filldraw[glowblue] (0.89,2.04) circle (0.101);
\filldraw[glowblue] (1.36,2.04) circle (0.101);
\draw[glowgold,line width=1.23pt] (3.1,1.02) to (4.54,1.02);
\node[] at (2.25,-0.42) {Ising pair};
\draw[glowblue,line width=1.12pt] (6.35,0) to (9.09,0);
\node[anchor=east] at (6.19,0) {$-3$};
\filldraw[glowblue] (7.24,0) circle (0.101);
\draw[glowblue,line width=1.12pt] (6.35,2.04) to (9.09,2.04);
\node[anchor=east] at (6.19,2.04) {$1$};
\filldraw[glowblue] (7.24,2.04) circle (0.101);
\filldraw[glowblue] (7.71,2.04) circle (0.101);
\filldraw[glowblue] (8.18,2.04) circle (0.101);
\draw[glowgold,line width=1.23pt] (9.45,1.02) to (10.89,1.02);
\node[] at (8.6,-0.42) {Pauli pair};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 28.}} Pair energies divided by $N$. Blue points count the states at each energy. Gold marks the lowest product energy, which misses the Pauli singlet by $2$ in these units.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

Conversely, let $N$ be even and add a unit perfect matching to the Ising exchange $N^{-1/2}(\mathbf1\mathbf1^{t}-I)$, using singleton blocks and no fields. On the pair-constant subspace orthogonal to $\mathbf1$ the eigenvalue is $1-N^{-1/2}$ with multiplicity $N/2-1$. The uniform mode has eigenvalue $1+(N-1)/\sqrt N$ and pair differences have eigenvalue $-1-N^{-1/2}$. Thus $\alpha\to1/2$, the positive tail condition holds, and $\mathcal K_N\to\infty$ by the all-ones test. Relative to the all-positive configuration, flipping $k\le N/2$ spins costs at least $2k(N-k)/\sqrt N\ge k\sqrt N$, since cutting a matching edge can only raise the cost. Spin reversal and the binomial formula imply
$$0\le\Delta\le T\log(2)/N+T\log(1+e^{-\sqrt N/T})\to0$$
Thus the tail condition alone also fails to ensure necessity.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Subspace} & \textcolor{glowblue}{Dimension} & \textcolor{glowblue}{Eigenvalue at $N=16$}\\
\hline
Uniform & $1$ & $19/4$\\
\hline
Pair constants of zero sum & $7$ & $3/4$\\
\hline
Pair differences & $8$ & $-5/4$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 17.}} Perfect matching in a complete ferromagnet of weight $1/\sqrt N$. The growing top mode can force near alignment even in the presence of the many other positive eigenvalues.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

The program \texttt{pressure\_check.py} tests finite compressions entering this argument.

\section{Propagation and the lower bound}

A locality estimate for the effective real-time dynamics can replace the assumption on a diagonalizing circuit. The exchange between the cells of the partition can still be dense. We give a construction using a sign attached to the first jump of a stationary quantum channel. No mixing estimate is required.

Take first a chain as one block. A short pulse at one end changes nearby observables more strongly than distant ones if the internal dynamics are local. We need a quantitative statement about this decay for the optimizing Hamiltonian, which includes the fields induced by all other blocks. The distance here is internal to the chain. Cross couplings can still join arbitrary pairs of sites.

Use the hypotheses of Theorem~\ref{st-clip}, including the varying dimensions and Gram lower bound of Theorem~\ref{growth}. Take $R>0$, $a=\beta_R>0$ and $z=1+R/a$. Equip each block with a metric $d(\cdot,\cdot)$, with distinct points at distance at least one and balls of radius $l$ containing at most $C(1+l)^D$ sites. Set $w_m(x,y)=(1+d(x,y))^{-m}$. Write $\tau_t(A)=e^{itG_B}A e^{-itG_B}$ within a block and
$$\partial_y A=\sup_{U_y}\|[U_y,A]\|$$
over one-site unitaries. Suppose at one optimizer, for each $m\ge1$,
\hypertarget{pulse-lr}{}
$$\partial_y\tau_t(A_x)\le C_m w_m(x,y) (1+z|t|)^{p_m}\|A_x\|$$
for every one-site operator and real time. The constants in this hypothesis are uniform. The argument uses only finitely many exponents, depending on $D$.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Distance $d$} & \textcolor{glowblue}{$0$} & \textcolor{glowblue}{$1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$}\\
\hline
$w_2$ & $1$ & $1/4$ & $1/9$ & $1/16$ & $1/25$ & $1/36$\\
\hline
$w_4$ & $1$ & $1/16$ & $1/81$ & $1/256$ & $1/625$ & $1/1296$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 18.}} Spatial weights of the propagation bound on a chain. Two sites occur at each positive distance from a fixed center in the infinite chain.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Propagation in place of spread]
Under these assumptions, uniformly over $N$ and $R$,
$$\Delta\ge c\,a^2\exp(-C R/a)$$
In particular the logarithmic scales of Theorem~\ref{blk-b} and Corollary~\ref{st-pmoment} hold without a diagonalization assumption for finite-range internal interactions on lattices of polynomial growth with uniformly bounded multisite norm incidence. The one-site terms and induced fields need only the previous mean budgets. Both exponential powers are sharp when $D_*>0$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For the finite-range assertion it even suffices that $\max_x\sum_{e\ni x,\,|e|>1}\|K_e\|\le C z$ with a uniform range bound. Indeed move the on-site terms into the interaction picture. The time-dependent multisite terms retain their supports and norms. The finite-range Lieb-Robinson estimate of Nachtergaele, Sims and Young \cite{NSY} gives a bound by $C\exp(cz|t|-c'd(x,y))\|A_x\|$ for the commutator, with constants uniform in the one-site terms. In the usual path expansion the $n$th term is bounded by $C(c''z|t|)^n/n!$ for unit observables since each next interaction must overlap the preceding bounded-size support. A chain reaching $y$ requires $n$ at least the distance divided by the range. Weighting each step by a fixed exponential gives the stated bound. Use the trivial estimate $2\|A_x\|$ up to distance $2cz|t|/c'$ and exponential decay beyond it to obtain \hyperlink{pulse-lr}{the propagation bound}. For the bounded-edge conclusion take $R=L$. For the moment conclusion use the same $R$ as in Corollary~\ref{st-pmoment}. The sharp examples there and in the \hyperlink{blk-ex}{concentrated field example} have only one-site internal terms.

The construction uses the idea of filtered jump operators and their thermal adjoints as in Ding, Li and Lin \cite{DLL}. The recent work of Ji and Wang \cite{JW} uses filtered gradients in a proof of strong convexity for local Gibbs families. Our objective is a simultaneous random preparation with exactly the specified barycenter. A lower bound on an equilibrium susceptibility alone would not supply such a preparation or account for exchange without spatial locality.

All maps on matrices will be written on observables unless the subscript $*$ indicates the trace dual. The constants may depend on the fixed budgets and the data of \hyperlink{pulse-lr}{the propagation bound}. Write $M$ for a bound of the form $C e^{Cz}$, enlarged a finite number of times independently of the block sizes. We first construct local generators indexed by physical coordinates $j=(x,b)$.

\smallskip
\noindent\textit{A filtered reset.} Retain all coordinates at sites with $v_x\le v_*=1+16qV R/a$, using the effective budget in Theorem~\ref{st-clip}. At most $aN/(16R)$ coordinates are omitted. Call the coordinate projection $Q$. At a retained site, use $D_x(e_b)$ from Theorem~\ref{growth}, its positive and negative parts $D^\pm$, and $K'=s/\kappa$. For the finite uniform unitary average used there set
$$V_\pm=(d_xD^\pm/K')^{1/2}U, \qquad E_U V_\pm \rho V_\pm^* =(D^\pm/K')\otimes\rho_{\bar x}$$
These contractions allow a dimension-independent implementation. For an operator $W$ put
$$\mathcal D_W(A)= W^*AW-\tfrac12(W^*WA+AW^*W)$$
The map $K'E_U(\mathcal D_{V_+}-\mathcal D_{V_-})$ sends each spin $S_i$ to $\delta_{ij} I$. Indeed the averaged difference of effects is zero by tracelessness and the signed reset uses the spin dual.

Take an even real Schwartz kernel $k$ with integral one whose Fourier transform is smooth and supported in $[-1,1]$. Use $r=A_0 z$ with $A_0$ a sufficiently large fixed constant and set
$$W_\pm=\int k(t)\tau_{t/r}(V_\pm)\,dt,\qquad \Psi_j=K'E_U(\mathcal D_{W_+}-\mathcal D_{W_-})$$
The uniform bounds $\|W_\pm\|\le\|k\|_1$ and $\|W_\pm-V_\pm\|\le C v_*/r$ follow by integration and the commutator budget. Also $\partial_y W_\pm\le C_m' w_m(x,y)$ by \hyperlink{pulse-lr}{the propagation bound}, uniformly for $A_0\ge1$. For retained coordinates we obtain, for fixed $\delta>0$ on taking $A_0$ large enough,
\hypertarget{pulse-reset}{}
$$\sum_i\|\Psi_j(S_i)-\delta_{ij}I\|\le\delta$$
Indeed on a fixed ball use the norm error. Outside use $2\mathcal D_W(A)=W^*[A,W]+[W^*,A]W$ and sum the tails with $m>D+1$. Every self-adjoint contraction is the average of $2$ unitaries by scalar functional calculus, so the same commutator bounds apply to spins after scaling. For omitted coordinates use zero generators.

\smallskip
\noindent\textit{An invariant channel with a signed part.} In the block write $\omega=e^{-G_B}/Tr\,e^{-G_B}$. For each $W=W_\pm$ and unitary choice include the $3$ jumps $I,W,W^*W$, with weight $K'$ times the averaging probability, and their partners $L^\natural=\sqrt\omega L^*\omega^{-1/2}$ with the same weights. Let $\mathcal J(A)$ be the weighted sum of the terms $L^*AL$, and write $E=\mathcal J(I)$. Both $\mathcal J\pm\Psi_j$ are completely positive. Indeed the jump coefficient matrix for adding or subtracting $\mathcal D_W$ on this triple has middle diagonal $1\pm1$, outside diagonals one and outside off-diagonal entries $\mp1/2$. This is positive semidefinite in either case. The partners give $\mathcal J_*(\omega)=\sqrt\omega E\sqrt\omega$ by pairing.

In an energy basis with energies $g_l$ define
$$X_{lh}=\frac{E_{lh}}{1+\exp((g_l-g_h)/2)},\qquad \mathcal L_j(A)=\mathcal J(A)-X^*A-AX$$
Then $X+X^*=E$ and $X\sqrt\omega=\sqrt\omega X^*$. It follows that $\mathcal L_j(I)=0$ and $(\mathcal L_j)_*(\omega)=0$. For $u>0$ let
$$B_t(A)=e^{-tX^*} A e^{-tX},\quad P_j=e^{u\mathcal L_j},\qquad D_j=\int_0^u B_{u-t}\Psi_j e^{t\mathcal L_j}\,dt$$
The map $e^{u\mathcal L_j}$ equals $B_u+\int_0^u B_{u-t}\mathcal J e^{t\mathcal L_j}\,dt$ by variation of constants. Iteration converges in norm and proves complete positivity. The identity is fixed. Replacing the displayed occurrence of $\mathcal J$ by $\mathcal J\pm\Psi_j$ therefore gives $2$ unital completely positive maps $P_j\pm D_j$. Only their average has to preserve $\omega$ in the state picture. For omitted coordinates take $P_j=I$ as a map and $D_j=0$.

\smallskip
\noindent\textit{Spatial estimates for the channel.} For each fixed $m$, all jumps and $X$ have norm at most $M$ and satisfy $\partial_y L,\partial_y X\le M w_m(x,y)$. Here and below a bound for a jump precedes multiplication by its averaging weight. To check this claim, in the energy basis $W$ is obtained using a frequency multiplier supported on $[-r,r]$. Each partner of $W$ can be obtained from the original adjoint by a smooth multiplier with the same support multiplied by $e^{-\nu/2}$ at energy difference $\nu$. Its inverse Fourier kernel has any fixed absolute polynomial moment bounded by $M$, by integrating by parts sufficiently many times and bounding the derivatives on the support. Products and adjoints are treated by the product rule for commutators, using $(AB)^\natural=B^\natural A^\natural$. More explicitly the evolved jumps $\tau_t(L)$ have the same spatial bounds times $(1+z|t|)^{p_m}$ by integrating \hyperlink{pulse-lr}{the propagation bound} at shifted times. The bandwidth of $E$ is at most $4r$. For $X$ multiply the displayed logistic function by a smooth cutoff equal to one on $[-4r,4r]$ and zero outside $[-5r,5r]$. The same kernel estimate applied to $\tau_t(E)$ proves the claim. The sum of all averaging weights is bounded uniformly. In particular $\|\mathcal L_j\|,\|X\|\le M$.

Here are the propagation details needed to use many channels in one block. Write $\delta_y(A)=\partial_y A$ and let $\mathcal M$ stand for $\mathcal L_j$ or $\Psi_j$. For a fixed $m>D+2$, enlarging $M$ gives
\hypertarget{pulse-m1}{}\hypertarget{pulse-m2}{}
$$\begin{aligned}
 \|\mathcal M(A)\|&\le M\sum_v w_m(x,v)\delta_v(A),\\
 \|[\operatorname{ad}_{U_y},\mathcal M](A)\|
 &\le M w_m(x,y)\sum_v w_m(x,v)\delta_v(A)
\end{aligned}$$
To verify this, order the sites by distance from $x$ and telescope by the successive normalized unitary averages on them. The final scalar is killed by both maps in the left sides, and the piece removed at site $v$ has norm at most $\delta_v(A)$ and is the identity on all earlier tensor factors. On such a piece $F$, $\mathcal M(F)$ has norm at most $M w_{2m}(x,v)\|F\|$. Indeed write the generator as a sum of the dissipators above and a commutator using $X-X^*$, and approximate their coefficients by their averages on the sites of distance at least $d(x,v)$. The required tail follows by using a larger spatial exponent than $2m+D+1$. The second map in \hyperlink{pulse-m2}{the commutator estimate} has the same distance bound on $F$, since $[U_y,F]$ also lives on the remaining factors or vanishes. It has in addition the bound $M w_{2m}(x,y)\|F\|$ by differentiating the coefficients by $[U_y,\cdot]$. Taking the geometric mean and summing proves both estimates.

Consider evolving one spin $S_i$ at site $i'$ by any ordered list of these unital semigroups, for times at most $u$ each, each coordinate used at most once. Let $d_y^*$ be the supremum of $\delta_y$ along this path. Variation of constants for the commutator with $U_y$, contractivity of the unital maps and \hyperlink{pulse-m2}{the commutator estimate} give
$$d_y^*\le 2s\mathbf1_{y=i'}+ uM q\sum_{x,v} w_m(x,y)w_m(x,v)d_v^*$$
The convolution of $2$ copies of $w_m$ is bounded by a constant times $w_m$. At least one distance is at least half the end-to-end distance and the other factor has bounded sum. Taking the maximum after division by $w_m(y,i')$ and absorbing the last term for $uM$ sufficiently small gives $d_y^*\le C w_m(y,i')$. Integration of \hyperlink{pulse-m1}{the local map estimate} also gives $\|A_i-S_i\|\le C uM$ for any intermediate observable $A_i$. Consequently
$$\delta_y(A_i-S_i)\le C\sqrt{uM}\, w_{m/2}(y,i')$$
Choose $m>2D+4$. Summing over $i$ and using \hyperlink{pulse-m1}{the local map estimate} now shows
$$\sum_i\|\Psi_j(A_i-S_i)\|\le M\sqrt u$$
with $M$ enlarged. These estimates hold also when the sequence ends in a partial step $e^{t\mathcal L_j}$ after all the later coordinates have been applied.

\smallskip
\noindent\textit{First coefficient and conversion.} Start from $\omega$ and use the channels on states in any fixed order, with independent signs $\operatorname{sgn}Z_j$ multiplying $D_j$, where the $Z_j$ are standard normals. Averaging the signs before step $j$ restores $\omega$. Averaging the later steps corresponds on observables to their ordered product $P_{>j}$. Thus the Gaussian first coefficient is
$$C_{ij}=\gamma Tr\,\omega D_j P_{>j}(S_i), \qquad \gamma=\sqrt{2/\pi}$$
In the integral for $D_j$ apply the last estimate to $A_i=e^{t\mathcal L_j}P_{>j}(S_i)$. The maps $B_{u-t}$ are contractions since $X^*+X\ge0$, and differ from the identity in operator norm on observables by at most $2u\|X\|$. Using \hyperlink{pulse-reset}{the reset estimate} and summing the column errors yields
$$\sum_i\left|C_{ij}/(\gamma u)-Q_{ij}\right| \le \delta+ M\sqrt u$$
Choose $\delta=1/8$ and $u=c_0e^{-C_0z}$ small enough for all preceding requirements and for the last bound to be at most $1/4$.

Use the direct sum over blocks. On retained rows and columns the matrix $C/(\gamma u)$ differs from the identity by an operator of induced $l^1$ norm at most $1/4$. Thus all its eigenvalues have modulus at least $3/4$, and the sum of squared singular values is at most $(5/4)^2 qN$ by the column bound. Comparing its absolute determinant with the product of singular values gives a sum of negative log parts at most $C_1N$. At threshold
$$t=\gamma u\exp(-16 C_1 R/a)$$
there are at most $aN/(16R)$ small singular values for the corresponding square compression of $C$. Passing to the full matrix cannot decrease the singular values at matching indices by the variational principle. The omitted coordinates therefore bring the total number below $t$ to at most $aN/(8R)$. Apply the compression, Gaussian covariance and entropy argument of Theorem~\ref{st-clip} with $m_*=q$. The result follows since $a\le qK$ and $t\ge c\exp(-C R/a)$.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!21] (0,2.1) to (0.93,2.1);
\filldraw[black!19] (0,2.1) circle (0.175);
\draw[black!21] (0.93,2.1) to (1.86,2.1);
\filldraw[black!19] (0.93,2.1) circle (0.175);
\draw[black!21] (1.86,2.1) to (2.79,2.1);
\filldraw[black!19] (1.86,2.1) circle (0.175);
\draw[black!21] (2.79,2.1) to (3.72,2.1);
\filldraw[black!19] (2.79,2.1) circle (0.175);
\draw[black!21] (3.72,2.1) to (4.65,2.1);
\filldraw[black!19] (3.72,2.1) circle (0.175);
\draw[black!21] (4.65,2.1) to (5.58,2.1);
\filldraw[glowblue] (4.65,2.1) circle (0.175);
\draw[black!21] (5.58,2.1) to (6.51,2.1);
\filldraw[glowgold] (5.58,2.1) circle (0.175);
\draw[black!21] (6.51,2.1) to (7.44,2.1);
\filldraw[glowblue] (6.51,2.1) circle (0.175);
\draw[black!21] (7.44,2.1) to (8.37,2.1);
\filldraw[black!19] (7.44,2.1) circle (0.175);
\draw[black!21] (8.37,2.1) to (9.3,2.1);
\filldraw[black!19] (8.37,2.1) circle (0.175);
\draw[black!21] (9.3,2.1) to (10.23,2.1);
\filldraw[black!19] (9.3,2.1) circle (0.175);
\draw[black!21] (10.23,2.1) to (11.16,2.1);
\filldraw[black!19] (10.23,2.1) circle (0.175);
\filldraw[black!19] (11.16,2.1) circle (0.175);
\node[] at (11.84,2.1) {$l=1$};
\draw[black!21] (0,1.05) to (0.93,1.05);
\filldraw[black!19] (0,1.05) circle (0.175);
\draw[black!21] (0.93,1.05) to (1.86,1.05);
\filldraw[black!19] (0.93,1.05) circle (0.175);
\draw[black!21] (1.86,1.05) to (2.79,1.05);
\filldraw[black!19] (1.86,1.05) circle (0.175);
\draw[black!21] (2.79,1.05) to (3.72,1.05);
\filldraw[black!19] (2.79,1.05) circle (0.175);
\draw[black!21] (3.72,1.05) to (4.65,1.05);
\filldraw[glowblue] (3.72,1.05) circle (0.175);
\draw[black!21] (4.65,1.05) to (5.58,1.05);
\filldraw[glowblue] (4.65,1.05) circle (0.175);
\draw[black!21] (5.58,1.05) to (6.51,1.05);
\filldraw[glowgold] (5.58,1.05) circle (0.175);
\draw[black!21] (6.51,1.05) to (7.44,1.05);
\filldraw[glowblue] (6.51,1.05) circle (0.175);
\draw[black!21] (7.44,1.05) to (8.37,1.05);
\filldraw[glowblue] (7.44,1.05) circle (0.175);
\draw[black!21] (8.37,1.05) to (9.3,1.05);
\filldraw[black!19] (8.37,1.05) circle (0.175);
\draw[black!21] (9.3,1.05) to (10.23,1.05);
\filldraw[black!19] (9.3,1.05) circle (0.175);
\draw[black!21] (10.23,1.05) to (11.16,1.05);
\filldraw[black!19] (10.23,1.05) circle (0.175);
\filldraw[black!19] (11.16,1.05) circle (0.175);
\node[] at (11.84,1.05) {$l=2$};
\draw[black!21] (0,0) to (0.93,0);
\filldraw[black!19] (0,0) circle (0.175);
\draw[black!21] (0.93,0) to (1.86,0);
\filldraw[black!19] (0.93,0) circle (0.175);
\draw[black!21] (1.86,0) to (2.79,0);
\filldraw[black!19] (1.86,0) circle (0.175);
\draw[black!21] (2.79,0) to (3.72,0);
\filldraw[glowblue] (2.79,0) circle (0.175);
\draw[black!21] (3.72,0) to (4.65,0);
\filldraw[glowblue] (3.72,0) circle (0.175);
\draw[black!21] (4.65,0) to (5.58,0);
\filldraw[glowblue] (4.65,0) circle (0.175);
\draw[black!21] (5.58,0) to (6.51,0);
\filldraw[glowgold] (5.58,0) circle (0.175);
\draw[black!21] (6.51,0) to (7.44,0);
\filldraw[glowblue] (6.51,0) circle (0.175);
\draw[black!21] (7.44,0) to (8.37,0);
\filldraw[glowblue] (7.44,0) circle (0.175);
\draw[black!21] (8.37,0) to (9.3,0);
\filldraw[glowblue] (8.37,0) circle (0.175);
\draw[black!21] (9.3,0) to (10.23,0);
\filldraw[black!19] (9.3,0) circle (0.175);
\draw[black!21] (10.23,0) to (11.16,0);
\filldraw[black!19] (10.23,0) circle (0.175);
\filldraw[black!19] (11.16,0) circle (0.175);
\node[] at (11.84,0) {$l=3$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 29.}} Balls of radius $l$ about the gold site. The number of sites in the ball grows linearly, so summable tails of spatial weights can be estimated independently of the block length.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[A quadratic estimate without a spectral tail assumption]
Suppose \hyperlink{pulse-lr}{the propagation bound} holds with $z=1$ and $\sup_x v_x$ is uniformly bounded for one choice of optimizers. Under the other assumptions of Theorem~\ref{st-clip}, one has $\Delta\ge c\alpha^2$, without uniform integrability of the positive spectrum.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Use every coordinate, take $v_*$ equal to a fixed upper bound on $v_x$ and choose $r$ a sufficiently large fixed constant. In \hyperlink{pulse-reset}{the reset estimate} one may sum over $j$ at fixed $i$ as well. The norm bound near the center and the spatial majorant outside a ball are uniform in both indices. In the propagation estimate the convolution bound gives $\|\Psi_j(A_i-S_i)\|\le M\sqrt u\,w_{m/2}(x,i')$ before summing in $i$. Its sum in $j$ is also $O(\sqrt u)$. Thus for fixed sufficiently small $u>0$ both the maximum absolute row and column sums of $C/(\gamma u)-I$ are at most $1/4$. By weighted Cauchy-Schwarz the Euclidean operator norm is at most their geometric mean. The least singular value is bounded below by $3\gamma u/4$. Use Theorem~\ref{st-clip}'s conversion with no discarded directions, so the retained positive trace is exactly $N\alpha$ and the threshold is constant. The quadratic bound follows since $\alpha\le qK$.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|}\hline
\textcolor{glowblue}{Source of the response error} & \textcolor{glowblue}{Bound}\\
\hline
Local reset & $\delta$\\
\hline
Propagation through other channels & $M\sqrt u$\\
\hline
Total absolute column error & $\delta+M\sqrt u$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 19.}} The column is scaled by $1/(\gamma u)$. Decreasing the pulse duration reduces the propagation term, while the local reset requires a separate choice of filter.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

A uniform bound on the fields is a genuine extra assumption. The single strong Ising pair can create an optimizing field that grows with its coupling. The example would contradict the quadratic bound if only the bare one-site terms were controlled.

The sharp bound above concerns dynamics obeying \hyperlink{pulse-lr}{the propagation bound}. The mean incidence hypothesis alone supplies the cutoff on $v_x$, but it gives no such propagation estimate by this proof. The optimal lower modulus over unrestricted internal interactions remains open.

The program \texttt{check6.py} tests the identities used in the response and channel estimates.

\section{Concentration on exceptional sites}

The preceding pair examples suggest separating the energetic advantage of a quantum state on a small set from the pressure on its complement. The separation requires a proof even for a star. A hub can interact with order $N$ leaves, so deleting all terms incident to it need not be a small perturbation.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!47,thick] (2.32,1.14) to (3.57,1.14);
\filldraw[glowblue] (3.57,1.14) circle (0.13);
\draw[black!47,thick] (2.32,1.14) to (2.945,2.2225);
\filldraw[glowblue] (2.945,2.2225) circle (0.13);
\draw[black!47,thick] (2.32,1.14) to (1.695,2.2225);
\filldraw[glowblue] (1.695,2.2225) circle (0.13);
\draw[black!47,thick] (2.32,1.14) to (1.07,1.14);
\filldraw[glowblue] (1.07,1.14) circle (0.13);
\draw[black!47,thick] (2.32,1.14) to (1.695,0.0575);
\filldraw[glowblue] (1.695,0.0575) circle (0.13);
\draw[black!47,thick] (2.32,1.14) to (2.945,0.0575);
\filldraw[glowblue] (2.945,0.0575) circle (0.13);
\filldraw[glowgold] (2.32,1.14) circle (0.178);
\node[] at (2.32,-0.59) {Single hub};
\draw[black!47,thick] (6.89,0) to (6.89,2.28);
\filldraw[glowblue] (6.89,0) circle (0.146);
\filldraw[glowblue] (6.89,2.28) circle (0.146);
\draw[black!47,thick] (8.27,0) to (8.27,2.28);
\filldraw[glowgold] (8.27,0) circle (0.146);
\filldraw[glowgold] (8.27,2.28) circle (0.146);
\draw[black!47,thick] (9.65,0) to (9.65,2.28);
\filldraw[glowblue] (9.65,0) circle (0.146);
\filldraw[glowblue] (9.65,2.28) circle (0.146);
\draw[black!47,thick] (11.03,0) to (11.03,2.28);
\filldraw[glowblue] (11.03,0) circle (0.146);
\filldraw[glowblue] (11.03,2.28) circle (0.146);
\node[] at (9.21,-0.59) {Disjoint pairs};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 30.}} Concentrated exchange in two geometries. Removing the gold hub loses every bond on the left. Removing the gold pair loses only its internal bond on the right.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

Keep the hypotheses of Theorem~\ref{st-clip} and first assume $d_x\le d_0$ uniformly. Write $b_N=\beta_1$. For a set of sites $C$ write $U=C^c$. Use exterior states $\eta$ that are products over the nonempty $U\cap B$, $B\in\mathcal B$. They need not be products over sites. Define an operator on $C$ and $2$ real functions by
$$H_C(\eta)=Tr_U[(I_C\otimes\eta)H],\qquad e(\eta)=\lambda_{\min}(H_C(\eta)),\qquad e_{\mathcal B}(\eta)=\min_\xi Tr\,\xi H_C(\eta)$$
where $\xi$ is a product over the nonempty $C\cap B$. Constants from the exterior are included in $H_C(\eta)$. Set
$$F(\eta)=T\mathcal S(\eta)-e_{\mathcal B}(\eta),\quad W_C=\frac1N\max_\eta\left\{ e_{\mathcal B}(\eta)-e(\eta)-\big(\max_{\eta'}F(\eta')-F(\eta)\big)\right\}$$
Thus $W_C\ge0$. A large quantum advantage at an exterior state is relevant only to the extent that it compensates for its loss in the restricted problem.

The exterior can influence the preferred state of the small system through the fields it creates. Replacing the product minimum by the true ground energy may also change the best exterior state. This is why the optimization must compare two maxima. The exterior penalty in the formula is exactly what one pays for making this change.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Small-set criterion]
If $b_N\to0$, there are sets $C=C_N$ chosen from $J$ and the internal norm incidences alone with $|C|=o(N)$ such that
$$\Delta=W_C+o(1)$$
In fact this holds for any such sets satisfying
$$N^{-1}\|J-J^{[C]}\|_1\to0,\qquad \frac{|C|}{N}\max_{x\in U}\sum_{e\ni x}\|K_e\|\to0, \qquad J^{[C]}=\Pi_C J\Pi_C$$
where $\Pi_C$ keeps the spin coordinates of $C$ and empty maxima are zero. Consequently exactness is equivalent to $b_N\to0$ and $W_C\to0$ for one such choice, equivalently for every such choice. If all the Hamiltonians are diagonal in site product bases, exactness is equivalent to $b_N\to0$ alone.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
First, $\Delta\to0$ implies $b_N\to0$ by Theorem~\ref{st-clip}. To construct $C$ when $b_N\to0$, use the dual of the semidefinite problem for $\mathcal K_N$ to find
$$D=\bigoplus_x d'_x I_{q_x}\ge J,\qquad d'_x\ge0,\qquad \sum_x d'_x\le KN$$
Here strict feasibility follows by taking a small positive scalar matrix in the primal and a large scalar bound in the dual. Alternatively, the optimal value as a function of positive site budgets is finite, concave, homogeneous and nondecreasing. At the all-ones budget a supporting supergradient $y$ has $y_x\ge0$ by monotonicity. By homogeneity its entries sum to the unnormalized optimum. Testing positive semidefinite matrices at their own site traces plus a vanishing positive allowance gives $D\ge J$.

Put $l_x=d'_x+\sum_{e\ni x}\|K_e\|$. Choose $R\to\infty$ so that $Rb_N\to0$ and $R|\{x:l_x>R\}|/N\to0$. Indeed with $z_N=b_N+1/N$, the dyadic numbers between $z_N^{-1/4}$ and $z_N^{-1/2}$ give a diverging number of options and the sum of $R|\{l_x>R\}|$ over them is at most $2\sum_x l_x$. Minimize this quantity and use $C=\{x:l_x>R\}$. Write $m=|C|$. The second limit in the statement follows. Since $J_{UU}\le RI$ and its trace vanishes, interlacing gives
$$\|J_{UU}\|_1\le 2NR b_N=o(N)$$
For $A=D-J\ge0$, factor $A_{CU}=A_{CC}^{1/2}V A_{UU}^{1/2}$ with $V$ a contraction, by applying Cauchy-Schwarz to the $2$ families of Gram vectors and restricting to the supports. The rank of $V$ is at most $qm$. Hence
$$\|J_{CU}\|_1^2\le (Tr\,A_{CC})Tr(V A_{UU}V^*) \le qKN\big(qmR+\|J_{UU}\|_1\big)=o(N^2)$$
This proves the first limit. It concerns trace norm, not the operator norm of the corresponding many-body Hamiltonian.

In either problem take an optimizer $\rho$. Up to $o(N)$ in free energy we can factor across $C$ and the exterior cells, with an unrestricted state on $C$ in the full problem and a product across $C\cap B$ in the restricted problem. We use information conditioning as in \cite{BH}, keeping the internal terms on the exterior cells and controlling those crossing the cut by their weighted incidences.

Choose $u$ uniformly on $[\theta,2\theta]$, $0<\theta<1/4$. Independently at each site select it with probability $u$. Measure the selection with a fixed informationally complete measurement at each site. For example take the mixture with recorded labels of binary tests $(I\pm W)/2$ over a basis of traceless self-adjoint contractions in each dimension. Its linear inverse on the range has bounded norm in the finitely many dimensions involved, and the site spin estimators can be taken unbiased with second moments bounded by $cI$ in real coordinate space. Constants here may depend on $d_0,s,q$. On each selected site put back its original one-site marginal independently. On the unselected part retain the conditional marginal of the sites in $C$ together, and the separate conditional marginals of the exterior cells, taking their product. If $\rho$ was a block product the conditional state still factors over the original blocks, as required. The average entropy does not decrease by the \hyperlink{blk-up}{sampling argument}, using also subadditivity for the selected sites.

Write $\Gamma$ for the initial covariance and $\Gamma'$ for the conditional covariance padded by zeros on the selection. At fixed $u$ the loss in exchange, before division by $2N$, is
$$(2u-u^2)Tr\,J\Gamma+ Tr(J-J^{[C]})E(\Gamma')$$
Indeed a pair hitting the selection loses its covariance, an untouched pair within $C$ keeps it on average, and $J$ is zero within each exterior cell. The same unbiased estimator argument as in the \hyperlink{blk-up}{sampling argument} gives $0\le E(\Gamma')\le c'I/u$. Thus the normalized loss is bounded above by
$$2\theta Ks^2+\frac{c'}{2N\theta}\|J-J^{[C]}\|_1$$
No lower spectral edge is used.

Internal terms meeting the selection cost at most $4\theta ND_*$ in expectation, and terms of size larger than $k$ cost at most $2ND_*/k$. Untouched terms wholly on one side agree on average. Consider a remaining term, with $P=e\cap C$, $Q=e\cap U$ both nonempty, $|e|\le k$. Define $Y$ as the joint classical outcomes of the product measurement on all sites in the original state, used here only for its marginal laws. For a selection $V$ avoiding $e$, the mean absolute cost of replacing the conditional joint state by the product of its conditional marginals is at most
$$c_{d_0,k}\|K_e\|\sqrt{I(Y_P:Y_Q\mid Y_V)}$$
The joint state averages to the original marginal. Measuring both states gives the joint law and the product of its marginals. Apply the tensor inverse on at most $k$ sites, the classical Pinsker inequality and Cauchy-Schwarz over the record. Pinsker here follows by grouping outcomes according to the sign of the probability difference and using the binary relative entropy second derivative bound $4$.

Write $V_C=V\cap C$ and $V_U=V\cap U$. Enlarging the first argument to $Y_C$ and removing $Y_{V_C}$ from the conditioning gives an upper bound $I(Y_C:Y_Q\mid Y_{V_U})$ by the chain rule. Let
$$g(u)=E_{V_U} I(Y_C:Y_{V_U}),\quad g'(u)=\sum_{x\in U}E_{W\subset U-\{x\}} I(Y_C:Y_x\mid Y_W)$$
The derivative identity follows by differentiating the Bernoulli probabilities one site at a time, with $W$ sampled at parameter $u$. Expand the bound for $Q$ by the chain rule in any ordering. For $x\in Q$ the preceding letters of $Q$ are now conditioned upon and the following letters are absent. Relative to the corresponding summand of $g'(u)$, this prescribes statuses of at most $k-1$ other sites, of probability at least $\theta^{k-1}$. Each conditional mutual information is $\ge0$. Dropping the probability of avoiding $e$ can only enlarge this estimate. Thus, writing $h=\max_{x\in U}\sum_{e\ni x}\|K_e\|$, the sum of the conditional informations weighted by $\|K_e\|$ and the avoidance indicators, averaged over selection and $u$, is bounded by
$$h\theta^{-k}\big(g(2\theta)-g(\theta)\big)\le c_{d_0} h\theta^{-k}|C|$$
The last bound uses the fixed finite outcome alphabet. Weighted Cauchy-Schwarz gives a normalized loss at most $c'_{d_0,k}\sqrt{D_* h |C|/(N\theta^k)}$. First send $N$ to infinity with $k,\theta$ fixed, then let $k$ grow and $\theta$ decrease. This proves both product reductions.

Finally the entropy contribution of $C$ in either reduced problem lies between zero and $T|C|\log d_0=o(N)$. Dropping it leaves the $2$ optimizations defining $W_C$. For diagonal Hamiltonians the minimum at each fixed $\eta$ is attained by a basis word on $C$, giving $W_C=0$.
\end{proof}

The conclusion still holds if the effective $H_C(\eta)$ have a block product ground state for every admissible $\eta$. This is a sufficient condition and can be weakened to a uniform $o(N)$ excess. Maximizing just the energy difference over arbitrary exterior states need not give a necessary test. The exterior pressure cost in $W_C$ avoids that step.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Isolated exceptional pair} & \textcolor{glowblue}{$e_{\mathcal B}/N$} & \textcolor{glowblue}{$e/N$} & \textcolor{glowblue}{$W_C$}\\
\hline
Ising & $-1$ & $-1$ & $0$\\
\hline
Pauli antiferromagnet & $-1$ & $-3$ & $2$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 20.}} For one strong pair across distinct blocks with all other sites idle, the exterior maximizes entropy independently of the pair. The two energy advantages give the respective limiting pressure gaps.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Negligible cuts in growing dimensions]
For the growing spaces of Theorem~\ref{st-clip}, suppose $b_N\to0$ and choose $C$ with $\|J-J^{[C]}\|_1=o(N)$ and $\sum_{e:\,e\cap C\ne\emptyset,\ e\cap U\ne\emptyset}\|K_e\|=o(N)$. Then $\Delta=W_C+o(1)$ with the $2$ minima defining the energies replaced by minima of $Tr\,\xi H_C(\eta)-T\mathcal S(\xi)$ over all densities and block products respectively. If $\sum_{x\in C}\log d_x=o(N)$ the ground-state formula remains valid. For singleton partitions the cut assumption is automatic.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Use the original spin measurements with dimension-independent second moment instead of informational completeness. Drop the mixed internal terms at twice their norm cost. The exchange and entropy comparison now works without an alphabet or dimension bound. Retaining the $2$ entropies gives the asserted formula.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|}\hline
\textcolor{glowblue}{Exceptional sites} & \textcolor{glowblue}{Local dimensions on $C$} & \textcolor{glowblue}{$\sum_{x\in C}\log d_x/N$}\\
\hline
$1$ & $2^N$ & $\log2$\\
\hline
$1$ & $N$ & $(\log N)/N$\\
\hline
$\lfloor\sqrt N\rfloor$ & $2$ & $\lfloor\sqrt N\rfloor(\log2)/N$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 21.}} Upper bounds on entropy per original site from the small set. A single cell of exponential dimension can contribute at leading order.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

The script \texttt{check6.py} constructs the signed channels for $2$ noncommuting qubits with $3$ Pauli components at each site. It checks complete positivity by Choi matrices, the Gibbs barycenter and the response by summing all $64$ sign histories, and tests the trace-norm estimate for a star. These numerical checks do not enter the proofs.

The finite compression tests in \texttt{pressure\_check.py} illustrate the truncated-spectrum argument.

\section{Local mixing and physical partitions}

We return to the block model of Section~\ref{block-start}, with fixed dimension $d_0$ and $J\le LI$. A stronger lower bound is available when maximal mixing occurs on a specified random set of sites. We write $\tau=N\alpha$ and $D_N=N^{-1}\sum_e|e|\|K_e\|$. The program \texttt{clusters.py} tests the signed expansion on $3$ qubits.

Let $\omega=\bigotimes_{B\in{\mathcal B}}\omega_B$ be one product optimizer, $m$ its means and $h=Jm$. Optimizing one factor at a time gives
$$\omega_B=\frac{e^{-K_B^*/T}}{{Tr}\, e^{-K_B^*/T}},\qquad K_B^*=\sum_{e\subset B} K_e-\sum_{x\in B}h_x\cdot S_x$$
Indeed the absent diagonal block makes the conditional objective a one-block Gibbs functional. A decomposition of $K_B^*$ into local terms $A_e$ is specified for each block. Scalar terms can be discarded. Write
$$a_x=T^{-1}\sum_{e\ni x}\|A_e\|_{{\mathrm{op}}}$$
for the total norm of the effective terms meeting site $x$, in units of temperature.

For a spin in a longitudinal field $h\ge0$, take $K^*=-h Z$. Its Gibbs density is the mixture of the completely mixed state with weight $1-\tanh(h/T)$ and the positive eigenstate of $Z$ with the remaining weight. A large field suppresses the first weight. A weak field leaves many opportunities to correlate this spin with an equally available spin in another block.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.05,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.595) to (8.05,0.595);
\node[anchor=east] at (-0.025,0.595) {$0.25$};
\draw[black!17] (0,1.19) to (8.05,1.19);
\node[anchor=east] at (-0.025,1.19) {$0.5$};
\draw[black!17] (0,1.785) to (8.05,1.785);
\node[anchor=east] at (-0.025,1.785) {$0.75$};
\draw[black!17] (0,2.38) to (8.05,2.38);
\node[anchor=east] at (-0.025,2.38) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.6833,0) to (2.6833,-0.065);
\node[anchor=north] at (2.6833,-0.07) {$1$};
\draw[black!55] (5.3667,0) to (5.3667,-0.065);
\node[anchor=north] at (5.3667,-0.07) {$2$};
\draw[black!55] (8.05,0) to (8.05,-0.065);
\node[anchor=north] at (8.05,-0.07) {$3$};
\draw[black!55] (0,0) to (8.05,0);
\draw[black!55] (0,0) to (0,2.38);
\node[anchor=west] at (8.07,0) {$a$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.38) (0.0619,2.3251) (0.1238,2.2702) (0.1858,2.2155) (0.2477,2.1609) (0.3096,2.1066) (0.3715,2.0526) (0.4335,1.9988) (0.4954,1.9455) (0.5573,1.8927) (0.6192,1.8403) (0.6812,1.7885) (0.7431,1.7373) (0.805,1.6867) (0.8669,1.6368) (0.9288,1.5876) (0.9908,1.5391) (1.0527,1.4914) (1.1146,1.4446) (1.1765,1.3986) (1.2385,1.3534) (1.3004,1.3092) (1.3623,1.2658) (1.4242,1.2234) (1.4862,1.1819) (1.5481,1.1414) (1.61,1.1018) (1.6719,1.0632) (1.7338,1.0256) (1.7958,0.989) (1.8577,0.9533) (1.9196,0.9186) (1.9815,0.8848) (2.0435,0.8521) (2.1054,0.8203) (2.1673,0.7894) (2.2292,0.7595) (2.2912,0.7305) (2.3531,0.7024) (2.415,0.6752) (2.4769,0.6489) (2.5388,0.6235) (2.6008,0.5989) (2.6627,0.5751) (2.7246,0.5522) (2.7865,0.5301) (2.8485,0.5087) (2.9104,0.4881) (2.9723,0.4683) (3.0342,0.4491) (3.0962,0.4307) (3.1581,0.413) (3.22,0.3959) (3.2819,0.3795) (3.3438,0.3637) (3.4058,0.3485) (3.4677,0.3338) (3.5296,0.3198) (3.5915,0.3063) (3.6535,0.2933) (3.7154,0.2809) (3.7773,0.2689) (3.8392,0.2575) (3.9012,0.2464) (3.9631,0.2359) (4.025,0.2257) (4.0869,0.216) (4.1488,0.2067) (4.2108,0.1978) (4.2727,0.1892) (4.3346,0.181) (4.3965,0.1731) (4.4585,0.1656) (4.5204,0.1584) (4.5823,0.1515) (4.6442,0.1448) (4.7062,0.1385) (4.7681,0.1324) (4.83,0.1266) (4.8919,0.121) (4.9538,0.1157) (5.0158,0.1106) (5.0777,0.1057) (5.1396,0.1011) (5.2015,0.0966) (5.2635,0.0923) (5.3254,0.0882) (5.3873,0.0843) (5.4492,0.0806) (5.5112,0.077) (5.5731,0.0736) (5.635,0.0703) (5.6969,0.0672) (5.7588,0.0642) (5.8208,0.0613) (5.8827,0.0586) (5.9446,0.056) (6.0065,0.0535) (6.0685,0.0511) (6.1304,0.0488) (6.1923,0.0467) (6.2542,0.0446) (6.3162,0.0426) (6.3781,0.0407) (6.44,0.0389) (6.5019,0.0371) (6.5638,0.0355) (6.6258,0.0339) (6.6877,0.0323) (6.7496,0.0309) (6.8115,0.0295) (6.8735,0.0282) (6.9354,0.0269) (6.9973,0.0257) (7.0592,0.0246) (7.1212,0.0235) (7.1831,0.0224) (7.245,0.0214) (7.3069,0.0204) (7.3688,0.0195) (7.4308,0.0186) (7.4927,0.0178) (7.5546,0.017) (7.6165,0.0162) (7.6785,0.0155) (7.7404,0.0148) (7.8023,0.0141) (7.8642,0.0135) (7.9262,0.0129) (7.9881,0.0123) (8.05,0.0118)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.38) (0.0619,2.2727) (0.1238,2.1701) (0.1858,2.0723) (0.2477,1.9788) (0.3096,1.8895) (0.3715,1.8043) (0.4335,1.7229) (0.4954,1.6452) (0.5573,1.571) (0.6192,1.5001) (0.6812,1.4325) (0.7431,1.3679) (0.805,1.3062) (0.8669,1.2473) (0.9288,1.191) (0.9908,1.1373) (1.0527,1.086) (1.1146,1.037) (1.1765,0.9902) (1.2385,0.9456) (1.3004,0.9029) (1.3623,0.8622) (1.4242,0.8233) (1.4862,0.7862) (1.5481,0.7507) (1.61,0.7168) (1.6719,0.6845) (1.7338,0.6536) (1.7958,0.6242) (1.8577,0.596) (1.9196,0.5691) (1.9815,0.5434) (2.0435,0.5189) (2.1054,0.4955) (2.1673,0.4732) (2.2292,0.4518) (2.2912,0.4315) (2.3531,0.412) (2.415,0.3934) (2.4769,0.3757) (2.5388,0.3587) (2.6008,0.3425) (2.6627,0.3271) (2.7246,0.3123) (2.7865,0.2983) (2.8485,0.2848) (2.9104,0.272) (2.9723,0.2597) (3.0342,0.248) (3.0962,0.2368) (3.1581,0.2261) (3.22,0.2159) (3.2819,0.2062) (3.3438,0.1969) (3.4058,0.188) (3.4677,0.1795) (3.5296,0.1714) (3.5915,0.1637) (3.6535,0.1563) (3.7154,0.1493) (3.7773,0.1425) (3.8392,0.1361) (3.9012,0.13) (3.9631,0.1241) (4.025,0.1185) (4.0869,0.1131) (4.1488,0.108) (4.2108,0.1032) (4.2727,0.0985) (4.3346,0.0941) (4.3965,0.0898) (4.4585,0.0858) (4.5204,0.0819) (4.5823,0.0782) (4.6442,0.0747) (4.7062,0.0713) (4.7681,0.0681) (4.83,0.065) (4.8919,0.0621) (4.9538,0.0593) (5.0158,0.0566) (5.0777,0.0541) (5.1396,0.0516) (5.2015,0.0493) (5.2635,0.0471) (5.3254,0.045) (5.3873,0.0429) (5.4492,0.041) (5.5112,0.0391) (5.5731,0.0374) (5.635,0.0357) (5.6969,0.0341) (5.7588,0.0325) (5.8208,0.0311) (5.8827,0.0297) (5.9446,0.0283) (6.0065,0.0271) (6.0685,0.0258) (6.1304,0.0247) (6.1923,0.0236) (6.2542,0.0225) (6.3162,0.0215) (6.3781,0.0205) (6.44,0.0196) (6.5019,0.0187) (6.5638,0.0179) (6.6258,0.0171) (6.6877,0.0163) (6.7496,0.0156) (6.8115,0.0148) (6.8735,0.0142) (6.9354,0.0135) (6.9973,0.0129) (7.0592,0.0123) (7.1212,0.0118) (7.1831,0.0113) (7.245,0.0107) (7.3069,0.0103) (7.3688,0.0098) (7.4308,0.0094) (7.4927,0.0089) (7.5546,0.0085) (7.6165,0.0081) (7.6785,0.0078) (7.7404,0.0074) (7.8023,0.0071) (7.8642,0.0068) (7.9262,0.0065) (7.9881,0.0062) (8.05,0.0059)};
\draw[glowblue,line width=1.1pt] (9.54,1.56) to (10.1,1.56);
\node[anchor=west] at (10.18,1.56) {$1-\tanh a$};
\draw[glowgold,line width=1.1pt] (9.54,1.02) to (10.1,1.02);
\node[anchor=west] at (10.18,1.02) {$e^{-2a}$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 31.}} The mixed fraction of one spin in a field. Here $a=h/T$. The simpler exponential estimate lies below the exact weight for every $a\ge0$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{A converse by exposing maximally mixed sites.} Say that $x$ is \emph{exposed} in a summand of a convex decomposition of $\omega_B$ if, in that summand, the density is a product of $I/d_0$ on a specified set of sites containing $x$ and a density on the rest. Write $p_x$ for its exposure probability in the chosen decomposition. Different blocks may have different decompositions.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}[Correlating exposures]\label{expo-mix}
Suppose the fixed spins are traceless and independent. Fix $u>0$ and let $b$ be the number of sites with $p_x<u$. If
$$3Lqb\le \tau/2$$
then $f-f_{{\mathcal B}}\ge c_u(\tau/N)^2$ for $L$ uniformly bounded. The constant depends only on $u,T$, the spin list and the chosen upper bound on $L$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
For $\tau=0$ the claim is trivial. Otherwise write $P$ for the positive spectral projection of $J$, $E$ for projection onto the coordinates of the $b$ exceptional sites and $A=(I-E)P(I-E)$. With $J=J_+-J_-$ one has ${Tr}\,EJ_-={Tr}\,EJ_+$ since the diagonal of $J$ vanishes. Using $0\le EPE\le E$,
$$0\le A\le I,\qquad {Tr}\, JA=\tau-2{Tr}\,EJ_++{Tr}\, JEPE\ge\tau-3Lqb\ge\tau/2$$
Let $A_0$ keep only the diagonal blocks of $A$ in the given partition. Then $0\le A_0\le I$ and $\|A-A_0\|_{{\mathrm{op}}}\le1$. Take coordinate signs $\zeta$ of a centered real Gaussian with covariance $I+{\varepsilon}(A-A_0)$, $0<{\varepsilon}\le1/2$. The signs \emph{within each block} are jointly uniform. Across blocks the sign correlations are $(2/\pi)\arcsin({\varepsilon} A_{ij})$, because the probability of opposite signs is the angle of the unit Gaussian directions divided by $\pi$. Denote the sign second moment by $C_\zeta$.

For all integers $l\ge1$, the entrywise power $A^{\circ l}$ is a positive contraction by compressing $A^{\otimes l}$ to the orthonormal vectors $e_j^{\otimes l}$. Hence $|{Tr}\, J A^{\circ l}|\le\tau$. The binomial series for the derivative gives $[z^j]\arcsin z\ge0$ for every $j$. Since $J$ only sees cross-block entries,
$${Tr}\, JC_\zeta\ge \frac2\pi\left({\varepsilon}\tau/2- \tau(\arcsin{\varepsilon}-{\varepsilon})\right)\ge\frac{{\varepsilon}\tau}{2\pi}$$
Indeed $\arcsin{\varepsilon}-{\varepsilon}\le {\varepsilon}(2/\sqrt3-1)<{\varepsilon}/4$.

Choose traceless self-adjoint matrices $D_a$ with ${Tr}\, D_a S^b=\delta_{ab}$ by inverting the trace Gram matrix. Take a fixed $\delta>0$ with $\delta\sum_a\|D_a\|_{{\mathrm{op}}}\le u/(2d_0)$. Independently of the signs, sample the given decomposition in each block independently. At every exposed site with $p_x\ge u$ replace $I/d_0$ by
$$I/d_0+\frac{\delta}{p_x}\sum_a\zeta_{xa}D_a$$
The norm bound ensures positivity and tracelessness of the increment ensures normalization. Average the resulting states over decompositions and signs. Each entire block marginal remains $\omega_B$, since the signs in it are independent, including at distinct exposed sites. Conditional on the signs and averaging over decompositions, each nonexceptional site mean changes by $\delta\zeta_x$. Across blocks the states at fixed signs remain independent. Thus the average exchange gain is $\delta^2{Tr}\, JC_\zeta/2$, since all exceptional signs have zero cross correlations.

The entropy penalty is the relative entropy of the new state to $\omega$ because all its block marginals agree. Under independent signs the output of the same preparation map is exactly $\omega$. The relative entropy therefore costs at most that of the correlated Gaussian against the standard Gaussian. Here taking signs uses the scalar log-sum inequality on orthants. For the preparation step, attach a binary label to a mixture of the $2$ input laws with weights $t,1-t$ and retain the input as well as the prepared state. Given the input, the label and output are independent. By strong subadditivity the mutual information of the label with the output cannot exceed that with the input. The right derivative at $t=0$ of this information for states $\rho_1,\rho_0$ is $D(\rho_1\|\rho_0)$, obtained by differentiating ${\mathcal S}(t\rho_1+(1-t)\rho_0)-t{\mathcal S}(\rho_1)-(1-t){\mathcal S}(\rho_0)$. The reference laws and $\omega$ are faithful. This proves the needed contraction.

Writing $u_i$ for the eigenvalues of ${\varepsilon}(A-A_0)$, integration of Gaussian log densities gives a cost $\tfrac12\sum_i(u_i-\log(1+u_i))\le Nq{\varepsilon}^2$ since $|u_i|\le 1/2$ and $|x/(1+x)|\le2|x|$ on this interval. We conclude
$$f-f_{{\mathcal B}}\ \ge\ \frac{\delta^2}{4\pi}\frac{\tau}{N}{\varepsilon}-Tq{\varepsilon}^2$$
If $L\le L_*>0$, take ${\varepsilon}=c_0\tau/N$ with $c_0=\min((2qL_*)^{-1},\delta^2/(8\pi Tq))$. Then ${\varepsilon}\le1/2$ and $c_u=\delta^2 c_0/(8\pi)$ works.
\end{proof}

\smallskip
\noindent\textit{Effective Gibbs decompositions.} We next construct the needed simultaneous exposures. A separate lower bound on each one-site eigenvalue would not justify simultaneous replacements.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{expo-pol}
If the effective terms commute within each block, we can take $p_x\ge e^{-2a_x}$. If they have support size at most $p$ with $3\mathrm e\,2^p p\,\max_x a_x\le1$, we can take $p_x\ge e^{-a_x}/2$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Consider one block $B$. Put $X_e=-A_e/T$, $t_e=\|X_e\|_{{\mathrm{op}}}$ and for $V'\subset B$ let $Y(V')=\exp(\sum_{e\subset V'}X_e)$ on $V'$. Use normalized matrix traces $\tau_{V'}$ in this proof. Set $Y(\emptyset)=1$. The Gibbs variational principle applied after tensoring the deleted site with its identity gives
$$\frac{\tau_{B-\{x\}}Y(B-\{x\})}{\tau_B Y(B)} \ge e^{-a_x}$$
Indeed the difference of the $2$ exponents on $B$ has norm at most $a_x$.

If all $X_e$ commute, expand the product of $e^{X_e}$ by splitting each factor into $e^{-t_e}I$ and $e^{X_e}-e^{-t_e}I$. Every summand is positive by commutation. Sites disjoint from all chosen second terms are maximally mixed after normalization. The sum in which $x$ is exposed has normalized trace $e^{-a_x}\tau_{B-\{x\}}Y(B-\{x\})$, giving the claim by the normalized trace bound.

In the noncommuting case form the exponential series in ordered words of terms $X_e$. For each nonempty $C\subset B$ let $W_C$ sum, with coefficients $1/n!$ for length $n$, the words with union $C$ whose graph on positions is connected, joining overlapping supports. Reversal shows that $W_C$ is self-adjoint. Let $w_C$ sum the same words in the numbers $t_e$ so $\|W_C\|_{{\mathrm{op}}}\le w_C$. Absolute convergence follows from the full scalar exponential series. Connected components have disjoint supports. For components of lengths $n_j$ the number of interleavings is $(\sum_j n_j)!/\prod_j n_j!$, and factors on different components commute. Thus
$$Y(V')=\sum_{\mathcal F}\prod_{C\in\mathcal F}W_C$$
where $\mathcal F$ runs over unordered disjoint families of nonempty subsets of $V'$, including the empty one. Operators on missing sites are identities.

Let $a_*=\max a_x$. For a connected word of length $n$ covering $x$, choose a root position containing $x$ and a spanning tree directed away from it. There are at most $n^{n}$ choices since the root has $n$ choices and each other position at most $n$ possible parents. Summing the weight first at the root and then along the tree costs at most $a_*(p a_*)^{n-1}$, because a child must meet its parent's support of at most $p$ sites. The union has size at most $pn$. With $n!\ge(n/\mathrm e)^n$,
$$\sum_{C\ni x}2^{|C|}w_C \le\sum_{n\ge1}(\mathrm e\,2^p p\, a_*)^n\le1/2$$
Counting a word once for each tree preserves the upper bound since $t_e\ge0$.

Define the scalar sum $Z_-(V')=\sum_\mathcal F\prod_{C\in\mathcal F}(-w_C)$. It is positive on every subset with $Z_-(\emptyset)=1$ and
$$1/2\le Z_-(V')/Z_-(V'-\{x\})\le1$$
Group the families according to the set containing $x$, if any. The recursion is
$$Z_-(V')=Z_-(V'-\{x\})-\sum_{C\subset V',C\ni x}w_C Z_-(V'- C)$$
Induction on cardinality bounds each $Z_-(V'- C)/Z_-(V'-\{x\})$ by $2^{|C|-1}$ after successive deletions. This proves both inequalities and positivity.

Set $U_C=W_C+w_C I\ge0$. Expand each $W_C=U_C-w_C I$ and sum the unused scalar families to obtain
$$Y(B)=\sum_\mathcal F Z_-(B-\cup\mathcal F)\prod_{C\in\mathcal F}U_C$$
Every term is positive and leaves its uncovered sites maximally mixed. Terms avoiding $x$ dominate, as a sum in operator order, half of $Y(B-\{x\})$ tensored with the identity, by the scalar ratio bound applied to each leftover set. Taking normalized traces and using the normalized trace bound finishes the proof. In both constructions the mixing probabilities are traces of summands divided by the total trace, with zero summands omitted.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Maximum support $p$} & \textcolor{glowblue}{$1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$}\\
\hline
Sufficient upper bound on $a_x$ & $0.06131$ & $0.01533$ & $0.00511$ & $0.00192$ & $0.00077$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 22.}} Local temperature condition for the expansion with noncommuting terms. The rounded numbers represent $1/(3\mathrm e\,2^p p)$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[$2$ converse regimes]\label{expo-b}
Suppose the fixed spin list is traceless and linearly independent over ${\mathbb R}$. Let $T>0$ be fixed and $L,D_N$ bounded. We have
$$f-f_{{\mathcal B}}\to0 \quad\Longleftrightarrow\quad \tau=o(N)$$
in either of the following regimes.
\begin{enumerate}
\item At an optimizer the effective terms $A_e$ commute within each block and $N^{-1}\sum_x a_x$ stays bounded. This covers classical interactions at arbitrary fixed positive temperature with $A_e$ given by the effective Gibbs formula.
\item At an optimizer the effective terms have support size at most $p$ and
$$3\mathrm e\,2^p p\,\max_x a_x\le 1$$
No commutation is required.
\end{enumerate}
With uniformly bounded $a_x$ in the first case or throughout the second case, a constant $c>0$ independent of $N$ gives $f-f_{{\mathcal B}}\ge c(\tau/N)^2$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The second condition can be checked before optimization, for example by bounding $|h_x|$ by $s\sum_y\|J_{xy}\|_{{\mathrm{op}}}$ with $q$ by $q$ site blocks. The first condition refers to the effective terms, including the fields. Commutation of the bare internal terms need not survive these fields.

Sufficiency follows from the sampling bound. When $a_x$ are uniformly bounded, Lemmas~\ref{expo-pol} and \ref{expo-mix} give the stated lower bound with $b=0$. If $\tau/N\ge\alpha>0$ along a subsequence and $N^{-1}\sum a_x\le K$, then at most $KN/H$ sites have $a_x>H$. Take $H>6L_*qK/\alpha$, so Lemma~\ref{expo-mix} with $u=e^{-2H}$ in the commuting regime yields a uniform positive gap along that subsequence.

For the stated classical application the mean incidence of the original terms is bounded. To control the field terms, the one-site mean body contains a ball of radius $r_0>0$ around zero, by the matrices $D_a$ in Lemma~\ref{expo-mix} and perturbations of $I/d_0$. In each block compare the effective Gibbs formula to a product giving $h_x\cdot m_x'=r_0|h_x|$ at every site. The difference of the internal energies is bounded by twice the sum of internal term norms, and the entropy difference by $N\log d_0$ after summing. Hence
$$r_0\sum_x |h_x|\le m^{t} J m+2ND_N+TN\log d_0 \le N(Ls^2+2D_N+T\log d_0)$$
Since $\|h_x\cdot S_x\|_{{\mathrm{op}}}\le s|h_x|$, the claimed mean bound follows. This argument applies whenever the given terms and the effective fields commute. The proof of Theorem~\ref{expo-b} is complete.
\end{proof}

\smallskip
\noindent\textit{$2$ boundary tests.} Take $2$ blocks of $N/2$ Ising sites and disjoint unit edges joining partners across them. There are no internal terms. For $T\ge1$ the optimal product has zero means, since the binary relative entropy to uniform is at least the squared mean divided by $2$ by its second derivative. Entropy subadditivity permits summing these one-site bounds even within a block. The exact gap is $T\log\cosh(1/T)/2$, strictly positive, with $\tau=N/2$. Thus $2$ macroscopic blocks alone do not force a vanishing gap.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.05,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.476) to (8.05,0.476);
\node[anchor=east] at (-0.025,0.476) {$0.05$};
\draw[black!17] (0,0.952) to (8.05,0.952);
\node[anchor=east] at (-0.025,0.952) {$0.1$};
\draw[black!17] (0,1.428) to (8.05,1.428);
\node[anchor=east] at (-0.025,1.428) {$0.15$};
\draw[black!17] (0,1.904) to (8.05,1.904);
\node[anchor=east] at (-0.025,1.904) {$0.2$};
\draw[black!17] (0,2.38) to (8.05,2.38);
\node[anchor=east] at (-0.025,2.38) {$0.25$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$1$};
\draw[black!55] (2.0125,0) to (2.0125,-0.065);
\node[anchor=north] at (2.0125,-0.07) {$2$};
\draw[black!55] (4.025,0) to (4.025,-0.065);
\node[anchor=north] at (4.025,-0.07) {$3$};
\draw[black!55] (6.0375,0) to (6.0375,-0.065);
\node[anchor=north] at (6.0375,-0.07) {$4$};
\draw[black!55] (8.05,0) to (8.05,-0.065);
\node[anchor=north] at (8.05,-0.07) {$5$};
\draw[black!55] (0,0) to (8.05,0);
\draw[black!55] (0,0) to (0,2.38);
\node[anchor=west] at (8.07,0) {$T$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.0648) (0.0619,2.0177) (0.1238,1.9724) (0.1858,1.9289) (0.2477,1.887) (0.3096,1.8467) (0.3715,1.8078) (0.4335,1.7704) (0.4954,1.7344) (0.5573,1.6997) (0.6192,1.6661) (0.6812,1.6338) (0.7431,1.6026) (0.805,1.5725) (0.8669,1.5434) (0.9288,1.5153) (0.9908,1.4881) (1.0527,1.4618) (1.1146,1.4363) (1.1765,1.4117) (1.2385,1.3879) (1.3004,1.3647) (1.3623,1.3424) (1.4242,1.3206) (1.4862,1.2996) (1.5481,1.2792) (1.61,1.2593) (1.6719,1.2401) (1.7338,1.2214) (1.7958,1.2032) (1.8577,1.1855) (1.9196,1.1684) (1.9815,1.1517) (2.0435,1.1354) (2.1054,1.1196) (2.1673,1.1042) (2.2292,1.0892) (2.2912,1.0746) (2.3531,1.0604) (2.415,1.0465) (2.4769,1.033) (2.5388,1.0198) (2.6008,1.0069) (2.6627,0.9943) (2.7246,0.9821) (2.7865,0.9701) (2.8485,0.9584) (2.9104,0.947) (2.9723,0.9358) (3.0342,0.9249) (3.0962,0.9143) (3.1581,0.9039) (3.22,0.8937) (3.2819,0.8837) (3.3438,0.8739) (3.4058,0.8644) (3.4677,0.855) (3.5296,0.8459) (3.5915,0.8369) (3.6535,0.8282) (3.7154,0.8196) (3.7773,0.8111) (3.8392,0.8029) (3.9012,0.7948) (3.9631,0.7868) (4.025,0.7791) (4.0869,0.7714) (4.1488,0.7639) (4.2108,0.7566) (4.2727,0.7494) (4.3346,0.7423) (4.3965,0.7354) (4.4585,0.7286) (4.5204,0.7219) (4.5823,0.7153) (4.6442,0.7088) (4.7062,0.7025) (4.7681,0.6963) (4.83,0.6901) (4.8919,0.6841) (4.9538,0.6782) (5.0158,0.6724) (5.0777,0.6667) (5.1396,0.661) (5.2015,0.6555) (5.2635,0.6501) (5.3254,0.6447) (5.3873,0.6395) (5.4492,0.6343) (5.5112,0.6292) (5.5731,0.6242) (5.635,0.6192) (5.6969,0.6144) (5.7588,0.6096) (5.8208,0.6049) (5.8827,0.6002) (5.9446,0.5956) (6.0065,0.5911) (6.0685,0.5867) (6.1304,0.5823) (6.1923,0.578) (6.2542,0.5738) (6.3162,0.5696) (6.3781,0.5655) (6.44,0.5614) (6.5019,0.5574) (6.5638,0.5534) (6.6258,0.5495) (6.6877,0.5457) (6.7496,0.5419) (6.8115,0.5382) (6.8735,0.5345) (6.9354,0.5308) (6.9973,0.5273) (7.0592,0.5237) (7.1212,0.5202) (7.1831,0.5168) (7.245,0.5134) (7.3069,0.51) (7.3688,0.5067) (7.4308,0.5034) (7.4927,0.5002) (7.5546,0.497) (7.6165,0.4938) (7.6785,0.4907) (7.7404,0.4877) (7.8023,0.4846) (7.8642,0.4816) (7.9262,0.4787) (7.9881,0.4757) (8.05,0.4729)};
\draw[glowgold,dashed,line width=1.1pt] plot coordinates {(0,2.38) (0.0619,2.309) (0.1238,2.242) (0.1858,2.1789) (0.2477,2.1192) (0.3096,2.0627) (0.3715,2.0091) (0.4335,1.9582) (0.4954,1.9099) (0.5573,1.8639) (0.6192,1.82) (0.6812,1.7782) (0.7431,1.7382) (0.805,1.7) (0.8669,1.6634) (0.9288,1.6284) (0.9908,1.5948) (1.0527,1.5626) (1.1146,1.5317) (1.1765,1.5019) (1.2385,1.4733) (1.3004,1.4458) (1.3623,1.4193) (1.4242,1.3937) (1.4862,1.369) (1.5481,1.3452) (1.61,1.3222) (1.6719,1.3) (1.7338,1.2785) (1.7958,1.2577) (1.8577,1.2376) (1.9196,1.2181) (1.9815,1.1992) (2.0435,1.1809) (2.1054,1.1632) (2.1673,1.1459) (2.2292,1.1292) (2.2912,1.1129) (2.3531,1.0972) (2.415,1.0818) (2.4769,1.0669) (2.5388,1.0524) (2.6008,1.0383) (2.6627,1.0245) (2.7246,1.0111) (2.7865,0.9981) (2.8485,0.9854) (2.9104,0.973) (2.9723,0.9609) (3.0342,0.9491) (3.0962,0.9376) (3.1581,0.9263) (3.22,0.9154) (3.2819,0.9047) (3.3438,0.8942) (3.4058,0.884) (3.4677,0.874) (3.5296,0.8642) (3.5915,0.8547) (3.6535,0.8454) (3.7154,0.8362) (3.7773,0.8273) (3.8392,0.8185) (3.9012,0.8099) (3.9631,0.8016) (4.025,0.7933) (4.0869,0.7853) (4.1488,0.7774) (4.2108,0.7697) (4.2727,0.7621) (4.3346,0.7546) (4.3965,0.7473) (4.4585,0.7402) (4.5204,0.7332) (4.5823,0.7263) (4.6442,0.7195) (4.7062,0.7129) (4.7681,0.7064) (4.83,0.7) (4.8919,0.6937) (4.9538,0.6876) (5.0158,0.6815) (5.0777,0.6755) (5.1396,0.6697) (5.2015,0.6639) (5.2635,0.6583) (5.3254,0.6527) (5.3873,0.6473) (5.4492,0.6419) (5.5112,0.6366) (5.5731,0.6314) (5.635,0.6263) (5.6969,0.6213) (5.7588,0.6163) (5.8208,0.6115) (5.8827,0.6067) (5.9446,0.6019) (6.0065,0.5973) (6.0685,0.5927) (6.1304,0.5882) (6.1923,0.5838) (6.2542,0.5794) (6.3162,0.5751) (6.3781,0.5708) (6.44,0.5667) (6.5019,0.5625) (6.5638,0.5585) (6.6258,0.5545) (6.6877,0.5505) (6.7496,0.5466) (6.8115,0.5428) (6.8735,0.539) (6.9354,0.5353) (6.9973,0.5316) (7.0592,0.528) (7.1212,0.5244) (7.1831,0.5209) (7.245,0.5174) (7.3069,0.514) (7.3688,0.5106) (7.4308,0.5072) (7.4927,0.5039) (7.5546,0.5006) (7.6165,0.4974) (7.6785,0.4942) (7.7404,0.4911) (7.8023,0.488) (7.8642,0.485) (7.9262,0.4819) (7.9881,0.4789) (8.05,0.476)};
\draw[glowblue,line width=1.1pt] (9.54,1.56) to (10.1,1.56);
\node[anchor=west] at (10.18,1.56) {$\Delta$};
\draw[glowgold,dashed,line width=1.1pt] (9.54,1.02) to (10.1,1.02);
\node[anchor=west] at (10.18,1.02) {$1/(4T)$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 32.}} Pressure gap per original site for disjoint Ising bonds of unit strength across two blocks. The full gap is independent of the number of bonds.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For the same exchange let each block have a single internal operator $-N^2$ times the projector onto its all-up configuration. The configuration with both rewards maximizes the exchange as well. Relative to it, all others cost at least $N^2$. Its product pressure is therefore within $(T/N)\log(1+2^Ne^{-N^2/T})$ of the true pressure despite $\tau=N/2$. The effective energy control matters. In both examples the normalization is per original site.

If all sites have exposure probabilities at least $u>0$ and $\|J\|\le K_1$, the same construction gives
$$\Delta\ge\left(\frac{\delta^2\varepsilon}{\pi}-T\varepsilon^2\right)\frac{Tr\,J^2}{N}\qquad(0<\varepsilon K_1\le1/2)$$
Use covariance $I+\varepsilon J$ directly. The gain follows from $z\arcsin z\ge z^2$ and the entropy cost is bounded by $\varepsilon^2Tr\,J^2$. For singleton blocks this works also under Theorem~\ref{growth} with uniform operator bounds on local energies up to constants and uniformly bounded optimizing fields. In fact the optimized one-site Gibbs density is then at least $uI/d_x$ for fixed $u>0$ by its spectral ratio. Use $D_x$ in place of the trace duals and choose $\delta\le u/(2K\sqrt q)$. The signs act only on the physical coordinates. A uniform bound on sums of operator norms in each site block row controls both the fields and the full exchange norm, by the scalar row sum estimate.

\smallskip
\noindent\textit{Exposing sites after a change of basis.} For a bounded spread optimizer one can use the commuting expansion on the input words, even when the physical terms have no common eigenbasis. This gives another proof of the lower estimate of Theorem~\ref{blk-b} and a stronger conclusion when the effective energies are uniformly controlled.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Simultaneous exposure after diagonalization]
Suppose an optimizer admits spread $b$. For every decomposition into effective terms as above there is a simultaneous exposure with
$$\sum_x\log(1/p_x)\le 2b^2\sum_x a_x$$
If $a_x\le K$ for every $x$ we can take $p_x\ge e^{-2b^2K}$ everywhere, giving $\Delta\ge c\alpha^2$ with $c>0$ independent of $N$ for fixed data and $b,K$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
In one block let $F_y$ be the support of the full physical algebra at $y$ pulled back by $U_B$ to the input words. We have $|F_y|\le b$ and each input belongs to at most $b$ such sets, by the reverse conjugation argument of Section~\ref{block-start}. Write $\mathcal D$ for the operation of retaining the diagonal in the word basis. Replace each $A_e$ by
$$\widetilde A_e=\mathcal D(U_B^*A_e U_B),\qquad F_e=\bigcup_{y\in e}F_y$$
The sum is unchanged in the input basis since the total energy is diagonal there. The new terms commute, are supported on $F_e$ and have norm at most $\|A_e\|$. The support assertion follows by writing each original term as a sum of products of one-site operators and using the product form of $\mathcal D$.

Expand all the exponentials as in the commuting case of Lemma~\ref{expo-pol}. Declare $x$ exposed if each factor with $F_e\cap F_x\ne\emptyset$ contributes its scalar term. Writing $r_x$ for the sum of $\|\widetilde A_e\|/T$ over those factors, their scalar product is $e^{-r_x}$. Deleting the corresponding terms changes the logarithm of the partition function by at most $r_x$. Hence
$$p_x\ge e^{-2r_x},\qquad r_x\le\sum_{y:F_y\cap F_x\ne\emptyset}a_y$$
For each summand of positive weight the density factors as the normalized identity on the union of the exposed input sets times a density on the complement. Upon conjugating back it commutes with the full matrix algebra of every declared physical site. The commutant of their joint matrix algebra consists of the identity on those sites tensored with operators on the others, as one sees using matrix units. Thus all the declared exposures hold simultaneously.

At most $b^2$ sets $F_y$ meet a given $F_x$. The incidence relation is symmetric, giving both bounds. Apply Lemma~\ref{expo-mix} with no exceptional sites in the uniform case.
\end{proof}

For the original decomposition, including the fields, the energy budget gives $\sum_x a_x\le VN/2$. Choose $u=\exp(-K'/\alpha)$ with $K'>6Lqb^2 V$. Then
$$3Lq\#\{x:p_x<u\}\le 3Lqb^2VN\alpha/K'\le N\alpha/2$$
In Lemma~\ref{expo-mix} one may take $\delta$ proportional to $u$ and $c_u$ at least a fixed multiple of $u^4$. This yields $\Delta\ge c\alpha^2\exp(-4K'/\alpha)$. The direct response argument also applies in situations where no such simultaneous decomposition is given.

\smallskip
\noindent\textit{Compression of modes by a physical partition.} For a complex matrix $R$ use the realification
$$\mathcal R(R)=\begin{pmatrix}\operatorname{Re}R&-\operatorname{Im}R\\
 \operatorname{Im}R&\operatorname{Re}R\end{pmatrix}$$
with the $2$ copies regrouped by site. Self-adjoint matrices give real symmetric ones with each eigenvalue repeated twice. Thus for self-adjoint $R$ with zero diagonal blocks and $J=\mathcal R(R)$ we have $\alpha=\|R\|_1/N$.

First, if $R=UKU^*$ with $U$ block diagonal unitary and $K$ self-adjoint with zero diagonal blocks, the criterion is independent of all the chosen within-block bases. In particular $2$ blocks of size $n$ with off-diagonal coupling $U_1\operatorname{diag}(d_j)U_2^*$ have $\alpha=n^{-1}\sum_j|d_j|$, since the eigenvalues before realification are $\pm |d_j|$ by singular value decomposition. For a real coupling and just one spin component divide $\alpha$ by $2$. A full normalized Hadamard coupling between the blocks gives a persistent gap, whereas retaining $o(n)$ unit modes gives asymptotic exactness. These statements need the internal hypotheses of Theorem~\ref{blocksF} or the corresponding separate hypotheses.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0547,0) rectangle (0.4428,1.98);
\fill[glowblue] (0.5522,0) rectangle (0.9403,1.98);
\fill[glowblue] (1.0497,0) rectangle (1.4378,1.98);
\fill[glowblue] (1.5472,0) rectangle (1.9353,1.98);
\fill[glowblue] (2.0447,0) rectangle (2.4328,1.98);
\fill[glowblue] (2.5422,0) rectangle (2.9303,1.98);
\fill[glowblue] (3.0397,0) rectangle (3.4278,1.98);
\fill[glowblue] (3.5372,0) rectangle (3.9253,1.98);
\draw[black!53] (0,0) to (3.98,0);
\node[] at (1.99,2.3) {Full table};
\node[] at (1.99,-0.35) {$\alpha=1.000$};
\fill[sea] (4.7347,0) rectangle (5.1228,1.98);
\fill[sea] (5.2322,0) rectangle (5.6203,1.98);
\fill[sea] (5.7297,0) rectangle (6.1178,1.98);
\draw[black!53] (4.68,0) to (8.66,0);
\node[] at (6.67,2.3) {Three modes};
\node[] at (6.67,-0.35) {$\alpha=0.375$};
\fill[glowgold] (9.4147,0) rectangle (9.8028,1.98);
\fill[glowgold] (9.9122,0) rectangle (10.3003,0.99);
\fill[glowgold] (10.4097,0) rectangle (10.7978,0.66);
\fill[glowgold] (10.9072,0) rectangle (11.2953,0.495);
\fill[glowgold] (11.4047,0) rectangle (11.7928,0.396);
\fill[glowgold] (11.9022,0) rectangle (12.2903,0.33);
\fill[glowgold] (12.3997,0) rectangle (12.7878,0.2829);
\fill[glowgold] (12.8972,0) rectangle (13.2853,0.2475);
\draw[black!53] (9.36,0) to (13.34,0);
\node[] at (11.35,2.3) {Decaying weights};
\node[] at (11.35,-0.35) {$\alpha=0.340$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 33.}} Singular values at block size $8$ with $2$ components per site. The trace cost is the arithmetic mean of the strengths, independent of the bases chosen on the two layers.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

Now let $U$ be an arbitrary unitary matrix on the $N$ sites, with real mode parameters $\lambda_i$. Write $\Pi_B$ for the physical projection onto the sites in $B$. Set
$$A=U\operatorname{diag}(\lambda)U^*,\qquad \mathcal E A=\sum_B\Pi_B A\Pi_B,\qquad R=A-\mathcal E A$$
and take $J=\mathcal R(R)$ on $2$ spin components. These are cross-block interactions specified by subtraction. To include $\mathcal E A$ as an additional physical interaction one must check the internal assumptions for the resulting terms.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!24] (0.0145,1.7545) rectangle (0.5655,2.3055);
\node[black] at (0.29,2.03) {$1$};
\fill[glowblue!48] (0.5945,1.7545) rectangle (1.1455,2.3055);
\node[black] at (0.87,2.03) {$2$};
\fill[glowblue!73] (1.1745,1.7545) rectangle (1.7255,2.3055);
\node[white] at (1.45,2.03) {$3$};
\fill[glowblue!97] (1.7545,1.7545) rectangle (2.3055,2.3055);
\node[white] at (2.03,2.03) {$4$};
\fill[glowblue!48] (0.0145,1.1745) rectangle (0.5655,1.7255);
\node[black] at (0.29,1.45) {$2$};
\fill[glowblue!24] (0.5945,1.1745) rectangle (1.1455,1.7255);
\node[black] at (0.87,1.45) {$1$};
\fill[glowblue!97] (1.1745,1.1745) rectangle (1.7255,1.7255);
\node[white] at (1.45,1.45) {$4$};
\fill[glowblue!73] (1.7545,1.1745) rectangle (2.3055,1.7255);
\node[white] at (2.03,1.45) {$3$};
\fill[glowblue!73] (0.0145,0.5945) rectangle (0.5655,1.1455);
\node[white] at (0.29,0.87) {$3$};
\fill[glowblue!97] (0.5945,0.5945) rectangle (1.1455,1.1455);
\node[white] at (0.87,0.87) {$4$};
\fill[glowblue!24] (1.1745,0.5945) rectangle (1.7255,1.1455);
\node[black] at (1.45,0.87) {$1$};
\fill[glowblue!48] (1.7545,0.5945) rectangle (2.3055,1.1455);
\node[black] at (2.03,0.87) {$2$};
\fill[glowblue!97] (0.0145,0.0145) rectangle (0.5655,0.5655);
\node[white] at (0.29,0.29) {$4$};
\fill[glowblue!73] (0.5945,0.0145) rectangle (1.1455,0.5655);
\node[white] at (0.87,0.29) {$3$};
\fill[glowblue!48] (1.1745,0.0145) rectangle (1.7255,0.5655);
\node[black] at (1.45,0.29) {$2$};
\fill[glowblue!24] (1.7545,0.0145) rectangle (2.3055,0.5655);
\node[black] at (2.03,0.29) {$1$};
\node[] at (1.16,-0.34) {$A$};
\fill[glowblue!48] (4.6745,1.7545) rectangle (5.2255,2.3055);
\node[black] at (4.95,2.03) {$1$};
\fill[glowblue!97] (5.2545,1.7545) rectangle (5.8055,2.3055);
\node[white] at (5.53,2.03) {$2$};
\fill[black!5] (5.8345,1.7545) rectangle (6.3855,2.3055);
\fill[black!5] (6.4145,1.7545) rectangle (6.9655,2.3055);
\fill[glowblue!97] (4.6745,1.1745) rectangle (5.2255,1.7255);
\node[white] at (4.95,1.45) {$2$};
\fill[glowblue!48] (5.2545,1.1745) rectangle (5.8055,1.7255);
\node[black] at (5.53,1.45) {$1$};
\fill[black!5] (5.8345,1.1745) rectangle (6.3855,1.7255);
\fill[black!5] (6.4145,1.1745) rectangle (6.9655,1.7255);
\fill[black!5] (4.6745,0.5945) rectangle (5.2255,1.1455);
\fill[black!5] (5.2545,0.5945) rectangle (5.8055,1.1455);
\fill[glowblue!48] (5.8345,0.5945) rectangle (6.3855,1.1455);
\node[black] at (6.11,0.87) {$1$};
\fill[glowblue!97] (6.4145,0.5945) rectangle (6.9655,1.1455);
\node[white] at (6.69,0.87) {$2$};
\fill[black!5] (4.6745,0.0145) rectangle (5.2255,0.5655);
\fill[black!5] (5.2545,0.0145) rectangle (5.8055,0.5655);
\fill[glowblue!97] (5.8345,0.0145) rectangle (6.3855,0.5655);
\node[white] at (6.11,0.29) {$2$};
\fill[glowblue!48] (6.4145,0.0145) rectangle (6.9655,0.5655);
\node[black] at (6.69,0.29) {$1$};
\node[] at (5.82,-0.34) {$\mathcal E A$};
\fill[black!5] (9.3345,1.7545) rectangle (9.8855,2.3055);
\fill[black!5] (9.9145,1.7545) rectangle (10.4655,2.3055);
\fill[glowblue!73] (10.4945,1.7545) rectangle (11.0455,2.3055);
\node[white] at (10.77,2.03) {$3$};
\fill[glowblue!97] (11.0745,1.7545) rectangle (11.6255,2.3055);
\node[white] at (11.35,2.03) {$4$};
\fill[black!5] (9.3345,1.1745) rectangle (9.8855,1.7255);
\fill[black!5] (9.9145,1.1745) rectangle (10.4655,1.7255);
\fill[glowblue!97] (10.4945,1.1745) rectangle (11.0455,1.7255);
\node[white] at (10.77,1.45) {$4$};
\fill[glowblue!73] (11.0745,1.1745) rectangle (11.6255,1.7255);
\node[white] at (11.35,1.45) {$3$};
\fill[glowblue!73] (9.3345,0.5945) rectangle (9.8855,1.1455);
\node[white] at (9.61,0.87) {$3$};
\fill[glowblue!97] (9.9145,0.5945) rectangle (10.4655,1.1455);
\node[white] at (10.19,0.87) {$4$};
\fill[black!5] (10.4945,0.5945) rectangle (11.0455,1.1455);
\fill[black!5] (11.0745,0.5945) rectangle (11.6255,1.1455);
\fill[glowblue!97] (9.3345,0.0145) rectangle (9.8855,0.5655);
\node[white] at (9.61,0.29) {$4$};
\fill[glowblue!73] (9.9145,0.0145) rectangle (10.4655,0.5655);
\node[white] at (10.19,0.29) {$3$};
\fill[black!5] (10.4945,0.0145) rectangle (11.0455,0.5655);
\fill[black!5] (11.0745,0.0145) rectangle (11.6255,0.5655);
\node[] at (10.48,-0.34) {$R$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 34.}} Two blocks of two sites each. The table in the middle contains all internal terms. The right table supplies the cross exchange.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Exchange in a prescribed basis]\label{blocksG}
Assume the hypotheses of Theorem~\ref{blocksF} for this exchange and set $P_{ij}=\sum_B|(U^*\Pi_B U)_{ij}|^2$. For uniformly bounded $\lambda_i$ we have
$$\Delta\to0\qquad\Longleftrightarrow\qquad \frac1N\sum_{ij}P_{ij}(\lambda_i-\lambda_j)^2\to0$$
If $U$ is a normalized complex Hadamard matrix and a fraction bounded away from zero of the sites are singletons, then $\Delta\to0$ is equivalent to $N^{-1}\sum_i|\lambda_i-\overline\lambda|\to0$, where $\overline\lambda=N^{-1}\sum_i\lambda_i$. This second assertion requires only the upper bound on the exchange edge, without a uniform bound on the mode parameters.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The projections $U^*\Pi_B U$ sum to the identity. Taking diagonal entries of their squares shows that $P$ is symmetric stochastic. The diagonal of $U^*\mathcal E(A)U$ is $P\lambda$. Since $\mathcal E$ is an orthogonal projection for the Hilbert-Schmidt inner product,
$$\mathcal D=N^{-1}Tr\,R^2=N^{-1}\lambda^t(I-P)\lambda =\frac1{2N}\sum_{ij}P_{ij}(\lambda_i-\lambda_j)^2$$
Consequently $R=0$ exactly when $\lambda$ is constant on each connected component of the weighted graph of $P$. If $|\lambda_i|\le M$ with $M>0$, then $\|R\|\le2M$ and
$$\frac{\mathcal D}{2M}\le\alpha\le\sqrt{\mathcal D}$$
by the eigenvalue bound and Cauchy-Schwarz. This proves the first assertion by Theorem~\ref{blocksF}.

For arbitrary parameters let $\mu=\lambda-\overline\lambda\mathbf1$. Diagonal pinching in the mode basis and contractivity of $\mathcal E$ for trace norm give
$$\frac{\|(I-P)\mu\|_1}{N}\le\alpha\le\frac{2\|\mu\|_1}{N}$$
Here the vector norm is the sum of absolute entries. If $P^r$ has entries at least $\delta/N$ for some integer $r\ge1$ and $0<\delta\le1$, subtract $\delta\mathbf1\mathbf1^t/N$. The remaining matrix has entries $\ge0$ and column sums $1-\delta$, and $\mathbf1^t\mu=0$. Hence
$$\delta\|\mu\|_1\le\|(I-P^r)\mu\|_1\le r\|(I-P)\mu\|_1$$
For flat $U$, each singleton contributes $1/N^2$ to every entry of $P$. A fraction at least $\delta$ therefore permits $r=1$, so $\delta\|\mu\|_1/N\le\alpha\le2\|\mu\|_1/N$. Theorem~\ref{blocksF} gives the second equivalence. For all singletons $\mathcal E A=\overline\lambda I$, giving exactly $\alpha=\|\mu\|_1/N$.
\end{proof}

For Fourier columns indexed by characters of a finite abelian group we have
$$P_{ij}=N^{-2}\sum_B|\sum_{x\in B}\overline{\chi_i(x)}\chi_j(x)|^2$$
If the blocks are cosets of a subgroup $H$, this is the averaging kernel within cosets of $H^\perp$ in the dual. Indeed the inner sum vanishes unless $\overline{\chi_i}\chi_j$ is trivial on $H$, and otherwise has modulus $|H|$. In this case $\mathcal E A=U\operatorname{diag}(P\lambda)U^*$, since pinching retains exactly those differences in $H$ in the Fourier expansion of $A$. Thus $\alpha=\|(I-P)\lambda\|_1/N$ without a $2$-sided spectral bound. For general Hadamard columns the graph need not have this form.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[A phase changes the block gap]\label{phasegap}
Let $|z|=1$, let $V$ be any normalized complex Hadamard matrix of order $m$ and set
$$U=\frac12\begin{pmatrix}1&1&1&1\\
1&z&-1&-z\\
1&-1&1&-1\\
1&-z&-1&z\end{pmatrix}\otimes V,\qquad
 \lambda=(1,1,-1,-1)^t\otimes\mathbf1_m$$
Use blocks $\{1,2\}\times[m]$ and $\{3,4\}\times[m]$. In the model of Theorem~\ref{blocksG}, $\alpha=\rho=|1-z|/2$. For Pauli $X,Y$ with zero internal energies we have
$$\Delta=T\log\cosh(\rho/T)$$
whenever $T\ge\rho$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The $4$ rows in the first factor are orthonormal by direct multiplication. The tensor factor $V$ cancels in $A$. The only surviving upper off-block entries before tensoring by $I_m$ are $(1,4)$ and $(2,3)$ with values $(1-\overline z)/2$ and $(1-z)/2$. Thus there are $2m$ disjoint pairs with singular strength $\rho$, proving the formula for $\alpha$. A rotation about the third Pauli axis on one site in each pair absorbs its phase, leaving pair Hamiltonian $-\rho(X\otimes X+Y\otimes Y)$. The eigenvalues are $0,0,\pm2\rho$ so the pair partition function is $4\cosh^2(\rho/T)$. In a block product every pair interaction is evaluated on the $2$ means. Entropy subadditivity within blocks and the one-site Pauli entropy cost $T|m_x|^2/2$ bound the excess per pair by $\rho|m_x||m_y|-T(|m_x|^2+|m_y|^2)/2\le0$. The completely mixed product attains zero. Division by $2$ sites proves the claim.
\end{proof}

At $z=1$ exactness holds for every size, whereas any fixed $z\ne1$ gives a positive limiting gap. Near $z=1$ the gap is asymptotic to $\alpha^2/(2T)$ for fixed $T>0$. The basis before pinching has unchanged mode parameters throughout. The surviving exchange spectrum changes. The program \texttt{modes.py} checks both the realification and the exact $4$-site pressure against direct diagonalization.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.36,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.595) to (8.36,0.595);
\node[anchor=east] at (-0.025,0.595) {$0.25$};
\draw[black!17] (0,1.19) to (8.36,1.19);
\node[anchor=east] at (-0.025,1.19) {$0.5$};
\draw[black!17] (0,1.785) to (8.36,1.785);
\node[anchor=east] at (-0.025,1.785) {$0.75$};
\draw[black!17] (0,2.38) to (8.36,2.38);
\node[anchor=east] at (-0.025,2.38) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.09,0) to (2.09,-0.065);
\node[anchor=north] at (2.09,-0.07) {$\pi/2$};
\draw[black!55] (4.18,0) to (4.18,-0.065);
\node[anchor=north] at (4.18,-0.07) {$\pi$};
\draw[black!55] (6.27,0) to (6.27,-0.065);
\node[anchor=north] at (6.27,-0.07) {$3\pi/2$};
\draw[black!55] (8.36,0) to (8.36,-0.065);
\node[anchor=north] at (8.36,-0.07) {$2\pi$};
\draw[black!55] (0,0) to (8.36,0);
\draw[black!55] (0,0) to (0,2.38);
\node[anchor=west] at (8.38,0) {$\theta$};
\draw[sea,line width=1.1pt] plot coordinates {(0,0) (0.0536,0.0479) (0.1072,0.0958) (0.1608,0.1437) (0.2144,0.1915) (0.2679,0.2392) (0.3215,0.2869) (0.3751,0.3344) (0.4287,0.3818) (0.4823,0.429) (0.5359,0.4761) (0.5895,0.5229) (0.6431,0.5696) (0.6967,0.616) (0.7503,0.6622) (0.8038,0.7081) (0.8574,0.7537) (0.911,0.799) (0.9646,0.844) (1.0182,0.8886) (1.0718,0.9329) (1.1254,0.9768) (1.179,1.0203) (1.2326,1.0634) (1.2862,1.106) (1.3397,1.1483) (1.3933,1.19) (1.4469,1.2313) (1.5005,1.272) (1.5541,1.3123) (1.6077,1.352) (1.6613,1.3912) (1.7149,1.4298) (1.7685,1.4678) (1.8221,1.5052) (1.8756,1.542) (1.9292,1.5782) (1.9828,1.6138) (2.0364,1.6487) (2.09,1.6829) (2.1436,1.7165) (2.1972,1.7493) (2.2508,1.7815) (2.3044,1.8129) (2.3579,1.8436) (2.4115,1.8735) (2.4651,1.9027) (2.5187,1.9311) (2.5723,1.9587) (2.6259,1.9855) (2.6795,2.0116) (2.7331,2.0368) (2.7867,2.0611) (2.8403,2.0847) (2.8938,2.1074) (2.9474,2.1292) (3.001,2.1502) (3.0546,2.1703) (3.1082,2.1896) (3.1618,2.2079) (3.2154,2.2253) (3.269,2.2419) (3.3226,2.2575) (3.3762,2.2722) (3.4297,2.286) (3.4833,2.2989) (3.5369,2.3108) (3.5905,2.3218) (3.6441,2.3319) (3.6977,2.341) (3.7513,2.3492) (3.8049,2.3564) (3.8585,2.3626) (3.9121,2.3679) (3.9656,2.3723) (4.0192,2.3757) (4.0728,2.3781) (4.1264,2.3795) (4.18,2.38) (4.2336,2.3795) (4.2872,2.3781) (4.3408,2.3757) (4.3944,2.3723) (4.4479,2.3679) (4.5015,2.3626) (4.5551,2.3564) (4.6087,2.3492) (4.6623,2.341) (4.7159,2.3319) (4.7695,2.3218) (4.8231,2.3108) (4.8767,2.2989) (4.9303,2.286) (4.9838,2.2722) (5.0374,2.2575) (5.091,2.2419) (5.1446,2.2253) (5.1982,2.2079) (5.2518,2.1896) (5.3054,2.1703) (5.359,2.1502) (5.4126,2.1292) (5.4662,2.1074) (5.5197,2.0847) (5.5733,2.0611) (5.6269,2.0368) (5.6805,2.0116) (5.7341,1.9855) (5.7877,1.9587) (5.8413,1.9311) (5.8949,1.9027) (5.9485,1.8735) (6.0021,1.8436) (6.0556,1.8129) (6.1092,1.7815) (6.1628,1.7493) (6.2164,1.7165) (6.27,1.6829) (6.3236,1.6487) (6.3772,1.6138) (6.4308,1.5782) (6.4844,1.542) (6.5379,1.5052) (6.5915,1.4678) (6.6451,1.4298) (6.6987,1.3912) (6.7523,1.352) (6.8059,1.3123) (6.8595,1.272) (6.9131,1.2313) (6.9667,1.19) (7.0203,1.1483) (7.0738,1.106) (7.1274,1.0634) (7.181,1.0203) (7.2346,0.9768) (7.2882,0.9329) (7.3418,0.8886) (7.3954,0.844) (7.449,0.799) (7.5026,0.7537) (7.5562,0.7081) (7.6097,0.6622) (7.6633,0.616) (7.7169,0.5696) (7.7705,0.5229) (7.8241,0.4761) (7.8777,0.429) (7.9313,0.3818) (7.9849,0.3344) (8.0385,0.2869) (8.0921,0.2392) (8.1456,0.1915) (8.1992,0.1437) (8.2528,0.0958) (8.3064,0.0479) (8.36,0)};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,0) (0.0536,0.0005) (0.1072,0.0019) (0.1608,0.0043) (0.2144,0.0077) (0.2679,0.012) (0.3215,0.0172) (0.3751,0.0234) (0.4287,0.0305) (0.4823,0.0385) (0.5359,0.0473) (0.5895,0.057) (0.6431,0.0675) (0.6967,0.0788) (0.7503,0.0909) (0.8038,0.1038) (0.8574,0.1174) (0.911,0.1317) (0.9646,0.1466) (1.0182,0.1622) (1.0718,0.1783) (1.1254,0.1951) (1.179,0.2123) (1.2326,0.2301) (1.2862,0.2483) (1.3397,0.2669) (1.3933,0.2859) (1.4469,0.3052) (1.5005,0.3249) (1.5541,0.3448) (1.6077,0.365) (1.6613,0.3853) (1.7149,0.4059) (1.7685,0.4265) (1.8221,0.4473) (1.8756,0.4681) (1.9292,0.4889) (1.9828,0.5097) (2.0364,0.5305) (2.09,0.5512) (2.1436,0.5717) (2.1972,0.5922) (2.2508,0.6124) (2.3044,0.6325) (2.3579,0.6523) (2.4115,0.6718) (2.4651,0.6911) (2.5187,0.7101) (2.5723,0.7287) (2.6259,0.7469) (2.6795,0.7647) (2.7331,0.7822) (2.7867,0.7992) (2.8403,0.8157) (2.8938,0.8317) (2.9474,0.8473) (3.001,0.8623) (3.0546,0.8768) (3.1082,0.8907) (3.1618,0.904) (3.2154,0.9168) (3.269,0.9289) (3.3226,0.9405) (3.3762,0.9514) (3.4297,0.9616) (3.4833,0.9712) (3.5369,0.9802) (3.5905,0.9884) (3.6441,0.996) (3.6977,1.0028) (3.7513,1.009) (3.8049,1.0145) (3.8585,1.0192) (3.9121,1.0232) (3.9656,1.0265) (4.0192,1.0291) (4.0728,1.0309) (4.1264,1.032) (4.18,1.0324) (4.2336,1.032) (4.2872,1.0309) (4.3408,1.0291) (4.3944,1.0265) (4.4479,1.0232) (4.5015,1.0192) (4.5551,1.0145) (4.6087,1.009) (4.6623,1.0028) (4.7159,0.996) (4.7695,0.9884) (4.8231,0.9802) (4.8767,0.9712) (4.9303,0.9616) (4.9838,0.9514) (5.0374,0.9405) (5.091,0.9289) (5.1446,0.9168) (5.1982,0.904) (5.2518,0.8907) (5.3054,0.8768) (5.359,0.8623) (5.4126,0.8473) (5.4662,0.8317) (5.5197,0.8157) (5.5733,0.7992) (5.6269,0.7822) (5.6805,0.7647) (5.7341,0.7469) (5.7877,0.7287) (5.8413,0.7101) (5.8949,0.6911) (5.9485,0.6718) (6.0021,0.6523) (6.0556,0.6325) (6.1092,0.6124) (6.1628,0.5922) (6.2164,0.5717) (6.27,0.5512) (6.3236,0.5305) (6.3772,0.5097) (6.4308,0.4889) (6.4844,0.4681) (6.5379,0.4473) (6.5915,0.4265) (6.6451,0.4059) (6.6987,0.3853) (6.7523,0.365) (6.8059,0.3448) (6.8595,0.3249) (6.9131,0.3052) (6.9667,0.2859) (7.0203,0.2669) (7.0738,0.2483) (7.1274,0.2301) (7.181,0.2123) (7.2346,0.1951) (7.2882,0.1783) (7.3418,0.1622) (7.3954,0.1466) (7.449,0.1317) (7.5026,0.1174) (7.5562,0.1038) (7.6097,0.0909) (7.6633,0.0788) (7.7169,0.0675) (7.7705,0.057) (7.8241,0.0473) (7.8777,0.0385) (7.9313,0.0305) (7.9849,0.0234) (8.0385,0.0172) (8.0921,0.012) (8.1456,0.0077) (8.1992,0.0043) (8.2528,0.0019) (8.3064,0.0005) (8.36,0)};
\draw[sea,line width=1.1pt] (9.68,1.57) to (10.24,1.57);
\node[anchor=west] at (10.32,1.57) {$\alpha$};
\draw[glowblue,line width=1.1pt] (9.68,1.03) to (10.24,1.03);
\node[anchor=west] at (10.32,1.03) {$\Delta$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 35.}} Gap of the Pauli pairs for $z=e^{i\theta}$ at $T=1$. The exchange strength vanishes linearly at the real table $z=1$, and the gap vanishes quadratically.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{A finite comparison with a real Hadamard coupling.}

Let $W$ be the Paley sign matrix of order $12$ with first row and column all positive, and remaining entries $+1$ for nonzero quadratic residues of the column minus row index modulo $11$ and $-1$ otherwise. The orthogonality check gives $WW^{t}=12I$. Take $2$ blocks of $12$ classical Ising spins with no fields and exchange $tW/\sqrt{12}$ between them at $T=1$, $0\le t\le1$. Then $\alpha=t/2$ and the block-product pressure is $\log 2$. Indeed a block of mean $u$ has entropy at most $12\log 2-\|u\|^2/2$, by subadditivity and the binary entropy second derivative. The interaction gain is at most $t(\|u\|^2+\|v\|^2)/2$, and the uniform law realizes equality at zero means. If $c_j$ counts pairs with $u^{t}Wv=j$ for sign vectors $u,v$, then
$$\Delta=\frac{1}{24}\log\left(2^{-24}\sum_j c_j e^{tj/\sqrt{12}}\right)$$
The programs \texttt{accelerator.py} and \texttt{crosscheck.py} compare direct CUDA enumeration with independent conditional convolution on the CPU. The counts agree over the $2^{24}$ configurations. At $t=1$ the gap is approximately $0.1900203081$.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!97] (0.0059,2.5909) rectangle (0.2291,2.8141);
\fill[glowblue!97] (0.2409,2.5909) rectangle (0.4641,2.8141);
\fill[glowblue!97] (0.4759,2.5909) rectangle (0.6991,2.8141);
\fill[glowblue!97] (0.7109,2.5909) rectangle (0.9341,2.8141);
\fill[glowblue!97] (0.9459,2.5909) rectangle (1.1691,2.8141);
\fill[glowblue!97] (1.1809,2.5909) rectangle (1.4041,2.8141);
\fill[glowblue!97] (1.4159,2.5909) rectangle (1.6391,2.8141);
\fill[glowblue!97] (1.6509,2.5909) rectangle (1.8741,2.8141);
\fill[glowblue!97] (1.8859,2.5909) rectangle (2.1091,2.8141);
\fill[glowblue!97] (2.1209,2.5909) rectangle (2.3441,2.8141);
\fill[glowblue!97] (2.3559,2.5909) rectangle (2.5791,2.8141);
\fill[glowblue!97] (2.5909,2.5909) rectangle (2.8141,2.8141);
\fill[glowblue!97] (0.0059,2.3559) rectangle (0.2291,2.5791);
\fill[glowgold!97] (0.2409,2.3559) rectangle (0.4641,2.5791);
\fill[glowblue!97] (0.4759,2.3559) rectangle (0.6991,2.5791);
\fill[glowgold!97] (0.7109,2.3559) rectangle (0.9341,2.5791);
\fill[glowblue!97] (0.9459,2.3559) rectangle (1.1691,2.5791);
\fill[glowblue!97] (1.1809,2.3559) rectangle (1.4041,2.5791);
\fill[glowblue!97] (1.4159,2.3559) rectangle (1.6391,2.5791);
\fill[glowgold!97] (1.6509,2.3559) rectangle (1.8741,2.5791);
\fill[glowgold!97] (1.8859,2.3559) rectangle (2.1091,2.5791);
\fill[glowgold!97] (2.1209,2.3559) rectangle (2.3441,2.5791);
\fill[glowblue!97] (2.3559,2.3559) rectangle (2.5791,2.5791);
\fill[glowgold!97] (2.5909,2.3559) rectangle (2.8141,2.5791);
\fill[glowblue!97] (0.0059,2.1209) rectangle (0.2291,2.3441);
\fill[glowgold!97] (0.2409,2.1209) rectangle (0.4641,2.3441);
\fill[glowgold!97] (0.4759,2.1209) rectangle (0.6991,2.3441);
\fill[glowblue!97] (0.7109,2.1209) rectangle (0.9341,2.3441);
\fill[glowgold!97] (0.9459,2.1209) rectangle (1.1691,2.3441);
\fill[glowblue!97] (1.1809,2.1209) rectangle (1.4041,2.3441);
\fill[glowblue!97] (1.4159,2.1209) rectangle (1.6391,2.3441);
\fill[glowblue!97] (1.6509,2.1209) rectangle (1.8741,2.3441);
\fill[glowgold!97] (1.8859,2.1209) rectangle (2.1091,2.3441);
\fill[glowgold!97] (2.1209,2.1209) rectangle (2.3441,2.3441);
\fill[glowgold!97] (2.3559,2.1209) rectangle (2.5791,2.3441);
\fill[glowblue!97] (2.5909,2.1209) rectangle (2.8141,2.3441);
\fill[glowblue!97] (0.0059,1.8859) rectangle (0.2291,2.1091);
\fill[glowblue!97] (0.2409,1.8859) rectangle (0.4641,2.1091);
\fill[glowgold!97] (0.4759,1.8859) rectangle (0.6991,2.1091);
\fill[glowgold!97] (0.7109,1.8859) rectangle (0.9341,2.1091);
\fill[glowblue!97] (0.9459,1.8859) rectangle (1.1691,2.1091);
\fill[glowgold!97] (1.1809,1.8859) rectangle (1.4041,2.1091);
\fill[glowblue!97] (1.4159,1.8859) rectangle (1.6391,2.1091);
\fill[glowblue!97] (1.6509,1.8859) rectangle (1.8741,2.1091);
\fill[glowblue!97] (1.8859,1.8859) rectangle (2.1091,2.1091);
\fill[glowgold!97] (2.1209,1.8859) rectangle (2.3441,2.1091);
\fill[glowgold!97] (2.3559,1.8859) rectangle (2.5791,2.1091);
\fill[glowgold!97] (2.5909,1.8859) rectangle (2.8141,2.1091);
\fill[glowblue!97] (0.0059,1.6509) rectangle (0.2291,1.8741);
\fill[glowgold!97] (0.2409,1.6509) rectangle (0.4641,1.8741);
\fill[glowblue!97] (0.4759,1.6509) rectangle (0.6991,1.8741);
\fill[glowgold!97] (0.7109,1.6509) rectangle (0.9341,1.8741);
\fill[glowgold!97] (0.9459,1.6509) rectangle (1.1691,1.8741);
\fill[glowblue!97] (1.1809,1.6509) rectangle (1.4041,1.8741);
\fill[glowgold!97] (1.4159,1.6509) rectangle (1.6391,1.8741);
\fill[glowblue!97] (1.6509,1.6509) rectangle (1.8741,1.8741);
\fill[glowblue!97] (1.8859,1.6509) rectangle (2.1091,1.8741);
\fill[glowblue!97] (2.1209,1.6509) rectangle (2.3441,1.8741);
\fill[glowgold!97] (2.3559,1.6509) rectangle (2.5791,1.8741);
\fill[glowgold!97] (2.5909,1.6509) rectangle (2.8141,1.8741);
\fill[glowblue!97] (0.0059,1.4159) rectangle (0.2291,1.6391);
\fill[glowgold!97] (0.2409,1.4159) rectangle (0.4641,1.6391);
\fill[glowgold!97] (0.4759,1.4159) rectangle (0.6991,1.6391);
\fill[glowblue!97] (0.7109,1.4159) rectangle (0.9341,1.6391);
\fill[glowgold!97] (0.9459,1.4159) rectangle (1.1691,1.6391);
\fill[glowgold!97] (1.1809,1.4159) rectangle (1.4041,1.6391);
\fill[glowblue!97] (1.4159,1.4159) rectangle (1.6391,1.6391);
\fill[glowgold!97] (1.6509,1.4159) rectangle (1.8741,1.6391);
\fill[glowblue!97] (1.8859,1.4159) rectangle (2.1091,1.6391);
\fill[glowblue!97] (2.1209,1.4159) rectangle (2.3441,1.6391);
\fill[glowblue!97] (2.3559,1.4159) rectangle (2.5791,1.6391);
\fill[glowgold!97] (2.5909,1.4159) rectangle (2.8141,1.6391);
\fill[glowblue!97] (0.0059,1.1809) rectangle (0.2291,1.4041);
\fill[glowgold!97] (0.2409,1.1809) rectangle (0.4641,1.4041);
\fill[glowgold!97] (0.4759,1.1809) rectangle (0.6991,1.4041);
\fill[glowgold!97] (0.7109,1.1809) rectangle (0.9341,1.4041);
\fill[glowblue!97] (0.9459,1.1809) rectangle (1.1691,1.4041);
\fill[glowgold!97] (1.1809,1.1809) rectangle (1.4041,1.4041);
\fill[glowgold!97] (1.4159,1.1809) rectangle (1.6391,1.4041);
\fill[glowblue!97] (1.6509,1.1809) rectangle (1.8741,1.4041);
\fill[glowgold!97] (1.8859,1.1809) rectangle (2.1091,1.4041);
\fill[glowblue!97] (2.1209,1.1809) rectangle (2.3441,1.4041);
\fill[glowblue!97] (2.3559,1.1809) rectangle (2.5791,1.4041);
\fill[glowblue!97] (2.5909,1.1809) rectangle (2.8141,1.4041);
\fill[glowblue!97] (0.0059,0.9459) rectangle (0.2291,1.1691);
\fill[glowblue!97] (0.2409,0.9459) rectangle (0.4641,1.1691);
\fill[glowgold!97] (0.4759,0.9459) rectangle (0.6991,1.1691);
\fill[glowgold!97] (0.7109,0.9459) rectangle (0.9341,1.1691);
\fill[glowgold!97] (0.9459,0.9459) rectangle (1.1691,1.1691);
\fill[glowblue!97] (1.1809,0.9459) rectangle (1.4041,1.1691);
\fill[glowgold!97] (1.4159,0.9459) rectangle (1.6391,1.1691);
\fill[glowgold!97] (1.6509,0.9459) rectangle (1.8741,1.1691);
\fill[glowblue!97] (1.8859,0.9459) rectangle (2.1091,1.1691);
\fill[glowgold!97] (2.1209,0.9459) rectangle (2.3441,1.1691);
\fill[glowblue!97] (2.3559,0.9459) rectangle (2.5791,1.1691);
\fill[glowblue!97] (2.5909,0.9459) rectangle (2.8141,1.1691);
\fill[glowblue!97] (0.0059,0.7109) rectangle (0.2291,0.9341);
\fill[glowblue!97] (0.2409,0.7109) rectangle (0.4641,0.9341);
\fill[glowblue!97] (0.4759,0.7109) rectangle (0.6991,0.9341);
\fill[glowgold!97] (0.7109,0.7109) rectangle (0.9341,0.9341);
\fill[glowgold!97] (0.9459,0.7109) rectangle (1.1691,0.9341);
\fill[glowgold!97] (1.1809,0.7109) rectangle (1.4041,0.9341);
\fill[glowblue!97] (1.4159,0.7109) rectangle (1.6391,0.9341);
\fill[glowgold!97] (1.6509,0.7109) rectangle (1.8741,0.9341);
\fill[glowgold!97] (1.8859,0.7109) rectangle (2.1091,0.9341);
\fill[glowblue!97] (2.1209,0.7109) rectangle (2.3441,0.9341);
\fill[glowgold!97] (2.3559,0.7109) rectangle (2.5791,0.9341);
\fill[glowblue!97] (2.5909,0.7109) rectangle (2.8141,0.9341);
\fill[glowblue!97] (0.0059,0.4759) rectangle (0.2291,0.6991);
\fill[glowblue!97] (0.2409,0.4759) rectangle (0.4641,0.6991);
\fill[glowblue!97] (0.4759,0.4759) rectangle (0.6991,0.6991);
\fill[glowblue!97] (0.7109,0.4759) rectangle (0.9341,0.6991);
\fill[glowgold!97] (0.9459,0.4759) rectangle (1.1691,0.6991);
\fill[glowgold!97] (1.1809,0.4759) rectangle (1.4041,0.6991);
\fill[glowgold!97] (1.4159,0.4759) rectangle (1.6391,0.6991);
\fill[glowblue!97] (1.6509,0.4759) rectangle (1.8741,0.6991);
\fill[glowgold!97] (1.8859,0.4759) rectangle (2.1091,0.6991);
\fill[glowgold!97] (2.1209,0.4759) rectangle (2.3441,0.6991);
\fill[glowblue!97] (2.3559,0.4759) rectangle (2.5791,0.6991);
\fill[glowgold!97] (2.5909,0.4759) rectangle (2.8141,0.6991);
\fill[glowblue!97] (0.0059,0.2409) rectangle (0.2291,0.4641);
\fill[glowgold!97] (0.2409,0.2409) rectangle (0.4641,0.4641);
\fill[glowblue!97] (0.4759,0.2409) rectangle (0.6991,0.4641);
\fill[glowblue!97] (0.7109,0.2409) rectangle (0.9341,0.4641);
\fill[glowblue!97] (0.9459,0.2409) rectangle (1.1691,0.4641);
\fill[glowgold!97] (1.1809,0.2409) rectangle (1.4041,0.4641);
\fill[glowgold!97] (1.4159,0.2409) rectangle (1.6391,0.4641);
\fill[glowgold!97] (1.6509,0.2409) rectangle (1.8741,0.4641);
\fill[glowblue!97] (1.8859,0.2409) rectangle (2.1091,0.4641);
\fill[glowgold!97] (2.1209,0.2409) rectangle (2.3441,0.4641);
\fill[glowgold!97] (2.3559,0.2409) rectangle (2.5791,0.4641);
\fill[glowblue!97] (2.5909,0.2409) rectangle (2.8141,0.4641);
\fill[glowblue!97] (0.0059,0.0059) rectangle (0.2291,0.2291);
\fill[glowblue!97] (0.2409,0.0059) rectangle (0.4641,0.2291);
\fill[glowgold!97] (0.4759,0.0059) rectangle (0.6991,0.2291);
\fill[glowblue!97] (0.7109,0.0059) rectangle (0.9341,0.2291);
\fill[glowblue!97] (0.9459,0.0059) rectangle (1.1691,0.2291);
\fill[glowblue!97] (1.1809,0.0059) rectangle (1.4041,0.2291);
\fill[glowgold!97] (1.4159,0.0059) rectangle (1.6391,0.2291);
\fill[glowgold!97] (1.6509,0.0059) rectangle (1.8741,0.2291);
\fill[glowgold!97] (1.8859,0.0059) rectangle (2.1091,0.2291);
\fill[glowblue!97] (2.1209,0.0059) rectangle (2.3441,0.2291);
\fill[glowgold!97] (2.3559,0.0059) rectangle (2.5791,0.2291);
\fill[glowgold!97] (2.5909,0.0059) rectangle (2.8141,0.2291);
\node[] at (1.41,-0.34) {Paley signs};
\draw[black!17] (4.88,0.18) to (12.34,0.18);
\node[anchor=east] at (4.855,0.18) {$0$};
\draw[black!17] (4.88,0.8175) to (12.34,0.8175);
\node[anchor=east] at (4.855,0.8175) {$0.05$};
\draw[black!17] (4.88,1.455) to (12.34,1.455);
\node[anchor=east] at (4.855,1.455) {$0.1$};
\draw[black!17] (4.88,2.0925) to (12.34,2.0925);
\node[anchor=east] at (4.855,2.0925) {$0.15$};
\draw[black!17] (4.88,2.73) to (12.34,2.73);
\node[anchor=east] at (4.855,2.73) {$0.2$};
\draw[black!55] (4.88,0.18) to (4.88,0.115);
\node[anchor=north] at (4.88,0.11) {$0$};
\draw[black!55] (6.745,0.18) to (6.745,0.115);
\node[anchor=north] at (6.745,0.11) {$0.25$};
\draw[black!55] (8.61,0.18) to (8.61,0.115);
\node[anchor=north] at (8.61,0.11) {$0.5$};
\draw[black!55] (10.475,0.18) to (10.475,0.115);
\node[anchor=north] at (10.475,0.11) {$0.75$};
\draw[black!55] (12.34,0.18) to (12.34,0.115);
\node[anchor=north] at (12.34,0.11) {$1$};
\draw[black!55] (4.88,0.18) to (12.34,0.18);
\draw[black!55] (4.88,0.18) to (4.88,2.73);
\node[anchor=west] at (12.36,0.18) {$t$};
\draw[glowblue,line width=1.1pt] plot coordinates {(4.88,0.18) (4.9546,0.1803) (5.0292,0.1813) (5.1038,0.1829) (5.1784,0.1851) (5.253,0.188) (5.3276,0.1915) (5.4022,0.1956) (5.4768,0.2003) (5.5514,0.2057) (5.626,0.2117) (5.7006,0.2184) (5.7752,0.2256) (5.8498,0.2334) (5.9244,0.2419) (5.999,0.251) (6.0736,0.2606) (6.1482,0.2709) (6.2228,0.2818) (6.2974,0.2932) (6.372,0.3052) (6.4466,0.3178) (6.5212,0.3309) (6.5958,0.3447) (6.6704,0.3589) (6.745,0.3737) (6.8196,0.3891) (6.8942,0.405) (6.9688,0.4214) (7.0434,0.4384) (7.118,0.4558) (7.1926,0.4738) (7.2672,0.4923) (7.3418,0.5112) (7.4164,0.5307) (7.491,0.5506) (7.5656,0.5711) (7.6402,0.592) (7.7148,0.6133) (7.7894,0.6351) (7.864,0.6574) (7.9386,0.68) (8.0132,0.7032) (8.0878,0.7267) (8.1624,0.7507) (8.237,0.7751) (8.3116,0.7999) (8.3862,0.8251) (8.4608,0.8507) (8.5354,0.8767) (8.61,0.9031) (8.6846,0.9299) (8.7592,0.957) (8.8338,0.9845) (8.9084,1.0123) (8.983,1.0406) (9.0576,1.0691) (9.1322,1.098) (9.2068,1.1273) (9.2814,1.1569) (9.356,1.1868) (9.4306,1.217) (9.5052,1.2476) (9.5798,1.2784) (9.6544,1.3096) (9.729,1.3411) (9.8036,1.3729) (9.8782,1.4049) (9.9528,1.4373) (10.0274,1.4699) (10.102,1.5029) (10.1766,1.5361) (10.2512,1.5695) (10.3258,1.6033) (10.4004,1.6373) (10.475,1.6716) (10.5496,1.7061) (10.6242,1.7409) (10.6988,1.7759) (10.7734,1.8112) (10.848,1.8467) (10.9226,1.8824) (10.9972,1.9184) (11.0718,1.9546) (11.1464,1.9911) (11.221,2.0278) (11.2956,2.0647) (11.3702,2.1018) (11.4448,2.1391) (11.5194,2.1766) (11.594,2.2144) (11.6686,2.2523) (11.7432,2.2905) (11.8178,2.3288) (11.8924,2.3674) (11.967,2.4062) (12.0416,2.4451) (12.1162,2.4842) (12.1908,2.5236) (12.2654,2.5631) (12.34,2.6028)};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 36.}} Pressure difference for the Paley magnet at $T=1$, evaluated with the exact spin counts. The block product remains unpolarized up to and including unit strength.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\section{Hadamard bases and block partitions}

Keeping a specified part of the interaction is a physical operation on bonds. Experiments on a patterned array can instead give direct access to collective variables, with coefficients given by the columns of a Hadamard matrix. When can one perform the same operation simply by changing the mode energies?

Take the normalized Walsh matrix with columns proportional to
$$(1,1,1,1)^t,\qquad(1,-1,1,-1)^t,\qquad(1,1,-1,-1)^t,\qquad(1,-1,-1,1)^t$$
and group the first $2$ sites together and the last $2$ together. Inside each block, columns $1,3$ give the same line, as do columns $2,4$. Keeping just the diagonal blocks of the exchange replaces $\lambda_1,\lambda_3$ by their average and $\lambda_2,\lambda_4$ by theirs. In particular we can compute the eigenvalues of the remaining exchange by subtracting these averages in the original basis.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue!97] (0.0147,1.7847) rectangle (0.5753,2.3453);
\fill[glowblue!97] (0.6048,1.7847) rectangle (1.1652,2.3453);
\fill[glowblue!97] (1.1947,1.7847) rectangle (1.7552,2.3453);
\fill[glowblue!97] (1.7847,1.7847) rectangle (2.3453,2.3453);
\fill[glowblue!97] (0.0147,1.1947) rectangle (0.5753,1.7552);
\fill[glowblue!97] (0.6048,1.1947) rectangle (1.1652,1.7552);
\fill[glowgold!97] (1.1947,1.1947) rectangle (1.7552,1.7552);
\fill[glowgold!97] (1.7847,1.1947) rectangle (2.3453,1.7552);
\fill[glowblue!97] (0.0147,0.6048) rectangle (0.5753,1.1652);
\fill[glowgold!97] (0.6048,0.6048) rectangle (1.1652,1.1652);
\fill[glowblue!97] (1.1947,0.6048) rectangle (1.7552,1.1652);
\fill[glowgold!97] (1.7847,0.6048) rectangle (2.3453,1.1652);
\fill[glowblue!97] (0.0147,0.0147) rectangle (0.5753,0.5753);
\fill[glowgold!97] (0.6048,0.0147) rectangle (1.1652,0.5753);
\fill[glowgold!97] (1.1947,0.0147) rectangle (1.7552,0.5753);
\fill[glowblue!97] (1.7847,0.0147) rectangle (2.3453,0.5753);
\node[] at (1.18,-0.34) {Columns $1,3,2,4$};
\draw[white,line width=1.3pt] (0,0) rectangle (1.18,1.18);
\draw[white,line width=1.3pt] (0,1.18) rectangle (1.18,2.36);
\draw[white,line width=1.3pt] (1.18,0) rectangle (2.36,1.18);
\draw[white,line width=1.3pt] (1.18,1.18) rectangle (2.36,2.36);
\fill[sea!100] (4.8647,1.7847) rectangle (5.4252,2.3453);
\node[white] at (5.145,2.065) {$1/2$};
\fill[black!5] (5.4547,1.7847) rectangle (6.0152,2.3453);
\fill[sea!100] (6.0447,1.7847) rectangle (6.6052,2.3453);
\node[white] at (6.325,2.065) {$1/2$};
\fill[black!5] (6.6347,1.7847) rectangle (7.1952,2.3453);
\fill[black!5] (4.8647,1.1947) rectangle (5.4252,1.7552);
\fill[sea!100] (5.4547,1.1947) rectangle (6.0152,1.7552);
\node[white] at (5.735,1.475) {$1/2$};
\fill[black!5] (6.0447,1.1947) rectangle (6.6052,1.7552);
\fill[sea!100] (6.6347,1.1947) rectangle (7.1952,1.7552);
\node[white] at (6.915,1.475) {$1/2$};
\fill[sea!100] (4.8647,0.6048) rectangle (5.4252,1.1652);
\node[white] at (5.145,0.885) {$1/2$};
\fill[black!5] (5.4547,0.6048) rectangle (6.0152,1.1652);
\fill[sea!100] (6.0447,0.6048) rectangle (6.6052,1.1652);
\node[white] at (6.325,0.885) {$1/2$};
\fill[black!5] (6.6347,0.6048) rectangle (7.1952,1.1652);
\fill[black!5] (4.8647,0.0147) rectangle (5.4252,0.5753);
\fill[sea!100] (5.4547,0.0147) rectangle (6.0152,0.5753);
\node[white] at (5.735,0.295) {$1/2$};
\fill[black!5] (6.0447,0.0147) rectangle (6.6052,0.5753);
\fill[sea!100] (6.6347,0.0147) rectangle (7.1952,0.5753);
\node[white] at (6.915,0.295) {$1/2$};
\node[] at (6.03,-0.34) {$P$};
\fill[sea] (9.1979,0) rectangle (9.8921,0.59);
\fill[sea] (10.0879,0) rectangle (10.7821,1.18);
\fill[sea] (10.9779,0) rectangle (11.6721,0.59);
\fill[sea] (11.8679,0) rectangle (12.5621,1.18);
\draw[black!53] (9.1,0) to (12.66,0);
\node[] at (10.88,-0.36) {$P\lambda=(1,2,1,2)^t$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 37.}} Walsh pinching at order $4$. The signs on the left exhibit the rank one rectangles. In the original order of modes take $\lambda=(4,3,-2,1)^t$. The green bars give the averaged parameters.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

What makes this calculation possible? We consider a normalized complex Hadamard matrix $U$ on $N$ sites, with columns $u_i$, and a partition $\mathcal B$ of the sites. With the notation of Theorem~\ref{blocksG}, put
$$A_\lambda=\sum_i\lambda_i u_i u_i^*,\qquad \mathcal E A=\sum_{B\in\mathcal B}\Pi_B A\Pi_B,\qquad P_{ij}=\sum_{B\in\mathcal B}|u_i^*\Pi_B u_j|^2$$
where $\lambda$ is real. We call $\mathcal E$ the pinching by the physical blocks. The matrix $P$ acts on modes. It records the result of pinching $A_\lambda$ and then taking the diagonal in the basis $U$. The full pinched matrix can also have entries off this diagonal. We use
$$R_\lambda=A_\lambda-\mathcal E A_\lambda,\qquad \alpha=\frac{\|R_\lambda\|_1}N$$
as in the exchange on $2$ real components. We use the trace norm on matrices and the sum of absolute values on vectors. Unless a pressure is mentioned the assertions here are finite matrix statements.

Recall the generalized tensor product of Hosoya and Suzuki \cite{HS}. Start with $k$ normalized Hadamard matrices $V^a$ of order $m$ and $m$ such matrices $W^c$ of order $k$. Form an $m$ by $m$ array of blocks of size $k$, putting
$$\operatorname{diag}(V^1_{xc},\ldots,V^k_{xc})W^c$$
in position $(x,c)$. Taking $V^a=V$ for every $a$ gives the construction of Di\c{t}\u{a} \cite{Dita}. To see the rank one rectangles, group the rows by their position $a$ inside the blocks. For each fixed $a,c$ the resulting rectangle is the product of column $c$ of $V^a$ and row $a$ of $W^c$. Conversely, rank one means that the ratio of any two columns in the same class is constant on each of the prescribed row blocks. This is the criterion of Hosoya and Suzuki in Lemma 4.3 of \cite{HS}.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Pinching in a flat basis]\label{mixrigid}
For a normalized complex Hadamard matrix $U$ and any partition of its rows the following conditions are equivalent.
\begin{enumerate}
\item The pinching $\mathcal E$ preserves the algebra of matrices diagonal in the basis $U$.
\item The stochastic matrix $P$ satisfies $P^2=P$.
\item For every real $\lambda$ we have $\|R_\lambda\|_1=\|(I-P)\lambda\|_1$.
\item For some $k,m$ with $N=km$, the physical partition has $k$ blocks of size $m$ and the modes have a partition into $m$ classes of size $k$ such that every block of rows restricted to any class of columns has rank one.
\end{enumerate}
In this case $P$ averages within the mode classes. Up to the choice of order within the $2$ partitions, the entries are
$$U_{(a,x),(c,y)}=V^a_{xc}W^c_{ay}$$
with normalized complex Hadamard matrices $V^a$ of order $m$ for $1\le a\le k$ and $W^c$ of order $k$ for $1\le c\le m$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The linear map $F(\lambda)=A_\lambda$ is an isometry from real Euclidean space into the self-adjoint matrices with Hilbert-Schmidt norm $\|\cdot\|_2$. Taking the diagonal in the basis $U$ is its adjoint. Since pinching is an orthogonal projection,
$$\|\mathcal E A_\lambda-A_{P\lambda}\|_2^2=\lambda^t(P-P^2)\lambda$$
by the Pythagorean identity. Thus $(1)$ and $(2)$ are equivalent, using complex linearity to pass from self-adjoint matrices to the algebra. If $(1)$ holds, $R_\lambda=A_{(I-P)\lambda}$, giving $(3)$.

Allocate one vertex to each mode and join $i,j$ if $P_{ij}>0$. The fixed vectors of $P$ are the vectors constant on each connected component, by the difference of squares formula
$$v^t(I-P)v=\frac12\sum_{ij}P_{ij}(v_i-v_j)^2$$
for real $v$. Under $(2)$ the matrix $P$ is the orthogonal projection onto these vectors. Thus on each component it averages the entries. Write $s_B=\#B/N$. Flatness gives
$$P_{ii}=\sum_B s_B^2$$
independently of $i$, and hence each component has the same size $k=1/\sum_B s_B^2$.

Let $C$ be such a component. The projection $A_{\mathbf1_C}$ is fixed by $\mathcal E$, since $\mathcal E A_{\mathbf1_C}=A_{P\mathbf1_C}$. Its restriction to a physical block $B$ is a projection of trace $r_B=ks_B$ by flatness. This is the rank of the submatrix $U_{B,C}$, since the restriction is $U_{B,C}U_{B,C}^*$. We now have
$$\sum_B r_B=k,\qquad \sum_B r_B^2=k^2\sum_B s_B^2=k$$
and every $r_B$ is a strictly positive integer. Thus each is $1$. There are $k$ blocks, each of size $m=N/k$. This proves $(4)$.

Conversely, under $(4)$ choose a unit vector $v_{ac}$ spanning the column line in block $a$ and class $c$. Write the corresponding submatrix as $v_{ac} w_{ac}^t$. Each of its columns has norm $1/\sqrt k$, so $w_{ac}$ has norm $1$ with entries of modulus $1/\sqrt k$ and $v_{ac}$ has entries of modulus $1/\sqrt m$. Orthogonality of the rows within block $a$ gives $\sum_c v_{ac}v_{ac}^*=I_m$. Orthogonality of the columns within class $c$ gives $\sum_a\bar w_{ac}w_{ac}^t=I_k$. Thus we can take the $v_{ac}$ as columns of $V^a$ and the $w_{ac}^t$ as rows of $W^c$. In the physical block $a$ the pinching of a single $u_i u_i^*$ with $i$ in class $c$ is $v_{ac}v_{ac}^*/k$. The off-diagonal blocks of the sum of these projections over the class vanish by orthogonality of the rows of $W^c$. Therefore
$$\mathcal E(u_i u_i^*)=\frac1k\sum_{j\in C}u_j u_j^*,\qquad i\in C$$
which gives $(1)$. The same orthogonality calculation shows that any matrices of the displayed product form yield a normalized complex Hadamard matrix.

To see the force of $(3)$, assume there are at least $2$ physical blocks, the one-block case being immediate. For $\lambda=e_i$ the restriction of $R_{e_i}$ to $u_i^\perp$ as a quadratic form is negative semidefinite. Its trace is zero and
$$u_i^*R_{e_i}u_i=1-\sum_B s_B^2>0$$
so it has exactly one positive eigenvalue. Its trace norm is twice that eigenvalue. Its diagonal in the mode basis has just one positive entry, at $i$, since this diagonal is $(I-P)e_i$. Condition $(3)$ forces the displayed Rayleigh quotient to be the largest eigenvalue. Hence $\mathcal E(u_i u_i^*)u_i$ is proportional to $u_i$. On each block $B$ this vector equals $s_B\Pi_B u_i$, and none of these restrictions vanishes. All $s_B$ coincide, say with $1/k$.

For each $j$ the vectors $\sqrt k\Pi_B u_j$ are orthonormal as $B$ varies. Write $Q_j$ for the projection onto their span, so $\mathcal E(u_j u_j^*)=Q_j/k$. Suppose $i\ne j$ and $P_{ij}>0$. For $\lambda=e_i+t e_j$ with $t>0$ small enough, the diagonal of $R_\lambda$ in the basis $U$ again has just one positive entry, at $i$. Indeed the entry at $j$ is $-P_{ji}+t(1-1/k)$. By $(3)$ this positive diagonal entry equals the sum of the positive eigenvalues, so $u_i$ is a maximizing eigenvector. Subtracting the equation for $e_i$ gives $Q_j u_i\in\mathbb C u_i$. Since $u_i^*Q_j u_i=kP_{ij}>0$, we get $Q_j u_i=u_i$. Thus on every block the restrictions of $u_i,u_j$ are proportional. In particular $P_{ij}=1/k$.

Proportionality on each block is transitive, and conversely it gives $P_{ij}=1/k$. Each row of $P$ sums to $1$, so each equivalence class has size $k$. This proves $(2)$ from $(3)$.
\end{proof}

We can also read the first condition in terms of column ratios. Let $M_{xy}$ be $1$ when $x,y$ belong to the same physical block and $0$ otherwise. Write $D_j=\operatorname{diag}(u_j)$. Since $D_j^*D_j=I/N$ we have
$$\mathcal E(u_ju_j^*)=D_j M D_j^*,\qquad \mathcal E(u_ju_j^*)u_i=\frac1N D_j M(D_j^{-1}u_i)$$
so the condition says precisely that every column ratio $D_j^{-1}u_i$ is an eigenvector of $M$. This is the defining condition for $M$ to belong to the Nomura algebra of $U$. This connects the pinching test with the partition criterion of Hosoya and Suzuki \cite{HS}.

In operator algebra terms, the block algebra and the algebra diagonal in $U$ form a commuting square. Indeed the trace-preserving expectations onto them are $\mathcal E$ and
$$\mathcal F(X)=\sum_i u_iu_i^* X u_iu_i^*$$
respectively. Both are orthogonal projections for the Hilbert-Schmidt scalar product. Invariance of the range of $\mathcal F$ under $\mathcal E$ is equivalent to $\mathcal E\mathcal F=\mathcal F\mathcal E$, since its orthogonal complement is then invariant too. Their product projects onto the intersection, spanned by the sums of $u_iu_i^*$ over the mode classes. For the connection with intermediate subfactors in the case of Di\c{t}\u{a} matrices see \cite{Nicoara}.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!27] (0.275,3.025) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.275,3.025) to (0.4976,3.025);
\filldraw[fill=white,draw=black!27] (0.825,3.025) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.825,3.025) to (1.0476,3.025);
\filldraw[fill=white,draw=black!27] (1.375,3.025) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.375,3.025) to (1.5976,3.025);
\filldraw[fill=white,draw=black!27] (1.925,3.025) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.925,3.025) to (2.1476,3.025);
\filldraw[fill=white,draw=black!27] (2.475,3.025) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.475,3.025) to (2.6976,3.025);
\filldraw[fill=white,draw=black!27] (3.025,3.025) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.025,3.025) to (3.2476,3.025);
\filldraw[fill=white,draw=black!27] (0.275,2.475) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.275,2.475) to (0.4976,2.475);
\filldraw[fill=white,draw=black!27] (0.825,2.475) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.825,2.475) to (1.0476,2.475);
\filldraw[fill=white,draw=black!27] (1.375,2.475) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.375,2.475) to (1.2637,2.6678);
\filldraw[fill=white,draw=black!27] (1.925,2.475) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.925,2.475) to (1.8137,2.6678);
\filldraw[fill=white,draw=black!27] (2.475,2.475) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.475,2.475) to (2.3637,2.2822);
\filldraw[fill=white,draw=black!27] (3.025,2.475) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.025,2.475) to (2.9137,2.2822);
\filldraw[fill=white,draw=black!27] (0.275,1.925) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.275,1.925) to (0.4976,1.925);
\filldraw[fill=white,draw=black!27] (0.825,1.925) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.825,1.925) to (1.0476,1.925);
\filldraw[fill=white,draw=black!27] (1.375,1.925) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.375,1.925) to (1.2637,1.7322);
\filldraw[fill=white,draw=black!27] (1.925,1.925) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.925,1.925) to (1.8137,1.7322);
\filldraw[fill=white,draw=black!27] (2.475,1.925) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.475,1.925) to (2.3637,2.1178);
\filldraw[fill=white,draw=black!27] (3.025,1.925) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.025,1.925) to (2.9137,2.1178);
\filldraw[fill=white,draw=black!27] (0.275,1.375) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.275,1.375) to (0.4976,1.375);
\filldraw[fill=white,draw=black!27] (0.825,1.375) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.825,1.375) to (0.6024,1.375);
\filldraw[fill=white,draw=black!27] (1.375,1.375) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.375,1.375) to (1.5976,1.375);
\filldraw[fill=white,draw=black!27] (1.925,1.375) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.925,1.375) to (1.7024,1.375);
\filldraw[fill=white,draw=black!27] (2.475,1.375) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.475,1.375) to (2.6976,1.375);
\filldraw[fill=white,draw=black!27] (3.025,1.375) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.025,1.375) to (2.8024,1.375);
\filldraw[fill=white,draw=black!27] (0.275,0.825) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.275,0.825) to (0.4976,0.825);
\filldraw[fill=white,draw=black!27] (0.825,0.825) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.825,0.825) to (0.6024,0.825);
\filldraw[fill=white,draw=black!27] (1.375,0.825) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.375,0.825) to (1.2637,1.0178);
\filldraw[fill=white,draw=black!27] (1.925,0.825) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.925,0.825) to (2.0363,0.6322);
\filldraw[fill=white,draw=black!27] (2.475,0.825) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.475,0.825) to (2.3637,0.6322);
\filldraw[fill=white,draw=black!27] (3.025,0.825) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.025,0.825) to (3.1363,1.0178);
\filldraw[fill=white,draw=black!27] (0.275,0.275) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.275,0.275) to (0.4976,0.275);
\filldraw[fill=white,draw=black!27] (0.825,0.275) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.825,0.275) to (0.6024,0.275);
\filldraw[fill=white,draw=black!27] (1.375,0.275) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.375,0.275) to (1.2637,0.0822);
\filldraw[fill=white,draw=black!27] (1.925,0.275) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.925,0.275) to (2.0363,0.4678);
\filldraw[fill=white,draw=black!27] (2.475,0.275) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.475,0.275) to (2.3637,0.4678);
\filldraw[fill=white,draw=black!27] (3.025,0.275) circle (0.2272);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.025,0.275) to (3.1363,0.0822);
\node[] at (1.65,-0.34) {Basis of order $6$};
\draw[black!36] (0,0) rectangle (1.1,1.65);
\draw[black!36] (1.1,0) rectangle (2.2,1.65);
\draw[black!36] (2.2,0) rectangle (3.3,1.65);
\draw[black!36] (0,1.65) rectangle (1.1,3.3);
\draw[black!36] (1.1,1.65) rectangle (2.2,3.3);
\draw[black!36] (2.2,1.65) rectangle (3.3,3.3);
\fill[sea!100] (5.0538,2.7638) rectangle (5.5762,3.2863);
\fill[sea!100] (5.6037,2.7638) rectangle (6.1263,3.2863);
\fill[black!5] (6.1538,2.7638) rectangle (6.6762,3.2863);
\fill[black!5] (6.7037,2.7638) rectangle (7.2263,3.2863);
\fill[black!5] (7.2538,2.7638) rectangle (7.7763,3.2863);
\fill[black!5] (7.8038,2.7638) rectangle (8.3263,3.2863);
\fill[sea!100] (5.0538,2.2138) rectangle (5.5762,2.7363);
\fill[sea!100] (5.6037,2.2138) rectangle (6.1263,2.7363);
\fill[black!5] (6.1538,2.2138) rectangle (6.6762,2.7363);
\fill[black!5] (6.7037,2.2138) rectangle (7.2263,2.7363);
\fill[black!5] (7.2538,2.2138) rectangle (7.7763,2.7363);
\fill[black!5] (7.8038,2.2138) rectangle (8.3263,2.7363);
\fill[black!5] (5.0538,1.6638) rectangle (5.5762,2.1863);
\fill[black!5] (5.6037,1.6638) rectangle (6.1263,2.1863);
\fill[sea!100] (6.1538,1.6638) rectangle (6.6762,2.1863);
\fill[sea!100] (6.7037,1.6638) rectangle (7.2263,2.1863);
\fill[black!5] (7.2538,1.6638) rectangle (7.7763,2.1863);
\fill[black!5] (7.8038,1.6638) rectangle (8.3263,2.1863);
\fill[black!5] (5.0538,1.1138) rectangle (5.5762,1.6362);
\fill[black!5] (5.6037,1.1138) rectangle (6.1263,1.6362);
\fill[sea!100] (6.1538,1.1138) rectangle (6.6762,1.6362);
\fill[sea!100] (6.7037,1.1138) rectangle (7.2263,1.6362);
\fill[black!5] (7.2538,1.1138) rectangle (7.7763,1.6362);
\fill[black!5] (7.8038,1.1138) rectangle (8.3263,1.6362);
\fill[black!5] (5.0538,0.5638) rectangle (5.5762,1.0863);
\fill[black!5] (5.6037,0.5638) rectangle (6.1263,1.0863);
\fill[black!5] (6.1538,0.5638) rectangle (6.6762,1.0863);
\fill[black!5] (6.7037,0.5638) rectangle (7.2263,1.0863);
\fill[sea!100] (7.2538,0.5638) rectangle (7.7763,1.0863);
\fill[sea!100] (7.8038,0.5638) rectangle (8.3263,1.0863);
\fill[black!5] (5.0538,0.0138) rectangle (5.5762,0.5363);
\fill[black!5] (5.6037,0.0138) rectangle (6.1263,0.5363);
\fill[black!5] (6.1538,0.0138) rectangle (6.6762,0.5363);
\fill[black!5] (6.7037,0.0138) rectangle (7.2263,0.5363);
\fill[sea!100] (7.2538,0.0138) rectangle (7.7763,0.5363);
\fill[sea!100] (7.8038,0.0138) rectangle (8.3263,0.5363);
\node[] at (6.69,-0.34) {$P$};
\fill[sea!100] (9.9738,2.7638) rectangle (10.4963,3.2863);
\fill[sea!100] (10.5237,2.7638) rectangle (11.0463,3.2863);
\fill[black!5] (11.0738,2.7638) rectangle (11.5963,3.2863);
\fill[black!5] (11.6238,2.7638) rectangle (12.1463,3.2863);
\fill[black!5] (12.1738,2.7638) rectangle (12.6963,3.2863);
\fill[black!5] (12.7238,2.7638) rectangle (13.2463,3.2863);
\fill[sea!100] (9.9738,2.2138) rectangle (10.4963,2.7363);
\fill[sea!100] (10.5237,2.2138) rectangle (11.0463,2.7363);
\fill[black!5] (11.0738,2.2138) rectangle (11.5963,2.7363);
\fill[black!5] (11.6238,2.2138) rectangle (12.1463,2.7363);
\fill[black!5] (12.1738,2.2138) rectangle (12.6963,2.7363);
\fill[black!5] (12.7238,2.2138) rectangle (13.2463,2.7363);
\fill[black!5] (9.9738,1.6638) rectangle (10.4963,2.1863);
\fill[black!5] (10.5237,1.6638) rectangle (11.0463,2.1863);
\fill[sea!100] (11.0738,1.6638) rectangle (11.5963,2.1863);
\fill[sea!100] (11.6238,1.6638) rectangle (12.1463,2.1863);
\fill[black!5] (12.1738,1.6638) rectangle (12.6963,2.1863);
\fill[black!5] (12.7238,1.6638) rectangle (13.2463,2.1863);
\fill[black!5] (9.9738,1.1138) rectangle (10.4963,1.6362);
\fill[black!5] (10.5237,1.1138) rectangle (11.0463,1.6362);
\fill[sea!100] (11.0738,1.1138) rectangle (11.5963,1.6362);
\fill[sea!100] (11.6238,1.1138) rectangle (12.1463,1.6362);
\fill[black!5] (12.1738,1.1138) rectangle (12.6963,1.6362);
\fill[black!5] (12.7238,1.1138) rectangle (13.2463,1.6362);
\fill[black!5] (9.9738,0.5638) rectangle (10.4963,1.0863);
\fill[black!5] (10.5237,0.5638) rectangle (11.0463,1.0863);
\fill[black!5] (11.0738,0.5638) rectangle (11.5963,1.0863);
\fill[black!5] (11.6238,0.5638) rectangle (12.1463,1.0863);
\fill[sea!100] (12.1738,0.5638) rectangle (12.6963,1.0863);
\fill[sea!100] (12.7238,0.5638) rectangle (13.2463,1.0863);
\fill[black!5] (9.9738,0.0138) rectangle (10.4963,0.5363);
\fill[black!5] (10.5237,0.0138) rectangle (11.0463,0.5363);
\fill[black!5] (11.0738,0.0138) rectangle (11.5963,0.5363);
\fill[black!5] (11.6238,0.0138) rectangle (12.1463,0.5363);
\fill[sea!100] (12.1738,0.0138) rectangle (12.6963,0.5363);
\fill[sea!100] (12.7238,0.0138) rectangle (13.2463,0.5363);
\node[] at (11.61,-0.34) {$P^2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 38.}} Tensor product of the Fourier tables of orders $2$ and $3$ with the columns grouped into pairs. Each of the $6$ rectangles has proportional columns. The stochastic matrix averages separately on $3$ pairs.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

The proof tests the trace norm identity on single modes and small positive combinations of $2$ modes. Hence it suffices to check these cases. There is also a quantitative test for the first condition in Hilbert-Schmidt norm. If $0\le\theta_j\le1$ are the eigenvalues of $P$, the total squared error on the $N$ column projections is
$$\sum_i\|\mathcal E(u_i u_i^*)-A_{P e_i}\|_2^2 =\sum_j\theta_j(1-\theta_j)$$
since $P$ is a compression of an orthogonal projection. For instance, each eigenvalue in $[a,1-a]$ with $0<a<1/2$ costs at least $a(1-a)$ in this sum.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (2.9182,1.005) rectangle (3.6501,1.5075);
\fill[glowblue] (3.8565,1.005) rectangle (4.5884,1.5075);
\fill[glowblue] (4.7949,1.005) rectangle (5.5268,2.01);
\draw[black!53] (0,1.005) to (5.63,1.005);
\node[] at (2.815,2.33) {Consecutive pairs};
\node[] at (2.815,-0.38) {$Tr(P-P^2)=0.5$};
\fill[sea] (10.8165,1.005) rectangle (11.5484,2.01);
\fill[sea] (11.7549,1.005) rectangle (12.4868,2.01);
\draw[black!53] (6.96,1.005) to (12.59,1.005);
\node[] at (9.775,2.33) {Opposite pairs};
\node[] at (9.775,-0.38) {$Tr(P-P^2)=0.0$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 39.}} Eigenvalues of $P$ for two partitions of $6$ cyclic sites. A value strictly between zero and one measures leakage out of the original diagonal algebra.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For any choice of the factors in Theorem~\ref{mixrigid} the exact trace criterion reads
$$\alpha=\frac1{km}\sum_{c=1}^m\sum_{y=1}^k \left|\lambda_{cy}-\frac1k\sum_{j=1}^k\lambda_{cj}\right|$$
and is unchanged if the factors are continuously deformed. It concerns disappearance of the pressure error under the hypotheses of Theorem~\ref{blocksF}. It does not specify the value of the pressure error at positive $\alpha$.

\smallskip
\noindent\textit{A trace norm criterion for general modes.} For a general basis, an average squared difference of the parameters can give too much weight to very large modes. Take all physical blocks to be singletons, $U$ flat, $\lambda_1=-\sqrt N$ and all the other entries zero. The upper eigenvalue of $R_\lambda$ is $1/\sqrt N$, and $\alpha=2(1-1/N)/\sqrt N$ tends to zero. Yet $N^{-1}Tr\, R_\lambda^2=1-1/N$. To obtain a criterion adapted to the trace norm we take square roots separately on the $2$ signs.

We first record a matrix estimate. For self-adjoint $D$ write $D=D_+-D_-$ with $D_\pm\ge0$ and $D_+D_-=0$. We use the Powers-St{\o}rmer inequality \cite{mixPS} in the form
$$\|X-Y\|_2^2\le\|X^2-Y^2\|_1,\qquad X,Y\ge0$$
which follows here by testing the trace norm against $\operatorname{sgn}(X-Y)$. Indeed the resulting trace is $Tr|X-Y|(X+Y)$. In an eigenbasis of $X-Y$ each diagonal entry of $X+Y$ dominates the absolute value of the corresponding eigenvalue of $X-Y$.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Sites} & \textcolor{glowblue}{Strength $-\sqrt N$} & \textcolor{glowblue}{$\|R_\lambda\|_1/N$} & \textcolor{glowblue}{$Tr\,R_\lambda^2/N$}\\
\hline
$4$ & $-2$ & $3/4$ & $3/4$\\
\hline
$16$ & $-4$ & $15/32$ & $15/16$\\
\hline
$64$ & $-8$ & $63/256$ & $63/64$\\
\hline
$256$ & $-16$ & $255/2048$ & $255/256$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 23.}} A single growing negative mode after removal of all site diagonals. The two norms behave differently even for a flat eigenvector.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{mixroot}
For any pinching $\mathcal E$ by orthogonal blocks and any self-adjoint $D$ put
$$L=\|D\|_1,\quad \delta=\|D-\mathcal E D\|_1,\quad d=\sum_{\sigma=\pm}\|\sqrt{D_\sigma}-\mathcal E\sqrt{D_\sigma}\|_2^2$$
where the norms are unnormalized. Then $d/3\le\delta\le 2\sqrt{2Ld}$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Write $B=\mathcal E D$. Let $Q_+$ project onto the spectral space of $B$ for $[0,\infty)$ and $Q_-=I-Q_+$. Put $X_\sigma=\sqrt{D_\sigma}$ and $Y_\sigma=\sqrt{B_\sigma}$. The mass assigned to opposite signs is
$$w=Tr(Q_-D_+)+Tr(Q_+D_-)=\frac{L-\|B\|_1}{2}\le\frac\delta2$$
since $Tr[(Q_+-Q_-)D]=Tr[(Q_+-Q_-)B]$ by pinching.

For each sign let $Z_\sigma=Q_\sigma X_\sigma Q_\sigma$. The compression $F_\sigma(X)=Q_\sigma XQ_\sigma$ is an orthogonal projection in Hilbert-Schmidt norm, fixing $Y_\sigma$. The discarded blocks satisfy
$$\sum_\sigma\|X_\sigma-Z_\sigma\|_2^2\le 2\sum_\sigma\|(I-Q_\sigma)X_\sigma\|_2^2=2w$$
by self-adjointness. For the kept blocks use the identity
$$Z_\sigma^2-Y_\sigma^2 =\sigma Q_\sigma(D-B)Q_\sigma+Q_\sigma D_{-\sigma}Q_\sigma -Q_\sigma X_\sigma(I-Q_\sigma)X_\sigma Q_\sigma$$
where $\sigma$ in a product denotes the sign $1$ or $-1$. The sum of the trace norms of the first terms is at most $\delta$ by pinching into the $2$ sign spaces. The other sums are at most $w$ each, the last by contraction of $Q_\sigma$ on the right of $(I-Q_\sigma)X_\sigma$. Applying the square root inequality and orthogonality gives
$$\sum_\sigma\|X_\sigma-Y_\sigma\|_2^2 \le 2w+\sum_\sigma\|Z_\sigma^2-Y_\sigma^2\|_1 \le\delta+4w\le3\delta$$
and $\mathcal E X_\sigma$ is at least as good a block diagonal approximation as $Y_\sigma$.

For the other direction let $W$ act by one independent uniform sign on each block. Then $E(WXW)=\mathcal E X$ and
$$E\big(\|X-WXW\|_2^2\big)=2\|X-\mathcal E X\|_2^2$$
by orthogonality of the projection. Factor the difference $X^2-(WXW)^2$ as $X(X-WXW)+(X-WXW)WXW$. The trace norm of this difference is at most $2\|X\|_2\|X-WXW\|_2$ by Cauchy-Schwarz for matrix products. Apply this to both $X_\sigma$, average and use Cauchy-Schwarz again. The sum of their squared norms is $L$, yielding $\delta\le2\sqrt{2Ld}$.
\end{proof}

We apply the lemma to the mode data. In this part $U$ can be any unitary. Let $\mathcal C$ be the set of connected components of $P$, including isolated vertices. For each $C\in\mathcal C$ choose a median $m_C$ of the real numbers $\lambda_i$, $i\in C$. Thus at most half the entries are strictly above $m_C$ and at most half strictly below. Set
$$\mu_i=\lambda_i-m_C\quad(i\in C),\qquad l=\frac1N\sum_i|\mu_i|,\qquad f_\pm(i)=\sqrt{(\pm\mu_i)_+}$$
where $x_+=\max(x,0)$. Subtracting these constants leaves $R_\lambda$ unchanged, because the subtracted vector is fixed by $P$ and hence gives a block diagonal matrix by the Hilbert-Schmidt identity of Theorem~\ref{blocksG}. Write
$$D=\frac1N\sum_{\sigma=\pm}f_\sigma^t(I-P)f_\sigma =\frac1{2N}\sum_{ij}P_{ij}\sum_{\sigma=\pm} \big(f_\sigma(i)-f_\sigma(j)\big)^2$$
for the sum of the $2$ Dirichlet forms. Let $\gamma$ be the largest number in $[0,1]$ such that
$$v^t(I-P)v\ge\gamma\sum_{C\in\mathcal C}\sum_{i\in C}(v_i-\bar v_C)^2, \qquad \bar v_C=\frac1{\#C}\sum_{i\in C}v_i$$
for every real vector $v$. This is the smallest spectral gap within nonsingleton components, with $\gamma=1$ if all are singletons.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Trace comparison on the mode graph]\label{mixgap}
For any unitary $U$, partition and real $\lambda$ we have
$$\frac{\gamma l}{6}\le\frac D3\le\alpha \le\min\{2l,2\sqrt{2l D}\}$$
with no bound on the individual entries. Under the spin and energy hypotheses of Theorem~\ref{blocksF} applied to $\mathcal R(R_\lambda)$ we obtain the following criteria along sequences.
\begin{enumerate}
\item For bounded $l$, $\Delta\to0$ if and only if $D\to0$.
\item For $\inf\gamma>0$, $\Delta\to0$ if and only if $l\to0$, even without an a priori bound on $l$.
\end{enumerate}
Both statements allow the number and sizes of the components to vary.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Apply Lemma~\ref{mixroot} to $A_\mu$ with $L=Nl$. The square roots of its positive and negative parts are $A_{f_+}$ and $A_{f_-}$, respectively. Their pinching errors in squared Hilbert-Schmidt norm sum to $ND$ by the same orthogonal projection calculation. The triangle inequality and contractivity of $\mathcal E$ in trace norm also give $\alpha\le2l$.

Within each component $C$ the support of $f_\sigma$ has at most $\#C/2$ elements. Consequently
$$\frac1{\#C}\left(\sum_{i\in C}f_\sigma(i)\right)^2 \le\frac12\sum_{i\in C} f_\sigma(i)^2$$
by Cauchy-Schwarz. Thus the sum of the variances in the gap inequality, without division by the sizes and summed over the signs, is at least $Nl/2$. This gives the first inequality. The pressure conclusions follow from the equivalence between $\Delta\to0$ and $\alpha\to0$.
\end{proof}

The criterion with $D$ is unaffected by using a different sequence of medians. In fact the trace comparison $D/3\le\alpha\le2\sqrt{2l D}$ holds with arbitrary centering constants on the components, if $l,D$ are both calculated with those constants. Median centering minimizes $l$. Replacing a median by the arithmetic mean increases the sum of absolute deviations by a factor at most $2$ by the triangle inequality.

The square root in the upper bound is necessary. Use the $4$-site deformation in Proposition~\ref{phasegap} with $m=1$ and $0<\operatorname{Re}z<1$. The physical blocks are the first $2$ and last $2$ sites. The mode graph is connected, since $P_{12}=P_{34}=(1+\operatorname{Re}z)/4$ and $P_{14}=P_{23}=(1-\operatorname{Re}z)/4$. With median zero for $\lambda=(1,1,-1,-1)^t$ we have $l=1$ and $f_\pm=(\mathbf1\pm\lambda)/2$. The surviving matrix has all singular values equal to $\rho=|1-z|/2$. Consequently
$$D=\frac1{2N}\lambda^t(I-P)\lambda=\frac1{2N}Tr\, R_\lambda^2=\frac{\rho^2}2,\qquad \alpha=\rho$$
and $\rho$ can be arbitrarily small.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=4.8097pt] (0,2) to (2.75,2);
\draw[glowgold,line width=0.1903pt] (2.75,2) to (2.75,0);
\draw[glowblue,line width=4.8097pt] (2.75,0) to (0,0);
\draw[glowgold,line width=0.1903pt] (0,0) to (0,2);
\filldraw[fill=white,draw=glowblue] (0,2) circle (0.235);
\node[] at (0,2) {$1$};
\filldraw[fill=white,draw=glowblue] (2.75,2) circle (0.235);
\node[] at (2.75,2) {$2$};
\filldraw[fill=white,draw=glowgold] (2.75,0) circle (0.235);
\node[] at (2.75,0) {$3$};
\filldraw[fill=white,draw=glowgold] (0,0) circle (0.235);
\node[] at (0,0) {$4$};
\node[] at (1.375,-0.56) {$\theta=\pi/8$};
\draw[glowblue,line width=3.75pt] (4.73,2) to (7.48,2);
\draw[glowgold,line width=1.25pt] (7.48,2) to (7.48,0);
\draw[glowblue,line width=3.75pt] (7.48,0) to (4.73,0);
\draw[glowgold,line width=1.25pt] (4.73,0) to (4.73,2);
\filldraw[fill=white,draw=glowblue] (4.73,2) circle (0.235);
\node[] at (4.73,2) {$1$};
\filldraw[fill=white,draw=glowblue] (7.48,2) circle (0.235);
\node[] at (7.48,2) {$2$};
\filldraw[fill=white,draw=glowgold] (7.48,0) circle (0.235);
\node[] at (7.48,0) {$3$};
\filldraw[fill=white,draw=glowgold] (4.73,0) circle (0.235);
\node[] at (4.73,0) {$4$};
\node[] at (6.105,-0.56) {$\theta=\pi/3$};
\draw[glowblue,line width=2.5pt] (9.46,2) to (12.21,2);
\draw[glowgold,line width=2.5pt] (12.21,2) to (12.21,0);
\draw[glowblue,line width=2.5pt] (12.21,0) to (9.46,0);
\draw[glowgold,line width=2.5pt] (9.46,0) to (9.46,2);
\filldraw[fill=white,draw=glowblue] (9.46,2) circle (0.235);
\node[] at (9.46,2) {$1$};
\filldraw[fill=white,draw=glowblue] (12.21,2) circle (0.235);
\node[] at (12.21,2) {$2$};
\filldraw[fill=white,draw=glowgold] (12.21,0) circle (0.235);
\node[] at (12.21,0) {$3$};
\filldraw[fill=white,draw=glowgold] (9.46,0) circle (0.235);
\node[] at (9.46,0) {$4$};
\node[] at (10.835,-0.56) {$\theta=\pi/2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 40.}} Mode graph at $z=e^{i\theta}$, suppressing the loops of weight $1/2$. Width is proportional to $P_{ij}$. The gold connections between opposite-sign groups weaken as $\theta$ approaches zero.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[Uniformity over the parameters]
For a family of bases and partitions, the existence of $c>0$ with $\alpha\ge cl$ for all real mode data in every member of the family is equivalent to $\inf\gamma>0$. This equivalence concerns the matrix norms on the unrestricted parameter spaces.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Sufficiency follows from Theorem~\ref{mixgap}. For necessity take a nonempty set $S$ of size at most half a component, inside that component. Use $\lambda=\mathbf1_S$ and median zero everywhere. Then $Nl=\#S$ and $ND=\sum_{i\in S,j\notin S}P_{ij}$. By the upper bound of Theorem~\ref{mixgap},
$$\sum_{i\in S,j\notin S}P_{ij}\ge h\#S,\qquad h=c^2/8$$
uniformly in $S$. We recall the elementary argument for the discrete Cheeger inequality \cite{mixLPW}. For a function $g\ge0$ supported on at most half a component, integrate the last bound over the level sets of $g^2$. This gives
$$h\sum_i g_i^2\le\frac12\sum_{ij}P_{ij}|g_i^2-g_j^2| \le\left(g^t(I-P)g\right)^{1/2}\left(2\sum_i g_i^2\right)^{1/2}$$
using Cauchy-Schwarz, $(g_i+g_j)^2\le2(g_i^2+g_j^2)$ and the row sums. For an arbitrary real vector on this component subtract its median and take the positive and negative parts separately. The sum of their Dirichlet forms is at most that of the original vector, by comparing the squared differences on each edge. The sum of their squared norms is at least the squared distance to the constants. Summing over the components gives the gap bound $\gamma\ge h^2/2$ if some component has at least $2$ elements. The all-singleton case is immediate.
\end{proof}

The uniformity in this formulation matters. Testing the inequality on artificially rescaled parameters need not respect an upper spectral bound on the physical exchange. The necessity argument uses the freedom to choose the mode parameters for each set $S$.

\smallskip
\noindent\textit{Translations and matchings.} Take the Fourier basis on a finite abelian group $G$ of order $N$. Label the physical blocks by a function $b$ on $G$, so $b(x)=b(y)$ exactly when the sites belong to the same block. On the dual group of modes the matrix $P$ is a convolution. Its eigenvalue on the character indexed by $h\in G$ is
$$p(h)=\frac1N\#\{x\in G:b(x)=b(x+h)\}$$
by expanding the squared character sum over each block and using orthogonality in the dual variable. Explicitly, in the sum of $P_{0j}\chi_j(h)$ over $j$ the pair $x,y$ inside a common block contributes $1/N$ when $y=x+h$ and zero otherwise.

The set $K=\{h:p(h)=1\}$ is the subgroup of translations preserving every block separately. Its annihilator $K^\perp$ consists of the modes trivial on $K$. The fixed vectors of $P$ are spanned by the characters indexed by $K$, so they are exactly the functions constant on cosets of $K^\perp$. These cosets are therefore the connected components. In particular $P$ is a projection exactly for partitions into cosets of a subgroup. Indeed, if $P^2=P$, every difference of $2$ sites in one block gives $p(h)>0$, hence $p(h)=1$. All such differences belong to $K$ and every block is a coset of $K$. Conversely a coset partition has $p$ equal to the indicator of its subgroup.

For example, on $\mathbb Z_{2n}$ put consecutive sites into the pairs $\{2j,2j+1\}$ for $0\le j<n$, with $n\ge2$. Here $p(1)=p(-1)=1/2$ and $p(h)=0$ for all other nonzero $h$. Thus the graph is connected with gap $1/2$ independently of $n$. In contrast, the pairs $\{j,j+n\}$ for $0\le j<n$ give $2$ components, the even and odd modes. Alternating parameters $\lambda_j=(-1)^j$ give zero exchange for the second partition, whereas $\alpha\ge1/12$ for the first, by Theorem~\ref{mixgap}. The bounded mode parameters give a uniform spectral bound on the residual exchange in both cases. With fixed admissible spins and no internal terms, the first partition therefore has a pressure error bounded away from zero as $n$ tends to infinity.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1pt] (0,1.27) to (0.7465,1.0275);
\draw[glowblue,line width=1pt] (1.2078,0.3925) to (1.2078,-0.3925);
\draw[glowblue,line width=1pt] (0.7465,-1.0275) to (0,-1.27);
\draw[glowblue,line width=1pt] (-0.7465,-1.0275) to (-1.2078,-0.3925);
\draw[glowblue,line width=1pt] (-1.2078,0.3925) to (-0.7465,1.0275);
\filldraw[glowblue] (0,1.27) circle (0.1);
\filldraw[glowblue] (0.7465,1.0275) circle (0.1);
\filldraw[glowblue] (1.2078,0.3925) circle (0.1);
\filldraw[glowblue] (1.2078,-0.3925) circle (0.1);
\filldraw[glowblue] (0.7465,-1.0275) circle (0.1);
\filldraw[glowblue] (0,-1.27) circle (0.1);
\filldraw[glowblue] (-0.7465,-1.0275) circle (0.1);
\filldraw[glowblue] (-1.2078,-0.3925) circle (0.1);
\filldraw[glowblue] (-1.2078,0.3925) circle (0.1);
\filldraw[glowblue] (-0.7465,1.0275) circle (0.1);
\fill[sea] (1.8653,-0.97) rectangle (2.1157,0.98);
\fill[sea] (2.1863,-0.97) rectangle (2.4367,0.005);
\fill[sea] (4.7543,-0.97) rectangle (5.0047,0.005);
\draw[black!53] (1.83,-0.97) to (5.04,-0.97);
\node[] at (1.46,-1.7) {Consecutive};
\draw[glowblue,line width=1pt] (7.01,1.27) to (7.01,-1.27);
\draw[glowblue,line width=1pt] (7.7565,1.0275) to (6.2635,-1.0275);
\draw[glowblue,line width=1pt] (8.2178,0.3925) to (5.8022,-0.3925);
\draw[glowblue,line width=1pt] (8.2178,-0.3925) to (5.8022,0.3925);
\draw[glowblue,line width=1pt] (7.7565,-1.0275) to (6.2635,1.0275);
\filldraw[glowblue] (7.01,1.27) circle (0.1);
\filldraw[glowblue] (7.7565,1.0275) circle (0.1);
\filldraw[glowblue] (8.2178,0.3925) circle (0.1);
\filldraw[glowblue] (8.2178,-0.3925) circle (0.1);
\filldraw[glowblue] (7.7565,-1.0275) circle (0.1);
\filldraw[glowblue] (7.01,-1.27) circle (0.1);
\filldraw[glowblue] (6.2635,-1.0275) circle (0.1);
\filldraw[glowblue] (5.8022,-0.3925) circle (0.1);
\filldraw[glowblue] (5.8022,0.3925) circle (0.1);
\filldraw[glowblue] (6.2635,1.0275) circle (0.1);
\fill[sea] (8.8753,-0.97) rectangle (9.1257,0.98);
\fill[sea] (10.4803,-0.97) rectangle (10.7307,0.98);
\draw[black!53] (8.84,-0.97) to (12.05,-0.97);
\node[] at (8.47,-1.7) {Opposite};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 41.}} Matchings on $\mathbb Z_{10}$ and the associated $p(h)$ for $h=0,\ldots,9$. Full height denotes one. Opposite pairing preserves translation by $5$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

There is a Walsh construction with gap tending to $1$ and no singleton blocks. On the additive group $G=\mathbb F_2\times\mathbb F_{2^d}$ with $d\ge2$ choose $c\ne0,1$ in the second field. Pair $(0,x)$ with $(1,cx)$ for every $x$. Every displacement $(1,y)$ occurs on exactly one pair since multiplication by $1+c$ is invertible. Thus $p(1,y)=2/N$ and $p(0,y)=0$ off zero, giving a connected graph with $\gamma=1-2/N$.

The same Walsh basis also exhibits the linear dependence on $\gamma$ in Theorem~\ref{mixgap}. Pair $(0,x)$ with $(1,x)$ and then exchange the partners of $(0,0)$ and $(0,1)$, keeping all other pairs. For $h=(1,0)$ we have $p(h)=1-4/N$, for $h'=(1,1)$ we have $p(h')=4/N$, and all other nonzero displacements give zero. At $N\ge8$ the graph is connected with $\gamma=4/N$. Use $\lambda_j=\chi_j(h)$ on the modes. The $2$ signs are equally frequent, so $l=1$. The matrix $A_\lambda$ translates by $h$. Its difference from its pinching is zero except on the $4$ sites whose partners changed, where it is a permutation matrix. Hence $\alpha=4/N=\gamma$. Even with all mode parameters bounded, connectedness alone does not force vanishing mean deviation when block products become exact in the limit.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Walsh order $N$} & \textcolor{glowblue}{$8$} & \textcolor{glowblue}{$16$} & \textcolor{glowblue}{$32$} & \textcolor{glowblue}{$64$} & \textcolor{glowblue}{$128$}\\
\hline
Field matching gap $1-2/N$ & $3/4$ & $7/8$ & $15/16$ & $31/32$ & $63/64$\\
\hline
Switched matching gap $4/N$ & $1/2$ & $1/4$ & $1/8$ & $1/16$ & $1/32$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 24.}} Two sequences of perfect matchings with connected mode graph. In the switched family a single exchange of partners suffices to join the components.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Random physical partitions.} The last construction used a group. For general Hadamard matrices the appropriate vectors are the row quotients in \cite{HM1}. To make the normalization explicit, put $H=\sqrt N U$ and
$$v_{xy}(i)=\frac{\bar H_{xi} H_{yi}}{\sqrt N},\qquad Q_{xy}=v_{xy}v_{xy}^*,\qquad P_0=\frac1N\mathbf1\mathbf1^t$$
with $v_{xy}$ a column on mode space. In the definition of $P$, expanding the square over each block gives
$$P=P_0+\frac1N\sum_{x\ne y,\ b(x)=b(y)}Q_{xy}$$
since $Q_{xx}=P_0$ for every $x$. With either $x$ or $y$ fixed the vectors give an orthonormal basis. In particular the matrix $P-P_0$ is positive semidefinite and $\sum_{x\ne y}Q_{xy}=N(I-P_0)$.

To measure the alignment of the $2$ orientations of a pair put
$$a=\frac1{N(N-1)}\sum_{x\ne y}Tr(Q_{xy}Q_{yx})$$
for $N\ge2$. The pair transfer $T_2(H)$ of \cite{HM1} has entries $Tr(Q_{xy}Q_{zt})/N$ at the pairs $xy,zt$. Indeed conjugating both quotient vectors does not change the squared modulus of their scalar product. For the flip $F(e_x\otimes e_y)=e_y\otimes e_x$ we get
$$a=\frac{Tr(T_2(H)F)-1}{N-1},\qquad 0\le a\le1$$
by separating the equal indices. Another expression uses the flat matrix $D_{xi}=H_{xi}^2/\sqrt N$, which need not be unitary. Since $|(DD^*)_{xy}|^2=Tr(Q_{xy}Q_{yx})$, one has
$$Tr[(DD^*)^2]=N+N(N-1)a$$
and $a=0$ exactly when the squared entries of $H$ again form a Hadamard matrix. Equality $a=1$ holds exactly for matrices equivalent to a real one. These are also the two extremal cases for planar rotators \cite{Unification,Rotators}. Indeed equality forces every row quotient to be real up to phase by the equality case of the triangle inequality for its squared entries. Dividing by the first row and then normalizing the first column gives a real matrix. Conversely, row and column phases and permutations leave $a$ unchanged, and it equals $1$ for real $H$.

In terms of the crossed wires one can measure $a$ without producing a random partition. Choose two different wires uniformly, form the vector of their coupling ratios, and project its normalized version onto the reversed ratio. The average intensity is $a$. A uniform matching of physical sites thus brings the same two-wire observable of \cite{HM1} into a question about pressure approximation.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[Uniformly permuted blocks]\label{mixrand}
Fix a normalized complex Hadamard matrix of order $N\ge4$ and permute the physical sites uniformly into blocks of given sizes $n_B$. Put
$$p=\frac{\sum_B n_B(n_B-1)}{N(N-1)},\qquad M=P_0+p(I-P_0)$$
where $p$ is the probability that a given pair lies in one block. Then
$$E(P)=M,\qquad E\big(\|P-M\|_2^2\big)\le12p$$
in Hilbert-Schmidt norm. For a uniform perfect matching, with even $N$, one has the exact identity
$$E\big(Tr[(P-P_0)^2]\big)=\frac1N\left(2+\frac{N-2}{N-3}a\right)$$
with $a$ the average for the $2$ orientations.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The formula for $E(P)$ follows by taking expectations in the sum of quotient projections. We compute the square by grouping pairs of directed edges according to their common endpoints. Fix $x\ne y$ and let $r=Tr(Q_{xy}Q_{yx})$. The sum of $Tr(Q_{xy}Q_{zt})$ over $z\ne t$ is $N$ since $v_{xy}$ is orthogonal to the constants. The contributions from $xy$ and $yx$ are $1$ and $r$. The sum with $z=x$ is $1$ by orthonormality, and the same is true with $z=y$, $t=x$ or $t=y$. In adding these $4$ sums we count $xy$ and $yx$ twice. Thus the sums over edges with exactly one endpoint in common and over disjoint edges are respectively
$$4-2(1+r)=2-2r,\qquad N-(1+r)-(2-2r)=N-3+r$$
without any assumption of a group structure.

Write $q$ for the probability that $3$ distinct sites are in one block and $b$ for the probability that each of $2$ disjoint pairs is internal to a block, possibly the same block. The joint probabilities for an edge and its equal or reverse, an edge sharing one endpoint, and a disjoint edge are $p,q,b$, respectively. Summing over $x\ne y$ gives
$$E\big(Tr[(P-P_0)^2]\big) =\frac{N-1}N\left[p(1+a)+2q(1-a)+b(N-3+a)\right]$$
by the preceding counts. For a perfect matching use $p=1/(N-1)$, $q=0$ and $b=1/[(N-1)(N-3)]$, proving the claimed identity.

For the variance subtract $\|M-P_0\|_2^2=p^2(N-1)$. We have $q\le p$ and
$$b\le p\,\frac{N(N-1)p}{(N-2)(N-3)}$$
because, after exposing the first pair and its positions, at most $N(N-1)p$ ordered positions belonging to a common block are available among the remaining sites. Using $0\le a\le1$ gives
$$E\big(\|P-M\|_2^2\big)\le\frac{N-1}{N} \left[4p+\frac{2Np^2}{N-3}\right]\le12p$$
as $N\ge4$ and $p\le1$.
\end{proof}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Partitions with small blocks]
For arbitrary sequences of normalized complex Hadamard matrices, let the uniformly permuted physical blocks have maximum size $o(N)$. With probability tending to $1$, the mode graph is connected and
$$\frac1{12N}\sum_i|\lambda_i-m|\le \alpha \le\frac2N\sum_i|\lambda_i-m|$$
simultaneously for all real parameters $\lambda$, where $m$ is any median of the full list. In fact the gap tends to $1$ in probability.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Since $p\le(\max_B n_B-1)/(N-1)$ we have $p\to0$. On the orthogonal complement of the constants the operator norm of $P$ is bounded by $p+\|P-M\|_2$. By Theorem~\ref{mixrand} and Markov's inequality this tends to zero in probability, uniformly over the choice of the initial matrix. When it is at most $1/2$ the constants give the whole fixed space and $\gamma\ge1/2$. Apply Theorem~\ref{mixgap} on this event.
\end{proof}

For the associated pressure comparison we can, for each $N$ sufficiently large, choose one partition satisfying the corollary. On any such deterministic sequence, the hypotheses of Theorem~\ref{blocksF} give exactness in the limit precisely for vanishing mean absolute deviation of the mode parameters. The choice of partition precedes the choice of the mode parameters. A change of physical partition may also change the internal energy budget, which has to be checked for the chosen sequence.

At order $4$ the matrix in Proposition~\ref{phasegap} with $m=1$ has $a=(1+2(\operatorname{Re}z)^2)/3$. Indeed the pairs of rows $1,3$ and $2,4$ have squared overlap $1$ with their reverses and the other $4$ pairs give $(\operatorname{Re}z)^2$. The mean squared distance from $P_0$ for a uniform matching therefore varies from $2/3$ to $1$. The program \texttt{modegraph.py} checks the averaging identity and the trace comparison on finite examples.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.13,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.7667) to (8.13,0.7667);
\node[anchor=east] at (-0.025,0.7667) {$1/3$};
\draw[black!17] (0,1.5333) to (8.13,1.5333);
\node[anchor=east] at (-0.025,1.5333) {$2/3$};
\draw[black!17] (0,2.3) to (8.13,2.3);
\node[anchor=east] at (-0.025,2.3) {$1$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.0325,0) to (2.0325,-0.065);
\node[anchor=north] at (2.0325,-0.07) {$\pi/2$};
\draw[black!55] (4.065,0) to (4.065,-0.065);
\node[anchor=north] at (4.065,-0.07) {$\pi$};
\draw[black!55] (6.0975,0) to (6.0975,-0.065);
\node[anchor=north] at (6.0975,-0.07) {$3\pi/2$};
\draw[black!55] (8.13,0) to (8.13,-0.065);
\node[anchor=north] at (8.13,-0.07) {$2\pi$};
\draw[black!55] (0,0) to (8.13,0);
\draw[black!55] (0,0) to (0,2.3);
\node[anchor=west] at (8.15,0) {$\theta$};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,2.3) (0.0502,2.2977) (0.1004,2.2908) (0.1506,2.2793) (0.2007,2.2634) (0.2509,2.2431) (0.3011,2.2185) (0.3513,2.1897) (0.4015,2.1571) (0.4517,2.1206) (0.5019,2.0807) (0.552,2.0374) (0.6022,1.9912) (0.6524,1.9421) (0.7026,1.8906) (0.7528,1.837) (0.803,1.7815) (0.8531,1.7246) (0.9033,1.6665) (0.9535,1.6076) (1.0037,1.5482) (1.0539,1.4888) (1.1041,1.4296) (1.1543,1.371) (1.2044,1.3135) (1.2546,1.2572) (1.3048,1.2026) (1.355,1.15) (1.4052,1.0997) (1.4554,1.052) (1.5056,1.0072) (1.5557,0.9656) (1.6059,0.9274) (1.6561,0.8928) (1.7063,0.8621) (1.7565,0.8354) (1.8067,0.8129) (1.8569,0.7947) (1.907,0.781) (1.9572,0.7719) (2.0074,0.7672) (2.0576,0.7672) (2.1078,0.7719) (2.158,0.781) (2.2081,0.7947) (2.2583,0.8129) (2.3085,0.8354) (2.3587,0.8621) (2.4089,0.8928) (2.4591,0.9274) (2.5093,0.9656) (2.5594,1.0072) (2.6096,1.052) (2.6598,1.0997) (2.71,1.15) (2.7602,1.2026) (2.8104,1.2572) (2.8606,1.3135) (2.9107,1.371) (2.9609,1.4296) (3.0111,1.4888) (3.0613,1.5482) (3.1115,1.6076) (3.1617,1.6665) (3.2119,1.7246) (3.262,1.7815) (3.3122,1.837) (3.3624,1.8906) (3.4126,1.9421) (3.4628,1.9912) (3.513,2.0374) (3.5631,2.0807) (3.6133,2.1206) (3.6635,2.1571) (3.7137,2.1897) (3.7639,2.2185) (3.8141,2.2431) (3.8643,2.2634) (3.9144,2.2793) (3.9646,2.2908) (4.0148,2.2977) (4.065,2.3) (4.1152,2.2977) (4.1654,2.2908) (4.2156,2.2793) (4.2657,2.2634) (4.3159,2.2431) (4.3661,2.2185) (4.4163,2.1897) (4.4665,2.1571) (4.5167,2.1206) (4.5669,2.0807) (4.617,2.0374) (4.6672,1.9912) (4.7174,1.9421) (4.7676,1.8906) (4.8178,1.837) (4.868,1.7815) (4.9181,1.7246) (4.9683,1.6665) (5.0185,1.6076) (5.0687,1.5482) (5.1189,1.4888) (5.1691,1.4296) (5.2193,1.371) (5.2694,1.3135) (5.3196,1.2572) (5.3698,1.2026) (5.42,1.15) (5.4702,1.0997) (5.5204,1.052) (5.5706,1.0072) (5.6207,0.9656) (5.6709,0.9274) (5.7211,0.8928) (5.7713,0.8621) (5.8215,0.8354) (5.8717,0.8129) (5.9219,0.7947) (5.972,0.781) (6.0222,0.7719) (6.0724,0.7672) (6.1226,0.7672) (6.1728,0.7719) (6.223,0.781) (6.2731,0.7947) (6.3233,0.8129) (6.3735,0.8354) (6.4237,0.8621) (6.4739,0.8928) (6.5241,0.9274) (6.5743,0.9656) (6.6244,1.0072) (6.6746,1.052) (6.7248,1.0997) (6.775,1.15) (6.8252,1.2026) (6.8754,1.2572) (6.9256,1.3135) (6.9757,1.371) (7.0259,1.4296) (7.0761,1.4888) (7.1263,1.5482) (7.1765,1.6076) (7.2267,1.6665) (7.2769,1.7246) (7.327,1.7815) (7.3772,1.837) (7.4274,1.8906) (7.4776,1.9421) (7.5278,1.9912) (7.578,2.0374) (7.6281,2.0807) (7.6783,2.1206) (7.7285,2.1571) (7.7787,2.1897) (7.8289,2.2185) (7.8791,2.2431) (7.9293,2.2634) (7.9794,2.2793) (8.0296,2.2908) (8.0798,2.2977) (8.13,2.3)};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.3) (0.0502,2.2988) (0.1004,2.2954) (0.1506,2.2897) (0.2007,2.2817) (0.2509,2.2715) (0.3011,2.2592) (0.3513,2.2449) (0.4015,2.2285) (0.4517,2.2103) (0.5019,2.1903) (0.552,2.1687) (0.6022,2.1456) (0.6524,2.1211) (0.7026,2.0953) (0.7528,2.0685) (0.803,2.0408) (0.8531,2.0123) (0.9033,1.9832) (0.9535,1.9538) (1.0037,1.9241) (1.0539,1.8944) (1.1041,1.8648) (1.1543,1.8355) (1.2044,1.8067) (1.2546,1.7786) (1.3048,1.7513) (1.355,1.725) (1.4052,1.6999) (1.4554,1.676) (1.5056,1.6536) (1.5557,1.6328) (1.6059,1.6137) (1.6561,1.5964) (1.7063,1.581) (1.7565,1.5677) (1.8067,1.5565) (1.8569,1.5474) (1.907,1.5405) (1.9572,1.5359) (2.0074,1.5336) (2.0576,1.5336) (2.1078,1.5359) (2.158,1.5405) (2.2081,1.5474) (2.2583,1.5565) (2.3085,1.5677) (2.3587,1.581) (2.4089,1.5964) (2.4591,1.6137) (2.5093,1.6328) (2.5594,1.6536) (2.6096,1.676) (2.6598,1.6999) (2.71,1.725) (2.7602,1.7513) (2.8104,1.7786) (2.8606,1.8067) (2.9107,1.8355) (2.9609,1.8648) (3.0111,1.8944) (3.0613,1.9241) (3.1115,1.9538) (3.1617,1.9832) (3.2119,2.0123) (3.262,2.0408) (3.3122,2.0685) (3.3624,2.0953) (3.4126,2.1211) (3.4628,2.1456) (3.513,2.1687) (3.5631,2.1903) (3.6133,2.2103) (3.6635,2.2285) (3.7137,2.2449) (3.7639,2.2592) (3.8141,2.2715) (3.8643,2.2817) (3.9144,2.2897) (3.9646,2.2954) (4.0148,2.2988) (4.065,2.3) (4.1152,2.2988) (4.1654,2.2954) (4.2156,2.2897) (4.2657,2.2817) (4.3159,2.2715) (4.3661,2.2592) (4.4163,2.2449) (4.4665,2.2285) (4.5167,2.2103) (4.5669,2.1903) (4.617,2.1687) (4.6672,2.1456) (4.7174,2.1211) (4.7676,2.0953) (4.8178,2.0685) (4.868,2.0408) (4.9181,2.0123) (4.9683,1.9832) (5.0185,1.9538) (5.0687,1.9241) (5.1189,1.8944) (5.1691,1.8648) (5.2193,1.8355) (5.2694,1.8067) (5.3196,1.7786) (5.3698,1.7513) (5.42,1.725) (5.4702,1.6999) (5.5204,1.676) (5.5706,1.6536) (5.6207,1.6328) (5.6709,1.6137) (5.7211,1.5964) (5.7713,1.581) (5.8215,1.5677) (5.8717,1.5565) (5.9219,1.5474) (5.972,1.5405) (6.0222,1.5359) (6.0724,1.5336) (6.1226,1.5336) (6.1728,1.5359) (6.223,1.5405) (6.2731,1.5474) (6.3233,1.5565) (6.3735,1.5677) (6.4237,1.581) (6.4739,1.5964) (6.5241,1.6137) (6.5743,1.6328) (6.6244,1.6536) (6.6746,1.676) (6.7248,1.6999) (6.775,1.725) (6.8252,1.7513) (6.8754,1.7786) (6.9256,1.8067) (6.9757,1.8355) (7.0259,1.8648) (7.0761,1.8944) (7.1263,1.9241) (7.1765,1.9538) (7.2267,1.9832) (7.2769,2.0123) (7.327,2.0408) (7.3772,2.0685) (7.4274,2.0953) (7.4776,2.1211) (7.5278,2.1456) (7.578,2.1687) (7.6281,2.1903) (7.6783,2.2103) (7.7285,2.2285) (7.7787,2.2449) (7.8289,2.2592) (7.8791,2.2715) (7.9293,2.2817) (7.9794,2.2897) (8.0296,2.2954) (8.0798,2.2988) (8.13,2.3)};
\draw[glowgold,line width=1.1pt] (9.55,1.5) to (10.11,1.5);
\node[anchor=west] at (10.19,1.5) {$a$};
\draw[glowblue,line width=1.1pt] (9.55,0.96) to (10.11,0.96);
\node[anchor=west] at (10.19,0.96) {Mean distance squared};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 42.}} Uniform matching on $4$ sites. The mean squared distance from $P_0$ is $(1+a)/2$. Here $a$ averages over different wires only.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\section{Isospectral exchanges}\label{isoexchange}

In Proposition~\ref{phasegap} the phase changes the singular values of the interaction between the $2$ blocks. What happens if we keep all these singular values equal to one? Consider the $2$ matrices
$$\Gamma_1=\begin{pmatrix}1&0\\
0&1\end{pmatrix},\qquad \Gamma_2=\frac12\begin{pmatrix}1-i&1+i\\
1+i&1-i\end{pmatrix}$$
Both are unitary. The first couples each site to a single partner. For the second each site has $2$ partners. A single spin excitation crosses the $2$ blocks by a unitary transformation in either case. $2$ excitations at different sites cannot both move to the same site, and the change of basis now matters.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.63pt] (0,2.1) to (0,0);
\draw[glowblue,line width=1.63pt] (3.1,2.1) to (3.1,0);
\filldraw[fill=white,draw=glowblue,thick] (0,0) circle (0.164);
\filldraw[fill=white,draw=glowblue,thick] (0,2.1) circle (0.164);
\filldraw[fill=white,draw=glowblue,thick] (3.1,0) circle (0.164);
\filldraw[fill=white,draw=glowblue,thick] (3.1,2.1) circle (0.164);
\node[] at (1.55,-0.56) {$\Gamma_1$};
\draw[glowblue,line width=1.1526pt] (6.79,2.1) to (6.79,0);
\draw[glowgold,line width=1.1526pt] (6.79,2.1) to (9.89,0);
\draw[glowgold,line width=1.1526pt] (9.89,2.1) to (6.79,0);
\draw[glowblue,line width=1.1526pt] (9.89,2.1) to (9.89,0);
\filldraw[fill=white,draw=glowblue,thick] (6.79,0) circle (0.164);
\filldraw[fill=white,draw=glowblue,thick] (6.79,2.1) circle (0.164);
\filldraw[fill=white,draw=glowblue,thick] (9.89,0) circle (0.164);
\filldraw[fill=white,draw=glowblue,thick] (9.89,2.1) circle (0.164);
\node[] at (8.34,-0.56) {$\Gamma_2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 43.}} Four spins with two unit bonds or four bonds of strength $1/\sqrt2$. On the right the phase is $-\pi/4$ on blue bonds and $\pi/4$ on gold bonds.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{$2$ blocks of Pauli spins.} Take $2$ blocks of $m$ sites, with Pauli observables $X,Y$, zero internal energies and $N=2m$. Let $\Gamma$ be unitary of order $m$. Put
$$A=\begin{pmatrix}0&\Gamma\\
\Gamma^*&0\end{pmatrix},\qquad J=\mathcal R(A)$$
using the realification on the $2$ spin components. Thus $\mathcal E A=0$, $A^2=I$, $\alpha=1$ and the spectrum of $J$ consists of $1,-1$, each with multiplicity $2m$.

There is a large class of these exchanges with a prescribed Hadamard eigenbasis. For normalized Hadamard matrices $V,W$ of order $m$ put
$$U=\frac1{\sqrt2}\begin{pmatrix}V&V\\
W&-W\end{pmatrix},\qquad
\lambda=(\mathbf1_m,-\mathbf1_m)^t$$
where $\lambda$ has $m$ entries of each sign. Then $U$ is a normalized Hadamard matrix of order $2m$ and $U\operatorname{diag}(\lambda)U^*=A$ with $\Gamma=VW^*$. Even the matrix $P$ of Theorem~\ref{blocksG} is fixed. Indeed the $2$ block projections in the basis $U$ have diagonal blocks $I/2$ and off-diagonal blocks $I/2$ and $-I/2$, respectively. Squaring the entry moduli and adding gives
$$P=\frac12\begin{pmatrix}I&I\\
I&I\end{pmatrix}$$
for every choice of $V,W$. We allow arbitrary unitary $\Gamma$ when studying the spin Hamiltonian itself.

Let $D=(X-iY)/2$ send the first standard basis vector to the second and annihilate the second. We call the second state an excitation. Use $D_i$ on the first block and $D'_j$ on the second. Expanding the realification in these operators gives
$$H_\Gamma=-2\sum_{ij}\left(\Gamma_{ij}D_i(D'_j)^*+\bar\Gamma_{ij}D_i^*D'_j\right)$$
where each term moves an excitation to an unoccupied site in the other block. In particular $H_\Gamma$ preserves the total number of excitations. A site permutation in each block and conjugations by diagonal one-site unitaries implement permutations and phase multiplications of the rows and columns of $\Gamma$. All these changes preserve both the spectrum of $H_\Gamma$ and the block-product variational problem.

With one excitation the possible positions are just the wires, so the matrix of $H_\Gamma$ is $-2A$. With two excitations start at distinct wires in the first layer. There are two ways to reach a specified pair in the opposite layer by two hops. The amplitudes add, and one must exclude destinations with two excitations on the same wire. This restriction is absent from two independent copies of the one-excitation operator.

The same hopping rule makes sense without the unitarity assumption. If all nonzero entries of $\Gamma$ equal a real number $a$, draw an edge between the corresponding wires. A configuration with $k$ excitations is a $k$-element subset of the vertices. Two configurations communicate in one hop precisely when their symmetric difference consists of the endpoints of an edge. Thus the sector matrix is $-2a$ times the adjacency matrix of the symmetric $k$-th power of the graph \cite{AGRR}. Transition amplitudes for two particles with this exclusion rule can distinguish some graphs with the same adjacency spectrum \cite{Gamble}. Here each allowed hop also carries a phase.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Excitations} & \textcolor{glowblue}{Both layers empty} & \textcolor{glowblue}{One occupied layer} & \textcolor{glowblue}{Both layers occupied} & \textcolor{glowblue}{Total}\\
\hline
$0$ & $1$ & $0$ & $0$ & $1$\\
\hline
$1$ & $0$ & $8$ & $0$ & $8$\\
\hline
$2$ & $0$ & $12$ & $16$ & $28$\\
\hline
$3$ & $0$ & $8$ & $48$ & $56$\\
\hline
$4$ & $0$ & $2$ & $68$ & $70$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 25.}} Configurations for $2$ layers of $4$ spins through half filling. Occupied and vacant wires can be interchanged to count the other sectors.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

Write $\tau=2^{-2m}Tr$ on the spin space and $p_\Gamma(T)=T\log\tau(e^{-H_\Gamma/T})/(2m)$ for the pressure in excess of the independent spins. Let $p_\Gamma^{\rm prod}(T)$ be the excess for products of the $2$ blocks, so $\Delta_\Gamma=p_\Gamma-p_\Gamma^{\rm prod}$. For $0\le r\le1$ write
$$I(r)=\frac{(1+r)\log(1+r)+(1-r)\log(1-r)}2,\qquad b(T)=\max_{0\le r\le1}\left(\frac{r^2}2-TI(r)\right)$$
with $0\log0=0$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{isoprod}
For every unitary $\Gamma$ we have $0\le p_\Gamma^{\rm prod}(T)\le b(T)$. In particular $p_\Gamma^{\rm prod}(T)=0$ for $T\ge1$. If there is a vector $v$ such that all entries of $v$ and $\Gamma v$ have modulus one, then $p_\Gamma^{\rm prod}(T)=b(T)$ for every $T>0$.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Represent the $2$ means of $X,Y$ by one complex number at each site. A prescribed mean of modulus $r$ costs at least $I(r)$ in entropy relative to the maximally mixed spin, with equality at zero third component. This follows by diagonalizing the one-site density, whose eigenvalues are $(1\pm r)/2$ when the third component vanishes. For a block product with vectors of means $u,v$ the interaction gain satisfies
$$\operatorname{Re}(u^*\Gamma v)\le\frac{\|u\|^2+\|v\|^2}2$$
by unitarity. Subadditivity within each block gives the upper bound after subtracting the entropy costs. The independent maximally mixed state gives zero. Since $I'(r)=\operatorname{artanh}r\ge r$ on $[0,1)$, $b(T)=0$ for $T\ge1$. For the last assertion take the means $r\Gamma v,rv$ with $r$ maximizing the scalar expression. The corresponding product of all one-site states attains every bound.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.52,0);
\node[anchor=east] at (-0.025,0) {$-0.4$};
\draw[black!17] (0,0.8) to (8.52,0.8);
\node[anchor=east] at (-0.025,0.8) {$-0.2$};
\draw[black!17] (0,1.6) to (8.52,1.6);
\node[anchor=east] at (-0.025,1.6) {$0$};
\draw[black!17] (0,2.4) to (8.52,2.4);
\node[anchor=east] at (-0.025,2.4) {$0.2$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.13,0) to (2.13,-0.065);
\node[anchor=north] at (2.13,-0.07) {$0.25$};
\draw[black!55] (4.26,0) to (4.26,-0.065);
\node[anchor=north] at (4.26,-0.07) {$0.5$};
\draw[black!55] (6.39,0) to (6.39,-0.065);
\node[anchor=north] at (6.39,-0.07) {$0.75$};
\draw[black!55] (8.52,0) to (8.52,-0.065);
\node[anchor=north] at (8.52,-0.07) {$1$};
\draw[black!55] (0,0) to (8.52,0);
\draw[black!55] (0,0) to (0,2.4);
\node[anchor=west] at (8.54,0) {$r$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,1.6) (0.049,1.6) (0.0979,1.6001) (0.1469,1.6003) (0.1959,1.6005) (0.2448,1.6008) (0.2938,1.6012) (0.3428,1.6016) (0.3917,1.6021) (0.4407,1.6027) (0.4897,1.6033) (0.5386,1.604) (0.5876,1.6048) (0.6366,1.6056) (0.6855,1.6065) (0.7345,1.6074) (0.7834,1.6084) (0.8324,1.6095) (0.8814,1.6107) (0.9303,1.6119) (0.9793,1.6132) (1.0283,1.6145) (1.0772,1.6159) (1.1262,1.6174) (1.1752,1.619) (1.2241,1.6206) (1.2731,1.6222) (1.3221,1.624) (1.371,1.6258) (1.42,1.6276) (1.469,1.6296) (1.5179,1.6316) (1.5669,1.6336) (1.6159,1.6358) (1.6648,1.6379) (1.7138,1.6402) (1.7628,1.6425) (1.8117,1.6449) (1.8607,1.6473) (1.9097,1.6498) (1.9586,1.6524) (2.0076,1.655) (2.0566,1.6577) (2.1055,1.6604) (2.1545,1.6632) (2.2034,1.6661) (2.2524,1.6691) (2.3014,1.672) (2.3503,1.6751) (2.3993,1.6782) (2.4483,1.6814) (2.4972,1.6846) (2.5462,1.6879) (2.5952,1.6913) (2.6441,1.6947) (2.6931,1.6982) (2.7421,1.7017) (2.791,1.7053) (2.84,1.709) (2.889,1.7127) (2.9379,1.7164) (2.9869,1.7203) (3.0359,1.7241) (3.0848,1.7281) (3.1338,1.7321) (3.1828,1.7361) (3.2317,1.7402) (3.2807,1.7444) (3.3297,1.7486) (3.3786,1.7528) (3.4276,1.7572) (3.4766,1.7615) (3.5255,1.766) (3.5745,1.7704) (3.6234,1.775) (3.6724,1.7796) (3.7214,1.7842) (3.7703,1.7889) (3.8193,1.7936) (3.8683,1.7984) (3.9172,1.8032) (3.9662,1.8081) (4.0152,1.813) (4.0641,1.818) (4.1131,1.823) (4.1621,1.8281) (4.211,1.8332) (4.26,1.8384) (4.309,1.8436) (4.3579,1.8488) (4.4069,1.8541) (4.4559,1.8594) (4.5048,1.8648) (4.5538,1.8702) (4.6028,1.8757) (4.6517,1.8812) (4.7007,1.8867) (4.7497,1.8923) (4.7986,1.8979) (4.8476,1.9035) (4.8966,1.9092) (4.9455,1.9149) (4.9945,1.9206) (5.0434,1.9264) (5.0924,1.9322) (5.1414,1.938) (5.1903,1.9439) (5.2393,1.9498) (5.2883,1.9557) (5.3372,1.9616) (5.3862,1.9676) (5.4352,1.9735) (5.4841,1.9795) (5.5331,1.9856) (5.5821,1.9916) (5.631,1.9976) (5.68,2.0037) (5.729,2.0098) (5.7779,2.0159) (5.8269,2.022) (5.8759,2.0281) (5.9248,2.0342) (5.9738,2.0403) (6.0228,2.0465) (6.0717,2.0526) (6.1207,2.0587) (6.1697,2.0648) (6.2186,2.0709) (6.2676,2.077) (6.3166,2.0831) (6.3655,2.0892) (6.4145,2.0953) (6.4634,2.1013) (6.5124,2.1073) (6.5614,2.1133) (6.6103,2.1193) (6.6593,2.1252) (6.7083,2.1311) (6.7572,2.1369) (6.8062,2.1427) (6.8552,2.1485) (6.9041,2.1542) (6.9531,2.1598) (7.0021,2.1654) (7.051,2.1708) (7.1,2.1763) (7.149,2.1816) (7.1979,2.1868) (7.2469,2.192) (7.2959,2.197) (7.3448,2.2019) (7.3938,2.2067) (7.4428,2.2114) (7.4917,2.2159) (7.5407,2.2203) (7.5897,2.2244) (7.6386,2.2284) (7.6876,2.2322) (7.7366,2.2358) (7.7855,2.2391) (7.8345,2.2422) (7.8834,2.2449) (7.9324,2.2473) (7.9814,2.2494) (8.0303,2.2511) (8.0793,2.2523) (8.1283,2.2529) (8.1772,2.253) (8.2262,2.2524) (8.2752,2.2509) (8.3241,2.2483) (8.3731,2.2445) (8.4221,2.2388) (8.471,2.2302) (8.52,2.2137)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,1.6) (0.049,1.6) (0.0979,1.6) (0.1469,1.6) (0.1959,1.6) (0.2448,1.6) (0.2938,1.6) (0.3428,1.6) (0.3917,1.6) (0.4407,1.6) (0.4897,1.6) (0.5386,1.6) (0.5876,1.6) (0.6366,1.6) (0.6855,1.6) (0.7345,1.6) (0.7834,1.6) (0.8324,1.6) (0.8814,1.6) (0.9303,1.6) (0.9793,1.5999) (1.0283,1.5999) (1.0772,1.5999) (1.1262,1.5999) (1.1752,1.5999) (1.2241,1.5999) (1.2731,1.5998) (1.3221,1.5998) (1.371,1.5998) (1.42,1.5997) (1.469,1.5997) (1.5179,1.5997) (1.5669,1.5996) (1.6159,1.5996) (1.6648,1.5995) (1.7138,1.5994) (1.7628,1.5994) (1.8117,1.5993) (1.8607,1.5992) (1.9097,1.5991) (1.9586,1.599) (2.0076,1.5989) (2.0566,1.5988) (2.1055,1.5987) (2.1545,1.5986) (2.2034,1.5985) (2.2524,1.5983) (2.3014,1.5982) (2.3503,1.598) (2.3993,1.5978) (2.4483,1.5976) (2.4972,1.5975) (2.5462,1.5972) (2.5952,1.597) (2.6441,1.5968) (2.6931,1.5965) (2.7421,1.5963) (2.791,1.596) (2.84,1.5957) (2.889,1.5954) (2.9379,1.595) (2.9869,1.5947) (3.0359,1.5943) (3.0848,1.5939) (3.1338,1.5935) (3.1828,1.5931) (3.2317,1.5927) (3.2807,1.5922) (3.3297,1.5917) (3.3786,1.5912) (3.4276,1.5906) (3.4766,1.5901) (3.5255,1.5895) (3.5745,1.5889) (3.6234,1.5882) (3.6724,1.5875) (3.7214,1.5868) (3.7703,1.5861) (3.8193,1.5853) (3.8683,1.5845) (3.9172,1.5837) (3.9662,1.5828) (4.0152,1.5819) (4.0641,1.5809) (4.1131,1.58) (4.1621,1.5789) (4.211,1.5779) (4.26,1.5768) (4.309,1.5756) (4.3579,1.5744) (4.4069,1.5731) (4.4559,1.5719) (4.5048,1.5705) (4.5538,1.5691) (4.6028,1.5677) (4.6517,1.5662) (4.7007,1.5646) (4.7497,1.563) (4.7986,1.5613) (4.8476,1.5596) (4.8966,1.5578) (4.9455,1.5559) (4.9945,1.554) (5.0434,1.5519) (5.0924,1.5499) (5.1414,1.5477) (5.1903,1.5455) (5.2393,1.5432) (5.2883,1.5408) (5.3372,1.5383) (5.3862,1.5358) (5.4352,1.5332) (5.4841,1.5304) (5.5331,1.5276) (5.5821,1.5247) (5.631,1.5217) (5.68,1.5185) (5.729,1.5153) (5.7779,1.512) (5.8269,1.5085) (5.8759,1.505) (5.9248,1.5013) (5.9738,1.4975) (6.0228,1.4935) (6.0717,1.4895) (6.1207,1.4853) (6.1697,1.4809) (6.2186,1.4764) (6.2676,1.4718) (6.3166,1.467) (6.3655,1.462) (6.4145,1.4569) (6.4634,1.4516) (6.5124,1.4461) (6.5614,1.4405) (6.6103,1.4346) (6.6593,1.4286) (6.7083,1.4223) (6.7572,1.4158) (6.8062,1.4091) (6.8552,1.4022) (6.9041,1.395) (6.9531,1.3876) (7.0021,1.3799) (7.051,1.3719) (7.1,1.3636) (7.149,1.3551) (7.1979,1.3462) (7.2469,1.337) (7.2959,1.3275) (7.3448,1.3176) (7.3938,1.3073) (7.4428,1.2966) (7.4917,1.2854) (7.5407,1.2739) (7.5897,1.2618) (7.6386,1.2493) (7.6876,1.2362) (7.7366,1.2225) (7.7855,1.2082) (7.8345,1.1932) (7.8834,1.1775) (7.9324,1.161) (7.9814,1.1437) (8.0303,1.1254) (8.0793,1.1061) (8.1283,1.0855) (8.1772,1.0637) (8.2262,1.0403) (8.2752,1.015) (8.3241,0.9876) (8.3731,0.9573) (8.4221,0.9232) (8.471,0.8832) (8.52,0.8274)};
\draw[sea,line width=1.1pt] plot coordinates {(0,1.6) (0.049,1.6) (0.0979,1.5999) (0.1469,1.5999) (0.1959,1.5997) (0.2448,1.5996) (0.2938,1.5994) (0.3428,1.5992) (0.3917,1.5989) (0.4407,1.5987) (0.4897,1.5983) (0.5386,1.598) (0.5876,1.5976) (0.6366,1.5972) (0.6855,1.5967) (0.7345,1.5963) (0.7834,1.5957) (0.8324,1.5952) (0.8814,1.5946) (0.9303,1.594) (0.9793,1.5933) (1.0283,1.5926) (1.0772,1.5919) (1.1262,1.5911) (1.1752,1.5903) (1.2241,1.5895) (1.2731,1.5886) (1.3221,1.5877) (1.371,1.5868) (1.42,1.5858) (1.469,1.5848) (1.5179,1.5837) (1.5669,1.5826) (1.6159,1.5815) (1.6648,1.5803) (1.7138,1.5791) (1.7628,1.5778) (1.8117,1.5765) (1.8607,1.5752) (1.9097,1.5738) (1.9586,1.5724) (2.0076,1.5709) (2.0566,1.5694) (2.1055,1.5679) (2.1545,1.5663) (2.2034,1.5646) (2.2524,1.563) (2.3014,1.5612) (2.3503,1.5595) (2.3993,1.5576) (2.4483,1.5558) (2.4972,1.5539) (2.5462,1.5519) (2.5952,1.5499) (2.6441,1.5478) (2.6931,1.5457) (2.7421,1.5435) (2.791,1.5413) (2.84,1.5391) (2.889,1.5367) (2.9379,1.5344) (2.9869,1.5319) (3.0359,1.5294) (3.0848,1.5269) (3.1338,1.5243) (3.1828,1.5216) (3.2317,1.5189) (3.2807,1.5161) (3.3297,1.5133) (3.3786,1.5104) (3.4276,1.5074) (3.4766,1.5044) (3.5255,1.5012) (3.5745,1.4981) (3.6234,1.4948) (3.6724,1.4915) (3.7214,1.4882) (3.7703,1.4847) (3.8193,1.4812) (3.8683,1.4776) (3.9172,1.4739) (3.9662,1.4702) (4.0152,1.4663) (4.0641,1.4624) (4.1131,1.4584) (4.1621,1.4543) (4.211,1.4502) (4.26,1.4459) (4.309,1.4416) (4.3579,1.4372) (4.4069,1.4327) (4.4559,1.4281) (4.5048,1.4234) (4.5538,1.4185) (4.6028,1.4136) (4.6517,1.4086) (4.7007,1.4035) (4.7497,1.3983) (4.7986,1.393) (4.8476,1.3876) (4.8966,1.382) (4.9455,1.3764) (4.9945,1.3706) (5.0434,1.3647) (5.0924,1.3587) (5.1414,1.3526) (5.1903,1.3463) (5.2393,1.3399) (5.2883,1.3334) (5.3372,1.3267) (5.3862,1.3199) (5.4352,1.313) (5.4841,1.3059) (5.5331,1.2986) (5.5821,1.2912) (5.631,1.2837) (5.68,1.276) (5.729,1.2681) (5.7779,1.26) (5.8269,1.2518) (5.8759,1.2434) (5.9248,1.2348) (5.9738,1.226) (6.0228,1.2171) (6.0717,1.2079) (6.1207,1.1985) (6.1697,1.189) (6.2186,1.1792) (6.2676,1.1692) (6.3166,1.1589) (6.3655,1.1484) (6.4145,1.1377) (6.4634,1.1268) (6.5124,1.1155) (6.5614,1.104) (6.6103,1.0923) (6.6593,1.0802) (6.7083,1.0679) (6.7572,1.0553) (6.8062,1.0423) (6.8552,1.029) (6.9041,1.0154) (6.9531,1.0015) (7.0021,0.9871) (7.051,0.9724) (7.1,0.9573) (7.149,0.9418) (7.1979,0.9259) (7.2469,0.9095) (7.2959,0.8927) (7.3448,0.8754) (7.3938,0.8575) (7.4428,0.8392) (7.4917,0.8202) (7.5407,0.8007) (7.5897,0.7805) (7.6386,0.7597) (7.6876,0.7381) (7.7366,0.7158) (7.7855,0.6927) (7.8345,0.6687) (7.8834,0.6438) (7.9324,0.6179) (7.9814,0.5908) (8.0303,0.5626) (8.0793,0.533) (8.1283,0.5018) (8.1772,0.469) (8.2262,0.4342) (8.2752,0.3971) (8.3241,0.3572) (8.3731,0.3137) (8.4221,0.2655) (8.471,0.2098) (8.52,0.1343)};
\draw[glowblue,line width=1.1pt] (9.7,1.8) to (10.26,1.8);
\node[anchor=west] at (10.34,1.8) {$T=1/2$};
\draw[glowgold,line width=1.1pt] (9.7,1.26) to (10.26,1.26);
\node[anchor=west] at (10.34,1.26) {$T=1$};
\draw[sea,line width=1.1pt] (9.7,0.72) to (10.26,0.72);
\node[anchor=west] at (10.34,0.72) {$T=5/4$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 44.}} Polarization energy minus entropy cost. At and above $T=1$ the maximum is zero. At lower temperatures a polarized product may gain pressure.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

We give a direct comparison at all temperatures. Write $F=2^{-1/2}\left(\begin{smallmatrix}1&1\\1&-1\end{smallmatrix}\right)$ and take $V=F$, $W=F\operatorname{diag}(1,q)$ with $q\in\mathbb T$. This gives
$$\Gamma=F\operatorname{diag}(1,\bar q)F=\frac12\begin{pmatrix}1+\bar q&1-\bar q\\
1-\bar q&1+\bar q\end{pmatrix}$$
including our opening matrices at $q=1,i$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[$4$ sites]\label{isofour}
For $c=|1+q|/2$ and $s=|1-q|/2$ we have
$$\Delta_\Gamma=\frac T4\log\left(\frac{4+8\cosh(2/T)+2\cosh(4c/T)+2\cosh(4s/T)}{16}\right)-b(T)$$
The gap is maximal at $q=\pm1$ and minimal at $q=\pm i$, with strict inequality between the $2$ values for every $T>0$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The row sums of $\Gamma$ are one, so Lemma~\ref{isoprod} gives the product pressure. Using row and column phases we can replace $\Gamma$ by $\left(\begin{smallmatrix}c&s\\s&-c\end{smallmatrix}\right)$. Indeed phases make the first row $(c,s)$ and the first column $(c,s)^t$. When $cs>0$ orthogonality then fixes the last entry. At an endpoint the nonzero entries can be phased independently.

The empty and full configurations have zero energy. On one excitation the matrix is $-2A$, with energies $2,-2$ each twice. Exchanging occupied and empty sites gives the same answer for $3$ excitations. On $2$ excitations take first the $2$ configurations filling one block, then the $4$ configurations with one excitation on each side in lexicographic order. The diagonal blocks vanish and the upper off-diagonal block is
$$-2\begin{pmatrix}s&-c&c&s\\
s&c&-c&s\end{pmatrix}$$
with singular values $4s,4c$ by addition and subtraction of the rows. Thus the $6$ energies are $0,0,\pm4s,\pm4c$. Summing the Boltzmann factors proves the formula. Finally $c^2+s^2=1$ and the function $f(x)=\cosh(4\sqrt{x}/T)$ is strictly convex for $x\ge0$ by its power series. The sum is maximal at the endpoints and minimal at $c^2=s^2$.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.05,0);
\node[anchor=east] at (-0.025,0) {$0.15$};
\draw[black!17] (0,0.7933) to (8.05,0.7933);
\node[anchor=east] at (-0.025,0.7933) {$0.25$};
\draw[black!17] (0,1.5867) to (8.05,1.5867);
\node[anchor=east] at (-0.025,1.5867) {$0.35$};
\draw[black!17] (0,2.38) to (8.05,2.38);
\node[anchor=east] at (-0.025,2.38) {$0.45$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$1$};
\draw[black!55] (2.0125,0) to (2.0125,-0.065);
\node[anchor=north] at (2.0125,-0.07) {$1.5$};
\draw[black!55] (4.025,0) to (4.025,-0.065);
\node[anchor=north] at (4.025,-0.07) {$2$};
\draw[black!55] (6.0375,0) to (6.0375,-0.065);
\node[anchor=north] at (6.0375,-0.07) {$2.5$};
\draw[black!55] (8.05,0) to (8.05,-0.065);
\node[anchor=north] at (8.05,-0.07) {$3$};
\draw[black!55] (0,0) to (8.05,0);
\draw[black!55] (0,0) to (0,2.38);
\node[anchor=west] at (8.07,0) {$T$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,2.2513) (0.0619,2.2117) (0.1238,2.1729) (0.1858,2.1348) (0.2477,2.0974) (0.3096,2.0608) (0.3715,2.0248) (0.4335,1.9896) (0.4954,1.955) (0.5573,1.9211) (0.6192,1.8878) (0.6812,1.8551) (0.7431,1.8231) (0.805,1.7916) (0.8669,1.7607) (0.9288,1.7304) (0.9908,1.7007) (1.0527,1.6714) (1.1146,1.6428) (1.1765,1.6146) (1.2385,1.5869) (1.3004,1.5597) (1.3623,1.533) (1.4242,1.5068) (1.4862,1.481) (1.5481,1.4557) (1.61,1.4308) (1.6719,1.4064) (1.7338,1.3823) (1.7958,1.3587) (1.8577,1.3354) (1.9196,1.3126) (1.9815,1.2901) (2.0435,1.268) (2.1054,1.2463) (2.1673,1.2249) (2.2292,1.2039) (2.2912,1.1832) (2.3531,1.1628) (2.415,1.1428) (2.4769,1.1231) (2.5388,1.1037) (2.6008,1.0846) (2.6627,1.0658) (2.7246,1.0473) (2.7865,1.029) (2.8485,1.0111) (2.9104,0.9934) (2.9723,0.976) (3.0342,0.9588) (3.0962,0.9419) (3.1581,0.9253) (3.22,0.9089) (3.2819,0.8927) (3.3438,0.8768) (3.4058,0.8611) (3.4677,0.8456) (3.5296,0.8304) (3.5915,0.8153) (3.6535,0.8005) (3.7154,0.7859) (3.7773,0.7715) (3.8392,0.7573) (3.9012,0.7433) (3.9631,0.7295) (4.025,0.7158) (4.0869,0.7024) (4.1488,0.6891) (4.2108,0.676) (4.2727,0.6631) (4.3346,0.6503) (4.3965,0.6378) (4.4585,0.6254) (4.5204,0.6131) (4.5823,0.601) (4.6442,0.5891) (4.7062,0.5773) (4.7681,0.5657) (4.83,0.5542) (4.8919,0.5428) (4.9538,0.5316) (5.0158,0.5206) (5.0777,0.5096) (5.1396,0.4988) (5.2015,0.4882) (5.2635,0.4776) (5.3254,0.4672) (5.3873,0.457) (5.4492,0.4468) (5.5112,0.4368) (5.5731,0.4269) (5.635,0.4171) (5.6969,0.4074) (5.7588,0.3978) (5.8208,0.3883) (5.8827,0.379) (5.9446,0.3697) (6.0065,0.3606) (6.0685,0.3516) (6.1304,0.3426) (6.1923,0.3338) (6.2542,0.3251) (6.3162,0.3164) (6.3781,0.3079) (6.44,0.2994) (6.5019,0.2911) (6.5638,0.2828) (6.6258,0.2747) (6.6877,0.2666) (6.7496,0.2586) (6.8115,0.2507) (6.8735,0.2428) (6.9354,0.2351) (6.9973,0.2274) (7.0592,0.2198) (7.1212,0.2123) (7.1831,0.2049) (7.245,0.1975) (7.3069,0.1903) (7.3688,0.1831) (7.4308,0.1759) (7.4927,0.1689) (7.5546,0.1619) (7.6165,0.155) (7.6785,0.1481) (7.7404,0.1413) (7.8023,0.1346) (7.8642,0.128) (7.9262,0.1214) (7.9881,0.1149) (8.05,0.1084)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,1.6813) (0.0619,1.6568) (0.1238,1.6327) (0.1858,1.6089) (0.2477,1.5854) (0.3096,1.5621) (0.3715,1.5392) (0.4335,1.5166) (0.4954,1.4943) (0.5573,1.4722) (0.6192,1.4505) (0.6812,1.429) (0.7431,1.4077) (0.805,1.3868) (0.8669,1.3661) (0.9288,1.3457) (0.9908,1.3256) (1.0527,1.3057) (1.1146,1.286) (1.1765,1.2666) (1.2385,1.2474) (1.3004,1.2285) (1.3623,1.2099) (1.4242,1.1914) (1.4862,1.1732) (1.5481,1.1552) (1.61,1.1375) (1.6719,1.1199) (1.7338,1.1026) (1.7958,1.0855) (1.8577,1.0686) (1.9196,1.0519) (1.9815,1.0354) (2.0435,1.0192) (2.1054,1.0031) (2.1673,0.9872) (2.2292,0.9715) (2.2912,0.956) (2.3531,0.9407) (2.415,0.9256) (2.4769,0.9107) (2.5388,0.8959) (2.6008,0.8813) (2.6627,0.8669) (2.7246,0.8527) (2.7865,0.8386) (2.8485,0.8247) (2.9104,0.811) (2.9723,0.7974) (3.0342,0.784) (3.0962,0.7708) (3.1581,0.7577) (3.22,0.7447) (3.2819,0.7319) (3.3438,0.7193) (3.4058,0.7068) (3.4677,0.6944) (3.5296,0.6822) (3.5915,0.6701) (3.6535,0.6582) (3.7154,0.6464) (3.7773,0.6347) (3.8392,0.6232) (3.9012,0.6118) (3.9631,0.6005) (4.025,0.5894) (4.0869,0.5783) (4.1488,0.5674) (4.2108,0.5566) (4.2727,0.546) (4.3346,0.5354) (4.3965,0.525) (4.4585,0.5147) (4.5204,0.5045) (4.5823,0.4944) (4.6442,0.4844) (4.7062,0.4745) (4.7681,0.4647) (4.83,0.455) (4.8919,0.4455) (4.9538,0.436) (5.0158,0.4266) (5.0777,0.4174) (5.1396,0.4082) (5.2015,0.3991) (5.2635,0.3901) (5.3254,0.3812) (5.3873,0.3724) (5.4492,0.3637) (5.5112,0.3551) (5.5731,0.3466) (5.635,0.3381) (5.6969,0.3298) (5.7588,0.3215) (5.8208,0.3133) (5.8827,0.3052) (5.9446,0.2972) (6.0065,0.2892) (6.0685,0.2813) (6.1304,0.2735) (6.1923,0.2658) (6.2542,0.2582) (6.3162,0.2506) (6.3781,0.2431) (6.44,0.2357) (6.5019,0.2283) (6.5638,0.2211) (6.6258,0.2138) (6.6877,0.2067) (6.7496,0.1996) (6.8115,0.1926) (6.8735,0.1857) (6.9354,0.1788) (6.9973,0.172) (7.0592,0.1653) (7.1212,0.1586) (7.1831,0.1519) (7.245,0.1454) (7.3069,0.1389) (7.3688,0.1324) (7.4308,0.1261) (7.4927,0.1197) (7.5546,0.1135) (7.6165,0.1072) (7.6785,0.1011) (7.7404,0.095) (7.8023,0.0889) (7.8642,0.0829) (7.9262,0.077) (7.9881,0.0711) (8.05,0.0653)};
\draw[glowblue,line width=1.1pt] (9.54,1.56) to (10.1,1.56);
\node[anchor=west] at (10.18,1.56) {$q=1$};
\draw[glowgold,line width=1.1pt] (9.54,1.02) to (10.1,1.02);
\node[anchor=west] at (10.18,1.02) {$q=i$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 45.}} Exact gap per spin on $4$ sites in the range $T\ge1$. The two pressures separate even though the entire one-excitation spectrum agrees.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

The comparison persists for arbitrarily large physical blocks. In the Hadamard construction replace $V,W$ by $V\otimes L,W\otimes L$ for any normalized Hadamard matrix $L$ of order $n$. Then $\Gamma$ becomes $\Gamma\otimes I_n$. The exact Hamiltonian is a sum on $n$ disjoint copies. For the block products, restricting the $2$ factors to one copy gives a feasible pair, and entropy subadditivity bounds the total functional by the sum of the separate optima. Independent copies attain this bound. Both pressures per site are unchanged.

\smallskip
\noindent\textit{The first coefficient depending on the basis.} An arbitrary unitary cross coupling still satisfies the same quadratic trace identity. Its fourth moment involves the entry moduli. Put
$$S(\Gamma)=\sum_{ij}|\Gamma_{ij}|^4$$
so $1\le S(\Gamma)\le m$ by summing the row bounds. The lower equality holds precisely for normalized Hadamard matrices, and the upper equality holds precisely for permutation matrices multiplied by phases on their nonzero entries.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}\label{isoquartic}
For any unitary $\Gamma$ of order $m$, the odd moments of $H_\Gamma$ vanish and
$$\tau(H_\Gamma^2)=2m,\qquad \tau(H_\Gamma^4)-3\tau(H_\Gamma^2)^2=16S(\Gamma)-20m$$
Consequently at fixed $m$ and $T\to\infty$ the block-product error is
$$\Delta_\Gamma=\frac1{2T}+\frac{4S(\Gamma)/m-5}{12T^3}+O_m(T^{-5})$$
with a uniform remainder over all unitaries of this order.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Changing the sign of all excitations on the first block by the product of its one-site Pauli $Z$ matrices conjugates $H_\Gamma$ to $-H_\Gamma$. Split $H_\Gamma$ into edge operators $h_e$ for $e=(i,j)$, putting $a_e=|\Gamma_{ij}|$. Each word with nonzero trace uses every site equally often for creation and annihilation. A single edge has energies $0,0,\pm2a_e$. Distinct edges are orthogonal for the trace, giving $2\sum_e a_e^2=2m$ for the second moment.

We compute the fourth cumulant. One edge repeated $4$ times contributes $8a_e^4-12a_e^4=-4a_e^4$. $2$ distinct edges used twice each cancel against the squared moment if they are disjoint. If $e,f$ meet, $4$ of the $6$ words are cyclic rotations of $h_e^2h_f^2$. Their individual traces equal $4a_e^2a_f^2$ because $h_e^2$ is $4a_e^2$ times the projection onto opposite occupation numbers at its endpoints. The $2$ alternating words have trace zero. In fact the $2$ uses of each edge must have opposite orientations by the site used by that edge alone. This is incompatible with alternating creation and annihilation at the common site in these words. The net contribution for this pair is
$$4\cdot4a_e^2a_f^2-6\cdot4a_e^2a_f^2=-8a_e^2a_f^2$$
and the sum of $a_e^2a_f^2$ over unordered pairs meeting at a site is $m-S(\Gamma)$ by the unit row and column norms.

The only other possibility is a $4$-cycle. For rows $i<k$ and columns $j<l$ put
$$w_{ikjl}=\Gamma_{ij}\bar\Gamma_{kj}\Gamma_{kl}\bar\Gamma_{il}$$
Each of the $24$ edge orders has $2$ balanced orientations. At every vertex the normalized one-site trace is $1/2$, canceling the $4$ factors of $2$. Thus the cycle contributes $48\operatorname{Re}w_{ikjl}$. Expanding the squared scalar product of rows $i,k$ gives
$$\sum_{j<l}\operatorname{Re}w_{ikjl}=-\frac12\sum_j|\Gamma_{ij}|^2|\Gamma_{kj}|^2$$
so the sum over all cycles is $-12(m-S(\Gamma))$. Adding the $3$ contributions proves the identity. Expanding the logarithm at inverse temperature zero and applying Lemma~\ref{isoprod} gives the pressure formula. The norm of $H_\Gamma$ is bounded at fixed $m$ by summing the edge norms, which makes the Taylor estimate uniform.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Cross matrix at $m=4$} & \textcolor{glowblue}{$S(\Gamma)$} & \textcolor{glowblue}{Second moment} & \textcolor{glowblue}{Fourth moment} & \textcolor{glowblue}{Fourth cumulant}\\
\hline
Permutation & $4$ & $8$ & $176$ & $-16$\\
\hline
Two flat blocks & $2$ & $8$ & $144$ & $-48$\\
\hline
Flat matrix & $1$ & $8$ & $128$ & $-64$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 26.}} Fourth cumulants change with the bond magnitudes. The middle example uses two blocks of order $2$. Once all bonds are flat this test stops distinguishing phases.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For the basis $U$ above, $S(\Gamma)=1$ precisely when the $2$ row bases of $V,W$ are mutually unbiased, meaning that all their scalar products have modulus $1/\sqrt m$. Thus this condition minimizes the first variable coefficient. Even among such pairs the pressures need not agree.

\smallskip
\noindent\textit{$2$ excitations and the entrywise square.} For a unitary $\Gamma$ put
$$Q=(\Gamma_{ij}^2)_{ij},\qquad B(\Gamma)=Tr[(QQ^*)^2]$$
Here $Q$ is the compression of $\Gamma\otimes\Gamma$ to the span of the vectors $e_i\otimes e_i$. Its singular values belong to $[0,1]$. They describe exactly the dependence on $\Gamma$ in the sector with $2$ excitations.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}\label{isotwo}
Let $m\ge3$, $r=m(m-1)/2$ and let $s_1,\ldots,s_r$ be the singular values of $Q$ including multiplicities, supplemented by $r-m$ copies of one. In the sector with $2$ excitations $H_\Gamma$ has $m$ zero eigenvalues together with the $4$ entries
$$\pm\sqrt{8(1+s_j)},\qquad \pm\sqrt{8(1-s_j)}$$
for each $j=1,\ldots,r$, including any extra zeros in this list. Thus the sector spectrum and the singular values of $Q$ determine one another.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Identify the configurations with one excitation in each block with the basis of $\mathbb C^m\otimes\mathbb C^m$. For $2$ excitations in one block let $E$ embed the space of unordered pairs of different sites into this tensor product by
$$E e_{\{i,j\}}=\frac{e_i\otimes e_j+e_j\otimes e_i}{\sqrt2}$$
so the range of $E$ is the orthogonal complement of the diagonal inside the symmetric square.

The Hamiltonian interchanges the mixed configurations and the sum of the $2$ spaces of same-block configurations. Its map from the latter to the former is
$$-2\sqrt2\big((I\otimes\Gamma^*)E,\ (\Gamma\otimes I)E\big)$$
by moving each of the $2$ occupied sites in turn. Multiplication on the left by $I\otimes\Gamma$ preserves singular values and makes the $2$ entries $-2\sqrt2E$ and $-2\sqrt2(\Gamma\otimes\Gamma)E$. The Gram matrix becomes
$$8\begin{pmatrix}I&C\\
 C^*&I\end{pmatrix},\qquad C=E^*(\Gamma\otimes\Gamma)E$$
whose eigenvalues are $8(1\pm s)$ for the singular values $s$ of $C$.

On the symmetric square, in the order diagonal followed by its orthogonal complement, the unitary $\Gamma\otimes\Gamma$ has diagonal blocks $Q,C$. Denote its upper right block by $L$. Unitarity gives $QQ^*=I_m-LL^*$ and $C^*C=I_r-L^*L$. The $2$ products involving $L$ have the same nonzero eigenvalues, so the singular values of $C$ are the asserted list. The difference of the dimensions of the mixed and same-block spaces is $m^2-2r=m$. This proves the spectrum formula. Conversely the positive energies above $\sqrt8$ recover every positive $s$ with multiplicity. The length $r$ determines the zeros, and removing $r-m$ ones recovers the original list.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.26,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.5725) to (8.26,0.5725);
\node[anchor=east] at (-0.025,0.5725) {$1$};
\draw[black!17] (0,1.145) to (8.26,1.145);
\node[anchor=east] at (-0.025,1.145) {$2$};
\draw[black!17] (0,1.7175) to (8.26,1.7175);
\node[anchor=east] at (-0.025,1.7175) {$3$};
\draw[black!17] (0,2.29) to (8.26,2.29);
\node[anchor=east] at (-0.025,2.29) {$4$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.065,0) to (2.065,-0.065);
\node[anchor=north] at (2.065,-0.07) {$0.25$};
\draw[black!55] (4.13,0) to (4.13,-0.065);
\node[anchor=north] at (4.13,-0.07) {$0.5$};
\draw[black!55] (6.195,0) to (6.195,-0.065);
\node[anchor=north] at (6.195,-0.07) {$0.75$};
\draw[black!55] (8.26,0) to (8.26,-0.065);
\node[anchor=north] at (8.26,-0.07) {$1$};
\draw[black!55] (0,0) to (8.26,0);
\draw[black!55] (0,0) to (0,2.29);
\node[anchor=west] at (8.28,0) {$s$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0,1.6193) (0.0688,1.626) (0.1377,1.6327) (0.2065,1.6394) (0.2753,1.646) (0.3442,1.6527) (0.413,1.6593) (0.4818,1.6658) (0.5507,1.6724) (0.6195,1.6789) (0.6883,1.6854) (0.7572,1.6919) (0.826,1.6983) (0.8948,1.7047) (0.9637,1.7111) (1.0325,1.7175) (1.1013,1.7238) (1.1702,1.7302) (1.239,1.7365) (1.3078,1.7428) (1.3767,1.749) (1.4455,1.7553) (1.5143,1.7615) (1.5832,1.7677) (1.652,1.7738) (1.7208,1.78) (1.7897,1.7861) (1.8585,1.7922) (1.9273,1.7983) (1.9962,1.8044) (2.065,1.8104) (2.1338,1.8164) (2.2027,1.8224) (2.2715,1.8284) (2.3403,1.8344) (2.4092,1.8403) (2.478,1.8463) (2.5468,1.8522) (2.6157,1.8581) (2.6845,1.8639) (2.7533,1.8698) (2.8222,1.8756) (2.891,1.8814) (2.9598,1.8872) (3.0287,1.893) (3.0975,1.8988) (3.1663,1.9045) (3.2352,1.9102) (3.304,1.916) (3.3728,1.9216) (3.4417,1.9273) (3.5105,1.933) (3.5793,1.9386) (3.6482,1.9443) (3.717,1.9499) (3.7858,1.9555) (3.8547,1.961) (3.9235,1.9666) (3.9923,1.9721) (4.0612,1.9777) (4.13,1.9832) (4.1988,1.9887) (4.2677,1.9942) (4.3365,1.9997) (4.4053,2.0051) (4.4742,2.0106) (4.543,2.016) (4.6118,2.0214) (4.6807,2.0268) (4.7495,2.0322) (4.8183,2.0375) (4.8872,2.0429) (4.956,2.0482) (5.0248,2.0536) (5.0937,2.0589) (5.1625,2.0642) (5.2313,2.0695) (5.3002,2.0747) (5.369,2.08) (5.4378,2.0852) (5.5067,2.0905) (5.5755,2.0957) (5.6443,2.1009) (5.7132,2.1061) (5.782,2.1113) (5.8508,2.1164) (5.9197,2.1216) (5.9885,2.1267) (6.0573,2.1319) (6.1262,2.137) (6.195,2.1421) (6.2638,2.1472) (6.3327,2.1523) (6.4015,2.1573) (6.4703,2.1624) (6.5392,2.1675) (6.608,2.1725) (6.6768,2.1775) (6.7457,2.1825) (6.8145,2.1875) (6.8833,2.1925) (6.9522,2.1975) (7.021,2.2025) (7.0898,2.2074) (7.1587,2.2124) (7.2275,2.2173) (7.2963,2.2222) (7.3652,2.2271) (7.434,2.232) (7.5028,2.2369) (7.5717,2.2418) (7.6405,2.2467) (7.7093,2.2515) (7.7782,2.2564) (7.847,2.2612) (7.9158,2.266) (7.9847,2.2708) (8.0535,2.2756) (8.1223,2.2804) (8.1912,2.2852) (8.26,2.29)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0,1.6193) (0.0688,1.6125) (0.1377,1.6057) (0.2065,1.5989) (0.2753,1.5921) (0.3442,1.5852) (0.413,1.5783) (0.4818,1.5713) (0.5507,1.5644) (0.6195,1.5574) (0.6883,1.5503) (0.7572,1.5433) (0.826,1.5362) (0.8948,1.5291) (0.9637,1.5219) (1.0325,1.5147) (1.1013,1.5075) (1.1702,1.5002) (1.239,1.4929) (1.3078,1.4856) (1.3767,1.4782) (1.4455,1.4708) (1.5143,1.4633) (1.5832,1.4558) (1.652,1.4483) (1.7208,1.4408) (1.7897,1.4332) (1.8585,1.4255) (1.9273,1.4178) (1.9962,1.4101) (2.065,1.4023) (2.1338,1.3945) (2.2027,1.3867) (2.2715,1.3788) (2.3403,1.3708) (2.4092,1.3628) (2.478,1.3548) (2.5468,1.3467) (2.6157,1.3386) (2.6845,1.3304) (2.7533,1.3221) (2.8222,1.3138) (2.891,1.3055) (2.9598,1.2971) (3.0287,1.2887) (3.0975,1.2801) (3.1663,1.2716) (3.2352,1.263) (3.304,1.2543) (3.3728,1.2455) (3.4417,1.2367) (3.5105,1.2279) (3.5793,1.2189) (3.6482,1.2099) (3.717,1.2009) (3.7858,1.1918) (3.8547,1.1826) (3.9235,1.1733) (3.9923,1.1639) (4.0612,1.1545) (4.13,1.145) (4.1988,1.1354) (4.2677,1.1258) (4.3365,1.116) (4.4053,1.1062) (4.4742,1.0963) (4.543,1.0862) (4.6118,1.0761) (4.6807,1.0659) (4.7495,1.0556) (4.8183,1.0452) (4.8872,1.0347) (4.956,1.0241) (5.0248,1.0134) (5.0937,1.0026) (5.1625,0.9916) (5.2313,0.9805) (5.3002,0.9693) (5.369,0.958) (5.4378,0.9465) (5.5067,0.9349) (5.5755,0.9231) (5.6443,0.9112) (5.7132,0.8991) (5.782,0.8869) (5.8508,0.8745) (5.9197,0.8619) (5.9885,0.8492) (6.0573,0.8362) (6.1262,0.823) (6.195,0.8096) (6.2638,0.796) (6.3327,0.7822) (6.4015,0.7681) (6.4703,0.7537) (6.5392,0.7391) (6.608,0.7242) (6.6768,0.7089) (6.7457,0.6933) (6.8145,0.6774) (6.8833,0.6611) (6.9522,0.6443) (7.021,0.6271) (7.0898,0.6095) (7.1587,0.5913) (7.2275,0.5725) (7.2963,0.5531) (7.3652,0.533) (7.434,0.5121) (7.5028,0.4903) (7.5717,0.4674) (7.6405,0.4435) (7.7093,0.4181) (7.7782,0.3911) (7.847,0.3621) (7.9158,0.3305) (7.9847,0.2956) (8.0535,0.256) (8.1223,0.209) (8.1912,0.1478) (8.26,0)};
\draw[glowblue,line width=1.1pt] (9.51,1.58) to (10.07,1.58);
\node[anchor=west] at (10.15,1.58) {$\sqrt{8(1+s)}$};
\draw[glowgold,line width=1.1pt] (9.51,1.04) to (10.07,1.04);
\node[anchor=west] at (10.15,1.04) {$\sqrt{8(1-s)}$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 46.}} Positive branches of the two-excitation spectrum from a singular value $s$. A value $s=1$ produces two extra zeros from the lower branch and its negative.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

Let $Z_2(\Gamma,T)$ be the trace of $e^{-H_\Gamma/T}$ in this sector. It can also be extracted as the coefficient of $u^2$ in the partition function with weight $u^k$ on the sector of $k$ excitations. The coefficients of $1,u$ are independent of $\Gamma$ because the one-excitation operator is $-2A$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}\label{isodilute}
Among normalized Hadamard cross couplings of order $m\ge3$, the sector partition function $Z_2(\Gamma,T)$ is maximal for every $T>0$ exactly when $\Gamma$ is equivalent to a real Hadamard matrix, provided such a matrix exists. The lower bound obtained by putting all $m$ singular values of $Q$ equal to $1/\sqrt m$ is attained exactly when $\sqrt m\,Q$ is unitary.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Flatness gives $\sum_{j=1}^m s_j^2=1$ for the original singular values. Apart from the fixed terms in Theorem~\ref{isotwo}, the sector trace is a sum of the function
$$g_T(x)=2\cosh\left(\frac{\sqrt{8(1+\sqrt x)}}T\right)+2\cosh\left(\frac{\sqrt{8(1-\sqrt x)}}T\right)$$
at $x=s_j^2$. Writing $g_T(x)=\sum_{j\ge0}a_jx^j$, we have $a_j\ge0$ for all $j$ and $a_2>0$. Indeed the $2$ terms at order $2k$ in the hyperbolic cosine expansion add the even powers in $(1+\sqrt x)^k$ and $(1-\sqrt x)^k$. Thus $g_T$ is strictly convex on $[0,1]$. Its sum is smallest at equal arguments and largest at the vertices of the simplex. Equality at a vertex says $Q$ has rank one. Since all its entries have modulus $1/m$, row and column phases on $\Gamma$ can then make every entry of $Q$ equal to $1/m$ by taking square roots of phases. The resulting $\Gamma$ is real. The converse follows by squaring a real table entrywise.
\end{proof}

The same argument with $g(x)=x^2$ gives $1/m\le B(\Gamma)\le1$ with precisely the same equality conditions. These bounds occur in the planar model as well \cite{Unification,Rotators}. A normalized Fourier matrix of odd order attains the lower bound since doubling permutes its frequencies. For any normalized Hadamard $\Gamma$, let $H=\sqrt m\,\Gamma$ and use the pair transfer $T_2(H)$ of \cite{HM1}. For the flip $F(e_i\otimes e_k)=e_k\otimes e_i$ the entries of this transfer give
$$Tr(T_2(H)F)=\frac1{m^3}\sum_{ik}\left|\sum_j H_{ij}^2\bar H_{kj}^2\right|^2=m B(\Gamma)$$
so the $2$-excitation spectrum recovers this transfer trace.

To compare normalizations, put independent uniform phases $a_i,b_j$ on the wires and let $\Omega=\sum_{ij}\bar a_i H_{ij}b_j$. The planar formula of \cite{Unification,Rotators} reads
$$E|\Omega|^8=P(m)+18\left(m^4B(\Gamma)-m^3\right)$$
where $P(m)$ is independent of $H$. The sum of the squared row overlaps for the entrywise square of $H$ is $m^4 B(\Gamma)$, of which $m^3$ comes from equal rows. We now recover the same invariant from the full quantum trace, without resolving the excitation number.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\fill[glowblue] (0.0836,0) rectangle (0.6764,0.39);
\fill[glowblue] (0.8436,0) rectangle (1.4364,0.39);
\fill[glowblue] (1.6036,0) rectangle (2.1964,0.39);
\fill[glowblue] (2.3636,0) rectangle (2.9564,0.39);
\fill[glowblue] (3.1236,0) rectangle (3.7164,0.39);
\draw[black!53] (0,0) to (3.8,0);
\node[] at (1.9,2.27) {Fourier order $5$};
\node[] at (1.9,-0.36) {$B=1/5$};
\fill[sea] (4.7845,0) rectangle (5.5255,0.975);
\fill[sea] (5.7345,0) rectangle (6.4755,0.975);
\draw[black!53] (4.68,0) to (8.48,0);
\node[] at (6.58,2.27) {Fourier order $4$};
\node[] at (6.58,-0.36) {$B=1/2$};
\fill[glowgold] (9.4645,0) rectangle (10.2055,1.95);
\draw[black!53] (9.36,0) to (13.16,0);
\node[] at (11.26,2.27) {Real order $4$};
\node[] at (11.26,-0.36) {$B=1$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 47.}} Squared singular values of $Q$. The bars sum to one in each case. Their squares sum to the normalized flip trace $B$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Expansion of the full trace.} We explain how the noncommuting one-site operators enter the coefficient of a graph. A word $w$ in $+,-$ specifies a product of the letters $D,D^*$ in the indicated order. Write $a(w)$ for its normalized one-site trace. A nonempty word has $a(w)=1/2$ if its signs alternate cyclically, and zero otherwise. Indeed $D^2=(D^*)^2=0$ and $DD^*,D^*D$ are complementary rank-one projections. Define the numbers $k(w)$ recursively by
$$a(w)=\sum_{\pi}\prod_{B\in\pi}k(w|_B)$$
where the sum is over set partitions of the positions, and each subword keeps its original order. The single-block term has coefficient one. We call a word balanced if it contains equally many letters of both signs. The recursion implies that $k$ vanishes on unbalanced words. The balanced words of length $2$ have $k=1/2$. For length $4$ there are $2$ balanced pairings of a balanced word, giving
$$k(w)=a(w)-\frac12=\begin{cases}
0&\text{for cyclically alternating signs},\\
-1/2&\text{otherwise}
\end{cases}$$
on the balanced words. The case distinction comes from the order of the spin operators.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[glowblue] (0,1.07) circle (0.275);
\node[white] at (0,1.07) {$+$};
\filldraw[glowgold] (0.88,1.07) circle (0.275);
\node[white] at (0.88,1.07) {$-$};
\filldraw[glowblue] (1.76,1.07) circle (0.275);
\node[white] at (1.76,1.07) {$+$};
\filldraw[glowgold] (2.64,1.07) circle (0.275);
\node[white] at (2.64,1.07) {$-$};
\node[] at (1.32,0.19) {$a=1/2$};
\node[] at (1.32,-0.37) {$k=0$};
\filldraw[glowblue] (4.63,1.07) circle (0.275);
\node[white] at (4.63,1.07) {$+$};
\filldraw[glowblue] (5.51,1.07) circle (0.275);
\node[white] at (5.51,1.07) {$+$};
\filldraw[glowgold] (6.39,1.07) circle (0.275);
\node[white] at (6.39,1.07) {$-$};
\filldraw[glowgold] (7.27,1.07) circle (0.275);
\node[white] at (7.27,1.07) {$-$};
\node[] at (5.95,0.19) {$a=0$};
\node[] at (5.95,-0.37) {$k=-1/2$};
\filldraw[glowblue] (9.26,1.07) circle (0.275);
\node[white] at (9.26,1.07) {$+$};
\filldraw[glowgold] (10.14,1.07) circle (0.275);
\node[white] at (10.14,1.07) {$-$};
\filldraw[glowgold] (11.02,1.07) circle (0.275);
\node[white] at (11.02,1.07) {$-$};
\filldraw[glowblue] (11.9,1.07) circle (0.275);
\node[white] at (11.9,1.07) {$+$};
\node[] at (10.58,0.19) {$a=0$};
\node[] at (10.58,-0.37) {$k=-1/2$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 48.}} Three local words with two signs of each kind. An adjacent repetition kills the ordinary trace. The coefficient left after subtracting the pair contributions is then $-1/2$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For a word $w$ of length $n$ and $2$ partitions $\pi,\sigma$ of its positions, form a bipartite graph. Its vertices are the blocks of $\pi$ and of $\sigma$. Each position joins its $2$ blocks, pointing from the first side to the second for a plus and in reverse for a minus. Assign a label from $1,\ldots,m$ independently to every vertex. An edge between labels $i$ on the first side and $j$ on the second has weight $\Gamma_{ij}$ for a plus and $\bar\Gamma_{ij}$ for a minus. Let $L(w,\pi,\sigma)$ be the sum of the products of the edge weights over all assignments, allowing coincidences even on the same side. Write $k_\pi(w)=\prod_{B\in\pi} k(w|_B)$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{lemma}\label{isowords}
For every even $n>0$ the full normalized moment is
$$\tau(H_\Gamma^n)=2^n\sum_{w,\pi,\sigma}k_\pi(w)k_\sigma(w)L(w,\pi,\sigma)$$
where each vertex has equal indegree and outdegree in every contributing graph.
\end{lemma}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Expand the power in the $2m^2$ oriented terms. For any assignment of sites to the positions on both sides, the normalized trace factors over sites. At a first-side site use the subword of $w$ belonging to that site. At a second-side site interchange the $2$ signs, which preserves $a$ and $k$ by conjugation by $X$. Expand every one-site trace by the recursion. On each side one obtains all partitions refining the equality partition of the site labels. Conversely for fixed partitions the only restriction on the labels is constancy within their blocks. Summation gives exactly $L$, and the balance assertion follows from the vanishing property of $k$.
\end{proof}

We apply this identity to a flat unitary. Its entry moduli and orthogonality eliminate all but one variable sum through order $8$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[The eighth moment]\label{isoeighth}
If $\Gamma$ is a normalized complex Hadamard matrix of order $m$, every moment of $H_\Gamma$ up to order $7$ depends only on $m$. There is a constant $C_m$ such that
$$\tau(H_\Gamma^8)=C_m+4736\,B(\Gamma)$$
where $B(\Gamma)=Tr[(QQ^*)^2]$ and $Q_{ij}=\Gamma_{ij}^2$. Thus $2$ such tables give
$$\Delta_\Gamma-\Delta_{\Gamma'}=\frac{4736}{2m\cdot8!\,T^7}\big(B(\Gamma)-B(\Gamma')\big)+O_m(T^{-9})$$
as $T\to\infty$ at fixed $m$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
In the unrestricted sums of Lemma~\ref{isowords}, cancel a pair of edges of opposite orientations between the same vertices, with factor $1/m$ by flatness. Sum out each isolated vertex with factor $m$. A vertex of total degree $2$ has one edge of each orientation. If its neighbors are distinct vertices, summing over its label gives a Kronecker symbol by unitarity. Remove both edges and identify the neighbors. These operations preserve balance. They apply to the sum $L$ alone, with the original coefficient $k_\pi(w)k_\sigma(w)$ unchanged.

If edges remain when no operation applies, every vertex has total degree at least $4$. There must be at least $2$ vertices on each side, since with a single vertex on one side the other side would have opposite edges by balance. Thus at least $8$ edges remain. With exactly $8$ there must be $2$ vertices on each side, each of indegree $2$ and outdegree $2$. At each vertex the $2$ outgoing edges go to the same neighbor, and the $2$ incoming edges come from its other neighbor. This is a directed $4$-cycle traversed twice, with sum
$$\sum_{ikjl}\Gamma_{ij}^2\bar\Gamma_{kj}^2\Gamma_{kl}^2\bar\Gamma_{il}^2 =\sum_{ik}|(QQ^*)_{ik}|^2=B(\Gamma)$$
as asserted. No reduction removing edges could have taken place for this term.

Name the $4$ directed edges in cyclic order $a,b,c,d$, each occurring twice in the ordered product. For the coefficient to be nonzero, at each vertex the $2$ incident letters must not interlace. Thus in the circular word of $8$ letters we exclude alternation on $a,b$ and on $b,c$, $c,d$, $d,a$. The surviving vertex weights have product $(-1/2)^4=1/16$.

Here is the count, with a distinguished first position. By cyclic symmetry of the list of letters we may first put $a$ there and multiply by $4$. Erasing $b,d$ leaves one of the $3$ words $acac,aacc,acca$. With $acac$, the $2$ copies of $b$ must occupy a single one of the $4$ gaps to avoid interlacing with $a$ or $c$, and likewise for $d$. Different gaps give $12$ placements and a common gap gives $4\binom42=24$.

For each of $aacc,acca$ there are $2$ gaps between equal letters and $2$ between different letters, in circular order. Each inserted pair must be inside one of the first $2$ gaps or use only the last $2$ gaps. $2$ different equal-letter gaps give $2$ placements, and the same one gives $12$. When exactly one pair uses an equal-letter gap, there are $2\cdot2\cdot3=12$ placements, since the other pair splits between the last $2$ gaps in $3$ ways. Using only the last $2$ gaps gives $5\binom42=30$, by cutting the sequence of $4$ inserted letters at any one of $5$ positions. The gap ending just before the distinguished $a$ is filled at the end of the linear word. This counts $56$ placements for each of the $2$ remaining words.

There are consequently $4(36+2\cdot56)=592$ words. A directed $4$-cycle with its $2$ sides specified admits exactly $2$ such namings, starting at either of its first-side vertices. Once this choice is made the word gives the partitions and the orientation of every position. Thus the coefficient is
$$2^8\cdot\frac1{16}\cdot\frac{592}2=4736$$
by Lemma~\ref{isowords}. The other terms reduce to constants depending on $m$. In the logarithm of the normalized partition function all products of lower moments cancel between the $2$ tables at order $8$. Lemma~\ref{isoprod} gives the claimed difference on multiplying by $T/(2m)$. Odd terms vanish and the bounded norm at fixed $m$ controls the remainder.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[glowblue] (0,1.15) circle (0.249);
\node[white] at (0,1.15) {$a$};
\filldraw[glowblue] (0.8132,0.8132) circle (0.249);
\node[white] at (0.8132,0.8132) {$a$};
\filldraw[glowgold] (1.15,0) circle (0.249);
\node[white] at (1.15,0) {$b$};
\filldraw[glowgold] (0.8132,-0.8132) circle (0.249);
\node[white] at (0.8132,-0.8132) {$b$};
\filldraw[sea] (0,-1.15) circle (0.249);
\node[white] at (0,-1.15) {$c$};
\filldraw[sea] (-0.8132,-0.8132) circle (0.249);
\node[white] at (-0.8132,-0.8132) {$c$};
\filldraw[violetink] (-1.15,-0) circle (0.249);
\node[white] at (-1.15,-0) {$d$};
\filldraw[violetink] (-0.8132,0.8132) circle (0.249);
\node[white] at (-0.8132,0.8132) {$d$};
\node[] at (0,-1.86) {Allowed};
\filldraw[glowblue] (4.61,1.15) circle (0.249);
\node[white] at (4.61,1.15) {$a$};
\filldraw[glowgold] (5.4232,0.8132) circle (0.249);
\node[white] at (5.4232,0.8132) {$b$};
\filldraw[glowblue] (5.76,0) circle (0.249);
\node[white] at (5.76,0) {$a$};
\filldraw[glowgold] (5.4232,-0.8132) circle (0.249);
\node[white] at (5.4232,-0.8132) {$b$};
\filldraw[sea] (4.61,-1.15) circle (0.249);
\node[white] at (4.61,-1.15) {$c$};
\filldraw[sea] (3.7968,-0.8132) circle (0.249);
\node[white] at (3.7968,-0.8132) {$c$};
\filldraw[violetink] (3.46,-0) circle (0.249);
\node[white] at (3.46,-0) {$d$};
\filldraw[violetink] (3.7968,0.8132) circle (0.249);
\node[white] at (3.7968,0.8132) {$d$};
\node[] at (4.61,-1.86) {Excluded};
\filldraw[glowblue] (9.22,1.15) circle (0.249);
\node[white] at (9.22,1.15) {$a$};
\filldraw[sea] (10.0332,0.8132) circle (0.249);
\node[white] at (10.0332,0.8132) {$c$};
\filldraw[glowblue] (10.37,0) circle (0.249);
\node[white] at (10.37,0) {$a$};
\filldraw[sea] (10.0332,-0.8132) circle (0.249);
\node[white] at (10.0332,-0.8132) {$c$};
\filldraw[glowgold] (9.22,-1.15) circle (0.249);
\node[white] at (9.22,-1.15) {$b$};
\filldraw[glowgold] (8.4068,-0.8132) circle (0.249);
\node[white] at (8.4068,-0.8132) {$b$};
\filldraw[violetink] (8.07,-0) circle (0.249);
\node[white] at (8.07,-0) {$d$};
\filldraw[violetink] (8.4068,0.8132) circle (0.249);
\node[white] at (8.4068,0.8132) {$d$};
\node[] at (9.22,-1.86) {Allowed};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 49.}} Edge words read clockwise from the top. Interlacing $a,b$ is forbidden because the edges meet. Interlacing $a,c$ is allowed because these edges are opposite.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For a direct arithmetic evaluation, the program \texttt{phase.py} enumerates the balanced partitions in Lemma~\ref{isowords}. At each step take the block of the first unused position, choosing as many letters of the opposite sign as letters of the first sign in this block. Apply the same rule to the unused positions in order. The recursion gives each partition once. Keeping the powers of $m$ in the reductions separately, the resulting constant terms for orders $6$ and $8$ are
$$\begin{aligned}
\tau(H_\Gamma^6)&=120m^3-600m^2+1632m-2208+1088/m,\\
C_m&=1680m^4-16800m^3+91952m^2-315168m\\
&\qquad+669696-776960/m+340992/m^2
\end{aligned}$$
respectively. These finite sums are independent of the analytic count of the variable coefficient. At $m=1$, for example, they give $\tau(H_\Gamma^6)=32$ and $C_1+4736=128$, the values for one edge.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Order $m$} & \textcolor{glowblue}{Sixth moment} & \textcolor{glowblue}{$C_m$} & \textcolor{glowblue}{$B$ for Fourier} & \textcolor{glowblue}{Fourier eighth moment}\\
\hline
$1$ & $32$ & $-4608$ & $1$ & $128$\\
\hline
$2$ & $160$ & $-3584$ & $1$ & $1152$\\
\hline
$3$ & $2672/3$ & $39424/3$ & $1/3$ & $14720$\\
\hline
$4$ & $2672$ & $62208$ & $1/2$ & $64576$\\
\hline
$6$ & $36256/3$ & $1552256/3$ & $1/3$ & $1556992/3$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 27.}} At the normalized cyclic table the exponential sum in $B$ vanishes unless the doubled frequencies agree. This gives $B=\gcd(m,2)/m$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\smallskip
\noindent\textit{Fixed moduli and fixed exchange spectrum.} Take $m=4$ and the one-parameter cross coupling
$$\Gamma(q)=\frac12\begin{pmatrix}
1&1&1&1\\
1&q&-1&-q\\
1&-1&1&-1\\
1&-q&-1&q
\end{pmatrix},\qquad q\in\mathbb T$$
This time we use the deformed table on the edges of the $2$ blocks. To realize it from a Hadamard eigenbasis as well, take $W$ with the $4$ columns
$$w_{ab}=\frac12(1,a,b,-ab)^t,\qquad a,b\in\{-1,1\}$$
and let $V=\Gamma(q)W$. The columns $w_{ab}$ are orthonormal by multiplying out the $2$ sign sums. For $b=1$ the image column is $(1,qa,1,-qa)^t/2$, and for $b=-1$ it is $(a,1,-a,1)^t/2$. Thus $V,W$ are normalized Hadamard matrices and $VW^*=\Gamma(q)$.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[$8$ sites]
The resulting family has fixed exchange spectrum, fixed absolute values of all complex cross couplings and fixed $P$. For $q=e^{i\theta}$ one has
$$\tau(H_{\Gamma(q)}^2)=8,\qquad \tau(H_{\Gamma(q)}^4)=128,\qquad \tau(H_{\Gamma(q)}^6)=2672$$
and the first moment that depends on the phase is
$$\tau(H_{\Gamma(q)}^8)=65760+1184\cos(2\theta)$$
In particular $\Delta_{\Gamma(1)}-\Delta_{\Gamma(i)}=37/(5040T^7)+O(T^{-9})$ at high temperature.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The first and third rows of $Q$ coincide, as do the second and fourth. The entries of $QQ^*$ on pairs of the same type are $1/4$. The other entries are $(1+q^2)/8$ or its conjugate. Hence
$$B(\Gamma(q))=\frac{8}{16}+\frac8{64}|1+q^2|^2 =\frac34+\frac18(q^2+\bar q^2)$$
and substitution into Theorems~\ref{isoquartic} and \ref{isoeighth} and the constant terms gives the result. The fixed exchange and projection data follow from the construction of $U$. The absolute value on every edge is $1/2$.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[glowblue,line width=1.6pt] (2.834,0) to (2.834,2.1379);
\draw[glowblue,line width=1.6pt] (1.962,0) to (1.962,0.2759);
\draw[glowblue,line width=1.6pt] (3.706,0) to (3.706,0.2759);
\draw[glowblue,line width=1.6pt] (1.09,0) to (1.09,0.4483);
\draw[glowblue,line width=1.6pt] (1.6008,0) to (1.6008,0.8276);
\draw[glowblue,line width=1.6pt] (4.0672,0) to (4.0672,0.8276);
\draw[glowblue,line width=1.6pt] (4.578,0) to (4.578,0.4483);
\draw[glowblue,line width=1.6pt] (0.6003,0) to (0.6003,0.2759);
\draw[glowblue,line width=1.6pt] (1.4231,0) to (1.4231,0.5517);
\draw[glowblue,line width=1.6pt] (1.4723,0) to (1.4723,0.2759);
\draw[glowblue,line width=1.6pt] (2.2951,0) to (2.2951,0.5517);
\draw[glowblue,line width=1.6pt] (3.3729,0) to (3.3729,0.5517);
\draw[glowblue,line width=1.6pt] (4.1957,0) to (4.1957,0.2759);
\draw[glowblue,line width=1.6pt] (4.2449,0) to (4.2449,0.5517);
\draw[glowblue,line width=1.6pt] (5.0677,0) to (5.0677,0.2759);
\draw[glowblue,line width=1.6pt] (0.0765,0) to (0.0765,0.0345);
\draw[glowblue,line width=1.6pt] (0.698,0) to (0.698,0.1034);
\draw[glowblue,line width=1.6pt] (4.97,0) to (4.97,0.1034);
\draw[glowblue,line width=1.6pt] (5.5915,0) to (5.5915,0.0345);
\draw[black!55] (0,0) to (5.67,0);
\node[] at (0.218,-0.33) {$-6$};
\node[] at (1.526,-0.33) {$-3$};
\node[] at (2.834,-0.33) {$0$};
\node[] at (4.142,-0.33) {$3$};
\node[] at (5.45,-0.33) {$6$};
\node[] at (2.84,2.51) {$q=1$};
\draw[glowgold,line width=1.6pt] (9.934,0) to (9.934,0.9655);
\draw[glowgold,line width=1.6pt] (9.062,0) to (9.062,0.5517);
\draw[glowgold,line width=1.6pt] (10.806,0) to (10.806,0.5517);
\draw[glowgold,line width=1.6pt] (8.19,0) to (8.19,0.1379);
\draw[glowgold,line width=1.6pt] (8.3228,0) to (8.3228,0.4138);
\draw[glowgold,line width=1.6pt] (8.7008,0) to (8.7008,0.3448);
\draw[glowgold,line width=1.6pt] (9.2666,0) to (9.2666,0.4138);
\draw[glowgold,line width=1.6pt] (10.6014,0) to (10.6014,0.4138);
\draw[glowgold,line width=1.6pt] (11.1672,0) to (11.1672,0.3448);
\draw[glowgold,line width=1.6pt] (11.5452,0) to (11.5452,0.4138);
\draw[glowgold,line width=1.6pt] (11.678,0) to (11.678,0.1379);
\draw[glowgold,line width=1.6pt] (7.7213,0) to (7.7213,0.2759);
\draw[glowgold,line width=1.6pt] (8.2793,0) to (8.2793,0.2759);
\draw[glowgold,line width=1.6pt] (8.5231,0) to (8.5231,0.2759);
\draw[glowgold,line width=1.6pt] (9.1934,0) to (9.1934,0.2759);
\draw[glowgold,line width=1.6pt] (9.3951,0) to (9.3951,0.2759);
\draw[glowgold,line width=1.6pt] (9.5075,0) to (9.5075,0.2759);
\draw[glowgold,line width=1.6pt] (10.3605,0) to (10.3605,0.2759);
\draw[glowgold,line width=1.6pt] (10.4729,0) to (10.4729,0.2759);
\draw[glowgold,line width=1.6pt] (10.6746,0) to (10.6746,0.2759);
\draw[glowgold,line width=1.6pt] (11.3449,0) to (11.3449,0.2759);
\draw[glowgold,line width=1.6pt] (11.5887,0) to (11.5887,0.2759);
\draw[glowgold,line width=1.6pt] (12.1467,0) to (12.1467,0.2759);
\draw[glowgold,line width=1.6pt] (7.376,0) to (7.376,0.069);
\draw[glowgold,line width=1.6pt] (7.9386,0) to (7.9386,0.1379);
\draw[glowgold,line width=1.6pt] (8.9043,0) to (8.9043,0.069);
\draw[glowgold,line width=1.6pt] (9.1718,0) to (9.1718,0.1379);
\draw[glowgold,line width=1.6pt] (10.6962,0) to (10.6962,0.1379);
\draw[glowgold,line width=1.6pt] (10.9637,0) to (10.9637,0.069);
\draw[glowgold,line width=1.6pt] (11.9294,0) to (11.9294,0.1379);
\draw[glowgold,line width=1.6pt] (12.492,0) to (12.492,0.069);
\draw[black!55] (7.1,0) to (12.77,0);
\node[] at (7.318,-0.33) {$-6$};
\node[] at (8.626,-0.33) {$-3$};
\node[] at (9.934,-0.33) {$0$};
\node[] at (11.242,-0.33) {$3$};
\node[] at (12.55,-0.33) {$6$};
\node[] at (9.94,2.51) {$q=i$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 50.}} Full energy levels of the $8$ spins, from diagonalizing each excitation sector. Heights on a common scale show multiplicities. At zero energy the respective counts are $62$ and $28$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

There is also a short direct check which uses no graph reductions. Index the spin basis by binary strings of length $8$. Apply $-H_{\Gamma(q)}$ to a string by interchanging unlike bits on each of the $16$ edges and adding the resulting strings with coefficients in $\{\pm1,\pm q,\pm\bar q\}$. For each starting string and $k\le4$ take the squared norm after $k$ steps, replacing $\bar q$ by $q^{-1}$ in the Laurent polynomials. Summing over the $256$ strings and dividing by $256$ gives the normalized moment of order $2k$ by self-adjointness. The independent computation in \texttt{phase.py} gives $65760+592(q^2+q^{-2})$ at order $8$.

Let us cool these two arrays. The real array has the larger specific heat at high temperature by the eighth moment comparison. Cooling can reverse the order. Write $\beta=1/T$,
$$Z_q(\beta)=\tau(e^{-\beta H_{\Gamma(q)}}),\qquad C_q(T)=\frac{\beta^2}{8}\left(\frac{Z_q''}{Z_q}-\left(\frac{Z_q'}{Z_q}\right)^2\right)$$
where the specific heat is per spin. We have the following finite temperature comparison.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[A unique specific heat crossing]\label{heatcross}
For the $8$ spins the specific heats $C_1,C_i$ cross exactly once at positive temperature. The crossing is simple and occurs at
$$0.241826492350<T_*<0.241826492351$$
in the units of $H_{\Gamma(q)}$. We have $C_1(T)<C_i(T)$ for $0<T<T_*$ and $C_1(T)>C_i(T)$ for $T>T_*$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Put $H=H_{\Gamma(q)}$ for $q=1,i$. Each edge term has norm one and so $\|H\|\le16$. Compute
$$m_{2j}=2^{-8}\sum_u\|H^j e_u\|^2,\qquad 0\le j\le145$$
by the binary string rule just described. All vector entries are Gaussian integers. The odd moments vanish. For $r=0,1,2$ take the rational sums
$$P_r=\sum_{0\le k\le288,\ k+r\ {\rm even}}\frac{\beta^k m_{k+r}}{k!}$$
at the reciprocals of $1/5,1/2,0.241826,0.241827$. For $r=0,1,2$ the remaining Taylor tail satisfies
$$0<Z_q^{(r)}-P_r<\varepsilon=\frac{512\cdot80^{289}}{289!}<10^{-20}$$
since $\beta\le5$ and the successive ratios of the majorant terms in the tail are at most $80/290$. For a lower bound on $C_q(T)$ use
$$\frac{\beta^2}{8}\left(\frac{P_2}{P_0+\varepsilon}-\left(\frac{P_1+\varepsilon}{P_0}\right)^2\right)$$
and for the upper bound interchange $P_r$ and $P_r+\varepsilon$. Here are the strict rational bounds from \texttt{heateight.py}. Each ordered pair gives the lower and upper endpoints.
$$\begin{array}{c|c|c}
T&10^9 C_1(T)&10^9 C_i(T)\\
\hline
1/5&(101600000,101700000)&(147200000,147300000)\\
0.241826&(193499769,193499770)&(193500429,193500430)\\
0.241827&(193501988,193501989)&(193501307,193501308)\\
1/2&(372500000,372600000)&(253200000,253300000)
\end{array}$$
The middle rows give a crossing. At the two endpoints of the smaller interval in the statement, the same rational test gives opposite strict inequalities again. We show that no other crossing is possible.

Write $X=256 Z_1$ and $Y=256 Z_i$, so both functions are unnormalized traces. Put
$$A=(X''X-(X')^2)Y^2,\qquad B=(Y''Y-(Y')^2)X^2$$
so that $C_1-C_i$ has the sign of $A-B$. Write $a_j=A^{(2j)}(0)$ and $b_j=B^{(2j)}(0)$. We claim that their difference changes sign just once. The finite part of the calculation gives
$$\begin{array}{c|cccc}
j&0,1,2&3\le j\le47&48\le j\le60&j=60\\ \hline
\text{Comparison}&a_j=b_j&a_j>b_j&a_j<b_j&100b_{60}>234^2 b_{59}>0
\end{array}$$
by integer arithmetic. To reproduce it, start with $X^{(2j)}(0)=256m_{2j}$ for the real array and likewise for $Y$. For even functions $f,g$ use
$$(fg)^{(2j)}(0)=\sum_{k=0}^j{2j\choose 2k}f^{(2k)}(0)g^{(2j-2k)}(0)$$
and take $X''X-(X')^2=2X''X-(X^2)''/2$, with the same rule for $Y$.

To control the tail let $\lambda_1\ge\lambda_2$ be the two largest positive eigenvalues of the real Hamiltonian, counted with multiplicity, and let $\mu_1$ be the largest for the Fourier Hamiltonian. By symmetry of the spectra, for $j\ge1$ the numbers
$$u_j=X^{(2j)}(0)/2,\qquad v_j=Y^{(2j)}(0)/2$$
sum the powers of order $2j$ of the positive energies. In particular $R=u_{144}/u_{143}\le\lambda_1^2$. The same moment lists give
$$u_{96}<6.4^{192},\qquad u_{96}-R^{96}<5.2^{192},\qquad v_{96}<5.9^{192}$$
so $\lambda_1<6.4$, $\lambda_2<5.2$ and $\mu_1<5.9$. All these comparisons, including the narrower temperature interval, are checked over the rationals by \texttt{heatgrid.py}.

To see how the bounds enter, sum over the eigenvalues $r,s$ of $-H_{\Gamma(1)}$ with multiplicities. We have
$$X''X-(X')^2=\frac12\sum_{r,s}(r-s)^2e^{\beta(r+s)}$$
and the equal energies drop out. Multiplying by $Y^2$ adds two Fourier energies to each exponent. Every resulting sum has absolute value at most $\lambda_1+\lambda_2+2\mu_1<23.4$. Hence $a_{j+1}\le23.4^2 a_j$. The analogous expansion for $B$ writes $b_j$ as a positive weighted sum of even powers, so Cauchy-Schwarz gives
$$b_j^2\le b_{j-1}b_{j+1}$$
for $j\ge1$. Thus $b_{60}/b_{59}>23.4^2$ propagates to all later ratios, and $a_j<b_j$ for every $j\ge48$.

Finally divide the entire even series by $\beta^{94}$. We obtain
$$\frac{A-B}{\beta^{94}}=\sum_{j\ge3}\frac{a_j-b_j}{(2j)!}\,\beta^{2j-94}$$
whose derivative is strictly negative for $\beta>0$. Indeed the positive coefficients have exponents at most zero, the negative ones strictly positive exponents. Thus the crossing is unique and simple. Changing from $\beta$ to $T=1/\beta$ gives the stated orderings.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (8.52,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.6825) to (8.52,0.6825);
\node[anchor=east] at (-0.025,0.6825) {$0.1$};
\draw[black!17] (0,1.365) to (8.52,1.365);
\node[anchor=east] at (-0.025,1.365) {$0.2$};
\draw[black!17] (0,2.0475) to (8.52,2.0475);
\node[anchor=east] at (-0.025,2.0475) {$0.3$};
\draw[black!17] (0,2.73) to (8.52,2.73);
\node[anchor=east] at (-0.025,2.73) {$0.4$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (1.136,0) to (1.136,-0.065);
\node[anchor=north] at (1.136,-0.07) {$0.2$};
\draw[black!55] (2.84,0) to (2.84,-0.065);
\node[anchor=north] at (2.84,-0.07) {$0.5$};
\draw[black!55] (4.544,0) to (4.544,-0.065);
\node[anchor=north] at (4.544,-0.07) {$0.8$};
\draw[black!55] (6.248,0) to (6.248,-0.065);
\node[anchor=north] at (6.248,-0.07) {$1.1$};
\draw[black!55] (8.52,0) to (8.52,-0.065);
\node[anchor=north] at (8.52,-0.07) {$1.5$};
\draw[black!55] (0,0) to (8.52,0);
\draw[black!55] (0,0) to (0,2.73);
\node[anchor=west] at (8.54,0) {$T$};
\draw[glowblue,line width=1.1pt] plot coordinates {(0.284,0) (0.3158,0) (0.3476,0) (0.3794,0) (0.4112,0.0001) (0.443,0.0003) (0.4748,0.0008) (0.5067,0.0018) (0.5385,0.0036) (0.5703,0.0066) (0.6021,0.0111) (0.6339,0.0179) (0.6657,0.0273) (0.6975,0.0399) (0.7293,0.0563) (0.7611,0.0769) (0.7929,0.1021) (0.8247,0.1323) (0.8565,0.1676) (0.8884,0.2083) (0.9202,0.2543) (0.952,0.3056) (0.9838,0.362) (1.0156,0.4234) (1.0474,0.4893) (1.0792,0.5595) (1.111,0.6334) (1.1428,0.7106) (1.1746,0.7906) (1.2064,0.8729) (1.2382,0.9569) (1.27,1.042) (1.3019,1.1277) (1.3337,1.2136) (1.3655,1.299) (1.3973,1.3835) (1.4291,1.4668) (1.4609,1.5483) (1.4927,1.6277) (1.5245,1.7047) (1.5563,1.779) (1.5881,1.8504) (1.6199,1.9187) (1.6517,1.9838) (1.6836,2.0455) (1.7154,2.1037) (1.7472,2.1585) (1.779,2.2098) (1.8108,2.2576) (1.8426,2.302) (1.8744,2.343) (1.9062,2.3806) (1.938,2.4151) (1.9698,2.4465) (2.0016,2.4749) (2.0334,2.5004) (2.0652,2.5231) (2.0971,2.5433) (2.1289,2.5609) (2.1607,2.5762) (2.1925,2.5893) (2.2243,2.6002) (2.2561,2.6092) (2.2879,2.6163) (2.3197,2.6217) (2.3515,2.6254) (2.3833,2.6276) (2.4151,2.6284) (2.4469,2.6279) (2.4788,2.6261) (2.5106,2.6231) (2.5424,2.6191) (2.5742,2.6142) (2.606,2.6082) (2.6378,2.6015) (2.6696,2.5939) (2.7014,2.5857) (2.7332,2.5767) (2.765,2.5672) (2.7968,2.557) (2.8286,2.5464) (2.8604,2.5353) (2.8923,2.5237) (2.9241,2.5117) (2.9559,2.4994) (2.9877,2.4867) (3.0195,2.4738) (3.0513,2.4605) (3.0831,2.4471) (3.1149,2.4334) (3.1467,2.4195) (3.1785,2.4054) (3.2103,2.3912) (3.2421,2.3768) (3.274,2.3624) (3.3058,2.3478) (3.3376,2.3332) (3.3694,2.3185) (3.4012,2.3037) (3.433,2.289) (3.4648,2.2742) (3.4966,2.2593) (3.5284,2.2445) (3.5602,2.2297) (3.592,2.215) (3.6238,2.2002) (3.6556,2.1855) (3.6875,2.1708) (3.7193,2.1562) (3.7511,2.1417) (3.7829,2.1272) (3.8147,2.1128) (3.8465,2.0985) (3.8783,2.0843) (3.9101,2.0702) (3.9419,2.0562) (3.9737,2.0422) (4.0055,2.0284) (4.0373,2.0147) (4.0692,2.0011) (4.101,1.9876) (4.1328,1.9743) (4.1646,1.9611) (4.1964,1.9479) (4.2282,1.935) (4.26,1.9221) (4.2918,1.9094) (4.3236,1.8968) (4.3554,1.8843) (4.3872,1.872) (4.419,1.8598) (4.4508,1.8477) (4.4827,1.8358) (4.5145,1.824) (4.5463,1.8123) (4.5781,1.8008) (4.6099,1.7894) (4.6417,1.7782) (4.6735,1.767) (4.7053,1.7561) (4.7371,1.7452) (4.7689,1.7345) (4.8007,1.7239) (4.8325,1.7135) (4.8644,1.7032) (4.8962,1.693) (4.928,1.6829) (4.9598,1.673) (4.9916,1.6632) (5.0234,1.6535) (5.0552,1.644) (5.087,1.6345) (5.1188,1.6252) (5.1506,1.616) (5.1824,1.607) (5.2142,1.598) (5.246,1.5892) (5.2779,1.5805) (5.3097,1.5719) (5.3415,1.5634) (5.3733,1.555) (5.4051,1.5468) (5.4369,1.5386) (5.4687,1.5306) (5.5005,1.5226) (5.5323,1.5148) (5.5641,1.507) (5.5959,1.4994) (5.6277,1.4918) (5.6596,1.4844) (5.6914,1.4771) (5.7232,1.4698) (5.755,1.4626) (5.7868,1.4556) (5.8186,1.4486) (5.8504,1.4417) (5.8822,1.4349) (5.914,1.4282) (5.9458,1.4215) (5.9776,1.415) (6.0094,1.4085) (6.0412,1.4021) (6.0731,1.3958) (6.1049,1.3896) (6.1367,1.3834) (6.1685,1.3773) (6.2003,1.3713) (6.2321,1.3654) (6.2639,1.3595) (6.2957,1.3537) (6.3275,1.348) (6.3593,1.3423) (6.3911,1.3367) (6.4229,1.3311) (6.4548,1.3257) (6.4866,1.3203) (6.5184,1.3149) (6.5502,1.3096) (6.582,1.3044) (6.6138,1.2992) (6.6456,1.2941) (6.6774,1.289) (6.7092,1.284) (6.741,1.279) (6.7728,1.2741) (6.8046,1.2692) (6.8364,1.2644) (6.8683,1.2597) (6.9001,1.255) (6.9319,1.2503) (6.9637,1.2457) (6.9955,1.2411) (7.0273,1.2366) (7.0591,1.2321) (7.0909,1.2276) (7.1227,1.2232) (7.1545,1.2189) (7.1863,1.2146) (7.2181,1.2103) (7.25,1.206) (7.2818,1.2018) (7.3136,1.1977) (7.3454,1.1935) (7.3772,1.1894) (7.409,1.1854) (7.4408,1.1814) (7.4726,1.1774) (7.5044,1.1734) (7.5362,1.1695) (7.568,1.1656) (7.5998,1.1617) (7.6316,1.1579) (7.6635,1.1541) (7.6953,1.1503) (7.7271,1.1466) (7.7589,1.1429) (7.7907,1.1392) (7.8225,1.1355) (7.8543,1.1319) (7.8861,1.1283) (7.9179,1.1247) (7.9497,1.1211) (7.9815,1.1176) (8.0133,1.1141) (8.0452,1.1106) (8.077,1.1071) (8.1088,1.1037) (8.1406,1.1003) (8.1724,1.0969) (8.2042,1.0935) (8.236,1.0902)};
\draw[glowgold,line width=1.1pt] plot coordinates {(0.284,0.0001) (0.3158,0.0004) (0.3476,0.0014) (0.3794,0.0034) (0.4112,0.0072) (0.443,0.0137) (0.4748,0.0236) (0.5067,0.0376) (0.5385,0.0563) (0.5703,0.0801) (0.6021,0.1091) (0.6339,0.1434) (0.6657,0.1827) (0.6975,0.2267) (0.7293,0.2749) (0.7611,0.3267) (0.7929,0.3816) (0.8247,0.4388) (0.8565,0.4977) (0.8884,0.5577) (0.9202,0.6182) (0.952,0.6786) (0.9838,0.7384) (1.0156,0.7973) (1.0474,0.8547) (1.0792,0.9105) (1.111,0.9643) (1.1428,1.016) (1.1746,1.0654) (1.2064,1.1125) (1.2382,1.1572) (1.27,1.1994) (1.3019,1.2393) (1.3337,1.2768) (1.3655,1.312) (1.3973,1.345) (1.4291,1.3759) (1.4609,1.4048) (1.4927,1.4318) (1.5245,1.4569) (1.5563,1.4803) (1.5881,1.5021) (1.6199,1.5224) (1.6517,1.5413) (1.6836,1.5589) (1.7154,1.5752) (1.7472,1.5903) (1.779,1.6044) (1.8108,1.6174) (1.8426,1.6295) (1.8744,1.6407) (1.9062,1.6511) (1.938,1.6607) (1.9698,1.6695) (2.0016,1.6777) (2.0334,1.6851) (2.0652,1.692) (2.0971,1.6982) (2.1289,1.7039) (2.1607,1.7091) (2.1925,1.7138) (2.2243,1.7179) (2.2561,1.7216) (2.2879,1.7249) (2.3197,1.7278) (2.3515,1.7302) (2.3833,1.7323) (2.4151,1.734) (2.4469,1.7353) (2.4788,1.7363) (2.5106,1.737) (2.5424,1.7374) (2.5742,1.7375) (2.606,1.7373) (2.6378,1.7368) (2.6696,1.7361) (2.7014,1.7351) (2.7332,1.7339) (2.765,1.7324) (2.7968,1.7308) (2.8286,1.7289) (2.8604,1.7268) (2.8923,1.7246) (2.9241,1.7221) (2.9559,1.7195) (2.9877,1.7168) (3.0195,1.7139) (3.0513,1.7108) (3.0831,1.7076) (3.1149,1.7042) (3.1467,1.7008) (3.1785,1.6972) (3.2103,1.6935) (3.2421,1.6897) (3.274,1.6858) (3.3058,1.6818) (3.3376,1.6777) (3.3694,1.6735) (3.4012,1.6693) (3.433,1.665) (3.4648,1.6606) (3.4966,1.6561) (3.5284,1.6516) (3.5602,1.6471) (3.592,1.6424) (3.6238,1.6378) (3.6556,1.6331) (3.6875,1.6283) (3.7193,1.6235) (3.7511,1.6187) (3.7829,1.6139) (3.8147,1.609) (3.8465,1.6041) (3.8783,1.5992) (3.9101,1.5943) (3.9419,1.5893) (3.9737,1.5844) (4.0055,1.5794) (4.0373,1.5744) (4.0692,1.5694) (4.101,1.5645) (4.1328,1.5595) (4.1646,1.5545) (4.1964,1.5495) (4.2282,1.5445) (4.26,1.5395) (4.2918,1.5345) (4.3236,1.5295) (4.3554,1.5246) (4.3872,1.5196) (4.419,1.5147) (4.4508,1.5097) (4.4827,1.5048) (4.5145,1.4999) (4.5463,1.495) (4.5781,1.4901) (4.6099,1.4852) (4.6417,1.4804) (4.6735,1.4756) (4.7053,1.4707) (4.7371,1.466) (4.7689,1.4612) (4.8007,1.4564) (4.8325,1.4517) (4.8644,1.447) (4.8962,1.4423) (4.928,1.4376) (4.9598,1.433) (4.9916,1.4284) (5.0234,1.4238) (5.0552,1.4192) (5.087,1.4146) (5.1188,1.4101) (5.1506,1.4056) (5.1824,1.4011) (5.2142,1.3966) (5.246,1.3922) (5.2779,1.3878) (5.3097,1.3834) (5.3415,1.379) (5.3733,1.3747) (5.4051,1.3704) (5.4369,1.3661) (5.4687,1.3618) (5.5005,1.3576) (5.5323,1.3533) (5.5641,1.3492) (5.5959,1.345) (5.6277,1.3408) (5.6596,1.3367) (5.6914,1.3326) (5.7232,1.3285) (5.755,1.3245) (5.7868,1.3204) (5.8186,1.3164) (5.8504,1.3125) (5.8822,1.3085) (5.914,1.3046) (5.9458,1.3006) (5.9776,1.2968) (6.0094,1.2929) (6.0412,1.289) (6.0731,1.2852) (6.1049,1.2814) (6.1367,1.2776) (6.1685,1.2738) (6.2003,1.2701) (6.2321,1.2664) (6.2639,1.2627) (6.2957,1.259) (6.3275,1.2553) (6.3593,1.2517) (6.3911,1.2481) (6.4229,1.2445) (6.4548,1.2409) (6.4866,1.2373) (6.5184,1.2338) (6.5502,1.2303) (6.582,1.2268) (6.6138,1.2233) (6.6456,1.2198) (6.6774,1.2163) (6.7092,1.2129) (6.741,1.2095) (6.7728,1.2061) (6.8046,1.2027) (6.8364,1.1993) (6.8683,1.196) (6.9001,1.1926) (6.9319,1.1893) (6.9637,1.186) (6.9955,1.1827) (7.0273,1.1794) (7.0591,1.1762) (7.0909,1.1729) (7.1227,1.1697) (7.1545,1.1665) (7.1863,1.1633) (7.2181,1.1601) (7.25,1.1569) (7.2818,1.1538) (7.3136,1.1506) (7.3454,1.1475) (7.3772,1.1444) (7.409,1.1413) (7.4408,1.1382) (7.4726,1.1351) (7.5044,1.1321) (7.5362,1.129) (7.568,1.126) (7.5998,1.1229) (7.6316,1.1199) (7.6635,1.1169) (7.6953,1.1139) (7.7271,1.1109) (7.7589,1.108) (7.7907,1.105) (7.8225,1.102) (7.8543,1.0991) (7.8861,1.0962) (7.9179,1.0933) (7.9497,1.0904) (7.9815,1.0875) (8.0133,1.0846) (8.0452,1.0817) (8.077,1.0788) (8.1088,1.076) (8.1406,1.0731) (8.1724,1.0703) (8.2042,1.0675) (8.236,1.0647)};
\filldraw[glowblue] (1.136,0.6938) circle (0.079);
\filldraw[glowblue] (2.84,2.5425) circle (0.079);
\filldraw[glowgold] (1.136,1.0051) circle (0.079);
\filldraw[glowgold] (2.84,1.7282) circle (0.079);
\draw[glowblue,line width=1.1pt] (9.73,1.92) to (10.29,1.92);
\node[anchor=west] at (10.37,1.92) {$q=1$};
\draw[glowgold,line width=1.1pt] (9.73,1.38) to (10.29,1.38);
\node[anchor=west] at (10.37,1.38) {$q=i$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 51.}} Specific heat per spin from the full spectra of the two $8$-spin arrays. Dots mark the comparisons at $T=1/5,1/2$. The curves cross just once, at $T=0.24182649\ldots$, and approach each other again at high temperature.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For any $T>0$ the $2$-excitation trace itself is strictly higher at $q=1$ than at $q=i$. Indeed $Q$ has at most $2$ nonzero singular values, with squares $1,0$ at the first phase and $1/2,1/2$ at the second. Strict convexity in Corollary~\ref{isodilute} applies to these $2$ entries. For the full trace the high-temperature comparison already gives arbitrarily large examples by the tensor construction after Proposition~\ref{isofour}. In this enlargement the coupling is $\Gamma(q)\otimes I_n$. Every nonzero edge still has modulus $1/2$, but the enlarged cross matrix has zeros for $n>1$.

\smallskip
\noindent\textit{Fourier deformations of twice odd order.} The first variable moment can occur much later. Let $G$ be a finite abelian group of odd order $q\ge3$ and put $m=2q$. Write $\widehat G$ for the character group and take $x\in\mathbb T^G$. For $u,v\in\mathbb Z_2$, $r\in\widehat G$ and $s\in G$ consider the normalized Hadamard matrix
$$\Gamma(x)_{ur,vs}=\frac1{\sqrt{2q}}(-1)^{uv}r(s)x_s^u$$
obtained by deforming the tensor product of the Fourier matrices of $\mathbb Z_2$ and $G$. Orthogonality follows by summing first over $v$. A common factor in the phases is immaterial. At $q=3$ we can take $x=(1,a,b)$, giving the $2$-parameter Fourier family of order $6$.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\filldraw[fill=white,draw=black!27] (0.273,3.003) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.273,3.003) to (0.494,3.003);
\filldraw[fill=white,draw=black!27] (0.819,3.003) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.819,3.003) to (1.04,3.003);
\filldraw[fill=white,draw=black!27] (1.365,3.003) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.365,3.003) to (1.586,3.003);
\filldraw[fill=white,draw=black!27] (1.911,3.003) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.911,3.003) to (2.132,3.003);
\filldraw[fill=white,draw=black!27] (2.457,3.003) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.457,3.003) to (2.678,3.003);
\filldraw[fill=white,draw=black!27] (3.003,3.003) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.003,3.003) to (3.224,3.003);
\filldraw[fill=white,draw=black!27] (0.273,2.457) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.273,2.457) to (0.494,2.457);
\filldraw[fill=white,draw=black!27] (0.819,2.457) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.819,2.457) to (0.7085,2.6484);
\filldraw[fill=white,draw=black!27] (1.365,2.457) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.365,2.457) to (1.2545,2.2656);
\filldraw[fill=white,draw=black!27] (1.911,2.457) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.911,2.457) to (2.132,2.457);
\filldraw[fill=white,draw=black!27] (2.457,2.457) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.457,2.457) to (2.3465,2.6484);
\filldraw[fill=white,draw=black!27] (3.003,2.457) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.003,2.457) to (2.8925,2.2656);
\filldraw[fill=white,draw=black!27] (0.273,1.911) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.273,1.911) to (0.494,1.911);
\filldraw[fill=white,draw=black!27] (0.819,1.911) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.819,1.911) to (0.7085,1.7196);
\filldraw[fill=white,draw=black!27] (1.365,1.911) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.365,1.911) to (1.2545,2.1024);
\filldraw[fill=white,draw=black!27] (1.911,1.911) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.911,1.911) to (2.132,1.911);
\filldraw[fill=white,draw=black!27] (2.457,1.911) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.457,1.911) to (2.3465,1.7196);
\filldraw[fill=white,draw=black!27] (3.003,1.911) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.003,1.911) to (2.8925,2.1024);
\filldraw[fill=white,draw=black!27] (0.273,1.365) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.273,1.365) to (0.494,1.365);
\filldraw[fill=white,draw=black!27] (0.819,1.365) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.819,1.365) to (1.04,1.365);
\filldraw[fill=white,draw=black!27] (1.365,1.365) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.365,1.365) to (1.586,1.365);
\filldraw[fill=white,draw=black!27] (1.911,1.365) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.911,1.365) to (1.69,1.365);
\filldraw[fill=white,draw=black!27] (2.457,1.365) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.457,1.365) to (2.236,1.365);
\filldraw[fill=white,draw=black!27] (3.003,1.365) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.003,1.365) to (2.782,1.365);
\filldraw[fill=white,draw=black!27] (0.273,0.819) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.273,0.819) to (0.494,0.819);
\filldraw[fill=white,draw=black!27] (0.819,0.819) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.819,0.819) to (0.7085,1.0104);
\filldraw[fill=white,draw=black!27] (1.365,0.819) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.365,0.819) to (1.2545,0.6276);
\filldraw[fill=white,draw=black!27] (1.911,0.819) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.911,0.819) to (1.69,0.819);
\filldraw[fill=white,draw=black!27] (2.457,0.819) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.457,0.819) to (2.5675,0.6276);
\filldraw[fill=white,draw=black!27] (3.003,0.819) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.003,0.819) to (3.1135,1.0104);
\filldraw[fill=white,draw=black!27] (0.273,0.273) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.273,0.273) to (0.494,0.273);
\filldraw[fill=white,draw=black!27] (0.819,0.273) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (0.819,0.273) to (0.7085,0.0816);
\filldraw[fill=white,draw=black!27] (1.365,0.273) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.365,0.273) to (1.2545,0.4644);
\filldraw[fill=white,draw=black!27] (1.911,0.273) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (1.911,0.273) to (1.69,0.273);
\filldraw[fill=white,draw=black!27] (2.457,0.273) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (2.457,0.273) to (2.5675,0.4644);
\filldraw[fill=white,draw=black!27] (3.003,0.273) circle (0.2255);
\draw[glowblue,line width=1.1pt,->,>=stealth] (3.003,0.273) to (3.1135,0.0816);
\node[] at (1.638,-0.34) {$x=(1,1,1)$};
\filldraw[fill=white,draw=black!27] (7.533,3.003) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.533,3.003) to (7.754,3.003);
\filldraw[fill=white,draw=black!27] (8.079,3.003) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.079,3.003) to (8.3,3.003);
\filldraw[fill=white,draw=black!27] (8.625,3.003) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.625,3.003) to (8.846,3.003);
\filldraw[fill=white,draw=black!27] (9.171,3.003) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.171,3.003) to (9.392,3.003);
\filldraw[fill=white,draw=black!27] (9.717,3.003) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.717,3.003) to (9.938,3.003);
\filldraw[fill=white,draw=black!27] (10.263,3.003) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (10.263,3.003) to (10.484,3.003);
\filldraw[fill=white,draw=black!27] (7.533,2.457) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.533,2.457) to (7.754,2.457);
\filldraw[fill=white,draw=black!27] (8.079,2.457) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.079,2.457) to (7.9685,2.6484);
\filldraw[fill=white,draw=black!27] (8.625,2.457) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.625,2.457) to (8.5145,2.2656);
\filldraw[fill=white,draw=black!27] (9.171,2.457) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.171,2.457) to (9.392,2.457);
\filldraw[fill=white,draw=black!27] (9.717,2.457) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.717,2.457) to (9.6065,2.6484);
\filldraw[fill=white,draw=black!27] (10.263,2.457) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (10.263,2.457) to (10.1525,2.2656);
\filldraw[fill=white,draw=black!27] (7.533,1.911) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.533,1.911) to (7.754,1.911);
\filldraw[fill=white,draw=black!27] (8.079,1.911) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.079,1.911) to (7.9685,1.7196);
\filldraw[fill=white,draw=black!27] (8.625,1.911) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.625,1.911) to (8.5145,2.1024);
\filldraw[fill=white,draw=black!27] (9.171,1.911) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.171,1.911) to (9.392,1.911);
\filldraw[fill=white,draw=black!27] (9.717,1.911) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.717,1.911) to (9.6065,1.7196);
\filldraw[fill=white,draw=black!27] (10.263,1.911) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (10.263,1.911) to (10.1525,2.1024);
\filldraw[fill=white,draw=black!27] (7.533,1.365) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.533,1.365) to (7.754,1.365);
\filldraw[fill=white,draw=black!27] (8.079,1.365) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.079,1.365) to (8.079,1.586);
\filldraw[fill=white,draw=black!27] (8.625,1.365) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.625,1.365) to (8.625,1.144);
\filldraw[fill=white,draw=black!27] (9.171,1.365) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.171,1.365) to (8.95,1.365);
\filldraw[fill=white,draw=black!27] (9.717,1.365) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.717,1.365) to (9.717,1.144);
\filldraw[fill=white,draw=black!27] (10.263,1.365) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (10.263,1.365) to (10.263,1.586);
\filldraw[fill=white,draw=black!27] (7.533,0.819) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.533,0.819) to (7.754,0.819);
\filldraw[fill=white,draw=black!27] (8.079,0.819) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.079,0.819) to (7.8876,0.7085);
\filldraw[fill=white,draw=black!27] (8.625,0.819) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.625,0.819) to (8.4336,0.9295);
\filldraw[fill=white,draw=black!27] (9.171,0.819) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.171,0.819) to (8.95,0.819);
\filldraw[fill=white,draw=black!27] (9.717,0.819) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.717,0.819) to (9.9084,0.9295);
\filldraw[fill=white,draw=black!27] (10.263,0.819) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (10.263,0.819) to (10.4544,0.7085);
\filldraw[fill=white,draw=black!27] (7.533,0.273) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (7.533,0.273) to (7.754,0.273);
\filldraw[fill=white,draw=black!27] (8.079,0.273) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.079,0.273) to (8.2704,0.1625);
\filldraw[fill=white,draw=black!27] (8.625,0.273) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (8.625,0.273) to (8.8164,0.3835);
\filldraw[fill=white,draw=black!27] (9.171,0.273) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.171,0.273) to (8.95,0.273);
\filldraw[fill=white,draw=black!27] (9.717,0.273) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (9.717,0.273) to (9.5256,0.3835);
\filldraw[fill=white,draw=black!27] (10.263,0.273) circle (0.2255);
\draw[glowgold,line width=1.1pt,->,>=stealth] (10.263,0.273) to (10.0716,0.1625);
\node[] at (8.898,-0.34) {$x=(1,i,-i)$};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 52.}} The undeformed table and a deformation of order $6$. The phases at the lower $3$ rows are changed in matching positions of the two column blocks.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}\label{oddphases}
For this family the spectrum of $H_{\Gamma(x)}$ is independent of $x$ on each sector with at most $3$ excitations. In every sector all moments of orders less than $16$ are independent of $x$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
The empty sector has energy zero. With one excitation the assertion follows from unitarity. With $2$, the entrywise square has $q$ singular values $1/\sqrt q$ and $q$ zeros. Indeed squaring removes the sign, replaces $r(s)$ by $r(2s)$ and leaves $2$ identical columns for each $s$. Columns for distinct $s$ are orthogonal since doubling is bijective, and each has squared norm $1/(2q)$. Apply Theorem~\ref{isotwo}.

With $3$ excitations let $n$ count those in the rows with $u=1$. On these rows use the simultaneous eigenspaces of all translations $t_\chi(r)=r\bar\chi$, $\chi\in\widehat G$, with eigenvalues $\chi(p)$ indexed by $p\in G$. Let $S\subset G$ consist of those $s$ for which interchanging the $2$ column sites $(0,s),(1,s)$ has eigenvalue $-1$. We use the joint eigenspaces of these commuting operators. The antisymmetric line is spanned by the difference of the $2$ singly occupied states. Thus $n+|S|\le3$.

A move into the rows with $u=0$ leaves all $3$ labels fixed. A move from the column pair $s$ into the rows with $u=1$ has phase $x_s$ and replaces $(n,p,S)$ by
$$(n+1,p+s,S\mathbin{\triangle}\{s\})$$
since the row creation operator $\sum_r r(s)D_{1r}$ is multiplied by $\chi(s)$ under translation and the column annihilation operator is antisymmetric. In particular the parity of $n+|S|$ is conserved.

On the even part multiply the joint eigenspaces by the scalars
$$f(n,p,S)=\begin{cases}
1&\text{if }n+|S|=0,\\
x_{(p+\sum_{s\in S}s)/2}^2\big/\prod_{s\in S}x_s&\text{if }n+|S|=2
\end{cases}$$
where division by $2$ takes place in $G$. For a move into $u=1$ the ratio of target to source scalars is $x_s$. Indeed if $s\in S$ the numerator stays fixed, and otherwise we must start with $n=|S|=0$, hence $p=0$. Thus this diagonal unitary conjugates $H_{\Gamma(\mathbf1)}$ to $H_{\Gamma(x)}$ on the even part.

Interchanging the $2$ row groups and multiplying the columns by $(-1)^v\bar x_s$ changes $\Gamma(x)$ to $\Gamma(\bar x)$. On the spin space the interchange changes the parity by the number of row excitations, and the column phases change it by the number of column excitations. In fact each singly occupied column pair switches its symmetry and the other pairs are symmetric. The total change is odd. This reduces the odd part to the even part.

Finally each sector trace of order $d$ is a Laurent polynomial. An exponent vector $e$ in its support satisfies
$$e_s\in2\mathbb Z,\qquad \sum_s e_s=0,\qquad \sum_s e_s s=0\ \text{in }G,\qquad 2\sum_s|e_s|\le d$$
Indeed the $2$ columns at $s$ may be interchanged, all phases may be multiplied by a common scalar and the rows with $u=1$ may be shifted. Translating the rows multiplies $x_s$ by $\chi(s)$ for every $s$, so the third condition follows since the characters separate points. In a closed path the net transfer from pair $s$ into these rows is $e_s$, so the net transfer into the other rows is $-e_s$. This proves the last bound. For $d<16$ a nonzero exponent would therefore have just $2$ nonzero entries $2,-2$ at distinct indices with equal doubles, which is impossible.
\end{proof}

For each fixed $k$ there are non-isomorphic graphs whose symmetric $k$-th powers have the same spectrum \cite{AIP,BP}. Here one continuous family of weighted exchanges keeps the spectra fixed simultaneously for $1,2,3$ excitations. Even with all sectors present, the first $15$ moments cannot distinguish the phases.

We compute the first variable moment. Write $H(x)=H_{\Gamma(x)}$ and let $\mathbf1$ denote the list with all phases one. For an unordered pair $P=\{i,j\}$ in $G$, allowing $i=j$, put $X_P=x_i^2x_j^2$. Take $2$ distinct pairs $P,P'$ with the same sum in $G$. They are disjoint, and at most one has a repeated index since $q$ is odd. Put $d(P,P')=1$ if an index is repeated and $d(P,P')=2$ otherwise.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Group} & \textcolor{glowblue}{Common sum} & \textcolor{glowblue}{$P$} & \textcolor{glowblue}{$P'$} & \textcolor{glowblue}{Type}\\
\hline
$\mathbb Z_3$ & $0$ & $(0,0)$ & $(1,2)$ & $1$\\
\hline
$\mathbb Z_5$ & $0$ & $(0,0)$ & $(1,4)$ & $1$\\
\hline
$\mathbb Z_5$ & $0$ & $(1,4)$ & $(2,3)$ & $2$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 28.}} Equal-sum pairs, allowing a repeated index. In the first row the contribution is proportional to $|x_0^4-x_1^2x_2^2|^2$.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[The sixteenth moment]\label{sixphases}
For every odd $q\ge3$ we have
$$\tau(H(\mathbf1)^{16})-\tau(H(x)^{16})=\sum_{\{P,P'\}}c_{d(P,P')}(q)|X_P-X_{P'}|^2$$
where the sum runs over unordered choices as above and
$$\begin{aligned}
c_1(q)&=\frac{16384}{q^6}(6086371q^2-35749184q+52296148),\\
c_2(q)&=\frac{8192}{q^6}(402729129q^2-3760132768q+8750644632)
\end{aligned}$$
In particular the first moment depending on the phases has order $16$.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
By the exponent conditions in the proof of Theorem~\ref{oddphases}, each possible nonconstant monomial has the form $X_P\overline{X_{P'}}$. Indeed dividing the positive and negative multiplicities by $2$ gives $2$ pairs with equal sums. Fix the order $P,P'$ and extract this coefficient. We may suppose that $P'$ has distinct indices since reversing the choice conjugates the coefficient.

Write $A,B,C,D$ for the following moves, respectively. Move from columns in $P$ to rows $u=1$, from these rows to columns in $P'$, from these columns to rows $u=0$ and from there back to columns in $P$. Equality in the path length bound forces these directions. Each letter occurs $4$ times. Label the occurrences of $A$ and of $D$ independently by $2$ copies of $P$, and those of $B$ and of $C$ by $2$ copies of $P'$. Thus an index repeated in $P$ labels all $4$ occurrences of each corresponding letter. We have removed the phases and set aside the common factor $2^{16}/(2q)^8$.

For one such labeled word, consider the row group $u=1$. Restrict to the letters $A,B$ with signs $+,-$ respectively, giving a word $w$ of length $8$. Expand the one-site traces using the numbers $k$ of Lemma~\ref{isowords}. On each balanced block the sum over its row index $r$ gives $q$ if the sums of the $2$ lists of labels agree in $G$ and zero otherwise.

No block of length $2$ can occur since $P,P'$ are disjoint. A block of length $4$ must take precisely $P$ on the positive side and $P'$ on the negative side. Indeed equal doubles would force a common index, and equality $2i=h+l$ with $P=\{i,j\}$ and $P'=\{h,l\}$ forces $i=j$. This exhausts the possibilities. The full block contributes since the $2$ sums agree. Hence the row factor is
$$R(w)=qk(w)+q^2\sum_{\{I,J\}} k(w|_I)k(w|_J)$$
where each part of the unordered split uses exactly $P,P'$ as just described. The rows $u=0$ give the same rule with $C,D$ and the pairs interchanged.

For a fixed column label $s$ there are $2$ sites. Denote their creation operators by $D_0,D_1$ and put $D_-=D_0-D_1$ and $D_+=D_0+D_1$. Sum over the binary column indices directly. For $s\in P$ the factor is the normalized trace on these $2$ sites of the subword at $s$, with $A,D$ replaced by $D_-^*,D_+$. For $s\in P'$ the replacements for $B,C$ are $D_-,D_+^*$. Interchanging occupied and empty sites gives the same rule $D_-^*,D_+$ in the latter trace.

For clarity we give the finite summation producing the constants. Let $W_{AB},W_{CD}$ be the $2$ row factors, and $W_{BC},W_{AD}$ the products of the column factors belonging to $P',P$ respectively. Each depends only on the indicated $2$-letter subword and its labels. Set
$$S_d(q)=\sum W_{AB}W_{CD}W_{BC}W_{AD}$$
summing over the words and labelings for the fixed ordered choice $P,P'$ of type $d$. The following are the coefficients of $S_d(q)/q^2$ in ascending order, computed by \texttt{six.py}.
$$\begin{array}{|c|rrr|}\hline
d&1&q&q^2\\
 \hline
1&3346953472&-2287947776&389527744\\
2&280020628224&-120324248576&12887332128\\
 \hline
\end{array}$$
To reproduce the sum, choose the $A,B$ subword starting with $A$ and the $C,D$ subword arbitrarily. Interleave them with $A$ first, and multiply by $4$ by cyclicity. This gives $4\cdot35\cdot70\binom{15}{7}=63063000$ words counting multiplicities. For each letter with $2$ distinct labels choose the $2$ positions of the first label among its $4$ occurrences. Sum first over the choices for $B,D$ separately with those for $A,C$ fixed, then over $A,C$. Thus each step uses only the $70$ balanced $2$-letter subwords of length $8$.

The coefficient of $X_P\overline{X_{P'}}$ is $256S_d(q)/q^8=c_d(q)$. Pairing inverse monomials gives the claimed difference. The polynomial in $c_1(q)$ is negative at $3$ and positive and increasing from $5$ on. The pairs $\{0,0\},\{s,-s\}$ occur for every $s\ne0$.
\end{proof}

For the $2$-parameter Fourier family on $12$ sites we take $G=\mathbb Z_3$. Only the first type occurs, giving
$$\tau(H(x)^{16})-\tau(H(\mathbf1)^{16})=\frac{2851880960}{729}\sum_{s\in\mathbb Z_3}\left|1-\frac{x_s^4}{x_{s+1}^2x_{s-1}^2}\right|^2$$
There is an independent way to see the coefficient and to locate the first sector depending on the phases. Choose $P=\{0,0\}$ and $P'=\{1,2\}$. In $-\sqrt6 H(\mathbf1)/2$ keep just the $4$ directions of the proof and call the resulting matrix $R$. Each closed path of length $16$ makes $4$ moves of each kind. Its first exponent is $4$, and the column swaps and row shifts still preserve the directions, so only $(4,-2,-2)$ survives in the trace.

Starting at each configuration of $j$ excitations, propagate its basis vector $8$ times by $R$, using $\omega=e^{2\pi i/3}$ and $\omega^2=-1-\omega$. Summing $(R^8)_{IK}(R^8)_{KI}$ over configurations $I,K$ in this sector gives the traces of $R^{16}$. The program \texttt{six.py} obtains zero for $j\le3$ and
$$4917952512,\qquad -95442960384,\qquad -229620842496$$
for $j=4,5,6$ respectively. Complementary sectors agree by exchanging occupied and empty sites and reversing paths. Summing and multiplying by $2^{16}/(2^{12}6^8)$ recovers $c_1(3)$. In particular already $4$ excitations suffice to detect a change of phases.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\node[] at (0.4562,-0.27) {$0$};
\node[] at (1.3685,-0.27) {$1$};
\node[] at (2.2808,-0.27) {$2$};
\node[] at (3.1931,-0.27) {$3$};
\fill[glowblue] (3.7496,1.57) rectangle (4.4612,1.6036);
\node[] at (4.1054,-0.27) {$4$};
\fill[glowgold] (4.6619,1.57) rectangle (5.3735,0.9185);
\node[] at (5.0177,-0.27) {$5$};
\fill[glowgold] (5.5742,1.57) rectangle (6.2858,0.0026);
\node[] at (5.93,-0.27) {$6$};
\fill[glowgold] (6.4865,1.57) rectangle (7.1981,0.9185);
\node[] at (6.8423,-0.27) {$7$};
\fill[glowblue] (7.3988,1.57) rectangle (8.1104,1.6036);
\node[] at (7.7546,-0.27) {$8$};
\node[] at (8.6669,-0.27) {$9$};
\node[] at (9.5792,-0.27) {$10$};
\node[] at (10.4915,-0.27) {$11$};
\node[] at (11.4038,-0.27) {$12$};
\draw[black!53] (0,1.57) to (11.86,1.57);
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 53.}} Directed traces of $R^{16}$ by excitation number in the order $6$ example. The positive terms in sectors $4,8$ are much smaller than the negative middle terms.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

The sign change at $q=3$ has a consequence for the inverse problem. One scalar measurement detects whether the deformation is equivalent to the original Fourier matrix. We can also estimate how close the phases are to the ones giving equivalence.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{corollary}[Recognition of the Fourier matrix]\label{sixrigid}
Put $y_s=x_s^2$ and
$$D(y)=\min_{\chi\in\widehat G,\ z\in\mathbb T}\frac1q\sum_{s\in G}|y_s-z\chi(s)|^2,\qquad M(x)=\left|\tau(H(\mathbf1)^{16})-\tau(H(x)^{16})\right|$$
and let $a,b$ be the minimum and maximum of $|c_1(q)|,|c_2(q)|/2$, omitting the second number at $q=3$. Then
$$\frac{a q^3}4 D(y)\le M(x)\le b q^3 D(y)$$
In particular $M(x)=0$ exactly when $\Gamma(x)$ is equivalent to $\Gamma(\mathbf1)$ by row and column permutations and phase changes. Within this family the Fourier value is the minimum at $q=3$ and the maximum for $q\ge5$.
\end{corollary}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Both quadratic polynomials in Theorem~\ref{sixphases} are positive and increasing from $q=5$ on, as is seen by expanding at $5$. At $3$ only $c_1(3)<0$ enters. Thus there is no cancellation. Write $\widehat y(\chi)=q^{-1}\sum_s y_s\overline{\chi(s)}$. Character orthogonality gives
$$\sum_{i+j=k+l}|y_i y_j-y_k y_l|^2=2q^3\left(1-\sum_\chi|\widehat y(\chi)|^4\right)$$
by expanding the square over ordered indices. A term of the first type in the theorem occurs $4$ times on the left, and one of the second type occurs $8$ times. Hence $M(x)$ lies between $a/4$ and $b/4$ times this sum. Now put $t=\max_\chi|\widehat y(\chi)|$. Optimizing over $z$ gives $D(y)=2(1-t)$, while Parseval gives
$$1-t\le1-t^2\le 1-\sum_\chi|\widehat y(\chi)|^4\le1-t^4\le4(1-t)$$
proving the estimates.

If $y=z\chi$, choose $w^2=z$ and $\psi^2=\chi$, possible since $q$ is odd. Then $x_s=\pm w\psi(s)$. Interchanging the columns in each pair with a minus sign removes these signs. A common phase and a translation of the characters in the row group $u=1$ remove the other factors. Conversely equivalence preserves the spin spectrum, hence the moment.
\end{proof}

For example, take $G=\mathbb Z_3$ and $x=(e^{i\theta},1,1)$. At sum zero the contribution to $M(x)/|c_1(3)|$ is $|e^{4i\theta}-1|^2$. At each of the other sums it is $|1-e^{2i\theta}|^2$. Thus the scaled difference is $4\sin^2(2\theta)+8\sin^2\theta$. It vanishes exactly at the multiples of $\pi$, when the phase change can be absorbed by exchanging columns.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tikzpicture}[x=1cm,y=1cm,font=\footnotesize,inner sep=1.65pt]
\draw[black!17] (0,0) to (10.05,0);
\node[anchor=east] at (-0.025,0) {$0$};
\draw[black!17] (0,0.53) to (10.05,0.53);
\node[anchor=east] at (-0.025,0.53) {$3$};
\draw[black!17] (0,1.06) to (10.05,1.06);
\node[anchor=east] at (-0.025,1.06) {$6$};
\draw[black!17] (0,1.59) to (10.05,1.59);
\node[anchor=east] at (-0.025,1.59) {$9$};
\draw[black!17] (0,2.12) to (10.05,2.12);
\node[anchor=east] at (-0.025,2.12) {$12$};
\draw[black!55] (0,0) to (0,-0.065);
\node[anchor=north] at (0,-0.07) {$0$};
\draw[black!55] (2.5125,0) to (2.5125,-0.065);
\node[anchor=north] at (2.5125,-0.07) {$\pi/2$};
\draw[black!55] (5.025,0) to (5.025,-0.065);
\node[anchor=north] at (5.025,-0.07) {$\pi$};
\draw[black!55] (7.5375,0) to (7.5375,-0.065);
\node[anchor=north] at (7.5375,-0.07) {$3\pi/2$};
\draw[black!55] (10.05,0) to (10.05,-0.065);
\node[anchor=north] at (10.05,-0.07) {$2\pi$};
\draw[black!55] (0,0) to (10.05,0);
\draw[black!55] (0,0) to (0,2.12);
\node[anchor=west] at (10.07,0) {$\theta$};
\draw[sea,line width=1.1pt] plot coordinates {(0,0) (0.0644,0.0069) (0.1288,0.0273) (0.1933,0.061) (0.2577,0.1072) (0.3221,0.1651) (0.3865,0.2336) (0.451,0.3113) (0.5154,0.3968) (0.5798,0.4885) (0.6442,0.5847) (0.7087,0.6837) (0.7731,0.7839) (0.8375,0.8833) (0.9019,0.9805) (0.9663,1.0739) (1.0308,1.162) (1.0952,1.2437) (1.1596,1.3179) (1.224,1.3837) (1.2885,1.4406) (1.3529,1.4882) (1.4173,1.5264) (1.4817,1.5552) (1.5462,1.5751) (1.6106,1.5864) (1.675,1.59) (1.7394,1.5867) (1.8038,1.5776) (1.8683,1.5638) (1.9327,1.5464) (1.9971,1.5266) (2.0615,1.5058) (2.126,1.485) (2.1904,1.4654) (2.2548,1.4478) (2.3192,1.4333) (2.3837,1.4224) (2.4481,1.4156) (2.5125,1.4133) (2.5769,1.4156) (2.6413,1.4224) (2.7058,1.4333) (2.7702,1.4478) (2.8346,1.4654) (2.899,1.485) (2.9635,1.5058) (3.0279,1.5266) (3.0923,1.5464) (3.1567,1.5638) (3.2212,1.5776) (3.2856,1.5867) (3.35,1.59) (3.4144,1.5864) (3.4788,1.5751) (3.5433,1.5552) (3.6077,1.5264) (3.6721,1.4882) (3.7365,1.4406) (3.801,1.3837) (3.8654,1.3179) (3.9298,1.2437) (3.9942,1.162) (4.0587,1.0739) (4.1231,0.9805) (4.1875,0.8833) (4.2519,0.7839) (4.3163,0.6837) (4.3808,0.5847) (4.4452,0.4885) (4.5096,0.3968) (4.574,0.3113) (4.6385,0.2336) (4.7029,0.1651) (4.7673,0.1072) (4.8317,0.061) (4.8962,0.0273) (4.9606,0.0069) (5.025,0) (5.0894,0.0069) (5.1538,0.0273) (5.2183,0.061) (5.2827,0.1072) (5.3471,0.1651) (5.4115,0.2336) (5.476,0.3113) (5.5404,0.3968) (5.6048,0.4885) (5.6692,0.5847) (5.7337,0.6837) (5.7981,0.7839) (5.8625,0.8833) (5.9269,0.9805) (5.9913,1.0739) (6.0558,1.162) (6.1202,1.2437) (6.1846,1.3179) (6.249,1.3837) (6.3135,1.4406) (6.3779,1.4882) (6.4423,1.5264) (6.5067,1.5552) (6.5712,1.5751) (6.6356,1.5864) (6.7,1.59) (6.7644,1.5867) (6.8288,1.5776) (6.8933,1.5638) (6.9577,1.5464) (7.0221,1.5266) (7.0865,1.5058) (7.151,1.485) (7.2154,1.4654) (7.2798,1.4478) (7.3442,1.4333) (7.4087,1.4224) (7.4731,1.4156) (7.5375,1.4133) (7.6019,1.4156) (7.6663,1.4224) (7.7308,1.4333) (7.7952,1.4478) (7.8596,1.4654) (7.924,1.485) (7.9885,1.5058) (8.0529,1.5266) (8.1173,1.5464) (8.1817,1.5638) (8.2462,1.5776) (8.3106,1.5867) (8.375,1.59) (8.4394,1.5864) (8.5038,1.5751) (8.5683,1.5552) (8.6327,1.5264) (8.6971,1.4882) (8.7615,1.4406) (8.826,1.3837) (8.8904,1.3179) (8.9548,1.2437) (9.0192,1.162) (9.0837,1.0739) (9.1481,0.9805) (9.2125,0.8833) (9.2769,0.7839) (9.3413,0.6837) (9.4058,0.5847) (9.4702,0.4885) (9.5346,0.3968) (9.599,0.3113) (9.6635,0.2336) (9.7279,0.1651) (9.7923,0.1072) (9.8567,0.061) (9.9212,0.0273) (9.9856,0.0069) (10.05,0)};
\end{tikzpicture}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Figure 54.}} Scaled absolute sixteenth-moment difference for a single deformed phase of order $6$. Even at $\theta=\pi/2$, where the repeated zero index contributes nothing, the other sums detect the change.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

We can now locate the first sector detecting the deformation for every abelian group of odd order $q\ge3$. Write $Tr_j$ for the unnormalized trace with $j$ excitations.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{proposition}[$4$ excitations]\label{foursector}
The formula in Theorem~\ref{sixphases} holds with $\tau$ replaced by $Tr_4$ and $c_1,c_2$ replaced by
$$\begin{aligned}
b_1(q)&=\frac{2^{25}}{q^6}(36273q^2-199544q+276344),\\
b_2(q)&=\frac{2^{30}}{q^6}(17111q^2-161632q+386998)
\end{aligned}$$
Thus $4$ is the least excitation number distinguishing the Fourier matrix from every inequivalent deformation in this family. The Fourier matrix maximizes this sector moment even at $q=3$.
\end{proposition}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
Use the product state with density $\operatorname{diag}(1-p,p)$ at each site. Its expectation of $H(x)^{16}$ is
$$\sum_{j=0}^{4q}p^j(1-p)^{4q-j}Tr_j(H(x)^{16})$$
By Theorem~\ref{oddphases} the coefficient of $p^4$ in the difference between $2$ such expectations is exactly the difference of the traces with $4$ excitations.

Repeat the sum in Theorem~\ref{sixphases} using this state. Cyclic rotation is still valid for the full words since each move preserves the excitation number. The one-site weight of a nonempty balanced alternating word is $p$ if it starts with creation and $1-p$ otherwise. The weight vanishes for other balanced words. In the $2$-site factors use $D_-^*,D_+$ on $P$ and $D_-,D_+^*$ on $P'$, keeping the original orientations. Taking the coefficient of $p^4$ in the resulting sum gives the $2$ displayed polynomials after the common normalization, as computed by \texttt{six.py}. At $q=3$ the first coefficient also equals $4917952512\cdot2^{16}/6^8$ from the directed trace. Both quadratics have negative discriminant and positive leading coefficient. Corollary~\ref{sixrigid} now gives the assertion.
\end{proof}

\medskip
\noindent\textit{Planar rotators.} What happens to the reversal at order $6$ if the spins can turn freely in the plane? Use the same couplings, now with entries of modulus one, and take independent uniform phases $a_{ur},b_{vs}$ on the wires. Put
$$\Omega_x=\sum_{u,r,v,s}\bar a_{ur}(-1)^{uv}r(s)x_s^u b_{vs}$$
so that the real part is the planar interaction up to a choice of sign. The law of $\Omega_x$ is rotation invariant. Consequently the moment of order $2p$ of its real part is $2^{-2p}{2p\choose p}E|\Omega_x|^{2p}$. We retain the complex amplitude to simplify the constants.

\par\addvspace{9pt plus 10pt minus 3pt}
\noindent\begin{minipage}{\linewidth}
\begin{theorem}[The planar sixteenth moment]\label{planar16}
For every odd $q\ge3$ the moments $E|\Omega_x|^{2p}$ with $p<8$ are independent of $x$. With the pairs of Theorem~\ref{sixphases} we have
$$E|\Omega_{\mathbf1}|^{16}-E|\Omega_x|^{16}=\sum_{\{P,P'\}}A_{d(P,P')}(q)|X_P-X_{P'}|^2$$
where the coefficients are
$$\begin{aligned}
A_1(q)&=420^2\cdot24q^2(12q-33)^2,\\
A_2(q)&=2520^2\cdot16q^2(8q-33)^2.
\end{aligned}$$
Thus the maximum is attained precisely at the matrices equivalent to the Fourier matrix.
\end{theorem}
\end{minipage}\par\addvspace{9pt plus 10pt minus 3pt}

\begin{proof}
A monomial $\prod_s x_s^{e_s}$ surviving the phase averages must be balanced at each wire. Swapping the two columns at $s$ changes the sign of $x_s$. Multiplying all the $x_s$ by a scalar phase only rephases the rows with $u=1$, and multiplying them by a character permutes these rows. Thus, for a nonzero coefficient,
$$e_s\in2\mathbb Z,\qquad \sum_s e_s=0,\qquad \sum_s e_s s=0\ \text{in }G$$
as in the quantum calculation. The net exponent at label $s$ from rows with $u=1$ is $e_s$. Column balance forces the opposite excess among the rows with $u=0$. Hence $2\sum_s|e_s|\le2p$. Below order $16$ the only possible nonconstant term would have exponents $2,-2$ at distinct labels with equal doubles. Since $q$ is odd this cannot happen.

At order $16$ fix a monomial $X_P\overline{X_{P'}}$ with $P\ne P'$ of equal sum. Equality in the length bound forces the $8$ factors of $\Omega_x$ to use two copies of $P$ in rows $u=1$ and two copies of $P'$ in rows $u=0$. The conjugate factors use the reverse assignment. The multinomial counts on each side, for types $1,2$ respectively, are
$$\frac{8!}{4!2!2!}=420,\qquad \frac{8!}{(2!)^4}=2520$$
and the orderings on the two sides are independent.

For a label of multiplicity $k$ on either side the sum over its two column choices gives, up to complex conjugation,
$$E\left[(b_{0s}-b_{1s})^k(\bar b_{0s}+\bar b_{1s})^k\right]=\sum_{j=0}^k(-1)^j{k\choose j}^2$$
which is $-2$ for $k=2$ and $6$ for $k=4$. The products for the two types are therefore $6(-2)^2=24$ and $(-2)^4=16$.

The two groups of rows give conjugate factors. Consider the group $u=1$. In the partition expansion of Lemma~\ref{isowords}, the local weight of every balanced word of phases is one. The corresponding cumulant $\kappa_l$ of a block with $l$ occurrences of each sign satisfies
$$\kappa_l=1-\sum_{j=1}^{l-1}{l-1\choose j-1}{l\choose j}\kappa_j$$
by choosing the block containing the first positive occurrence and summing all partitions of the remaining balanced word. Thus the first four values are $1,-1,4,-33$.

Summing the character on a block gives $q$ if its positive and negative label sums agree, and zero otherwise. As in Theorem~\ref{sixphases}, disjointness rules out blocks of size $2$. A block of size $4$ must use $P$ against $P'$. Hence we have either the whole word or a split into two such blocks. A repeated pair gives ${4\choose2}$ choices on its side of the first block, and a distinct pair gives $2\cdot2$ choices. Dividing by $2$ to forget the order of the blocks gives $12$ splits for type $1$ and $8$ for type $2$. The respective row factors are
$$-33q+12q^2,\qquad -33q+8q^2$$
since $\kappa_2^2=1$. Squaring these factors and multiplying by the column products and the two multinomial counts gives the stated coefficients. Pairing a monomial with its conjugate gives $|X_P-X_{P'}|^2$ in the difference from the Fourier value. Both coefficients are strictly positive. The equality criterion now follows from Corollary~\ref{sixrigid}.
\end{proof}

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|}\hline
\textcolor{glowblue}{Group} & \textcolor{glowblue}{Row, type $1$} & \textcolor{glowblue}{Row, type $2$} & \textcolor{glowblue}{$A_1$} & \textcolor{glowblue}{$A_2$}\\ \hline
$\mathbb Z_3$ & $9$ & & $342921600$ & \\ \hline
$\mathbb Z_5$ & $135$ & $35$ & $77157360000$ & $124467840000$ \\ \hline
$\mathbb Z_7$ & $357$ & $161$ & $539568086400$ & $2633739494400$ \\ \hline
$\mathbb Z_9,\ \mathbb Z_3^2$ & $675$ & $351$ & $1928934000000$ & $12518010086400$ \\ \hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 29.}} Planar row factors and coefficients from a direct sum over characters in \texttt{planar.py}. At order $6$ every admissible comparison involves a repeated pair. The two groups of order $9$ give the same numbers.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

At $q=3$ each pair $\{s,s\}$ has a unique partner $\{s+1,s-1\}$. The formula reduces to
$$E|\Omega_{\mathbf1}|^{16}-E|\Omega_x|^{16}=342921600\sum_{s\in\mathbb Z_3}\left|1-\frac{x_s^4}{x_{s+1}^2x_{s-1}^2}\right|^2$$
so the planar maximum agrees with that for $4$ excitations. The minimum in the full quantum trace comes from summing over the other excitation sectors as well.

\section{Computational checks}

The programs are available on the authors' GitHub pages. Use Python $3.12$ with assertions enabled. From the directory containing the programs, install the packages with \texttt{python3 -m pip install -r requirements.txt} and run \texttt{python3 -B run.py}. The script compares $14$ CPU outputs with the corresponding logs. Counts and text must agree exactly. For decimal entries the allowed error is $10^{-10}$ in absolute value or $10^{-9}$ in relative value.

Run the other $3$ checks with \texttt{python3 -B pressure\_check.py}, \texttt{python3 -B crosscheck.py} and \texttt{python3 -B check6.py}.

The script \texttt{check6.py} checks the channel and response calculations on small spin systems. The script \texttt{pressure\_check.py} tests finite block compressions in the truncated-spectrum argument.

\noindent\textit{Quantum estimates.} The program \texttt{check\_IX.py} includes finite spin diagonalizations, all $24$ orders of $4$ pointers and $12$ skew and reset tests. The program \texttt{section\_seven.py} tests the rotation estimate on $300$ lists and checks the double commutator bound, reset identity, local compression and omitted transitions on $120$ systems of $3$ or $4$ qubits. The largest reset identity residual was below $2\cdot10^{-13}$ in the recorded run. We also test the weighted skew and omission bounds of Theorem~\ref{weighted}. Multiply $J,H_0,T$ by the same number $\min(1,N/(2Tr\,J_+))$ before computing the new cutoff. This leaves the Gibbs state unchanged and puts the cutoff below $1$. Of the $120$ systems, $66$ have positive retained rank after rescaling. The largest ratios to the respective bounds are below $0.000082$ and $0.027$. This test concerns the compression estimates alone.

The program \texttt{sharp.py} sums spin multiplicities at $T=1$, $\gamma=0.05,0.3,0.9$ and $N=100,1000,10000$ for Pauli and Ising spins. It checks both bounds of Proposition~\ref{sharp} and their Ising counterparts. The program \texttt{heisenberg.py} couples the spins of the $2$ sign classes for $N=40,160,640,1280$ and $b=0.6,1,1.6,2.5$. The largest recorded value of $(f_N-\Phi(l))/\gamma$ is about $1.444$. Here the retained rank is $3$, so the rank-zero estimate alone does not apply.

The program \texttt{mean8.py} uses $4$ $2$-qubit Gibbs systems, with checks of the score identity, binomial transition powers and a Gaussian version of the $2$ filters. It tests exchange spectra through order $32$. The program \texttt{press9.py} checks the phase prescription, diagonal response, support compression and determinant inequalities on $32$ ensembles. It tests the $2$ sharpness examples and runs $18$ quadratures for the shifted sinc kernel.

The program \texttt{clusters.py} checks the positive decomposition on small blocks. The tests in \texttt{modes.py} include local unitary averages, mode compression in complex bases and the gap in the $4$-site deformation. For the Paley example the record \texttt{cuda.json} from \texttt{accelerator.py} contains the full histogram. The CPU check in \texttt{crosscheck.py} compares it with a conditional convolution. The optional GPU computations are separate from the CPU runner.

The program \texttt{modegraph.py} enumerates all physical partitions for $7$ normalized Hadamard matrices. It uses the Walsh and Fourier matrices of orders $4,8$, the Fourier matrix of order $6$, the order $4$ deformation with $z=e^{0.6i}$, and a product of the form in Theorem~\ref{mixrigid} of order $8$. Among $12668$ matrix and partition choices it finds $39$ stochastic projections, checking the rank-one condition independently on the mode components. It tests the trace comparison of Theorem~\ref{mixgap} on one parameter vector per choice with a fixed seed and compares the empirical means for all $92$ matrix and block-size choices with the calculation in Theorem~\ref{mixrand}. These numerical tests use NumPy, an absolute tolerance of $10^{-10}$ and a threshold of $10^{-12}$ for graph adjacency. They illustrate the formulas and are independent of their proofs.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|}\hline
\textcolor{glowblue}{Order} & \textcolor{glowblue}{Tables} & \textcolor{glowblue}{Partitions per table} & \textcolor{glowblue}{Combinations}\\
\hline
$4$ & $3$ & $15$ & $45$\\
\hline
$6$ & $1$ & $203$ & $203$\\
\hline
$8$ & $3$ & $4140$ & $12420$\\
\hline
Total & $7$ &  & $12668$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 30.}} Enumeration of physical partitions for the mode graph. The middle counts are Bell numbers. All partitions are counted before any identifications by symmetry.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

The script \texttt{phase.py} checks the isospectral exchanges of Section~\ref{isoexchange} with integers and rational numbers. For orders $2,4,6,8$ it generates balanced words and the $2$ balanced partitions, evaluates their local coefficients recursively and reduces the unrestricted label sums by flatness and unitarity. The record \texttt{phase.log} lists the resulting powers of $m$ and the coefficient $4736$ of the double cycle. The script counts the admissible orders of the $4$ letters separately. On $8$ sites it also propagates each of the $256$ spin basis vectors for up to $4$ steps over the Laurent polynomials in $q$, checking each moment against the partition calculation. These tests use no temperature approximation.

The program \texttt{heateight.py} uses the same binary strings in the $9$ excitation sectors for the specific heat comparison. It represents the two parts of every Gaussian integer by Python integers, adds the squared norms through power $145$ and bounds the $3$ Taylor tails by the common rational majorant. It checks the moments through order $8$ and verifies all $8$ strict intervals using rational arithmetic. The plotted specific heats can also be obtained by diagonalizing those finite Hermitian sector matrices and taking $\beta^2/8$ times the energy variance in the Gibbs distribution.

The program \texttt{heatgrid.py} uses these same integer moments for the uniqueness argument in Proposition~\ref{heatcross}. It checks the signs through derivative order $120$, the ratio at that order and the three spectral bounds. It also compares the specific heats at both ends of the interval of length $10^{-12}$. On a uniform grid of $40000$ temperatures including $0.02$ and $200$ this places $45$ points below the crossing and $39955$ above it. The sign on the whole grid follows without subtracting nearly equal floating point values.

\par\addvspace{6.0pt plus 10pt minus 1pt}
\noindent\begin{minipage}{\linewidth}
\centering
\small
\begin{tabular}{|c|c|c|c|c|c|c|c|c|c|}\hline
\textcolor{glowblue}{Excitations} & \textcolor{glowblue}{$0$} & \textcolor{glowblue}{$1$} & \textcolor{glowblue}{$2$} & \textcolor{glowblue}{$3$} & \textcolor{glowblue}{$4$} & \textcolor{glowblue}{$5$} & \textcolor{glowblue}{$6$} & \textcolor{glowblue}{$7$} & \textcolor{glowblue}{$8$}\\
\hline
Sector size & $1$ & $8$ & $28$ & $56$ & $70$ & $56$ & $28$ & $8$ & $1$\\
\hline
Hops per configuration & $0$ & $4$ & $6,8$ & $8,12$ & $8,10,16$ & $8,12$ & $6,8$ & $4$ & $0$\\
\hline
\end{tabular}
\par\smallskip
\begin{minipage}{0.96\linewidth}
\small \textcolor{glowblue}{\textbf{Table 31.}} Work per initial configuration in the $8$-spin calculation. With $a,b$ excitations on the two layers, there are $a(4-b)+b(4-a)$ possible moves to unoccupied wires.
\end{minipage}
\end{minipage}\par\addvspace{6.0pt plus 10pt minus 1pt}

For Theorem~\ref{sixphases} and Proposition~\ref{foursector}, \texttt{six.py} enumerates the interleavings of the $2$ row words, grouping identical lists of the $4$ $2$-letter subwords. It evaluates the local traces and cumulants as integer polynomials in $p$. After dividing each row factor by $q$ it collects the coefficients of $1,q,q^2$ separately. The program evaluates at $p=1/2$ for the full normalized trace and extracts the coefficient of $p^4$ for the trace with $4$ excitations. It checks the bounds for signed $64$-bit products before the final sums, which use arbitrary precision integers. The independent computation on $12$ sites stores the $2$ integer matrices forming $R^8$ in the basis $1,\omega$. The record \texttt{six.log} includes the general coefficients multiplied by $q^6$ in ascending powers of $q$ and the directed traces by excitation number.

For Theorem~\ref{planar16} the program \texttt{planar.py} checks one example of each available type in each of the five groups of Table 29. It sums over all ordered lists of four row characters and all distinct permutations of each list on the conjugate side. The resulting polynomial in a root of unity is reduced modulo its cyclotomic polynomial. This gives the row factors independently of the cumulant expansion. The program also checks the column averages, the ordering counts and the resulting coefficients.

\medskip
\noindent\begin{minipage}{\linewidth}
\noindent TB: Researcher, Cergy. \href{https://github.com/teobanica}{github.com/teobanica}, \href{mailto:teo.banica@gmail.com}{teo.banica@gmail.com}\\
SPM: Researcher, Medellin. \href{https://github.com/sapinedamo}{github.com/sapinedamo}, \href{mailto:sapinedamoscience@gmail.com}{sapinedamoscience@gmail.com}
\end{minipage}
\end{document}